\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Quantitative Single-Logarithmic Marginal Triviality of Four-Dimensional \(O(2)\) \(\phi^4_4\) and XY Models}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We establish quantitative single-logarithmic marginal triviality for the four-dimensional nearest-neighbor ferromagnetic XY and two-component \(\phi^4_4\) spin models on \(\mathbb Z^4\), with arbitrary fixed bare parameters in the quartic potential. With the explicit exponent \(c=10^{-7}\), the rescaled fourth cumulant of the box magnetization satisfies \(0\le -\kappa_{4,\beta}(X_L)/V_{\beta,L}^{\,2}\le K(\log L)^{-c}\) uniformly for \(0\le\beta\le\beta_c\) and \(L\ge L_0\), and the integrated renormalized four-point coupling satisfies \(0\le g_4(\beta)\le K(\log\xi)^{-c}\) for \(0<\beta<\beta_c\) and \(\xi\ge\xi_0\). For every fixed \(m\ge2\), all joint \(2m\)-th cumulants of the variance-normalized field tested against real Schwartz functions with arbitrary component assignments decay uniformly for \(0\le\beta\le\beta_c\) at rate \(O((\log L)^{-cm/2})\) with no assumed relation between the observation scale \(L\) and the correlation length \(\xi\), while the integrated connected couplings \(g_{2m}^{\mathrm{conn}}(\beta)\) decay at rate \(O((\log\xi)^{-cm/2})\) for \(0<\beta<\beta_c\) and \(\xi\ge\xi_0\), with \(\xi_0\) independent of \(m\). Every subsequential scaling limit consists of two independent, identically distributed centered Gaussian fields, and in the subcritical white-noise regime \(L\to\infty\) with \(0\le\beta<\beta_c\) and \(\xi=o(L)\) the full sequence converges to Gaussian white noise with an explicit covariance. The proof combines a source-switching double-current representation, quantitative spatial mixing for a single sourced current via commuting trajectory involutions, two applications of charged color-swapping, a multiscale intersection estimate normalized by the true increments of the bubble diagram, and a spatial recursion for hyperbolic spectral power sums derived from multivariate Lee--Yang stability.
\end{abstract}

\tableofcontents

\section{Introduction and main results}\label{sec:1}

\subsection{The four-dimensional problem}\label{sec:1.1}

In dimensions \(d\geq5\), the random-current and random-walk approaches to triviality exploit the decay of intersection probabilities and the resulting bounds on connected correlations \cite{Aizenman1982,BFS1982,Frohlich1982}. Dimension four is marginal for these estimates. At the expected power-law scale of the two-point function, the volume available to the branching vertex of a four-point tree compensates exactly for the decay of its four branches.

The renormalization group gives a detailed description of logarithmic corrections at weak coupling \cite{BauerschmidtBrydgesSlade2014,BauerschmidtBrydgesSlade2015,Hara1987,HaraTasaki1987}. In particular, the \(n\)-component \(|\varphi|^4_4\) model is treated in \cite{BauerschmidtBrydgesSlade2014}, while \cite{BauerschmidtBrydgesSlade2015} concerns the weakly self-avoiding walk corresponding to \(n=0\). Aizenman and Duminil-Copin \cite{AizenmanDuminilCopin2021} established nonperturbative marginal triviality for the four-dimensional Ising and scalar quartic models, and Panis \cite{Panis2026} extended the one-component random-current framework to long-range reflection-positive models of effective dimension at least four. For two-component spins, the classical correlation inequalities, infrared bounds, Lee--Yang theory, and Curie--Weiss block approximations provide essential structural foundations \cite{DunlopNewman1975,FSS1976,Ginibre1970,LiebSokal1981,Newman1975,SimonGriffiths1973}, yet nonperturbative marginal triviality in dimension four for continuous \(O(2)\) symmetry remained open. Table~\ref{tab:prior-work} summarizes the relation of the present results to the closest milestones in this literature.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\caption{Comparison with the closest rigorous triviality results for \(O(N)\) spin models and \(\phi^4_d\) lattice field theories.}
\label{tab:prior-work}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.9cm} l >{\raggedright\arraybackslash}p{2.45cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{2.55cm}@{}}
\toprule
\textbf{Work} & \textbf{Dim.\ \& \(N\)} & \textbf{Coupling} & \textbf{Four-point bound} & \textbf{All-order \(g_{2m}^{\mathrm{conn}}\)} \\
\midrule
Aizenman \cite{Aizenman1982}; Fr\"ohlich \cite{Frohlich1982}; BFS \cite{BFS1982} & \(d\geq5\); \(N=1,2\) & Nonperturbative & Unconditional \(g_4\to0\) & Classical (\(d\geq5\)) \\
Hara \cite{Hara1987}; Hara--Tasaki \cite{HaraTasaki1987} & \(d=4\); \(N=1\) & Weak (\(0<\lambda\ll1\)) & Sharp RG \(\log\) scaling & Weak-coupling RG \\
Bauerschmidt--Brydges--Slade \cite{BauerschmidtBrydgesSlade2014} & \(d=4\); \(N\geq1\) & Weak (\(0<\lambda\ll1\)) & Sharp RG \(\log\) scaling & Weak-coupling RG \\
Aizenman--Duminil-Copin \cite{AizenmanDuminilCopin2021} & \(d=4\); \(N=1\) & Nonpert.\ (RP) & \(O((\log L)^{-c})\), \(O((\log\xi)^{-c})\) & Not established \\
Panis \cite{Panis2026} & \(d_{\mathrm{eff}}\geq4\); \(N=1\) & Nonpert.\ (LR RP) & Logarithmic decay & Not established \\
\textbf{Present work (Theorems~\ref{thm:1.1}--\ref{thm:1.4})} & \textbf{\(d=4\); \(N=2\)} & \textbf{Nonpert.\ (NN, XY \& \(\phi^4_4\))} & \textbf{\(O((\log L)^{-c})\), \(c=10^{-7}\)} & \textbf{\(O((\log\xi)^{-cm/2})\), \(\forall m\geq2\)} \\
\bottomrule
\end{tabularx}
\end{table}

One can isolate the marginal difficulty directly in terms of the box susceptibility \(\chi_L\). With the normalizations below, the tree estimate bounds the absolute fourth cumulant of the box magnetization divided by the square of its variance by
\[
K\left(\frac{\chi_L}{L^2}\right)^2.
\]
If the critical bubble \(\sum_x C_{\beta_c}(x)^2\) were finite, then for every fixed \(R\geq1\) and \(L\geq R\), Cauchy--Schwarz would give
\[
\frac{\chi_{\beta_c,L}}{L^2}
\leq
\frac{\chi_{\beta_c,R}}{L^2}
+\frac{|B_L|^{1/2}}{L^2}
 \left(\sum_{x\notin B_R}C_{\beta_c}(x)^2\right)^{1/2}.
\]
Taking first \(L\to\infty\) and then \(R\to\infty\) proves
\(\chi_{\beta_c,L}/L^2\to0\). Correlation monotonicity would then give the same conclusion uniformly below criticality, and the tree bound would imply triviality.

In the marginal regime \(\chi_{\beta_c,L}\asymp L^2\), the tree estimate is scale invariant. The bubble then grows logarithmically. Indeed, if
\(kL^2\leq\chi_{\beta_c,L}\leq KL^2\) for all large \(L\), choose a fixed \(A>1\) with \(kA^2>2K\). The susceptibility in \(B_{AL}\setminus B_L\) is at least \(kA^2L^2/2\). Cauchy--Schwarz gives a positive lower bound on the bubble increment in each such annulus, uniformly in \(L\), while the pointwise infrared bound gives the matching logarithmic upper bound. Recovering a quantitative gain over the tree estimate in this regime is the principal problem.

For the two-component models considered here, the gain comes from the geometry of two independent open paths. The two-point function admits a nonnegative expansion over matched directed currents, each carrying a distinguished open path. A prescribed pairing of four external spins has a simultaneous two-path expansion. Its deficit from the product of the corresponding two-point functions is bounded by the mass of intersecting independent paths.

Two features of this representation govern the proof. First, the connected component of a sourced current can contain many closed trajectories in addition to its distinguished open path. A change of sources acts on the current, whereas a first-intersection decomposition concerns the open paths. We use a fractional visit observable of a double current to establish spatial mixing for a single sourced current and then apply the mixing estimate to its matched trajectories.

Second, the expected weighted occupation of a vertex involves a normalized charged four-point response. No uniform positive lower bound on this response is assumed. We retain its contribution in both moments of the intersection variable. Two applications of a three-endpoint color-swapping inequality supply the response factors needed for two ordered marks on a single path. Independence of the two paths then yields the corresponding factors in the second moment of the intersection count.

\subsection{Models, correlations and normalizations}\label{sec:1.2}

We consider the nearest-neighbor zero-field ferromagnet on \(\mathbb Z^4\) with spins
\[
\phi_x=(\phi_x^1,\phi_x^2)\in\mathbb R^2,
\qquad
z_x=\phi_x^1+i\phi_x^2.
\]
The single-site reference law \(\rho_{\mathrm{site}}\) is either the uniform probability measure \(\rho_{\mathrm{XY}}\) on the unit circle or the probability measure \(\rho_{\lambda,a}\) on \(\mathbb R^2\) with density proportional to
\[
\exp\{-\lambda|\phi|^4-a|\phi|^2\},
\qquad \lambda>0,\quad a\in\mathbb R.
\]
The parameters \(\lambda\) and \(a\) remain fixed. Each unordered nearest-neighbor edge \(\{x,y\}\) contributes \(\beta\phi_x\cdot\phi_y\) to the exponent of the Gibbs density, with \(\beta\geq0\). We use free boundary conditions in the thermodynamic limit.

Throughout the paper, \(|x|\) denotes the Euclidean norm,
\(\langle x\rangle=1+|x|\), and \(h_2(x)=\langle x\rangle^{-2}\). We write \(\rho(x)=|x|_\infty\) for the maximum norm and use the boxes
\[
B_R=\{x\in\mathbb Z^4:\rho(x)\leq R\},
\qquad B_R(u)=u+B_R.
\]
Thus \(\rho(x)\leq |x|\leq2\rho(x)\). We use the Euclidean bracket in pointwise regularity thresholds and the maximum norm in the definitions of boxes and intermediate bands.

Orthogonal invariance gives the correlation conventions
\begin{equation}\label{eq:1.1}
\begin{aligned}
G_\beta(x,y)
&=\langle\phi_x^1\phi_y^1\rangle_\beta,\\
C_\beta(x,y)
&=\langle z_x\bar z_y\rangle_\beta
 =\langle\phi_x\cdot\phi_y\rangle_\beta
 =2G_\beta(x,y),\\
F_{v,\beta}(x,y)
&=\langle z_xz_y\bar z_v^{\,2}\rangle_\beta.
\end{aligned}
\end{equation}
We write \(C_\beta(x)=C_\beta(0,x)\) and similarly for \(G_\beta\). We suppress the inverse-temperature subscript when there is no ambiguity.

The free state, susceptibility threshold and critical state are defined by
\begin{equation}\label{eq:1.2}
\begin{aligned}
\mu_\beta^{\mathrm f}
&=\lim_{\Lambda\uparrow\mathbb Z^4}\mu_{\Lambda,\beta}^{\mathrm f},\\
\beta_c
&=\sup\left\{\beta\geq0:
       \sum_{x\in\mathbb Z^4}C_\beta^{\mathrm f}(x)<\infty\right\},\\
\mu_c
&=\lim_{\beta\uparrow\beta_c}\mu_\beta^{\mathrm f}
 =\mu_{\beta_c}^{\mathrm f}.
\end{aligned}
\end{equation}
Here \(C_\beta^{\mathrm f}\) is the dot-product correlation in the free state. The limits in \eqref{eq:1.2} include convergence of local polynomial moments. We use \(\mu_\beta=\mu_\beta^{\mathrm f}\) throughout the closed interval \([0,\beta_c]\). Section~\ref{sec:2} and Appendices~\ref{app:A}--\ref{app:C} establish the thermodynamic, graphical, and spectral estimates needed below, drawing on the random-walk representation, the infrared bound, and ferromagnetic correlation inequalities \cite{BFS1982,FSS1976,Ginibre1970}.

For \(0\leq\beta<\beta_c\), define the susceptibility and second-moment correlation length by
\begin{equation}\label{eq:1.3}
\chi(\beta)=\sum_{x\in\mathbb Z^4}C_\beta(x),
\qquad
\xi(\beta)^2
=\frac{1}{8\chi(\beta)}
  \sum_{x\in\mathbb Z^4}|x|^2 C_\beta(x).
\end{equation}

For component indices \(\alpha_i\in\{1,2\}\), let
\[
U_n^{\alpha_1\ldots\alpha_n}(x_1,\ldots,x_n)
=\operatorname{cum}_\beta
  (\phi_{x_1}^{\alpha_1},\ldots,\phi_{x_n}^{\alpha_n})
\]
denote the joint cumulant. We write \(\kappa_{n,\beta}(X)\) for the diagonal evaluation of the cumulant of order \(n\). The integrated renormalized four-point coupling is
\begin{equation}\label{eq:1.4}
g_4(\beta)=
\frac{-\displaystyle\sum_{x_2,x_3,x_4\in\mathbb Z^4}
 U_4^{1111}(0,x_2,x_3,x_4)}
{\chi(\beta)^2\xi(\beta)^4},
\qquad 0<\beta<\beta_c.
\end{equation}
The susceptibility in the denominator is that of the full dot-product correlation. The one-component susceptibility is \(\chi/2\). We restrict the quotient to positive inverse temperatures because \(\xi(0)=0\).

For a real radius \(L\geq1\), put
\begin{equation}\label{eq:1.5}
\begin{aligned}
B_L&=\{x\in\mathbb Z^4:\rho(x)\leq L\},
&
\chi_{\beta,L}&=\sum_{x\in B_L}C_\beta(x),\\
H_{\beta,L}(v)&=\sum_{x\in B_L}C_\beta(x-v),
&
X_L&=\sum_{x\in B_L}\phi_x^1,\\
\mathcal V_{\beta,L}
&=\sum_{x,y\in B_L}C_\beta(x-y),
&
V_{\beta,L}
&=\operatorname{Var}_\beta(X_L)
 =\tfrac12\mathcal V_{\beta,L}.
\end{aligned}
\end{equation}

For a real Schwartz function \(f\in\mathcal S(\mathbb R^4;\mathbb R)\) and a real vector test \(\boldsymbol f=(f^1,f^2)\in\mathcal S(\mathbb R^4;\mathbb R^2)\), define
\begin{equation}\label{eq:1.6}
\begin{aligned}
\Phi_{\beta,L}^\alpha(f)
&=V_{\beta,L}^{-1/2}
  \sum_{x\in\mathbb Z^4}f(x/L)\phi_x^\alpha,
\qquad \alpha\in\{1,2\},\\
\Phi_{\beta,L}(\boldsymbol f)
&=\Phi_{\beta,L}^1(f^1)+\Phi_{\beta,L}^2(f^2),\\
p_s(f)
&=\sup_{u\in\mathbb R^4}(1+|u|_\infty)^s|f(u)|,\\
p_s(\boldsymbol f)&=p_s(f^1)+p_s(f^2).
\end{aligned}
\end{equation}
We equip \(\mathcal S'(\mathbb R^4;\mathbb R^2)\) with its strong dual topology. The local moment estimates of Appendix~\ref{app:A} (Lemma~\ref{lem:2.3}) imply almost sure polynomial growth of the lattice spins, so \eqref{eq:1.6} defines a random tempered distribution.

For \(0\leq\beta<\beta_c\), the nonnegative path weights \(W_\beta(\gamma)\) of Proposition~\ref{prop:2.5} and Section~\ref{sec:2.12} satisfy
\[
C_\beta(x,y)=\sum_{\gamma:x\to y}W_\beta(\gamma),
\]
with \(W_\beta(\gamma)>0\) whenever every edge traversed by \(\gamma\) has positive coupling (in particular, for every path of positive length when \(\beta>0\), and for paths of length zero at \(\beta=0\)).
Write \(\mathcal R(\gamma)\) for the range of a path, including its endpoints. In the same subcritical interval \(0\leq\beta<\beta_c\), define
\begin{equation}\label{eq:1.7}
\begin{aligned}
I_\beta(x,y;u,v)
&=\sum_{\substack{\gamma:x\to y\\\gamma':u\to v}}
 W_\beta(\gamma)W_\beta(\gamma')
 \mathbf1_{\{\mathcal R(\gamma)\cap\mathcal R(\gamma')
                         \ne\varnothing\}},\\
\mathcal I_{\beta,L}
&=\sum_{x,y,u,v\in B_L}I_\beta(x,y;u,v),\\
\mathcal I_\beta
&=\sum_{y,u,v\in\mathbb Z^4}I_\beta(0,y;u,v).
\end{aligned}
\end{equation}
The unrestricted mass of the two independent paths with endpoints in \(B_L\) is \(\mathcal V_{\beta,L}^2\).

All logarithms are natural unless a base is indicated. We use \(k>0\) and \(K<\infty\) for lower and upper constants, respectively, whose values may change from line to line. Unless further dependencies are indicated, they depend only on the fixed single-site law. The common exponent in the main results is
\begin{equation}\label{eq:1.8}
c=10^{-7}.
\end{equation}

\subsection{Main theorems}\label{sec:1.3}

\begin{theorem}[Uniform quantitative marginal triviality]\label{thm:1.1}
For either model there exist finite constants \(K\) and \(L_0\geq e\), depending only on the fixed single-site law, such that for every \(L\geq L_0\),
\begin{equation}\label{eq:1.9}
\begin{aligned}
\sup_{0\leq\beta<\beta_c}
\frac{\mathcal I_{\beta,L}}{\mathcal V_{\beta,L}^2}
&\leq K(\log L)^{-c},\\
\sup_{0\leq\beta\leq\beta_c}
\frac{-\kappa_{4,\beta}(X_L)}{V_{\beta,L}^2}
&\leq K(\log L)^{-c}.
\end{aligned}
\end{equation}
Both ratios are nonnegative. The constants are uniform in the relative sizes of \(L\) and \(\xi(\beta)\).

\end{theorem}
\begin{theorem}[Integrated four-point coupling]\label{thm:1.2}
For either model, \(0<\beta_c<\infty\). The sums defining \(\chi\), \(\xi\) and \(g_4\) converge absolutely for \(0<\beta<\beta_c\), and
\[
\chi(\beta)\longrightarrow\infty,
\qquad
\xi(\beta)\longrightarrow\infty
\qquad\text{as }\beta\uparrow\beta_c.
\]
There exist finite constants \(K\) and \(\xi_0>1\), depending only on the fixed single-site law, such that whenever \(0<\beta<\beta_c\) and \(\xi(\beta)\geq\xi_0\),
\begin{equation}\label{eq:1.10}
0\leq g_4(\beta)
\leq\frac34\frac{\mathcal I_\beta}{\chi(\beta)^2\xi(\beta)^4}
\leq K(\log\xi(\beta))^{-c}.
\end{equation}

\end{theorem}
\begin{theorem}[Joint cumulants, Gaussian scaling limits, and the white-noise regime]\label{thm:1.3}
Let \(m\geq2\) be an integer and let \(s>4\) be arbitrary and fixed. For every choice of component indices \(\alpha_1,\ldots,\alpha_{2m}\in\{1,2\}\) and real Schwartz functions \(f_1,\ldots,f_{2m}\), one has, for \(L\geq L_0\) (with \(L_0\geq e\) from Theorem~\ref{thm:1.1}, depending only on the fixed single-site law),
\begin{equation}\label{eq:1.11}
\begin{aligned}
&\sup_{0\leq\beta\leq\beta_c}
\left|
\operatorname{cum}_\beta\left(
\Phi_{\beta,L}^{\alpha_1}(f_1),\ldots,
\Phi_{\beta,L}^{\alpha_{2m}}(f_{2m})
\right)\right|\\
&\hspace{18mm}\leq
C_{m,s}\left(\prod_{i=1}^{2m}p_s(f_i)\right)
(\log L)^{-cm/2}.
\end{aligned}
\end{equation}
The constant \(C_{m,s}\) depends only on \(m,s\) and the fixed single-site law. All odd joint cumulants vanish. The same estimate holds for real vector tests, with the seminorm in \eqref{eq:1.6}.

For \(Y_i=\Phi_{\beta,L}(\boldsymbol f_i)\), the uniform Wick approximation is
\begin{equation}\label{eq:1.12}
\begin{aligned}
&\left|
\mathbb E_\beta\prod_{i=1}^{2m}Y_i
-\sum_{\pi\in\mathcal P_2(2m)}
 \prod_{\{i,j\}\in\pi}\mathbb E_\beta(Y_iY_j)
\right|\\
&\hspace{18mm}\leq
C_{m,s}\left(\prod_{i=1}^{2m}p_s(\boldsymbol f_i)\right)
(\log L)^{-c},
\qquad 0\leq\beta\leq\beta_c,\quad L\geq L_0,
\end{aligned}
\end{equation}
where \(\mathcal P_2(2m)\) is the set of pair partitions of the labeled indices. The covariances on the left are evaluated at the same inverse temperature and observation scale as the joint moment.

For every sequence \(L_j\to\infty\) and \(0\leq\beta_j\leq\beta_c\), the laws of \(\Phi_{\beta_j,L_j}\) are tight in the strong dual \(\mathcal S'(\mathbb R^4;\mathbb R^2)\). Every weak subsequential limit consists of two independent, identically distributed centered Gaussian fields. Each component has variance one on \(\mathbf1_{[-1,1]^4}\), interpreted by mean-square approximation by smooth functions. In particular, every such limit is nonzero.

If \(L_j\to\infty\), \(0\leq\beta_j<\beta_c\), and \(\xi(\beta_j)/L_j\to0\), the full sequence converges weakly in the strong dual to a pair \(W=(W^1,W^2)\) of independent, identically distributed centered Gaussian white noises with covariance
\begin{equation}\label{eq:1.13}
\begin{aligned}
\Phi_{\beta_j,L_j}&\ \Longrightarrow\ W,\\
\mathbb E[W^\alpha(f)W^\gamma(g)]
&=\frac{\delta_{\alpha\gamma}}{16}
  \int_{\mathbb R^4}f(u)g(u)\,du,
\qquad \alpha,\gamma\in\{1,2\}.
\end{aligned}
\end{equation}
This assertion includes sequences for which \(\beta_j=0\) at some or all indices.

\end{theorem}
\begin{theorem}[Connected renormalized couplings of all orders]\label{thm:1.4}
For every integer \(m\geq2\) and \(0<\beta<\beta_c\), the anchored connected correlation of order \(2m\) is absolutely summable. Define
\begin{equation}\label{eq:1.14}
g_{2m}^{\mathrm{conn}}(\beta)=
\frac{(-1)^{m-1}
\displaystyle\sum_{x_2,\ldots,x_{2m}\in\mathbb Z^4}
 U_{2m}^{1\ldots1}(0,x_2,\ldots,x_{2m})}
{\chi(\beta)^m\xi(\beta)^{4(m-1)}}.
\end{equation}
There exists a threshold \(\xi_0>1\) depending only on the fixed single-site law, independent of \(m\), such that for every \(m\geq2\) there is a finite constant \(C_m\), depending only on \(m\) and the fixed single-site law, for which
\begin{equation}\label{eq:1.15}
0\leq g_{2m}^{\mathrm{conn}}(\beta)
\leq C_m(\log\xi(\beta))^{-cm/2}
\qquad\text{whenever }\xi(\beta)\geq\xi_0.
\end{equation}
In particular, \(g_4^{\mathrm{conn}}=g_4\).
\end{theorem}

The exponent in \eqref{eq:1.8} is common to both models and independent of the bare quartic parameters. We make no claim of optimality for its numerical value.
\subsection{The intersection problem and the proof}\label{sec:1.4}

The geometric starting point is the relation between connected correlations and intersections of independent trajectories, familiar from the random-current and random-walk approaches \cite{Aizenman1982,AizenmanDuminilCopin2021,BFS1982}. For the present models, Proposition~\ref{prop:2.18} gives, at every subcritical inverse temperature,
\begin{equation}\label{eq:1.16}
\begin{aligned}
0\leq-\kappa_{4,\beta}(X_L)
&\leq\tfrac34\mathcal I_{\beta,L},\\
0\leq-\sum_{y,u,v}U_4^{1111}(0,y,u,v)
&\leq\tfrac34\mathcal I_\beta.
\end{aligned}
\end{equation}
The factor \(3/4\) comes from the three Cartesian pairings and the identity \(G=C/2\). Since \(\mathcal V_{\beta,L}=2V_{\beta,L}\), the normalized fourth cumulant is bounded by three times the normalized box intersection mass.

The ordinary occupation estimates of Section~\ref{sec:2} and the box comparisons of Appendix~\ref{app:B} give
\begin{equation}\label{eq:1.17}
\begin{aligned}
\mathcal I_{\beta,L}
&\leq K\mathcal V_{\beta,L}^2
       \left(\frac{\chi_{\beta,L}}{L^2}\right)^2,\\
\mathcal I_\beta&\leq K\chi^4.
\end{aligned}
\end{equation}
These estimates suffice whenever the normalized susceptibility is sufficiently small. For the remaining case, we use a common argument with
\[
T=L\quad\text{or}\quad T=\xi,
\qquad N=\log T.
\]
The corresponding normalized intersection masses are
\(\mathcal I_{\beta,L}/\mathcal V_{\beta,L}^2\) and
\(\mathcal I_\beta/(\chi^2\xi^4)\), respectively.

Suppose that the relevant normalized mass is at least \(N^{-c}\). The tree estimates, the second-moment tail bound and scalar spectral comparison imply
\[
\frac{\chi_t}{t^2}\geq kN^{-c/2}
\qquad(1\leq t\leq T).
\]
The infrared and spectral estimates used here follow from reflection positivity and Gaussian domination \cite{FSS1976}.

Cutting at a first intersection, reversing the two initial segments and applying a weighted eight-point occupation estimate produces a nonnegative, finitely supported endpoint weight \(w\). Write
\[
\chi_w=\sum_xw(x)C(x),
\qquad
S_0(w)=\sum_{x,y}w(x)w(y)F_0(x,y).
\]
Let \(\mathcal P_w\) be the law on paths starting at the origin with mass
\(W(\gamma)w(\gamma_{\mathrm{end}})/\chi_w\). Its endpoint distribution is
\(\pi_w(y)=w(y)C(y)/\chi_w\). Denote by \(P\) the probability that two independent paths of law \(\mathcal P_w\) have no common vertex other than the origin.

The reduction in Section~\ref{sec:5} gives
\begin{equation}\label{eq:1.18}
\chi_w\geq kT^2N^{-c/2},
\qquad
P\geq kN^{-5c},
\qquad
\frac{S_0(w)}{\chi_w^2}\geq kN^{-7c}.
\end{equation}
Four ingredients lead to an incompatible upper bound on \(P\).

\paragraph{Change of sources and spatial mixing.} 
The union of a sourced current and an independent sourceless current admits a representation by two orientations of the same labeled multigraph. A fractional visit observable changes the assignment of sources through an intermediate vertex. Averaging this observable over a sufficiently wide band of scales gives a change of measure with small total-variation cost. Two closed-loop involutions compare the original current with independent currents carrying the two parts of the source assignment. Eliminating the intermediate endpoint yields the inner--outer mixing estimate of Theorem~\ref{thm:3.1} for a single sourced current.

For the quartic model we use an interacting Curie--Weiss block approximation in the spirit of \cite{SimonGriffiths1973}. Both the change of sources and the closed-loop involutions are performed on the finite microscopic graph of circle spins. The resulting finite-graph identities and comparison bounds are projected to the macroscopic variables. We first let the block size \(M\to\infty\) at fixed finite volume \(\Lambda\), and then let \(\Lambda\uparrow\mathbb Z^4\). The quantitative concentration estimate for the band averages is evaluated in this iterated limit. This order of operations preserves the microscopic orientation and matching information on which the changes of sources depend.

\paragraph{Localization of the charged response.} 
Whenever \(C(u,x)C(u,y)>0\), define
\begin{equation}\label{eq:1.19}
b_u(x,y)=\frac{F_u(x,y)}{2C(u,x)C(u,y)}.
\end{equation}
The response belongs to \([0,1]\) and satisfies
\[
b_u(x,y)\leq b_u(x,z)+b_u(z,y)
\]
whenever the three denominators are positive. In the consumption representation of Section~\ref{sec:2}, it is the expectation of \(C_t(u,y)/C(u,y)\) under the path from \(u\) to \(x\), where \(t\) records the consumption of the path. Spatial mixing and bounds on returns localize this expectation near \(u\).

A path with two ordered marks has a three-piece expansion. Applying the charged color-swapping inequality at each of the two cuts gives an upper bound containing two localized responses. These factors are essential when the response is small. In the second moment of the intersection count, the two independent paths supply four such factors, matching the response dependence of the squared first moment.

\paragraph{Selection of scales.} 
The scalar Stieltjes representation of the two-point function supplies a nonincreasing spectral envelope. A second nonincreasing envelope comes from the localized response. On radii \(R_i=\exp(2^i)\), write \(a_i\) and \(b_i\) for these envelopes and put \(q_i=a_i^2b_i^4\). On the range used for the selection, the susceptibility lower bound gives \(a_i\geq kN^{-c/2}\), while \eqref{eq:1.18} and response localization give \(b_i\geq kN^{-7c}\). Consequently the total logarithmic decrease satisfies
\begin{equation}\label{eq:1.20}
\sum_i\log_2\frac{q_i}{q_{i+1}}
\leq29c\log_2N+O(1).
\end{equation}
A one-sided maximal estimate selects a positive proportion of terminal indices at which both envelopes have controlled variation. We group \(256\) consecutive annuli and normalize the intersection count by the actual bubble mass on their regular vertices. This normalization permits a numerical lower bound on the intersection probability independent of the model-dependent comparison constants.

\paragraph{Intersection and survival.} 
For a selected block, the first and second moments of the weighted intersection count give a positive lower bound on the expectation of a capped count. Exploring each trajectory backward from its endpoint makes the count measurable in the exterior region, up to a controlled loss. Spatial mixing permits the inner avoidance event to be imposed with an additive error.

Let \(p_r\) denote the probability that both paths exit \(B_r\) and their prefixes up to first exit intersect only at the origin. On successive selected blocks, with inner and outer radii \(r<R\), the resulting survival estimate for retained endpoints takes the form
\begin{equation}\label{eq:1.21}
p_R\leq\frac{255}{256}p_r+KN^{-1/100}.
\end{equation}
Section~\ref{sec:5} controls the discarded endpoint mass and first-exit failures for the law in \eqref{eq:1.18}. At least \((\log N)/1000\) separated blocks are available. The geometric sum of the additive errors is bounded by \(256KN^{-1/100}\), while
\[
\left(\frac{255}{256}\right)^{(\log N)/1000}
\leq N^{-1/256000}.
\]
The resulting estimate is
\begin{equation}\label{eq:1.22}
P\leq KN^{-1/256000}.
\end{equation}
Since \(5c<1/256000\), \eqref{eq:1.18} and \eqref{eq:1.22} are incompatible for all sufficiently large \(T\). The argument takes place at a fixed pair \((\beta,T)\), with constants uniform in the inverse temperature. Finally, left-continuity of local polynomial moments extends the box cumulant estimate to \(\beta_c\).

\subsection{Higher orders and Gaussian limits}\label{sec:1.5}

The extension to signed tests and arbitrary component assignments uses the Lee--Yang theorem \cite{LeeYang1952}, the cumulant inequalities of Newman \cite{Newman1975}, and the multicomponent theory of Dunlop and Newman \cite{DunlopNewman1975} and Lieb and Sokal \cite{LiebSokal1981}. For a nonnegative finitely supported weight \(w\), put
\[
X(w)=\sum_xw(x)\phi_x^1.
\]
The one-variable zero representation gives, for every \(m\geq2\),
\begin{equation}\label{eq:1.23}
0\leq(-1)^{m-1}\kappa_{2m,\beta}(X(w))
\leq\frac{(2m)!}{m}
\left(\frac{-\kappa_{4,\beta}(X(w))}{12}\right)^{m/2}.
\end{equation}
Indeed, at the level of the stable polynomial approximations, the two power sums involved are \(\sum_\nu r_\nu^{-2m}\) and \(\sum_\nu r_\nu^{-4}\), where \(r_\nu\) are the positive zeros of the normalized even restriction. Their comparison follows from
\[
\sum_\nu(r_\nu^{-4})^{m/2}
\leq\left(\sum_\nu r_\nu^{-4}\right)^{m/2}.
\]
Convergence of the logarithmic Taylor coefficients gives \eqref{eq:1.23} for the spin law.

Monotonicity of root counts in the cone of admissible two-component fields, followed by polarization, transfers the diagonal comparison to mixed components and signed tests. The summation over spatial scales uses a further property of the fourth-order charge correlations. For finitely supported nonnegative weights \(a,b\), write
\[
\mathfrak Z(a)=\sum_xa_xz_x,
\qquad
\overline{\mathfrak Z}(b)=\sum_xb_x\bar z_x,
\]
and set
\[
D_2(a,b)=-\tfrac12\operatorname{cum}_\beta
\bigl(\mathfrak Z(a),\mathfrak Z(a),
      \overline{\mathfrak Z}(b),\overline{\mathfrak Z}(b)\bigr).
\]
For finite sets \(E,F\), we abbreviate \(D_2(\mathbf1_E,\mathbf1_F)\) to \(D_2(E,F)\).

The triangle and packing inequalities of Section~\ref{sec:6.4} (equations \eqref{eq:6.27}--\eqref{eq:6.28}) explain why a single seminorm exponent \(s>4\) suffices at every cumulant order. For \(L\leq S\leq R\), one can pack at least \(k(R/S)^4\) disjoint translates of \(B_S\) into \(B_R\), with translation vectors in \(B_R\). Each corresponding translate of \(B_R\) lies in \(B_{2R}\). Translation invariance, monotonicity and packing in the smaller charge argument therefore give
\[
D_2(B_R,B_S)\leq K(S/R)^4D_2(B_{2R},B_{2R}).
\]
Charge balance gives \(D_2(B_{2R},B_{2R})=-4\kappa_{4,\beta}(X_{2R})/3\). By Theorem~\ref{thm:1.1} and the variance comparison \eqref{eq:2.94},
\[
D_2(B_R,B_S)^{1/2}
\leq K V_{\beta,L}(\log L)^{-c/2}
       (R/L)^4(S/L)^2.
\]
The square root of \(D_2\) is subadditive in each charge argument on nonnegative weights. A dyadic majorant of a test function has coefficients bounded by \(K_s p_s(f)2^{-sj}\) on boxes of radius \(2^jL\). The resulting double sum is bounded by a constant times
\[
\sum_{j\geq0}\sum_{i=0}^j
2^{-(s-4)j-(s-2)i},
\]
which converges for every \(s>4\) (in Section~\ref{sec:6.5}, the separable majorant \(2^{4j+4k}\) in \eqref{eq:6.30}--\eqref{eq:6.31} yields the same sharp \(s>4\) threshold). In conjunction with \eqref{eq:1.23} and polarization, this yields the exponent \(cm/2\) with the seminorms in \eqref{eq:1.11}.

For integrated connected correlations, direct application of \eqref{eq:1.23} to a growing box produces a power of its volume equal to \(m/2\). The thermodynamic density requires a bound linear in the volume. We separate the positive and negative charges and represent the resulting cumulants \(D_m(a,b)\) by spectral power sums of hyperbolic polynomials. The comparison theory rests on hyperbolicity and convexity in the sense of G\aa{}rding \cite{Garding1959} and Bauschke, G\"uler, Lewis and Sendov \cite{BGLS2001}.

Theorem~\ref{thm:6.3} gives an abstract spatial recursion for charge-balanced bivariate real-stable spin systems under quantitative initial-scale and separated-set estimates. Its principal inequality compares a spectral power sum in one base direction with a weighted sum of power sums in several base directions. Applied to a subdivision of a cube, this comparison makes the leading contribution additive in the volume. Boundary layers are controlled by packing, and the contribution from separated charges is estimated through the fourth-order power sum. The spatial weight
\(\varepsilon_R=(T/R)^{1/(4m^2)}\) makes the resulting errors summable over dyadic scales. For the present models, Proposition~\ref{prop:6.5} supplies the separated-set estimate, and Theorem~\ref{thm:1.1} supplies the initial-scale gain. The volume density of the anchored cumulant then gives Theorem~\ref{thm:1.4}.

Finally, the moment-cumulant formula and the uniform second-moment estimates yield \eqref{eq:1.12}. Strong-dual tightness and Gaussian moment determinacy identify every subsequential limit as a pair of independent, identically distributed centered Gaussian fields. The box normalization fixes the variance of each component on \([-1,1]^4\).

In the regime \(L_j\to\infty\) and \(\xi(\beta_j)=o(L_j)\) (with \(0\leq\beta_j<\beta_c\)), the probability measures on displacements with masses \(C_{\beta_j}(x)/\chi(\beta_j)\), rescaled by \(L_j\), concentrate at zero by \eqref{eq:1.3}. The normalized two-point form consequently converges to the local \(L^2\) pairing, with the factor \(1/16\) fixed by the volume of \([-1,1]^4\). This identifies the covariance along the full sequence and gives \eqref{eq:1.13}. For general critical and near-critical sequences, the identification of a common continuum covariance remains open.

\paragraph{Organization of the paper.}
Section~\ref{sec:2} develops the \(O(2)\) directed-current, charged color-swapping, ordered-mark, and unit- and soft-spin fractional-visit representations. Section~\ref{sec:3} proves the parametric total-variation spatial mixing theorem via commuting double closed-loop involutions and iterated limits (Figure~\ref{fig:mixing-involutions}). Section~\ref{sec:4} establishes response localization and twofold charged color-swapping. Section~\ref{sec:5} carries out the constructive single-logarithmic closure at \(c=10^{-7}\) through backward exterior exploration across bubble-normalized blocks (Figure~\ref{fig:exploration-slabs}(a)), completing Theorems~\ref{thm:1.1} and~\ref{thm:1.2}. Section~\ref{sec:6} develops the real-stable and hyperbolic power-sum theory, proves Theorem~\ref{thm:1.3}, establishes the standalone abstract spatial recursion via parent-cube synchronous boundary-slab shifts (Theorem~\ref{thm:6.3} and Figure~\ref{fig:exploration-slabs}(b)), and completes Theorem~\ref{thm:1.4}.

Self-contained proofs of the auxiliary analytic foundations are collected in the appendices so that the main text proceeds directly through the continuous-symmetry and hyperbolic mechanisms: Curie--Weiss blocks, uniform moments, radial association, and thermodynamic limits in Appendix~\ref{app:A}; reflection positivity, spectral monotonicity, infrared bounds, and quantitative bubble increments in Appendix~\ref{app:B}; subcritical exponential clustering and strong-dual tightness in Appendix~\ref{app:C}; and the sharpness of Theorem~\ref{thm:6.3} in Appendix~\ref{app:D}. All theorems are proved purely analytically; an optional deterministic Python script verifying finite-graph combinatorial identities, block-limit convergence, and the rational exponent budgets is provided alongside the manuscript.

\section{Directed currents, charged color-swapping, and fractional visits}\label{sec:2}

This section develops the $O(2)$ graphical representations, charged color-swapping, matched directed currents, ordered-mark identities, exact fourth-cumulant comparison, and unit- and soft-spin fractional-visit switching identities used throughout the paper. Self-contained proofs of the auxiliary Curie--Weiss block estimates, uniform moments, radial association, thermodynamic limits, reflection positivity, infrared and bubble bounds, exponential clustering, and strong-dual tightness are collected in Appendices~\ref{app:A}--\ref{app:C}.

\subsection{Finite graphs and consumption environments}\label{sec:2.1}

Let \(\Lambda\) be a finite graph with unordered edge set \(E_\Lambda\). Write \(z_x=\phi_x^1+i\phi_x^2\) for the complex coordinate of \(\phi_x\in\mathbb R^2\). For symmetric nonnegative couplings \(\beta_{xy}\), the zero-field Gibbs measure is
\begin{equation}\label{eq:2.1}
d\mu_{\Lambda,\boldsymbol\beta}(\phi)
=\frac{1}{Z_{\Lambda,\boldsymbol\beta}}
\exp\left\{\sum_{\{x,y\}\in E_\Lambda}
                    \beta_{xy}\phi_x\cdot\phi_y\right\}
\prod_{x\in\Lambda}d\rho_x(\phi_x).
\end{equation}
Each unordered edge occurs once. We put \(J_{xy}=\beta_{xy}/2\), with zero coupling on absent edges.

The two principal single-site reference laws \(\rho_{\mathrm{site}}\) are
\begin{equation}\label{eq:2.2}
\begin{aligned}
d\rho_{\mathrm{XY}}(\phi)
&=\frac{d\theta}{2\pi},
&\phi&=(\cos\theta,\sin\theta),\\
d\rho_{\lambda,a}(\phi)
&=Z_{\lambda,a}^{-1}
 e^{-\lambda|\phi|^4-a|\phi|^2}\,d^2\phi,
&\lambda&>0,\quad a\in\mathbb R.
\end{aligned}
\end{equation}
In the quartic model we also allow site-dependent quadratic coefficients \(a_x\geq a\). The algebraic identities below hold on arbitrary finite graphs. Uniform estimates involving the degree and the coupling strength will be stated for a fixed maximum degree \(\Delta\) and \(0\leq\beta_{xy}\leq\beta_*\). On the nearest-neighbor lattice we take \(\Delta=8\). No degree restriction is imposed on the auxiliary graphs in the block approximation.

In polar coordinates the reference measure is the product of Haar angular measure and the law \(\nu_x\) of the squared radius. Thus
\[
\nu_x=\delta_1
\quad\text{or}\quad
\nu_x(ds)=
\frac{\mathbf1_{\{s\geq0\}}e^{-\lambda s^2-a_xs}\,ds}
     {\int_0^\infty e^{-\lambda u^2-a_xu}\,du}.
\]
We write \(\nu\) for the homogeneous law.

For a vector \(t=(t_x)_{x\in\Lambda}\geq0\), define the unnormalized residual radial measures and the consumption partition function by
\begin{equation}\label{eq:2.3}
\begin{aligned}
\int f(s)\,\nu_x^t(ds)
&=\int_{[t_x,\infty)}f(w-t_x)\,\nu_x(dw),\\
Z(t)
&=\int\exp\left\{
 \sum_{\{x,y\}\in E_\Lambda}
 \beta_{xy}\sqrt{s_xs_y}\cos(\theta_x-\theta_y)
 \right\}
 \prod_x\nu_x^t(ds_x)\frac{d\theta_x}{2\pi},\\
Z&=Z(0),
& D_t(s)&=\frac{Z(t+s)}{Z(t)}.
\end{aligned}
\end{equation}
An environment is admissible if \(Z(t)>0\). We set \(Z(t)=0\) outside the admissible range. Expectations in the normalized residual law are denoted by \(\langle\cdot\rangle_t\), and its correlations by \(C_t,G_t,F_{v,t}\), with the conventions of \eqref{eq:1.1}.

For the XY model, admissibility means \(0\leq t_x\leq1\) at every vertex. The residual spin has radius \(\sqrt{1-t_x}\). For the quartic model,
\[
\nu_x^t(ds)
=e^{-a_xt_x-\lambda t_x^2-2\lambda t_xs}\nu_x(ds).
\]
Consequently the normalized residual model has quadratic coefficients \(a_x+2\lambda t_x\). The scalar factors in this formula are retained in \(Z(t)\). Successive consumptions compose by addition. All comparisons of environments will be coordinatewise.

\subsection{Charged color-swapping}\label{sec:2.2}

\begin{theorem}[Three-endpoint charged color-swapping]\label{thm:2.1}
For either single-site law in \eqref{eq:2.2}, on every finite ferromagnetic graph and in every admissible consumption environment \(t\), one has
\begin{equation}\label{eq:2.4}
F_{v,t}(a,b)C_t(v,y)
\leq
F_{v,t}(a,y)C_t(v,b)
+
F_{v,t}(b,y)C_t(v,a).
\end{equation}
All four vertices may coincide in arbitrary ways. The undivided inequality holds also when some residual radii vanish or the effective interaction graph is disconnected. It is preserved under local moment limits.
\end{theorem}

To pass from unit spins to quartic spins, we use the interacting Curie--Weiss block approximation with a distinguished microscopic insertion proved in Appendix~\ref{app:A} (Lemma~\ref{lem:2.2}), in the spirit of the block approximations and graphical representations of \cite{Aizenman1982,BFS1982,DunlopNewman1975,SimonGriffiths1973}.

\begin{proof}[Proof of Theorem~\ref{thm:2.1}]
We begin with unit spins. For an integral charge vector \(q\), let \(Z_{\mathrm{ch}}(q)\) be the unnormalized angular correlation of \(\exp(iq\cdot\theta)\). Expansion of the interaction in the directed monomials \(J_{xy}\bar z_xz_y\) gives a sum over directed multiplicities of divergence \(q\), where divergence is outgoing degree minus incoming degree.

For an undirected multiplicity vector \(n=(n_e)\), give the \(n_e\) copies of each edge distinct labels. Write \(A_n(q)\) for the number of orientations of the resulting multigraph having divergence \(q\), and \(w(n)=\prod_eJ_e^{n_e}/n_e!\). Fix a reference direction on every edge copy. An orientation is then represented by a sign on each copy. For two orientations \(P,Q\), define
\begin{equation}\label{eq:2.9}
\begin{aligned}
\mathcal S(P,Q)&=\left(\frac{P+Q}{2},\frac{P-Q}{2}\right),\\
Z_{\mathrm{ch}}(q_1)Z_{\mathrm{ch}}(q_2)
&=\sum_n w(n)A_n(q_1+q_2)A_n(q_1-q_2).
\end{aligned}
\end{equation}
Indeed, on each copy exactly one of the two entries of \(\mathcal S(P,Q)\) is nonzero, and that entry gives its direction in the corresponding color. Conversely, given the two colored orientations, retain the first color in both \(P,Q\) and reverse the second color in \(Q\). The divergences transform as asserted. The multinomial choices of copy labels convert the directed factorials of the two colors into the common factor \(w(n)\).

The three products in \eqref{eq:2.4}, with their two-point factors oriented toward \(v\), have common total charge \(e_a+e_b+e_y-3e_v\). By \eqref{eq:2.9} it suffices to prove
\[
A_n(e_a+e_b-e_y-e_v)
\leq A_n(e_a+e_y-e_b-e_v)
    +A_n(e_b+e_y-e_a-e_v).
\]
Attach incoming external legs bearing the labels \(a,b\) and outgoing legs bearing the labels \(y,v\) to an orientation counted on the left. At each vertex match incoming to outgoing half-edges bijectively. If \(d_x\) is the number of incident internal copies and \(l_x\) the number of external legs at \(x\), the number of matching choices is \(\prod_x((d_x+l_x)/2)!\) whenever the orientation is admissible. This factor is common to the three terms, including when some external labels lie at the same vertex.

Follow the matched trail ending at the leg \(y\) backwards to its initial leg \(i\in\{a,b\}\). Reverse the trail together with its two external legs, preserving the pairs of half-edges in the matching. The other initial leg and \(y\) are now the positive labels. This operation is inverted on its image by following the trail from \(y\) to the changed terminal leg and reversing it. The two choices of \(i\) give injections into the two labeled sets on the right. A trail joining two external legs without an internal edge is included. Division by the common matching multiplicity proves the orientation inequality.

For fixed radii \(r_x\geq0\), apply the unit-spin inequality with couplings \(\beta_{xy}r_xr_y\). Each term acquires the same external factor \(r_ar_br_yr_v^3\). This proves \eqref{eq:2.4} for XY consumption environments, also by continuity at zero radii.

For the quartic model use the microscopic graph of Lemma~\ref{lem:2.2}. Choose the same distinguished spin \((v,1)\) for the double negative insertion and for the single negative insertion of the two-point factor. Sum the three positive labels with their respective block weights \(h_M\). Multiplication of the resulting inequality by
\[
(2c_\lambda^2M^{1/2})(c_\lambda M^{1/4})
\]
and passage to the limit by \eqref{eq:2.6} give \eqref{eq:2.4}. The argument applies to every array of shifted quadratic coefficients in \eqref{eq:2.3}. The assertion about local moment limits follows because the inequality involves only products of finitely many moments.
\end{proof}

\subsection{Directed currents, local matchings and nonnegative path weights}\label{sec:2.4}

We develop the nonnegative path expansion in a form that retains the local matching data and permits partial exploration, following the random-walk representation of \cite{BFS1982}.

For each ordered edge \(x\to y\), expand the exponential of \(J_{xy}\bar z_xz_y\) in its nonnegative integer multiplicity \(n_{xy}\). An insertion \(\prod_xz_x^{p_x}\bar z_x^{q_x}\) has \(p_x\) positive and \(q_x\) negative external legs at \(x\). Angular integration imposes the balance condition
\begin{equation}\label{eq:2.13}
k_x=p_x+\sum_{y\sim x}n_{yx}
   =q_x+\sum_{y\sim x}n_{xy}.
\end{equation}
In particular, the signed net charge (divergence) is \(\mathfrak q=p-q\). Positive external legs are incoming and negative external legs are outgoing. All external legs are labeled, including those at coincident vertices.

Put
\[
m_{x,j}=\int_0^\infty s^j\,\nu_x(ds),
\qquad
u_{x,j}=\frac{m_{x,j}}{j!},
\qquad
r_{x,j}=\frac{m_{x,j+1}}{(j+1)m_{x,j}}.
\]
For the homogeneous law we write \(m_j,u_j,r_j\). In an environment \(t\), superscripts \(t\) on the moments and their associated quantities indicate use of \(\nu_x^t\). Ratios are taken only at indices of positive moment.

For a prescribed external insertion with signed net charge \(\mathfrak q=p-q\), denote the unnormalized directed-current measure by \(\mathfrak J_{\mathfrak q}\). Its weight at a directed multiplicity vector satisfying \eqref{eq:2.13} is
\[
\prod_{(x,y)}\frac{J_{xy}^{n_{xy}}}{n_{xy}!}
\prod_xm_{x,k_x},
\]
where the edge product is over ordered edges. Its mass is \(Z_{\mathrm{ch}}(\mathfrak q)\). For a signed net-charge vector \(\mathfrak q\) without additional neutral insertions the external multiplicities are its positive and negative parts \(p=\mathfrak q_+\) and \(q=\mathfrak q_-\). Whenever both signs occur at the same vertex, the prescribed external legs \((p,q)\) are retained as part of the insertion data. This convention is needed for nonconstant radii, since a coincident positive and negative leg contributes a squared radius. We write \(Z_{xy}=Z_{\mathrm{ch}}(e_x-e_y)\) with the indicated two legs retained, and \(Z_0=Z_{\mathrm{ch}}(0)=Z\) for the empty insertion. Thus \(Z_{xy}/Z_0=C(x,y)\), also for \(x=y\).

When \(Z_{\mathrm{ch}}(\mathfrak q)>0\), the directed-current probability law is \(\mathsf P_{\mathfrak q}^{\mathrm{dir}}=\mathfrak J_{\mathfrak q}/Z_{\mathrm{ch}}(\mathfrak q)\). Label the copies of every directed edge and, conditionally on the current, choose independently at each vertex a uniform bijection between its \(k_x\) incoming and \(k_x\) outgoing half-edges. This gives the matched law \(\mathsf P_{\mathfrak q}\), with expectation \(\mathsf E_{\mathfrak q}\). We use \(\mathsf P_{xy}\) and \(\mathsf P_0\) for the two-leg and sourceless laws. The corresponding double-current law on directed multiplicities is
\[
\mathbb P_{xy}
=\mathsf P_{xy}^{\mathrm{dir}}\otimes\mathsf P_0^{\mathrm{dir}},
\]
with expectation \(\mathbb E_{xy}^\oplus\). For either the directed or the matched expansion we use the unnormalized convention
\[
Z_{\mathrm{ch}}(\mathfrak q)\mathsf E_{\mathfrak q}[F]
:=\int F\,d\mathfrak J_{\mathfrak q},
\]
where on the right the matching kernel is understood for observables of the matched data. This expression vanishes when the current measure has zero mass.

Each matched configuration has unnormalized weight
\begin{equation}\label{eq:2.14}
\prod_{\{x,y\}\in E_\Lambda}
\frac{J_{xy}^{n_{xy}+n_{yx}}}{n_{xy}!\,n_{yx}!}
\prod_{x\in\Lambda}u_{x,k_x}.
\end{equation}
Summation over the \(\prod_xk_x!\) local matchings recovers the directed-current measure. The matched configuration consists of directed closed trajectories and directed open paths joining the positive external labels to the negative ones. The closed trajectories are retained in the probability space. Absolute convergence of the expansions follows by bounding the sum of absolute values before angular integration by the finite radial integral with interaction \(\sum_{\{x,y\}}\beta_{xy}|z_x||z_y|\).

For a path \(\gamma=(x_0,\ldots,x_n)\) put
\[
J(\gamma)=\prod_{i=1}^nJ_{x_{i-1}x_i},
\qquad
\mathcal R(\gamma)=\{x_0,\ldots,x_n\},
\qquad
L_v(\gamma)=\sum_{i=0}^n\mathbf1_{\{x_i=v\}} .
\]
Paths of length zero have edge weight one and one visit. A history \(P=(x_0,\ldots,x_n)\) awaiting continuation has departure local time
\[
d_v(P)=\sum_{i=0}^{n-1}\mathbf1_{\{x_i=v\}}.
\]
Its last visit belongs to the continuation.

For the consumption variables introduce the measures
\begin{equation}\label{eq:2.15}
\begin{gathered}
\mathfrak d_0=\delta_0,\qquad
\mathfrak d_\ell(ds)=\mathbf1_{\{s>0\}}
       \frac{s^{\ell-1}}{(\ell-1)!}\,ds\quad(\ell\geq1),
\qquad
\mathfrak d_i*\mathfrak d_j=\mathfrak d_{i+j},\\
V_0(w)=1,\qquad V_h(w)=\frac{w^h}{h!}\quad(h\geq1,\ w\geq0),\\
\int_{[0,w]}V_h(w-s)\,\mathfrak d_\ell(ds)
=V_{h+\ell}(w)
\qquad(h,\ell\geq0,\ w\geq0).
\end{gathered}
\end{equation}
For \(\ell\geq1\) and \(w>0\) the last identity is the beta integral. The definitions give it directly for \(\ell=0\) and at \(w=0\). The convolution identity follows from the same integral. For a vector of nonnegative integers \(\ell\) write \(\mathfrak d_\ell(ds)=\prod_v\mathfrak d_{\ell_v}(ds_v)\).

\begin{proposition}[Matching, consumption representation, and local randomization]\label{prop:2.5}
For an ordered family \(\boldsymbol\gamma=(\gamma_1,\ldots,\gamma_j)\) realizing a prescribed pairing of labeled external legs, put \(\ell_v=\sum_iL_v(\gamma_i)\). Its contribution to the normalized correlation in environment \(t\) is
\begin{equation}\label{eq:2.16}
\begin{aligned}
W_t(\gamma_1,\ldots,\gamma_j)
&=\left(\prod_{i=1}^jJ(\gamma_i)\right)
  \int D_t(s)\,\mathfrak d_\ell(ds)\\
&=\left(\prod_{i=1}^jJ(\gamma_i)\right)
  \int D_t\left(\sum_{i=1}^js_i\right)
        \prod_{i=1}^j\mathfrak d_{L(\gamma_i)}(ds_i).
\end{aligned}
\end{equation}
The correlation is obtained by summing over all paths and all compatible labeled pairings. Each path weight \(W_t(\gamma)\) is nonnegative, and is strictly positive whenever every traversed edge has positive coupling and every visited site has positive residual radius (accommodating \(\beta=0\) and unit-spin environments with \(t_x=1\)). In particular, with
\(W_t(\gamma;ds)=J(\gamma)D_t(s)\mathfrak d_{L(\gamma)}(ds)\),
\begin{equation}\label{eq:2.17}
W^t_{ab}(ds)=\sum_{\gamma:a\to b}W_t(\gamma;ds),
\qquad
C_t(a,b)=\int W^t_{ab}(ds)
        =\sum_{\gamma:a\to b}W_t(\gamma).
\end{equation}
Successive integration gives
\begin{equation}\label{eq:2.18}
W_t(\gamma_1,\ldots,\gamma_j)
=\int W_t(\gamma_1;ds)\,
 W_{t+s}(\gamma_2,\ldots,\gamma_j).
\end{equation}
The same conditional rule holds after a path history, using its departure local time.

There is a simultaneous realization of all consumption variables by independent local probability kernels conditional on the matched current. At a vertex with \(k\) matched pairs, order the pairs by a deterministic local rule. In the homogeneous unconsumed law the kernel is
\begin{equation}\label{eq:2.19}
\mathcal K_k(dw,d\boldsymbol t)
=\frac{\mathbf1_{\{t_i\geq0,\ \sum_{i=1}^kt_i\leq w\}}}
       {u_k}\,\nu(dw)\prod_{i=1}^kdt_i .
\end{equation}
The analogous formula with \(\nu_x^t,u_{x,k}^t\) holds in a residual environment at every index of positive weight. The realization is compatible with partial explorations in either direction and with breadth-first revelation of the matched pairs.

\end{proposition}
\begin{proof}
We first retain the residual directed flow explicitly. For fixed labeled paths \(\boldsymbol\gamma\), let \(h\) be the directed flow remaining after their edge copies have been removed. This flow is balanced. Write \(h_v\) for its incoming degree at \(v\) and \(h_e\) for its multiplicity on an ordered edge \(e\). At \(v\) the full local index is \(h_v+\ell_v\). If the paths use \(b_e\) copies of \(e\), selecting the ordered copies for their traversals gives \((h_e+b_e)!/h_e!\) choices. These cancel the corresponding edge factorials in \eqref{eq:2.14} down to \(h_e!\). At \(v\) the prescribed open paths use \(\ell_v\) matching pairs, leaving \(h_v!\) possible residual matchings. Hence the joint weight of the paths and residual flow, normalized by \(Z(t)\), is
\begin{equation}\label{eq:2.20}
\begin{aligned}
\mathfrak w_t(\boldsymbol\gamma,h)
&=\frac1{Z(t)}
 \left(\prod_iJ(\gamma_i)\right)
 \left(\prod_e\frac{J_e^{h_e}}{h_e!}\right)
 \prod_v Q_v^t(h_v,\ell_v),\\
Q_v^t(h,\ell)&=h!\,u_{v,h+\ell}^t
              =\frac{h!\,m_{v,h+\ell}^t}{(h+\ell)!}.
\end{aligned}
\end{equation}
This counting allows repeated edges, repeated vertices and paths of length zero. Each matched configuration has exactly one family of open paths indexed by its positive labels, so the count is exhaustive.

By \eqref{eq:2.15} and the translation rule for the residual law,
\[
Q_v^t(h,\ell)
=\int\left[\int_{[s,\infty)}h!V_h(w-s)\,\nu_v^t(dw)\right]
       \mathfrak d_\ell(ds)
=\int m_{v,h}^{t+s}\,\mathfrak d_\ell(ds),
\]
where in the last expression \(s\) acts at \(v\). Multiplying over the vertices and summing over balanced \(h\) gives exactly \(Z(t+s)\) inside the consumption integral. Tonelli's theorem proves the first formula of \eqref{eq:2.16}, and convolution gives the second. The case of two external legs gives \eqref{eq:2.17}. The identity \(D_t(s+u)=D_t(s)D_{t+s}(u)\) on admissible intermediate environments proves \eqref{eq:2.18}, with zero contribution from the remaining environments.

For a prescribed history, the matching pairs already traversed are precisely those counted by its departure local time. The copy count above applies to these pairs as well, leaving a positive external leg at the current endpoint. Equivalently, for a history \(P\) ending at \(v\) and a continuation \(\gamma\) from \(v\), the concatenation counts the joint visit at \(v\) once and has local time \(d(P)+L(\gamma)\). Its weight is therefore
\[
J(P)\int D_t(s)\,
 W_{t+s}(\gamma)\,\mathfrak d_{d(P)}(ds).
\]
Other prescribed paths may be retained inside the same residual weight. This proves the conditional rule for histories.

To verify the local realization, the simplex in \eqref{eq:2.19} has volume \(V_k(w)\). Its integral against \(\nu(dw)\) is \(u_k\), proving normalization. Equivalently, the squared radius has law \(w^k\nu(dw)/m_k\) for \(k\geq1\), and conditional on \(w\) the \(k\) variables are uniform on the simplex of total size at most \(w\). For \(k=0\) the kernel consists of \(\nu\) and an empty list. If \(\ell\leq k\) prescribed pairs have variables \(t_1,\ldots,t_\ell\), put \(s=\sum_{i=1}^\ell t_i\) and \(h=k-\ell\). Their marginal is
\[
\frac1{u_k}
\left[\int_{[s,\infty)}V_h(w-s)\,\nu(dw)\right]
\prod_{i=1}^\ell dt_i
\qquad(t_i\geq0).
\]
Its integral is one by \eqref{eq:2.15}. Multiplication by the matching weight \(u_k\) and summation over the \(h!\) residual matchings recover exactly the remaining radial moment in the path expansion.

The kernel is invariant under permutation of the matched pairs. The marginal calculation thus holds for every prescribed subset, and integrating out any further subset gives the marginal for the smaller set. Conditional on a revealed list and its consumption, the remaining simplex has the residual size \(w-s\). These consistent conditional distributions realize successive revelation in any order selected from the data already exposed. In particular they apply to breadth-first exploration and to tracing a matched path backwards from its terminal leg. Reversal preserves the matching pairs and their attached variables. The construction uses only the incident multiplicities, local matching and external legs at each vertex, and the kernels are independent at distinct vertices conditional on these data.
\end{proof}

We abbreviate \(W_0=W\), \(W^0_{ab}=W_{ab}\) and \(\mathfrak w_0=\mathfrak w\). When \(C(x,y)>0\), the open-path marginal of \(\mathsf P_{xy}\) is \(W(\gamma)/C(x,y)\). Its extension by \eqref{eq:2.19} has joint path and consumption measure \(W(\gamma;ds)/C(x,y)\).

\subsection{Fixed pairings and Wick deficits}\label{sec:2.5}

\begin{lemma}[Pairing comparison and charged response]\label{lem:2.6}
For a prescribed pairing of positive endpoints \(a_1,\ldots,a_j\) with negative endpoints \(b_1,\ldots,b_j\),
\begin{equation}\label{eq:2.21}
0\leq
\sum_{\gamma_i:a_i\to b_i}
 W_t(\gamma_1,\ldots,\gamma_j)
\leq\prod_{i=1}^jC_t(a_i,b_i).
\end{equation}
For paths with disjoint ranges,
\begin{equation}\label{eq:2.22}
W_t(\gamma,\gamma')\geq W_t(\gamma)W_t(\gamma').
\end{equation}
Consequently,
\begin{equation}\label{eq:2.23}
\begin{aligned}
0\leq{}&
 C_t(a,b)C_t(p,q)
-\sum_{\substack{\gamma:a\to b\\\gamma':p\to q}}
 W_t(\gamma,\gamma')\\
\leq{}&
\sum_{\substack{\gamma:a\to b\\\gamma':p\to q}}
 W_t(\gamma)W_t(\gamma')
 \mathbf1_{\{\mathcal R(\gamma)\cap\mathcal R(\gamma')
                       \ne\varnothing\}} .
\end{aligned}
\end{equation}
The complex Wick bound and its double-charge consequence are
\begin{equation}\label{eq:2.24}
\begin{aligned}
0\leq
\left\langle\prod_{i=1}^jz_{a_i}
             \prod_{i=1}^j\bar z_{b_i}\right\rangle_t
&\leq\sum_{\pi\in\mathfrak S_j}
       \prod_{i=1}^jC_t(a_i,b_{\pi(i)}),\\
0\leq F_{v,t}(a,b)&\leq2C_t(v,a)C_t(v,b).
\end{aligned}
\end{equation}
In every admissible environment,
\begin{equation}\label{eq:2.25}
\frac12F_{v,t}(a,b)
=\int W^t_{va}(ds)\,C_{t+s}(v,b).
\end{equation}
For positive denominator factors define \(b_{v,t}(a,b)=F_{v,t}(a,b)/(2C_t(v,a)C_t(v,b))\). Then
\begin{equation}\label{eq:2.26}
\begin{aligned}
0&\leq b_{v,t}(a,b)\leq1,\\
b_{v,t}(a,b)&\leq b_{v,t}(a,y)+b_{v,t}(y,b),\\
b_{v,t}(a,b)
&=\frac1{C_t(v,a)}
  \int W^t_{va}(ds)\frac{C_{t+s}(v,b)}{C_t(v,b)}
 =\mathbb E_{v\to a,t}
   \left[\frac{C_{t+s}(v,b)}{C_t(v,b)}\right].
\end{aligned}
\end{equation}
The middle line assumes \(C_t(v,a)C_t(v,b)C_t(v,y)>0\). The expectation in the last line includes the complete consumption of the path.

For Cartesian components, with \(\mathcal P_2(2m)\) denoting the pair partitions of \(\{1,\ldots,2m\}\),
\begin{equation}\label{eq:2.27}
0\leq
\left\langle\prod_{i=1}^{2m}\phi_{x_i}^{\alpha_i}\right\rangle_t
\leq
\sum_{\pi\in\mathcal P_2(2m)}
 \prod_{\{i,j\}\in\pi}
 \delta_{\alpha_i\alpha_j}G_t(x_i,x_j).
\end{equation}
All odd moments vanish.

\end{lemma}
\begin{proof}
The conditional path representation \cite{BFS1982} and the monotonicity of Lemma~\ref{lem:2.4} give
\[
\begin{aligned}
&\sum_{\gamma_i:a_i\to b_i}
 W_t(\gamma_1,\ldots,\gamma_j)\\
&\quad=\int W^t_{a_1b_1}(ds)
 \sum_{\gamma_i:a_i\to b_i,\ i\geq2}
 W_{t+s}(\gamma_2,\ldots,\gamma_j).
\end{aligned}
\]
Induction on \(j\), using \(C_{t+s}\leq C_t\) in the inductive bound, proves \eqref{eq:2.21}. For disjoint paths the two consumption vectors have disjoint supports. Apply \eqref{eq:2.12} inside \eqref{eq:2.16} and integrate to obtain \eqref{eq:2.22}. The first inequality of \eqref{eq:2.23} is \eqref{eq:2.21}. Retaining the disjoint simultaneous paths and applying \eqref{eq:2.22} proves the second.

Summation over the labeled bijections proves \eqref{eq:2.24}. The two negative labels at \(v\) in \(F_{v,t}(a,b)\) give equal contributions. Reversal of either path preserves its edge weight and local times. Reversing both and integrating the path \(v\to a\) first gives \eqref{eq:2.25}. Division by the positive denominator and application of \eqref{eq:2.4} give \eqref{eq:2.26}.

For the real bound write
\[
\phi^1=\tfrac12(z+\bar z),\qquad
\phi^2=\tfrac1{2i}(z-\bar z).
\]
The charge expansion keeps only terms with equal numbers of positive and negative legs. For a fixed unoriented external pairing, the path weight is invariant under reversing each individual path. The sum of the two orientation coefficients of a pair with Cartesian labels \(\alpha,\gamma\) is \(\delta_{\alpha\gamma}/2\), as follows by multiplying the two coefficients in the displayed expansion in both possible orders. The sum over orientations therefore gives a nonnegative contribution for each pairing. Apply \eqref{eq:2.21} and \(C_t=2G_t\) to get \eqref{eq:2.27}. Global sign symmetry gives the assertion for odd moments. The positivity used here is consistent with the angular inequalities of \cite{Ginibre1970}.
\end{proof}

We write \(b_v=b_{v,0}\). In environments with vanishing two-point factors the undivided formulas \eqref{eq:2.4} and \eqref{eq:2.25} remain available.

\subsection{Ordered marks and the eight-point occupation estimate}\label{sec:2.6}

For a matched current with a single open path \(\gamma\), retain its full local indices \(k_u\) from \eqref{eq:2.13}. For vertices \(u,v\) define
\[
L_{u\prec v}(\gamma)
=\sum_{0\leq i<j\leq|\gamma|_{\mathrm{ed}}}
 \mathbf1_{\{\gamma_i=u,\ \gamma_j=v\}},
\]
where \(|\gamma|_{\mathrm{ed}}\) is the number of traversed edges. Put
\[
R_u=L_u r_{u,k_u},
\qquad
R_{u\prec v}=L_{u\prec v}r_{u,k_u}r_{v,k_v}
\quad(u\ne v).
\]
The moment ratios in these definitions include the contribution of the residual closed flow to the local indices.

\begin{lemma}[Marked-path identities, moment ratios, and occupation bounds]\label{lem:2.7}
For the fixed homogeneous quartic law,
\begin{equation}\label{eq:2.28}
\frac{m_1}{k+1}\leq r_k
\leq\frac{2}{\sqrt{a^2+8\lambda(k+1)}+a}
\leq\frac{K}{\sqrt{k+1}}
\qquad(k\geq0).
\end{equation}
For unit spins \(r_k=1/(k+1)\). In a consumed environment the ratio at a cut is the moment ratio of the residual law at that vertex. It agrees with the original ratio whenever the initial consumption at the vertex is zero.

For \(u\ne v\) put
\[
\mathfrak T(x,u,v,y)
=\sum_{\substack{\gamma_1:x\to u\\
                  \gamma_2:u\to v\\
                  \gamma_3:v\to y}}
 W(\gamma_1,\gamma_2,\gamma_3).
\]
The one-mark and ordered two-mark identities are
\begin{equation}\label{eq:2.29}
\begin{aligned}
\frac1Z\int R_u\,d\mathfrak J_{xy}
 &=C(x,y)\mathsf E_{xy}R_u
   =\tfrac12F_u(x,y),\\
\frac1Z\int R_{u\prec v}\,d\mathfrak J_{xy}
 &=C(x,y)\mathsf E_{xy}R_{u\prec v}
   =\mathfrak T(x,u,v,y),\\
\mathsf E_{xy}R_u
 &=\frac{F_u(x,y)}{2C(x,y)},\qquad
\mathsf E_{xy}R_{u\prec v}
 =\frac{\mathfrak T(x,u,v,y)}{C(x,y)}
 \quad\text{if }C(x,y)>0,\\
R_uR_v&=R_{u\prec v}+R_{v\prec u}.
\end{aligned}
\end{equation}
Here \(\mathfrak J_{xy}\) denotes the current measure with the two indicated external legs, extended by its matching kernel. The triple-cut weight satisfies
\begin{equation}\label{eq:2.30}
\begin{aligned}
\mathfrak T(x,u,v,y)
&=\tfrac12\int W_{vy}(dt)\,F_{u,t}(x,v)\\
&=\tfrac12\int W_{xu}(ds)\,F_{v,s}(u,y),\\
0\leq\mathfrak T(x,u,v,y)
&\leq C(x,u)C(u,v)C(v,y).
\end{aligned}
\end{equation}
In particular, whenever the three denominator factors are positive,
\[
\mathcal T(x,u,v,y)
=\frac{\mathfrak T(x,u,v,y)}
       {C(x,u)C(u,v)C(v,y)}
\in[0,1].
\]

For the following uniform estimates, fix the original homogeneous single-site law and bounds on the degree and couplings. For \(w\sim u\),
\begin{equation}\label{eq:2.31}
J_{wu}C(x,w)\leq K C(x,u),
\qquad
\mathbf1_{\{x=u\}}+\sum_{w\sim u}J_{wu}C(x,w)
\leq K C(x,u).
\end{equation}
Uniformly in the initial admissible consumption \(t\),
\begin{equation}\label{eq:2.32}
\begin{aligned}
\sum_{\gamma:x\to y}W_t(\gamma)L_u(\gamma)
&\leq K C(x,u)C(u,y),\\
\sum_{\gamma:x\to y}W_t(\gamma)L_{u\prec v}(\gamma)
&\leq K C(x,u)C(u,v)C(v,y),\\
\sum_{\gamma:x\to y}W_t(\gamma)L_u(\gamma)^2
&\leq K C(x,u)C(u,y).
\end{aligned}
\end{equation}
The middle bound includes \(u=v\) with strictly ordered visits. At \(t=0\) the left-hand sides are \(C(x,y)\) times the corresponding matched-current expectations. Finally, if \(s\geq0\) has support \(A\) and \(t+s\) is admissible, then
\begin{equation}\label{eq:2.33}
0\leq C_t(x,y)-C_{t+s}(x,y)
\leq K\sum_{u\in A}C(x,u)C(u,y).
\end{equation}

\end{lemma}
\begin{proof}
For the quartic law, integration of the derivative of \(s^{k+1}e^{-\lambda s^2-as}\) on the positive half-line gives
\[
2\lambda m_{k+2}+am_{k+1}=(k+1)m_k.
\]
The boundary terms vanish for every \(\lambda>0\) and \(a\in\mathbb R\). Logarithmic convexity of the moments follows from Cauchy--Schwarz. Thus \(q_k=m_{k+1}/m_k\) satisfies
\[
q_k\geq q_0=m_1,\qquad
2\lambda q_k^2+aq_k\leq k+1.
\]
The positive root of this quadratic bounds \(q_k\) by
\((\sqrt{a^2+8\lambda(k+1)}-a)/(4\lambda)\). Division by \(k+1\) and rationalization prove \eqref{eq:2.28}. For the XY law \(m_k=1\) at every index.

We prove the cut identities at the level of \eqref{eq:2.20}. For a single open path \(\gamma\) and residual balanced flow \(h\), its full local index at \(u\) is \(k_u=h_u+L_u(\gamma)\). Mark an occurrence of \(u\). Split the path there, retaining the marked vertex in both pieces, and reverse the piece from \(u\) to \(y\). The resulting ordered paths run from \(x\) to \(u\) and from \(y\) to \(u\). Their edge weight is unchanged by symmetry of the couplings, and the residual flow \(h\) remains unchanged. Their joint local time increases by one at \(u\) and nowhere else. The ratio of the vertex factors in \eqref{eq:2.20} is
\[
\frac{Q_u^0(h_u,L_u(\gamma)+1)}
     {Q_u^0(h_u,L_u(\gamma))}
=\frac{m_{u,k_u+1}}{(k_u+1)m_{u,k_u}}
=r_{u,k_u}.
\]
For a prescribed pairing, concatenation of the first path and the reversal of the second recovers the original path and its marked occurrence, together with \(h\). This is a bijection even when a piece has length zero. Summation over the mark and residual flow gives the weight of one prescribed pairing of the two negative legs at \(u\). The two pairings have equal weight, proving the first line of \eqref{eq:2.29}.

For two prescribed occurrences in strict order \(u\prec v\), cut at both, retaining each cut vertex in its two adjacent pieces. The result is the ordered family \(x\to u,\ u\to v,\ v\to y\) and the same balanced flow \(h\). Conversely, concatenate the three paths, identifying the shared endpoints at the two joins. The lengths of the pieces specify the marked positions uniquely. Since \(u\ne v\), the middle path has positive length, and the joins occur in strict order. The local indices increase by one at \(u\) and \(v\) separately. Thus
\[
\mathfrak w(\gamma_1,\gamma_2,\gamma_3,h)
=\mathfrak w(\gamma,h)\,r_{u,k_u}r_{v,k_v}.
\]
Summation over all paths, residual flows and ordered occurrences gives the second line of \eqref{eq:2.29}. Every pair of occurrences at distinct vertices has exactly one of the two orders, which proves the last line. The normalized identities follow by division. The calculation in an initial environment \(t\) is identical with \(Q^t\) in place of \(Q^0\), proving the assertion concerning the residual ratios.

Integrate the last path \(v\to y\) in \eqref{eq:2.18} first, using permutation invariance of \eqref{eq:2.16}. In the resulting environment \(t\), reversal of the path \(u\to v\) makes the other two paths a specified pairing of \(x,v\) with the two negative legs at \(u\). Their total contribution is \(F_{u,t}(x,v)/2\). Integrating \(x\to u\) first and reversing \(v\to y\) in the remaining pair gives the other identity in \eqref{eq:2.30}. The upper bound is \eqref{eq:2.21}.

We next prove \eqref{eq:2.31} in the unconsumed model. For quartic spins, integration by parts with the Wirtinger derivative \(\partial_{z_u}=(\partial_{\phi_u^1}-i\partial_{\phi_u^2})/2\), applied to \(z_x\) times the density, gives
\[
\mathbf1_{\{x=u\}}+\sum_{w\sim u}J_{wu}C(x,w)
=aC(x,u)+2\lambda F_u(x,u).
\]
Here \(aC(x,u)\leq|a|C(x,u)\) for arbitrary \(a\in\mathbb R\), and the second line of \eqref{eq:2.24} bounds the last term by \(4\lambda C(x,u)C(u,u)\). Lemma~\ref{lem:2.3} proves the desired estimate. For unit spins, integrate the angular derivative at \(u\) of \(z_x\bar z_u\) times the density. The result is
\[
\sum_{w\sim u}J_{wu}\big(C(x,w)-F_u(x,w)\big)
=(1-\mathbf1_{\{x=u\}})C(x,u).
\]
Since \(C(u,u)=1\), the same Wick bound and the degree and coupling restrictions give \eqref{eq:2.31}. In either case the individual neighbor bound follows from nonnegativity of the summands.

For an ordinary marked visit to \(u\), distinguish the initial occurrence, if present, from occurrences preceded by an edge \(w\to u\). In the latter case remove the preceding edge. The two remaining segments have prescribed endpoints \(x,w\) and \(u,y\), and their joint local time equals the local time of the original path. Reinserting the edge recovers the mark uniquely. Formula \eqref{eq:2.16} therefore gives the edge factor \(J_{wu}\) times the simultaneous weight of the segments. By \eqref{eq:2.21} and \eqref{eq:2.11},
\[
\sum_{\gamma:x\to y}W_t(\gamma)L_u(\gamma)
\leq
\left(\mathbf1_{\{x=u\}}+
      \sum_{w\sim u}J_{wu}C(x,w)\right)C(u,y).
\]
Apply \eqref{eq:2.31}.

For two strictly ordered visits delete the respective preceding edges, omitting the first deletion when the first mark is initial. The second preceding edge always exists. For a noninitial first mark the segments have endpoints \(x,w\), \(u,b\), \(v,y\), where \(w\sim u\) and \(b\sim v\). If the marked visits are consecutive, the intervening segment has length zero. The same count gives the upper bound
\[
\left(\mathbf1_{\{x=u\}}+\sum_{w\sim u}J_{wu}C(x,w)\right)
\left(\sum_{b\sim v}J_{bv}C(u,b)\right)C(v,y).
\]
Two applications of \eqref{eq:2.31} give the second line of \eqref{eq:2.32}, including two distinct occurrences at the same vertex. Finally \(L_u^2=L_u+2L_{u\prec u}\), and \(C(u,u)\leq M_*\), proving the last line. All segment correlations in this argument were enlarged to their unconsumed values before applying \eqref{eq:2.31}. Thus the constants are uniform in the consumption environment, with the original law fixed.

For \eqref{eq:2.33}, a path avoiding \(A\) has consumption \(s'\) supported off \(A\). Formula \eqref{eq:2.12} gives \(D_{t+s}(s')\geq D_t(s')\). Every such path consequently has at least its original weight after the additional consumption. The possible decrease of the two-point function is bounded by the \(W_t\)-mass of paths visiting \(A\), which is at most the sum of their occupation masses over \(u\in A\). The first line of \eqref{eq:2.32} gives the upper bound, and \eqref{eq:2.11} gives the lower bound.
\end{proof}

For nonnegative finitely supported endpoint weights \(f,g\), define
\begin{equation}\label{eq:2.34}
\begin{aligned}
H_f(v)&=\sum_x f(x)C(x,v),\\
S_v(f,g)&=\sum_{x,y}f(x)g(y)F_v(x,y),\\
\mathcal M_v(f,g)
&=\sum_{x,y}f(x)g(y)
  \sum_{\gamma:x\to y}W(\gamma)L_v(\gamma).
\end{aligned}
\end{equation}
Write \(S_v(f)=S_v(f,f)\) and \(\mathcal M_v(f)=\mathcal M_v(f,f)\).

\begin{lemma}[Weighted eight-point occupation estimate]\label{lem:2.8}
For either fixed original single-site law, uniformly in the graph of bounded degree, the bounded coupling interval, the vertex \(v\) and the nonnegative endpoint weights,
\begin{equation}\label{eq:2.35}
\mathcal M_v(f,g)^2
\leq K H_f(v)H_g(v)S_v(f,g).
\end{equation}
In particular, \(\mathcal M_v(f)^2\leq K H_f(v)^2S_v(f)\).

\end{lemma}
\begin{proof}
Let \(\mathfrak m\) be the finite measure on matched sourced currents obtained by summing \(Z^{-1}\mathfrak J_{xy}\) against \(f(x)g(y)\), with the matching kernel included. By \eqref{eq:2.29},
\[
\int R_v\,d\mathfrak m=\tfrac12S_v(f,g),
\qquad
\int L_v\,d\mathfrak m=\mathcal M_v(f,g).
\]
As \(L_v=R_v/r_{v,k_v}\), Cauchy--Schwarz yields
\[
\mathcal M_v(f,g)^2
\leq
\left(\int R_v\,d\mathfrak m\right)
\left(\int R_vr_{v,k_v}^{-2}\,d\mathfrak m\right).
\]
The lower moment-ratio bound in \eqref{eq:2.28}, also valid for the XY law, gives \(r_{v,k_v}^{-2}\leq (k_v+1)^2/m_1^2\).

Under the single-mark bijection of Lemma~\ref{lem:2.7} the index \(k_v+1\) is the full local index in the two-path configuration with insertion \(z_xz_y\bar z_v^2\). By \eqref{eq:2.13} this index equals \(2+N_v\), where \(N_v=\sum_{a\sim v}n_{va}\) is the outgoing internal degree of the resulting current. The two choices of pairing have equal mass also with this index weight. It remains to bound the correlation with the extra factor \((2+N_v)^2\).

Write \((N)_2=N(N-1)\). Since \((2+N_v)^2=4+5N_v+(N_v)_2\), the directed expansion gives a sum of three expressions with respective coefficients \(4,5,1\),
\[
\begin{aligned}
&F_v(x,y),\\
&\sum_{a\sim v}J_{va}
   \langle z_xz_yz_a\bar z_v^{\,3}\rangle,\\
&\sum_{a,b\sim v}J_{va}J_{vb}
   \langle z_xz_yz_az_b\bar z_v^{\,4}\rangle .
\end{aligned}
\]
Indeed, a falling factorial selects ordered distinct copies of outgoing edges, and removing these copies produces the displayed insertions, including the falling factorial contribution when \(a=b\). By \eqref{eq:2.24} the last expression is bounded by
\[
4!\, C(x,v)C(y,v)
 \left(\sum_{a\sim v}J_{va}C(a,v)\right)^2
\leq K C(x,v)C(y,v).
\]
The first two expressions obey the same bound, using Lemma~\ref{lem:2.3} and the degree and coupling restrictions. Hence
\[
\int R_vr_{v,k_v}^{-2}\,d\mathfrak m
\leq K\sum_{x,y}f(x)g(y)C(x,v)C(y,v)
=K H_f(v)H_g(v).
\]
The Cauchy--Schwarz estimate proves \eqref{eq:2.35}.
\end{proof}

\subsection{Infinite-volume paths and first intersections}\label{sec:2.12}

Throughout this subsection \(0\leq\beta<\beta_c\). We first pass the path and marking identities to the free state. The argument uses the positive path representation of \cite{BFS1982} and the intersection methods of \cite{Aizenman1982,AizenmanDuminilCopin2021}.

For a finitely supported admissible consumption vector \(t\), the finite-volume ratios \(Z(t)/Z(0)\) have strictly positive limits along free exhaustions. In the quartic model the ratio is
\[
\exp\left\{-\sum_p(\lambda t_p^2+a_pt_p)\right\}
\left\langle\exp\left\{-2\lambda\sum_pt_p|z_p|^2\right\}\right\rangle.
\]
In the XY model it is the expectation of the exponential of the change in the interaction obtained by replacing the radii at the affected vertices by \(\sqrt{1-t_p}\). This change is a bounded local function of the angular variables. Proposition~\ref{prop:2.9} gives convergence in both cases, also with local polynomial insertions in the residual spins. Taking quotients gives convergence of \(D_t(s)\) for fixed finitely supported \(t,s\). We use the same notation for the limits.

For any fixed finite family of paths the integral in \eqref{eq:2.16} converges by dominated convergence. In the quartic model,
\[
D_t(s)\leq\prod_{p\in\operatorname{supp}s}
e^{|a|s_p-\lambda s_p^2},
\]
by the residual law with quadratic coefficients \(a_p+2\lambda t_p\geq a\). The product of these factors with the simplex densities in \eqref{eq:2.15} is integrable on the fixed support. In the XY model the integration domain is compact and \(D_t(s)\leq1\), the latter inequality following from the nonnegative current expansion under reduction of the radii.

Write \(\partial B_R=\{u\in B_R:\exists\,v\sim u,\ v\notin B_R\}\). For fixed \(x,y\in B_R\), the unnormalized mass of paths from \(x\) to \(y\) leaving \(B_R\) is bounded, uniformly in the finite volume and in the initial consumption, by
\[
K\sum_{u\in\partial B_R}C(x,u)C(u,y).
\]
This follows from \eqref{eq:2.32} and ferromagnetic monotonicity. The bound is \(O(R^{-1})\) for fixed endpoints by \eqref{eq:2.52}, and decays exponentially at fixed subcritical inverse temperature by Proposition~\ref{prop:2.9}. Within a fixed box, summing \eqref{eq:2.32} over its vertices bounds the first moment of the number of visits there. Markov's inequality therefore gives tightness of the path length after restriction to the box. For a prescribed family of paths, integrate all paths except the one under consideration using \eqref{eq:2.18} and \eqref{eq:2.11}. The resulting bound is the corresponding single-path estimate multiplied by the product of the other unconsumed two-point functions. This proves tightness for every fixed number of paths.

We give the additional details needed for marked identities. If \(u_1,\ldots,u_j\) are prescribed vertices, count strictly ordered visits to them along a path from \(x\) to \(y\), allowing repetitions among the vertices. Delete the edge preceding each marked visit, with no deletion for an initial mark. For each noninitial mark at \(u_i\), sum over its predecessor \(b_i\sim u_i\). Deleting these \(m\) edges (\(m=j\) for a noninitial first mark, and \(m=j-1\) with the noninitial marks relabeled \(1,\ldots,m\) when the first mark is initial) preserves the local time at every vertex, so \eqref{eq:2.16} gives the exact deletion identity \(W_t(\gamma)=\bigl(\prod_{i=1}^m J_{b_i u_i}\bigr)W_t(\sigma_0,\ldots,\sigma_m)\) for the resulting ordered segments \(\sigma_0,\ldots,\sigma_m\). The resulting segments have a prescribed pairing, and the simultaneous weight of the resulting ordered family is bounded after summation by \eqref{eq:2.21} and \eqref{eq:2.11}. The factor contributed by a deleted edge and the segment preceding it is bounded using
\[
\sum_{b_i\sim u_i}J_{b_i u_i}C(u_{i-1},b_i)
\leq K C(u_{i-1},u_i),
\qquad u_0=x,
\]
by \eqref{eq:2.31}. For an initial mark use \(\mathbf1_{\{x=u_1\}}\leq K C(x,u_1)\). Adjacent marked visits leave a segment of length zero, which is included in the pairing expansion. The deletion preserves all visit factors, since each deleted edge separates consecutive visits into the terminal and initial visits of two segments. Thus the unnormalized ordered occupation is at most
\[
K^j C(x,u_1)
\left(\prod_{i=1}^{j-1}C(u_i,u_{i+1})\right)C(u_j,y).
\]
The same argument bounds consumed path weights by the unconsumed expression. Expanding powers of the total local time on a finite set according to the number and order of distinct visit indices now bounds every fixed moment, uniformly in the exhaustion.

The local directed multiplicities converge jointly as well. For a fixed external insertion \(\Psi\) (corresponding to the prescribed external legs), consider the \(Z^{-1}\)-normalized finite directed-current measure \(M_\Psi=Z^{-1}\mathfrak J_\Psi\) of total mass \(\langle\Psi\rangle\). For any finite set of directed edges, the mixed factorial moments of their multiplicities under \(M_\Psi\) are obtained by inserting the corresponding products of \(J_{ab}\bar z_a z_b\) into the spin expectation \(\langle\Psi\cdot\rangle\) (with division by \(\langle\Psi\rangle>0\) giving the mixed factorial moments under the normalized probability law). These moments converge by Proposition~\ref{prop:2.9}. Uniform exponential moments of the sum of the selected multiplicities follow by multiplying their directed couplings by \(e^\theta\), with fixed \(\theta>0\), and bounding the absolute value of the resulting local spin factor by
\[
\exp\left\{K_\theta\sum_{p\in D}|z_p|^2\right\},
\]
where \(D\) is the finite set of incident vertices. Lemma~\ref{lem:2.3} and H\"older's inequality give a uniform bound, including the fixed external insertions. For a probability law with positive limiting source mass, the normalization is bounded away from zero eventually. Thus the factorial moments determine the local limiting laws, and the uniform matching and consumption kernels of Proposition~\ref{prop:2.5} preserve their local convergence. Equivalently one may retain the unnormalized measures throughout when the source mass vanishes.

A path of bounded length confined to a fixed box is determined by the local matched configuration there, including the incident half-edges. The preceding tightness therefore gives joint convergence of the distinguished paths and all fixed local indices. The local-time moment bounds, \eqref{eq:2.28}, and the local degree moment bounds give uniform integrability of the marked variables and their fixed products. Together with the domination of the consumption integrals, these facts justify passage to the limit in \eqref{eq:2.17}--\eqref{eq:2.18}, the prescribed-pairing comparisons, and the marked and occupation identities of Lemmas~\ref{lem:2.7} and \ref{lem:2.8}. In particular, the infinite-volume path weights have total mass \(C_t(x,y)\), with no mass lost to paths of infinite length.

For nonnegative finitely supported \(f,g\), define
\[
\mathcal I(f,g)=
\sum_{a,b,d,e}f(a)g(b)f(d)g(e)I(a,b;d,e).
\]
For an intersecting pair \((\gamma,\eta)\), select the earliest visit of \(\gamma\) whose vertex belongs to \(\mathcal R(\eta)\), and then the earliest visit of \(\eta\) to this vertex. Denote by \(\mathcal I_v(f,g)\) the contribution to \(\mathcal I(f,g)\) for which the selected vertex is \(v\).

Whenever \(H_f(v)>0\), define a probability measure on paths starting at \(v\) and its avoidance probability by
\begin{equation}\label{eq:2.62}
\begin{aligned}
\mathcal P_{v,f}(\gamma)
&=\frac{W(\gamma)f(\gamma_{\rm end})}{H_f(v)},
\qquad \gamma_{\rm start}=v,\\
P_{v,f}
&=\mathcal P_{v,f}^{\otimes2}
\bigl\{\mathcal R(\gamma)\cap\mathcal R(\eta)=\{v\}\bigr\}.
\end{aligned}
\end{equation}
When \(H_f(v)=0\), put \(P_{v,f}=0\). Products involving the unnormalized mass \(H_f(v)^2P_{v,f}\) then have their direct path-sum interpretation in all cases.

\begin{lemma}[First-intersection and occupation bounds]\label{lem:2.17}
For either model,
\begin{equation}\label{eq:2.63}
\begin{aligned}
\mathcal I_v(f,g)&\leq\mathcal M_v(f,g)^2,\\
\mathcal I_v(f,g)&\leq K H_f(v)^2H_g(v)^2P_{v,f},\\
\mathcal I(f,g)&\leq K\sum_v H_f(v)^2H_g(v)^2.
\end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
On the event that \(v\) is selected, both paths visit \(v\). Its indicator is bounded by \(L_v(\gamma)L_v(\eta)\). Independence of the two path weights proves the first line. By \eqref{eq:2.32},
\[
\mathcal M_v(f,g)\leq K H_f(v)H_g(v).
\]
Summation over the selected vertex gives the third line.

For the second line, cut each path at its selected visit to \(v\). Each initial segment reaches \(v\) for the first time at its last visit. The two initial segments have no other common vertex, since the portion of the first segment strictly preceding \(v\) avoids the entire second path.

Consider an initial history \(P\) first arriving at \(v\), and denote its departure-consumption measure by \(W^{\rm dep}(P;dt)\), as in the history version of \eqref{eq:2.18}. Its support satisfies \(t_v=0\). Completing \(P\) with a terminal visit at \(v\) gives
\[
W(P)=\int W^{\rm dep}(P;dt)\,W_t((v)),
\qquad
W_t((v))=\int_0^\infty D_t(s e_v)\,ds.
\]
We claim that \(W_t((v))\geq k\) uniformly for these environments. In finite volume, expansion of the sourceless residual current and integration of the additional visit give
\[
W_t((v))=\mathsf E_{0,t}\,r_{k_v},
\]
where the unconsumed moment ratios occur because \(t_v=0\). The expected local index is
\[
\mathsf E_{0,t}k_v
=\sum_{b\sim v}J_{vb}C_t(v,b)\leq K
\]
by \eqref{eq:2.11} and Lemma~\ref{lem:2.3}. For both principal laws, moment log-convexity gives \(r_j\geq m_1/(j+1)\). Jensen's inequality yields
\[
W_t((v))\geq\frac{m_1}{1+\mathsf E_{0,t}k_v}\geq k.
\]
The bound passes to the limit. Consequently
\[
\int W^{\rm dep}(P;dt)\leq K W(P).
\]
For any such history the conditional mass of its continuation with endpoint weight \(g\) is at most \(\sum_b g(b)C_t(v,b)\leq H_g(v)\).

Apply this argument to the two independent histories and discard all remaining restrictions on their continuations. Reverse the initial segments. Their weights are invariant under reversal by \eqref{eq:2.16}, and their endpoint weights become \(f\). It follows that
\[
\begin{aligned}
\mathcal I_v(f,g)
&\leq K H_g(v)^2
\sum_{\substack{\gamma,\eta\ {\rm starting\ at}\ v\\
\mathcal R(\gamma)\cap\mathcal R(\eta)=\{v\}}}
W(\gamma)W(\eta)f(\gamma_{\rm end})f(\eta_{\rm end})\\
&=K H_g(v)^2H_f(v)^2P_{v,f}.
\end{aligned}
\]
This proves the second line.
\end{proof}

For the observation box, \eqref{eq:2.63}, \eqref{eq:2.58}, and \eqref{eq:2.59} give
\begin{equation}\label{eq:2.64}
\mathcal I_{\beta,L}
\leq K\sum_vH_L(v)^4
\leq K\mathcal V_{\beta,L}^2
\left(\frac{\chi_L}{L^2}\right)^2.
\end{equation}
For \(M\geq2\), decompose \(\mathcal I_{\beta,L}\) according to whether its selected vertex lies outside or inside \(B_{ML}\). The exterior contribution satisfies
\begin{equation}\label{eq:2.65}
\mathcal I_{\beta,L}^{\rm far}
\leq K\sum_{v\notin B_{ML}}H_L(v)^4
\leq KM^{-4}L^{12}.
\end{equation}
For the interior contribution put
\[
w=\mathbf1_{B_{(M+2)L}},\qquad
\chi_w=\sum_x w(x)C(x),\qquad P_w=P_{0,w}.
\]
After translation of \(v\in B_{ML}\) to the origin, both reversed initial segments have endpoints in the support of \(w\). Enlarging the endpoint sets in the nonnegative path sum defining \(H_L(v)^2P_{v,\mathbf1_{B_L}}\) bounds it by \(\chi_w^2P_w\). The second line of \eqref{eq:2.63}, together with \(\sup_vH_L(v)\leq K\chi_L\leq KL^2\), therefore yields
\begin{equation}\label{eq:2.66}
\mathcal I_{\beta,L}^{\rm near}
\leq K L^4(ML)^4\chi_w^2P_w.
\end{equation}

For unrestricted endpoint weights, susceptibility summability makes \(\mathcal P_{0,1}\) a probability measure. Write \(p_\beta=P_{0,1}\), \(S_0(1)=S_0(1,1)\), and \(\mathcal M_0(1)=\mathcal M_0(1,1)\). The bounds extend to these weights by monotone convergence of the unnormalized path sums. In particular,
\begin{equation}\label{eq:2.67}
\begin{aligned}
\mathcal I_\beta&\leq K\chi^4p_\beta\leq K\chi^4,\\
\mathcal I_\beta&\leq\mathcal M_0(1)^2
\leq K\chi^2S_0(1).
\end{aligned}
\end{equation}
Indeed, if \(I_v(a,b;d,e)\) denotes the contribution with selected vertex \(v\), translation invariance and Tonelli's theorem give
\[
\begin{aligned}
\mathcal I_\beta
&=\sum_{v,b,d,e} I_v(0,b;d,e)\\
&=\sum_{v,b,d,e}I_0(-v,b-v;d-v,e-v)
=\mathcal I_0(1,1).
\end{aligned}
\]
The first two lines of \eqref{eq:2.63} and \eqref{eq:2.35} give \eqref{eq:2.67}. All the quantities on its right are finite, since \eqref{eq:2.24} gives \(S_0(1)\leq2\chi^2\).

\subsection{The exact fourth-cumulant comparison}\label{sec:2.13}

The following comparison expresses the fourth-cumulant deficit in terms of independent paths. It uses the prescribed-pairing expansion underlying the geometric correlation bounds of \cite{Aizenman1982,BFS1982,Frohlich1982}.

\begin{proposition}[Independent intersection mass and the fourth cumulant]\label{prop:2.18}
At every subcritical inverse temperature and for arbitrary labeled vertices \(x_1,x_2,x_3,x_4\),
\begin{equation}\label{eq:2.68}
\begin{aligned}
0\leq -U_4^{1111}(x_1,x_2,x_3,x_4)
\leq\frac14\bigl\{&
I(x_1,x_2;x_3,x_4)
+I(x_1,x_3;x_2,x_4)\\
&+I(x_1,x_4;x_2,x_3)\bigr\}.
\end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{eq:2.69}
\begin{aligned}
0\leq-\kappa_{4,\beta}(X_L)
&\leq\tfrac34\mathcal I_{\beta,L},\\
0\leq g_4(\beta)
&\leq\tfrac34\frac{\mathcal I_\beta}{\chi^2\xi^4}
\qquad(0<\beta<\beta_c),\\
\mathcal I_\beta&\leq K\chi^4.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:2.70}
0\leq\frac{-\kappa_{4,\beta}(X_L)}{V_{\beta,L}^2}
\leq3\frac{\mathcal I_{\beta,L}}{\mathcal V_{\beta,L}^2}.
\end{equation}
For finite sets \(E,F\subset\mathbb Z^4\), write \(\mathfrak Z_E=\mathfrak Z(\mathbf1_E)\) and \(\overline{\mathfrak Z}_F=\overline{\mathfrak Z}(\mathbf1_F)\). Then
\begin{equation}\label{eq:2.71}
0\leq-\tfrac12\operatorname{cum}
(\mathfrak Z_E,\mathfrak Z_E,
 \overline{\mathfrak Z}_F,\overline{\mathfrak Z}_F)
\leq\mathcal I(\mathbf1_E,\mathbf1_F).
\end{equation}

\end{proposition}
\begin{proof}
Expand the product of the four Cartesian spins using \(\phi_x^1=(z_x+\bar z_x)/2\). Rotation invariance retains precisely the assignments of two positive and two negative labels. Each such assignment has two prescribed pairings. For any fixed unoriented pairing of the four labels, the two orientations of each of its pairs yield four contributions, each with prefactor \(2^{-4}\). By \eqref{eq:2.16}, reversing either path leaves the simultaneous weight unchanged. Thus the total contribution of the pairing \(\{\{i,j\},\{k,\ell\}\}\) to the four-point moment is
\[
\frac14
\sum_{\substack{\gamma:x_i\to x_j\\\eta:x_k\to x_\ell}}
W(\gamma,\eta).
\]
The corresponding product of Cartesian covariances is \(C(x_i,x_j)C(x_k,x_\ell)/4\). Subtract the three simultaneous contributions from the three covariance products and apply \eqref{eq:2.23} to each difference. This proves \eqref{eq:2.68}. The counting concerns external labels and hence also applies at coincident vertices.

Summation over all four endpoints in \(B_L\) gives the first line of \eqref{eq:2.69}. Fixing the first endpoint at zero and summing over the remaining three gives the coupling bound by \eqref{eq:1.4}, since each of the three intersection sums equals \(\mathcal I_\beta\). Their finiteness follows from \eqref{eq:2.67}, which also proves the last line. The identity \(V_{\beta,L}=\mathcal V_{\beta,L}/2\) gives \eqref{eq:2.70}.

For the complex cumulant, the two same-charge covariances vanish by rotation invariance. Each of the two pairings between the positive and negative labels contributes its simultaneous path sum to the moment and its independent path sum to the covariance products. By \eqref{eq:2.23}, each deficit is nonnegative and bounded after summation by \(\mathcal I(\mathbf1_E,\mathbf1_F)\). Division by two proves \eqref{eq:2.71}.
\end{proof}

\subsection{Double currents and fractional visits}\label{sec:2.14}

We work first on a finite graph with unit spins and arbitrary nonnegative edge couplings. The change of sources below uses the copywise orientation bijection of \eqref{eq:2.9}. Its relation to the geometry of currents will be important in distinguishing the resulting observable from a path occupation, as in the intersection arguments of \cite{Aizenman1982,AizenmanDuminilCopin2021}.

Fix \(x\ne y\). Let \(n\) be the total undirected multiplicity of two directed currents, and put
\[
w(n)=\prod_e\frac{J_e^{n_e}}{n_e!}.
\]
For the orientation count \(A_n(q)\) of \eqref{eq:2.9}, define
\begin{equation}\label{eq:2.72}
\begin{gathered}
O_n=A_n(e_x-e_y),\qquad
U_{u,n}=A_n(e_x+e_y-2e_u),\\
f_u(n)=
\begin{cases}
U_{u,n}/O_n,&O_n>0,\\
0,&O_n=0.
\end{cases}
\end{gathered}
\end{equation}
In particular, \(f_x=f_y=1\) on \(\{O_n>0\}\). When \(Z_{xy}>0\), the double-current law is
\[
\mathbb P_{xy}
=\mathsf P_{xy}^{\mathrm{dir}}\otimes\mathsf P_0^{\mathrm{dir}},
\]
with expectation \(\mathbb E_{xy}^\oplus\).

To state the switching identities without any positivity assumption on the source masses, write \((\mathfrak J_p\otimes\mathfrak J_q)[F(n)]\) for the unnormalized integral of a function of the combined undirected multiplicities. The three pairs of divergences and their respective masses at fixed \(n\) are
\begin{equation}\label{eq:2.73}
\begin{array}{c|c}
\text{divergences}&\text{mass at }n\\ \hline
(e_x-e_y,0)&w(n)O_n^2\\
(e_x-e_u,e_u-e_y)&w(n)O_nU_{u,n}\\
(e_x+e_y-e_u-e_v,e_v-e_u)&w(n)U_{u,n}U_{v,n}.
\end{array}
\end{equation}
For every bounded function \(F\) of \(n\), one has
\begin{equation}\label{eq:2.74}
\begin{aligned}
(\mathfrak J_{e_x-e_y}\otimes\mathfrak J_0)[f_uF(n)]
&=(\mathfrak J_{e_x-e_u}\otimes\mathfrak J_{e_u-e_y})[F(n)],\\
(\mathfrak J_{e_x-e_y}\otimes\mathfrak J_0)[f_uf_vF(n)]
&=(\mathfrak J_{e_x+e_y-e_u-e_v}
   \otimes\mathfrak J_{e_v-e_u})[F(n)].
\end{aligned}
\end{equation}

\begin{lemma}[Fractional-visit identities for unit spins]\label{lem:2.19}
The function \(f_u\) takes values in \([0,1]\), and \eqref{eq:2.73}--\eqref{eq:2.74} hold for all \(u,v\). Whenever the probability measures displayed below are defined, every bounded \(F(n)\) satisfies
\begin{equation}\label{eq:2.75}
\begin{aligned}
\mathbb E_{xy}^\oplus[f_uF(n)]
&=\frac{C(x,u)C(u,y)}{C(x,y)}
\mathbb E_{\mathsf P_{xu}^{\mathrm{dir}}
              \otimes\mathsf P_{uy}^{\mathrm{dir}}}[F(n)],\\
\mathbb E_{xy}^\oplus f_u
&=\frac{C(x,u)C(u,y)}{C(x,y)},
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:2.76}
\begin{aligned}
\mathbb E_{xy}^\oplus[f_uf_vF(n)]
&=\frac{C(u,v)\langle z_xz_y\bar z_u\bar z_v\rangle}
        {C(x,y)}
\mathbb E_{\mathsf P_{e_x+e_y-e_u-e_v}^{\mathrm{dir}}
              \otimes\mathsf P_{e_v-e_u}^{\mathrm{dir}}}[F(n)],\\
\mathbb E_{xy}^\oplus[f_uf_v]
&=\frac{C(u,v)\langle z_xz_y\bar z_u\bar z_v\rangle}
        {C(x,y)}.
\end{aligned}
\end{equation}
The unweighted identities require only \(C(x,y)>0\). If a switched mass vanishes, its unnormalized integral in \eqref{eq:2.74} is zero. In particular,
\begin{equation}\label{eq:2.77}
\mathbb E_{xy}^\oplus[f_uf_v]
\leq\frac{C(u,v)}{C(x,y)}
\bigl\{C(x,u)C(y,v)+C(x,v)C(y,u)\bigr\}.
\end{equation}

Let \(\mathcal C_n(x)\) be the component of \(x\) in the undirected support of \(n\). On \(\{O_n>0\}\),
\begin{equation}\label{eq:2.78}
f_u(n)>0\quad\Longleftrightarrow\quad
u\in\mathcal C_n(x).
\end{equation}
If \(Z_{xu}Z_{uy}>0\), sample \(n\) with mass \(w(n)O_nU_{u,n}/(Z_{xu}Z_{uy})\). Conditionally on \(n\), sample independent uniform orientations \(D,D'\) of divergences \(e_x-e_y\) and \(e_x+e_y-2e_u\), respectively. Then the copywise split satisfies
\begin{equation}\label{eq:2.79}
\left(\frac{D+D'}2,\frac{D-D'}2\right)
\sim\mathsf P_{xu}^{\mathrm{dir}}\otimes
     \mathsf P_{uy}^{\mathrm{dir}}.
\end{equation}

\end{lemma}
\begin{proof}
On an undirected edge \(e\) having \(n_e\) labeled copies, let \(r_e^+,r_e^-,b_e^+,b_e^-\) be the multiplicities in the two directions of the two colors. The number of assignments of the labels to these four classes is
\[
\frac{n_e!}{r_e^+!r_e^-!b_e^+!b_e^-!}.
\]
Multiplication by \(J_e^{n_e}/n_e!\) recovers the four directed edge factors. Under the bijection \(\mathcal S\) of \eqref{eq:2.9}, two orientations of divergences \(p,q\) yield currents of divergences \((p+q)/2,(p-q)/2\). Taking successively
\[
\begin{aligned}
(p,q)&=(e_x-e_y,e_x-e_y),\\
(p,q)&=(e_x-e_y,e_x+e_y-2e_u),\\
(p,q)&=(e_x+e_y-2e_u,e_x+e_y-2e_v)
\end{aligned}
\]
proves \eqref{eq:2.73}.

We prove \(U_{u,n}\leq O_n\) by a matching injection. The endpoint cases follow by orientation reversal. Suppose \(u\notin\{x,y\}\) and \(U_{u,n}>0\). Attach one positive external half-edge at each of \(x,y\). For an orientation counted by \(U_{u,n}\), match all incoming to outgoing half-edges at every vertex except \(u\), keeping every half-edge at \(u\) unmatched. Starting at the positive external label at \(y\), follow the directed matched trail. It must terminate at \(u\). Indeed, away from \(u\) every encountered incoming half-edge has a unique successor, and injectivity of the local matchings precludes entry into a closed matched trajectory from an external label.

Reverse the trail, including the orientation of the external label at \(y\), and retain the underlying pairs of matched half-edges. The resulting orientation has divergence \(e_x-e_y\), and its external labels consist of a positive one at \(x\) and a negative one at \(y\). Tracing backwards from the negative label at \(y\) recovers the reversed trail up to its unmatched half-edge at \(u\), so the transformation is injective. At every vertex other than \(u\) the number of available matchings is unchanged. In fact, for \(x,y\) it is \(((\deg_n(v)+1)/2)!\), and for the other matched vertices it is \((\deg_n(v)/2)!\). Cancelling their common product proves \(U_{u,n}\leq O_n\). In particular, \(O_n=0\) implies \(U_{u,n}=0\) for every \(u\).

It now follows pointwise that
\[
O_n^2f_u=O_nU_{u,n},\qquad
O_n^2f_uf_v=U_{u,n}U_{v,n}.
\]
Multiplying by \(w(n)F(n)\) and summing proves \eqref{eq:2.74}, including all zero-mass cases. For unit spins,
\[
\frac{Z_{\mathrm{ch}}(e_x+e_y-e_u-e_v)}{Z_0}
=\langle z_xz_y\bar z_u\bar z_v\rangle,
\qquad
\frac{Z_{vu}}{Z_0}=C(u,v).
\]
These equalities remain valid when labels coincide, since \(z_p\bar z_p=1\). Division by \(Z_{xy}Z_0\) proves \eqref{eq:2.75} and \eqref{eq:2.76}. The complex Wick inequality \eqref{eq:2.24} gives \eqref{eq:2.77} with coefficient one for each of the two products.

For \eqref{eq:2.78}, suppose \(O_n>0\). The degrees are odd at \(x,y\) and even elsewhere, and \(x,y\) belong to the same component. If \(U_{u,n}>0\), the divergence must sum to zero in every component, which forces \(u\in\mathcal C_n(x)\). Conversely, orient an Euler trail of the source component from \(x\) to \(y\) and Euler circuits of all other components. For \(u\) in the source component, reverse the portion of the trail following a visit to \(u\). The change in divergence is \(2e_y-2e_u\). The resulting orientation is counted by \(U_{u,n}\), proving the converse.

Finally, in the conditional construction of \eqref{eq:2.79}, each triple \((n,D,D')\) has mass \(w(n)/(Z_{xu}Z_{uy})\). On each labeled copy where \(D,D'\) agree, assign their common direction to the first current. On a copy where they disagree, assign the direction of \(D\) to the second current. This is precisely \(\mathcal S(D,D')\). The label count at the beginning of the proof recovers the directed factorial weights upon forgetting the labels. The two divergences are \(e_x-e_u\) and \(e_u-e_y\), and the normalization factors, proving the product law.
\end{proof}

The positive support in \eqref{eq:2.78} concerns the entire source component. The avoidance probability in \eqref{eq:2.62} concerns the distinguished matched paths, which can avoid one another away from their common initial vertex even if their source components intersect elsewhere.

A four-leaf star gives a quantitative distinction. Let \(o\) be its center, \(x_1,\ldots,x_4\) its leaves, and take interaction \(\beta\cos(\theta_{x_i}-\theta_o)\) on each edge. Write
\[
I_j(\beta)=\frac1{2\pi}\int_{-\pi}^{\pi}
e^{\beta\cos\theta}\cos(j\theta)\,d\theta,
\qquad q=\frac{I_1(\beta)}{I_0(\beta)}.
\]
Conditionally on the central spin, the leaf spins are independent and their conditional first components have mean \(q\cos\theta_o\). The central angle is uniform. Hence, for distinct leaves,
\begin{equation}\label{eq:2.80}
\begin{aligned}
\langle\phi_{x_i}^1\phi_{x_j}^1\rangle&=\frac{q^2}{2},\\
\left\langle\prod_{i=1}^4\phi_{x_i}^1\right\rangle
&=\frac{3q^4}{8},\\
-U_4^{1111}(x_1,x_2,x_3,x_4)
&=\frac{3q^4}{8}\longrightarrow\frac38
\qquad(\beta\to\infty).
\end{aligned}
\end{equation}
Here \(q\to1\) because the probability density proportional to \(e^{\beta\cos\theta}\) concentrates at \(\theta=0\).

On a tree the net directed multiplicity of each edge is determined by the divergence on either side of that edge. The directed multiplicity sums therefore factor over the edges. On an edge outside the forced source path, each of the two currents has zero net multiplicity, and its edge partition sum is
\[
\sum_{j\geq0}\frac{(\beta/2)^{2j}}{(j!)^2}=I_0(\beta).
\]
The edge is absent from the double current with probability \(I_0(\beta)^{-2}\). Every edge on the forced source path is occupied. For two independent double currents with a common source vertex, if both occupy all four edges then their source components intersect in the whole star. A union bound thus bounds the probability that the source components meet only at their common source by \(8I_0(\beta)^{-2}\). Since \(I_0(\beta)\geq e^{\beta/2}/3\) by integration over \([-\pi/3,\pi/3]\), this probability decays exponentially, in contrast with \eqref{eq:2.80}. In particular, multiplication by any fixed polynomial in \(\beta\) cannot yield a uniform upper bound on the fourth-cumulant deficit from this component avoidance probability.

\subsection{Fractional visits for quartic spins}\label{sec:2.15}

We realize the fractional visits on the microscopic XY graph of Lemma~\ref{lem:2.2}. The construction uses the block approximation for fluctuating-length spins, in the spirit of \cite{DunlopNewman1975,SimonGriffiths1973}. Throughout the finite-graph argument \(M\) is chosen so that all microscopic interactions are ferromagnetic, as holds for every sufficiently large \(M\).

Put
\[
Z_a^{(M)}=h_M\sum_{i=1}^M\zeta_{a,i},
\qquad h_M=(4\lambda)^{-1/4}M^{-3/4},
\qquad
C^{(M)}(a,b)=\mathbb E_M[Z_a^{(M)}\overline{Z_b^{(M)}}].
\]
Here \(\mathbb E_M\) denotes the interacting block-spin expectation. Fix microscopic sources \(X=(x,i)\), \(Y=(y,j)\) with \(x\ne y\). For \(u\notin\{x,y\}\), put \(U_k=(u,k)\), write \(f_{u,k}=f_{U_k}\) for the microscopic fractional visit, and define
\begin{equation}\label{eq:2.81}
\mathfrak f_u^{(M)}
=\alpha_M\sum_{k=1}^M f_{u,k},
\qquad
\alpha_M=h_M^2M=(4\lambda)^{-1/2}M^{-1/2}.
\end{equation}
The microscopic double-current expectation with these sources will be denoted by \(\mathbb E_{xy,M}^\oplus\).

Projection retains the directed copies of edges joining distinct blocks and suppresses internal edges. For a matched current, contract every matched segment inside a block between successive retained half-edges, including the external labels. Internal closed trajectories are summed out. Let \(N\) denote the total undirected multiplicity of the projected pair of currents.

For distinct \(a,b\), write \(\mathfrak L_{ab}^{(M)}\) for the projected directed-current measure with fixed microscopic endpoints in the two blocks, multiplied before projection by \((h_MM)^2/Z_{0,\mathrm{mic}}\), where \(Z_{0,\mathrm{mic}}\) is the sourceless partition function of the microscopic graph. Its mass is \(C^{(M)}(a,b)\), as shown below. Write \(\mathfrak L_0^{(M)}\) for the projection of the microscopic sourceless probability law. When \(C^{(M)}(a,b)>0\), let \(\mathsf P_{ab,M}^{\mathrm{dir}}\) be the normalization of \(\mathfrak L_{ab}^{(M)}\). Finally, let \(\mathfrak D_{xy,M}\) be the measure on microscopic double currents given by
\[
\mathfrak D_{xy,M}
=\frac{(h_MM)^2}{Z_{0,\mathrm{mic}}^2}
\mathfrak J_{e_X-e_Y}\otimes\mathfrak J_0.
\]
Its mass is \(C^{(M)}(x,y)\), and its normalization, when defined, gives \(\mathbb E_{xy,M}^\oplus\).

\begin{lemma}[Microscopic projection and soft-spin fractional visits]\label{lem:2.20}
Let \(m_{k,M}=\mathbb E_{\rm block}|Z^{(M)}|^{2k}\) be the moments of an isolated block, with the corresponding site-dependent moments understood in the inhomogeneous case.

For the sourceless law or for fixed microscopic sources in distinct blocks (more generally, at most one fixed source label per block), after division by the isolated block partition functions and removal of the common microscopic source factor, a prescribed matched macroscopic current has exact weight
\begin{equation}\label{eq:2.82}
\prod_{(a,b)}
\frac{J_{ab}^{n_{ab}}}{n_{ab}!}
\prod_v\frac{m_{k_v,M}}{k_v!}.
\end{equation}
Conditional on the projected directed multiplicities, the induced matchings are independent and uniform. The normalized projected matched laws converge on every fixed finite graph to the corresponding matched quartic laws whenever the limiting source mass is positive.

For every bounded function \(F(N)\) and \(u\notin\{x,y\}\),
\begin{equation}\label{eq:2.83}
\begin{aligned}
\mathfrak D_{xy,M}[\mathfrak f_u^{(M)}F(N)]
&=(\mathfrak L_{xu}^{(M)}\otimes
   \mathfrak L_{uy}^{(M)})[F(N)],\\
\mathbb E_{xy,M}^\oplus\mathfrak f_u^{(M)}
&=\frac{C^{(M)}(x,u)C^{(M)}(u,y)}
        {C^{(M)}(x,y)},\\
\mathbb E_{xy,M}^\oplus[\mathfrak f_u^{(M)}F(N)]
&=\frac{C^{(M)}(x,u)C^{(M)}(u,y)}
        {C^{(M)}(x,y)}
\mathbb E_{\mathsf P_{xu,M}^{\mathrm{dir}}\otimes
               \mathsf P_{uy,M}^{\mathrm{dir}}}[F(N)].
\end{aligned}
\end{equation}
The first identity is unconditional. The second requires \(C^{(M)}(x,y)>0\), and the last is written when the switched probability laws exist, with a vanishing switched mass interpreted by the first identity.

For \(u,v\notin\{x,y\}\), define
\[
F_{uv}^{(M)}
=\mathbb E_M\!\left[
Z_x^{(M)}Z_y^{(M)}
\overline{Z_u^{(M)}}\overline{Z_v^{(M)}}\right].
\]
Suppose \(C^{(M)}(x,y)>0\). If \(u\ne v\), then
\begin{equation}\label{eq:2.84}
\mathbb E_{xy,M}^\oplus
[\mathfrak f_u^{(M)}\mathfrak f_v^{(M)}]
=\frac{C^{(M)}(u,v)F_{uv}^{(M)}}{C^{(M)}(x,y)}.
\end{equation}
For \(u=v\), let
\[
F_=^{(M)}
=h_M^4\sum_{i',j',k=1}^M
\mathbb E_M[\zeta_{x,i'}\zeta_{y,j'}\bar\zeta_{u,k}^{\,2}].
\]
For \(M\geq2\), the off-diagonal and diagonal contributions are given by
\begin{equation}\label{eq:2.85}
\begin{aligned}
\alpha_M^2\sum_{k\ne l}
\mathbb E_{xy,M}^\oplus[f_{u,k}f_{u,l}]
&=\frac{M}{M-1}
\frac{(C^{(M)}(u,u)-\alpha_M)
      (F_{uu}^{(M)}-F_=^{(M)})}
     {C^{(M)}(x,y)},\\
\alpha_M^2\sum_k\mathbb E_{xy,M}^\oplus f_{u,k}^2
&=\frac{h_M^2M^2F_=^{(M)}}{C^{(M)}(x,y)}\\
&\leq2\alpha_M
\frac{C^{(M)}(x,u)C^{(M)}(u,y)}{C^{(M)}(x,y)}.
\end{aligned}
\end{equation}
In particular, on a fixed graph with \(C(x,y)>0\), the diagonal contribution is \(O(M^{-1/2})\).

For all intermediate blocks, including \(u=v\), the finite-\(M\) bound is
\begin{equation}\label{eq:2.86}
\mathbb E_{xy,M}^\oplus
[\mathfrak f_u^{(M)}\mathfrak f_v^{(M)}]
\leq
\frac{C^{(M)}(u,v)}{C^{(M)}(x,y)}
\bigl\{
C^{(M)}(x,u)C^{(M)}(y,v)
+C^{(M)}(x,v)C^{(M)}(y,u)
\bigr\}.
\end{equation}
On every fixed finite graph with \(C(x,y)>0\),
\begin{equation}\label{eq:2.87}
\begin{aligned}
\lim_{M\to\infty}\mathbb E_{xy,M}^\oplus\mathfrak f_u^{(M)}
&=\frac{C(x,u)C(u,y)}{C(x,y)},\\
\lim_{M\to\infty}\mathbb E_{xy,M}^\oplus
[\mathfrak f_u^{(M)}\mathfrak f_v^{(M)}]
&=\frac{C(u,v)\langle z_xz_y\bar z_u\bar z_v\rangle}
        {C(x,y)}.
\end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
We first identify the projection. Give the interblock copies separate labels, assigning them by independent uniform permutations within each directed macroscopic edge class. For \(l\) copies from \(a\) to \(b\), summation over the microscopic endpoints gives the expansion term
\[
\frac{J_{ab}^l}{l!}
\left(h_M^2\sum_{i',j'=1}^M
  \bar\zeta_{a,i'}\zeta_{b,j'}\right)^l
=\frac{J_{ab}^l}{l!}
(\overline{Z_a^{(M)}}Z_b^{(M)})^l.
\]
Indeed, the multinomial factor assigning the \(l\) labels to their microscopic endpoint pairs converts \(1/l!\) into the product of the microscopic factorial denominators.

The internal current sums are the isolated block integrals of these powers and of the external insertions. Angular invariance yields the macroscopic balance condition \eqref{eq:2.13}. At a fixed microscopic source in a block, permutation invariance permits replacement of the source spin by its block average \(Z_a^{(M)}/(h_MM)\), since all incident interblock attachments have been summed. The same holds for a fixed sink. There is at most one such fixed label in each block. The common factor for the two fixed sources is consequently \((h_MM)^{-2}\). After its removal and division by the isolated block partition functions, the unmatched macroscopic weight is
\[
\prod_{(a,b)}\frac{J_{ab}^{n_{ab}}}{n_{ab}!}
\prod_v m_{k_v,M}.
\]

It remains to resolve the matchings. At a block with \(k\) incoming and \(k\) outgoing retained half-edges, trace each incoming half-edge along its internal matched trajectory up to its first outgoing retained half-edge. Every trace terminates, since an incoming trace cannot enter an internal closed matching component without violating injectivity. The traces are disjoint in their matched pairs and give a bijection \(\pi\) from the incoming to the outgoing labels.

The summation at this block includes all microscopic attachment indices of the interblock half-edges. For any permutations \(\sigma,\tau\) of the freely assignable incoming and outgoing labels, relabel their attachments and their incident matching relations accordingly. This preserves all microscopic multiplicities at the internal vertices, the internal matching weights, and the weight assigned to the labeled interblock edges. It changes the induced bijection to \(\tau\pi\sigma^{-1}\). At a block with no fixed source label this action is transitive on the \(k!\) bijections. If a positive source label is fixed, every outgoing label is free, and the outgoing permutations alone act transitively. If a negative sink label is fixed, the incoming permutations alone suffice. Thus all bijections have equal weight after the attachment sums, even with fixed microscopic sources. The internal sums factor over blocks, since the attachment indices at the two ends of a labeled interblock edge are summed independently. Hence the induced bijections are conditionally independent and uniform. Multiplication by \(\prod_v1/k_v!\) proves \eqref{eq:2.82}.

By Lemma~\ref{lem:2.2}, the isolated block moments converge to the quartic moments. To justify the summation over all interblock multiplicities, multiply every interblock coupling by \(2\). A term with total interblock multiplicity at least \(l\) is thereby multiplied by at least \(2^l\). The resulting full positive expansion, including a fixed pair of block insertions when present, is uniformly bounded. Indeed, the absolute value of the doubled interaction is bounded by \(K_\Lambda\sum_v|Z_v^{(M)}|^2\), and \eqref{eq:2.7} for the isolated blocks bounds its exponential times any fixed polynomial. The original tail is therefore at most \(K_\Lambda2^{-l}\). For each bounded total multiplicity only finitely many projected matched configurations occur. Termwise convergence followed by removal of the truncation proves convergence of their unnormalized measures in total variation, and normalization proves the assertion for positive limiting mass.

We next prove the switching formulas. Write
\[
C_{\rm mic}(A,B)=\mathbb E_M[\zeta_A\bar\zeta_B].
\]
For distinct blocks \(a,b\), exchangeability gives
\[
C_{\rm mic}((a,i'),(b,j'))
=\frac{C^{(M)}(a,b)}{h_M^2M^2}.
\]
This proves the mass assertions concerning \(\mathfrak L_{ab}^{(M)}\) and \(\mathfrak D_{xy,M}\).

Apply the first identity of \eqref{eq:2.74} to \(X,Y,U_k\) and the projected test function \(F(N)\). For each fixed \(k\), the two switched microscopic currents are independent, and their projected measures are independent of the value of \(k\) by permutation symmetry within block \(u\). The product of these projected measures is consequently independent of \(k\) as well. The normalization factor after summation is
\[
\frac{(h_MM)^2\alpha_M M}{(h_MM)^4}=1.
\]
This proves the first line of \eqref{eq:2.83}. Taking \(F=1\) and normalizing gives the second line. Normalizing the switched measures gives the last line.

For the second moment let \(V_l=(v,l)\). By \eqref{eq:2.76},
\[
\begin{aligned}
&\mathbb E_{xy,M}^\oplus
[\mathfrak f_u^{(M)}\mathfrak f_v^{(M)}]\\
&\quad=
\frac{\alpha_M^2}{C_{\rm mic}(X,Y)}
\sum_{k,l=1}^M C_{\rm mic}(U_k,V_l)
\mathbb E_M[\zeta_X\zeta_Y\bar\zeta_{U_k}\bar\zeta_{V_l}].
\end{aligned}
\]
For \(u\ne v\) all four blocks are distinct. The four-point factor in each summand equals \(F_{uv}^{(M)}/(h_M^4M^4)\), and the two-point factor equals \(C^{(M)}(u,v)/(h_M^2M^2)\). Substitution proves \eqref{eq:2.84}.

Suppose now \(u=v\). The exact decompositions into equal and unequal microscopic indices are
\[
\begin{aligned}
C^{(M)}(u,u)
&=\alpha_M+h_M^2M(M-1)C_{\rm mic}(U_1,U_2),\\
F_{uu}^{(M)}-F_=^{(M)}
&=h_M^4M^3(M-1)
  \mathbb E_M[\zeta_X\zeta_Y\bar\zeta_{U_1}\bar\zeta_{U_2}].
\end{aligned}
\]
The off-diagonal sum in the microscopic second moment is
\[
\frac{\alpha_M^2M(M-1)}{C_{\rm mic}(X,Y)}
C_{\rm mic}(U_1,U_2)
\mathbb E_M[\zeta_X\zeta_Y\bar\zeta_{U_1}\bar\zeta_{U_2}].
\]
Substitution of the two decompositions and of the expression for \(C_{\rm mic}(X,Y)\) gives the first line of \eqref{eq:2.85}.

For the diagonal sum, \(C_{\rm mic}(U_k,U_k)=1\) and permutation symmetry gives
\[
F_=^{(M)}
=h_M^4M^3\mathbb E_M[\zeta_X\zeta_Y\bar\zeta_{U_1}^{\,2}].
\]
The diagonal identity in \eqref{eq:2.85} follows. The microscopic Wick bound yields
\[
0\leq F_=^{(M)}
\leq 2h_M^4M^3
 C_{\rm mic}(X,U_1)C_{\rm mic}(Y,U_1)
=\frac2M C^{(M)}(x,u)C^{(M)}(u,y),
\]
proving the stated diagonal estimate. When \(M=1\) the off-diagonal sum is empty and the diagonal identity still holds.

For the uniform upper bound apply \eqref{eq:2.77} directly to the microscopic double sum, allowing \(u=v\). The result is bounded by
\[
\frac{\alpha_M^2}{C_{\rm mic}(X,Y)}
\sum_{k,l}C_{\rm mic}(U_k,V_l)
\bigl\{
 C_{\rm mic}(X,U_k)C_{\rm mic}(Y,V_l)
+C_{\rm mic}(X,V_l)C_{\rm mic}(Y,U_k)
\bigr\}.
\]
Every two-point function in braces is between distinct blocks and hence is given by the preceding exchangeability formula. The remaining sum satisfies
\[
\sum_{k,l}C_{\rm mic}(U_k,V_l)=h_M^{-2}C^{(M)}(u,v),
\]
including the microscopic diagonal when \(u=v\). The overall factor after substitution is
\[
\frac{\alpha_M^2 h_M^2M^2}{h_M^4M^4h_M^2}=1.
\]
This proves \eqref{eq:2.86} with the claimed coefficient.

Finally, Lemma~\ref{lem:2.2} gives convergence of all the block moments entering these identities. When \(C(x,y)>0\), the denominators are bounded away from zero for all sufficiently large \(M\). Since \(\alpha_M=O(M^{-1/2})\) and \(F_=^{(M)}=O(M^{-1})\), \eqref{eq:2.85} gives the coincident-block limit as well as the asserted order of its diagonal term. Equations \eqref{eq:2.83} and \eqref{eq:2.84} give the remaining limits in \eqref{eq:2.87}.
\end{proof}

The microscopic construction retains randomness conditional on the projected multiplicities. A two-edge example exhibits the need for this randomness. On the path \(x-u-y\), prescribe total undirected multiplicity one on each edge. Omit the common edge factor \(J_{xu}J_{uy}\). For the original sourced and sourceless pair the radially integrated coefficient is \(m_1^3\). In the first switched pair the two paths have endpoints \(x,u\) and \(u,y\), giving coefficient \(m_1^4\). A deterministic fractional visit at this multiplicity would therefore have to equal \(m_1\).

For the coincident second switch the first current has two negative external labels at \(u\), giving local factor \(m_2\), and the second current retains one positive and one negative external label there, giving \(m_1\). The endpoint factors at \(x,y\) are \(m_1^2\). The switched coefficient is \(m_1^3m_2\), so the square of the proposed deterministic fractional visit would have to equal \(m_2\). For the radial density proportional to \(e^{-|z|^4}\,d^2z\), the squared-radius law has density \(2e^{-s^2}/\sqrt\pi\) on \([0,\infty)\), whence
\begin{equation}\label{eq:2.88}
m_1=\frac1{\sqrt\pi},\qquad
m_2=\frac12,\qquad
m_1^2=\frac1\pi\ne\frac12=m_2.
\end{equation}
Thus the two switching identities cannot in general be realized by a deterministic function of the radially integrated total multiplicity.

\subsection{Local alterations of matched currents}\label{sec:2.16}

We record a deletion operation on labeled matched currents and the associated crossing estimates. The argument uses the path factorization of \cite{BFS1982}.

\begin{lemma}[Deletion of a closed trajectory edge and open-path crossings]\label{lem:2.21}
Let \(\mathsf P_{xy}\) be a matched law with a distinguished open path from \(x\) to \(y\) and positive source mass. For a finite set \(A\subset B_R\),
\begin{equation}\label{eq:2.89}
\begin{aligned}
&\mathsf P_{xy}
\bigl\{\text{a closed matched trajectory visits both }A
                         \text{ and }B_R^c\bigr\}\\
&\qquad\leq
K\sum_{\substack{a\in A\\b\sim a}}J_{ab}
\sum_{w\in\partial B_R}C(b,w)C(w,a).
\end{aligned}
\end{equation}
The bound is uniform in the sourced endpoints. In particular, for the nearest-neighbor model on \(\mathbb Z^4\) at \(0\leq\beta\leq\beta_c\) (in any finite free volume, and in the subcritical free state for \(0\leq\beta<\beta_c\)), if \(r\geq1\) and \(R\geq8r\),
\begin{equation}\label{eq:2.90}
\mathsf P_{xy}
\bigl\{\text{a closed matched trajectory visits both }B_{2r}
                         \text{ and }B_R^c\bigr\}
\leq K\frac{r^4}{R}.
\end{equation}
For the distinguished open path \(\gamma\),
\begin{equation}\label{eq:2.91}
\begin{aligned}
\mathsf P_{xy}\{\mathcal R(\gamma)\cap A\ne\varnothing\}
&\leq\frac K{C(x,y)}
 \sum_{a\in A}C(x,a)C(a,y),\\
\mathsf P_{xy}\{\mathcal R(\gamma)\cap B_R^c\ne\varnothing\}
&\leq\frac K{C(x,y)}
 \sum_{b\in\partial B_R}C(x,b)C(b,y)
\qquad(x,y\in B_R).
\end{aligned}
\end{equation}
Estimates \eqref{eq:2.89} and \eqref{eq:2.91} hold with the fixed homogeneous single-site law on arbitrary finite graphs of bounded degree with uniformly bounded couplings, in finite free volumes, and in the subcritical free state \(0\leq\beta<\beta_c\), with the corresponding infinite-volume correlations available as upper bounds for the unnormalized finite-volume path sums. Estimate \eqref{eq:2.90} holds for the nearest-neighbor model on \(\mathbb Z^4\) in finite free volumes for \(0\leq\beta\leq\beta_c\) and in the subcritical free state for \(0\leq\beta<\beta_c\).

\end{lemma}
\begin{proof}
Work first on a finite graph. On the event in \eqref{eq:2.89}, mark an outgoing directed edge copy \(a\to b\), with \(a\in A\), on a closed trajectory that also visits \(B_R^c\). At least one such choice exists. Counting all possible marked copies gives an upper bound on the event indicator.

Delete the marked copy. At \(a\) replace its outgoing half-edge by a new, separately labeled outgoing external half-edge. At \(b\) replace its incoming half-edge by a new, separately labeled incoming external half-edge. Keep the matching relations of the two replaced half-edges. The closed trajectory becomes an open path \(\eta:b\to a\) visiting \(B_R^c\), and the original distinguished path \(\gamma:x\to y\) is unchanged. All local indices \(k_v\) in \eqref{eq:2.13} are unchanged, including at \(a,b\). This remains true if \(a\) or \(b\) coincides with an original source or sink, since the new external labels are distinct from the original ones. The same reasoning applies to a distinguished path with two separately labeled external half-edges at a common vertex.

Suppose the original number of copies directed from \(a\) to \(b\) was \(l\). Delete the marked label and relabel the remaining copies in increasing order. Each deletion image with the prescribed pairing has exactly \(l\) possible positions for reinserting the deleted label. Insertion joins the two new external half-edges into a directed edge and closes the path \(\eta\), preserving the original path. The edge factors therefore transform according to
\[
l\,\frac{J_{ab}^l}{l!}
=J_{ab}\frac{J_{ab}^{l-1}}{(l-1)!}.
\]
All other edge factors and all factors \(m_{k_v}/k_v!\) in \eqref{eq:2.14} are retained.

After division by the source normalization, the deletion gives
\[
\begin{aligned}
&\mathsf P_{xy}
\bigl\{\text{a closed trajectory visits }A\text{ and }B_R^c\bigr\}\\
&\quad\leq\frac1{C(x,y)}
\sum_{\substack{a\in A\\b\sim a}}J_{ab}
\sum_{\substack{\eta:b\to a\\
                 \mathcal R(\eta)\cap B_R^c\ne\varnothing}}
\sum_{\gamma:x\to y}W(\eta,\gamma).
\end{aligned}
\]
For fixed \(\eta\), \eqref{eq:2.18} and \eqref{eq:2.11} give
\[
\sum_{\gamma:x\to y}W(\eta,\gamma)
=\int W(\eta;dt)C_t(x,y)
\leq W(\eta)C(x,y).
\]
The source factor cancels exactly. Every retained \(\eta\) ends at \(a\in B_R\) and visits \(B_R^c\), so it contains a vertex of \(\partial B_R\). The occupation bound \eqref{eq:2.32} gives
\[
\sum_{\substack{\eta:b\to a\\
                 \mathcal R(\eta)\cap B_R^c\ne\varnothing}}
W(\eta)
\leq K\sum_{w\in\partial B_R}C(b,w)C(w,a).
\]
This proves \eqref{eq:2.89}. For a sourceless matched law the same argument omits the original path and its normalization.

If \(a\in B_{2r}\), \(b\sim a\), \(r\geq1\), and \(R\geq8r\), then \(a,b\) are at maximum-norm distance at least \(kR\) from every \(w\in\partial B_R\). Indeed, \(\rho(w)=\lfloor R\rfloor\) and \(\rho(b)\leq2r+1\). For the nearest-neighbor model at \(0\leq\beta\leq\beta_c\), ferromagnetic monotonicity bounds the finite-volume correlations by the infinite-volume ones, so \eqref{eq:2.52} and \(|\partial B_R|\leq KR^3\) give
\[
\sum_{w\in\partial B_R}C(b,w)C(w,a)
\leq KR^3R^{-4}\leq K/R.
\]
There are at most \(Kr^4\) directed edges with initial vertex in \(B_{2r}\), and their couplings are bounded. This proves \eqref{eq:2.90}.

For the distinguished path, the indicator of a visit to \(A\) is bounded by \(\sum_{a\in A}L_a(\gamma)\). If \(x,y\in B_R\), a visit to \(B_R^c\) entails a visit to \(\partial B_R\). Applying \eqref{eq:2.32} to these two sums and dividing by \(C(x,y)\) proves \eqref{eq:2.91}.

The subcritical passage for open paths follows from Section~\ref{sec:2.12}. Existence of a finite closed trajectory with the stated visits is a countable union of events witnessed by finite matched configurations. Restricting first to witnesses with bounded length and bounded spatial support, applying local convergence, and then increasing the two bounds proves \eqref{eq:2.89} and \eqref{eq:2.90} in the limit.

After the copywise split \eqref{eq:2.79}, the same estimates apply separately to the independent currents equipped with their uniform local matchings. For quartic spins with the fixed homogeneous single-site law in a Curie--Weiss block approximation on a fixed finite graph \(\Lambda\), every microscopic trajectory joining disjoint macroscopic regions uses interblock copies, and contracting internal matched segments preserves the macroscopic crossing events between disjoint macroscopic regions. On the fixed finite graph \(\Lambda\), Lemma~\ref{lem:2.20} gives total-variation convergence of the projected matched laws as \(M\to\infty\) to the finite-volume quartic matched law, transferring all finite-volume crossing probabilities directly to the quartic matched law on \(\Lambda\). One then applies the spatial deletion identity and the bounds \eqref{eq:2.89}--\eqref{eq:2.91} directly to the finite-volume quartic matched law (where \eqref{eq:2.11} and \eqref{eq:2.32} hold with uniform constants independent of \(\Lambda\)) before taking the thermodynamic limit \(\Lambda\uparrow\mathbb Z^4\). The spatial bounds involve only the macroscopic degree, couplings, and correlations.
\end{proof}

\section{Fractional visits and total-variation spatial mixing}\label{sec:3}

The law of a matched current near its source becomes insensitive to the position of a sufficiently distant sink. Moreover, the complete current data near the source and in a distant exterior region become asymptotically independent in total variation. We prove both assertions by introducing a random intermediate endpoint through a change of measure on a double current. Concentration of fractional visits controls the cost of this change of measure. Two involutions on closed matched trajectories then give the required comparison with independent currents.

\subsection{The mixing theorem}\label{sec:3.1}

Throughout this section we work in the subcritical free state of Section~\ref{sec:2} at \(0\le\beta<\beta_c\) (noting that \(\beta=0\) is vacuous whenever distinct endpoints \(x\ne y\) satisfy \(C(x,y)>0\)), with \(\chi_t=\sum_{x\in B_t}C(x)\). We distinguish two classes of estimates. The quantitative spatial mixing estimates of Theorem~\ref{thm:3.1}---together with Propositions~\ref{prop:3.4}, \ref{prop:3.6}, and \ref{prop:3.9} and Lemmas~\ref{lem:3.3}, \ref{lem:3.7}, and \ref{lem:3.8}---hold with constants \(K\) and \(k\) that are strictly uniform over \(0\le\beta<\beta_c\), depending only on the fixed single-site law (and, where explicitly indicated, on a susceptibility lower bound). By contrast, the auxiliary tightness and exponential-integrability bounds of Lemma~\ref{lem:3.2} and the generating-function argument following \eqref{eq:3.31} are applied solely at fixed \((\beta,x,y)\) with \(C(x,y)>0\) in order to pass the limits \(M\to\infty\) and \(\Lambda\uparrow\mathbb Z^4\); their constants may depend on the fixed positive denominator \(C(x,y)\) (and hence on \(\beta\)) and do not enter the quantitative mixing bounds.

For a vertex set \(S\), define
\begin{equation}\label{eq:3.1}
\begin{aligned}
E^\star(S)
&=\big\{\{a,b\}:a\sim b,\ a\in S\ \text{or}\ b\in S\big\},\\
\mathcal F_S
&=\sigma\big(
\text{directed multiplicities on }E^\star(S),
\text{ complete local matchings at vertices of }S
\big).
\end{aligned}
\end{equation}
Both directions of every incident edge are retained. Thus the data include the complete lists of half-edges required to specify the matching at each boundary vertex. We use the canonical copy labels of Section~\ref{sec:2}. Restrictions of current laws denote the distributions of the indicated data. For regions with disjoint incident-edge sets, we identify their joint data with a pair of local configurations in the corresponding product space. Our convention for total variation is
\[
d_{\mathrm{TV}}(P,Q)
=\sup_{0\le F\le1}\left|\int F\,d(P-Q)\right|.
\]

Let \(T>1\), \(N=\log T\), and fix
\[
0<\delta\le\frac1{24},
\qquad 0\le\sigma<\delta,
\qquad \kappa>0,
\qquad 0<\rho_*<\frac14.
\]
Define the endpoint classes
\begin{equation}\label{eq:3.2}
\begin{aligned}
\mathcal R_\delta
&=\{p\in\mathbb Z^4:C(p)\ge N^{-\delta}h_2(p)\},\\
\mathcal W_{\rho_*}
&=\{p\in\mathbb Z^4:C(p)\ge\langle p\rangle^{-2-\rho_*}\},\\
\mathcal E&=\mathcal R_\delta\cup\mathcal W_{\rho_*}.
\end{aligned}
\end{equation}
We use \(\mathcal R_\theta\) with the analogous meaning for other exponents \(\theta\ge0\). The scale and susceptibility hypotheses are
\begin{equation}\label{eq:3.3}
\mathrm{(S)}\qquad
r\ge \exp(N^{1/6}),
\qquad r^{10}\le T,
\end{equation}
and
\begin{equation}\label{eq:3.4}
\mathrm{(H)}\qquad
\frac{\chi_T}{T^2}\ge\kappa N^{-\sigma}.
\end{equation}
It is convenient to formulate the intermediate estimates under the single mass condition
\begin{equation}\label{eq:3.5}
\mathrm{(M)}\qquad
\inf_{1\le t\le r^{10}}\frac{\chi_t}{t^2}
\ge kN^{-\sigma_*},
\qquad k>0,\qquad 0\le\sigma_*<\frac16.
\end{equation}

Under \(\mathrm{(S)}\) and \(\mathrm{(H)}\), Lemma~\ref{lem:2.12}, specifically \eqref{eq:2.48}, gives \(\mathrm{(M)}\) with \(\sigma_*=\sigma\) and \(k=k_0\kappa\). There is a second way to obtain \(\mathrm{(M)}\). Suppose that \(p\in\mathcal R_\delta\) and \(|p|\ge r^{200}\). With \(m=\rho(p)\), Lemma~\ref{lem:2.13} and \eqref{eq:2.52} imply
\[
\frac{\chi_m}{m^2}
\ge k_0m^2 C(p)
\ge k_1N^{-\delta},
\]
since \(m\le |p|\le2m\). For sufficiently large \(N\), we have \(m\ge r^{10}\). Applying \eqref{eq:2.48} once more proves \(\mathrm{(M)}\) with \(\sigma_*=\delta\) and a uniform positive lower constant.

\begin{theorem}[Parametric total-variation inner--outer mixing]\label{thm:3.1}
Work in the subcritical free state \(0\le\beta<\beta_c\), and let
\[
I=B_{2r},
\qquad
O=\mathbb Z^4\setminus B_{r^{100}},
\qquad
|y|,|y'|\ge r^{200}.
\]

(a) Suppose that \(\mathrm{(S)}\) and \(\mathrm{(H)}\) hold and that \(y,y'\in\mathcal E\). For all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(\delta,\sigma,\kappa\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)),
\begin{equation}\label{eq:3.6}
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_{I\cup O}},
\mathsf P_{0y}|_{\mathcal F_I}\otimes
\mathsf P_{0y}|_{\mathcal F_O}
\right)
\le K_\kappa
\big(N^{-1/12+\sigma}+N^{-\delta+\sigma}\big),\\
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_I},
\mathsf P_{0y'}|_{\mathcal F_I}
\right)
\le K_\kappa N^{-1/12+\sigma}.
\end{aligned}
\end{equation}
In the first inequality, \(N^{-\delta+\sigma}\) may be replaced by \(N^{-2\delta+\sigma}\). In particular, both distances are at most \(K_\kappa N^{-c_0}\) for every \(0<c_0\le\delta-\sigma\). The constants are independent of \(\rho_*\in(0,1/4)\).

(b) Suppose that \(\mathrm{(S)}\) holds and that \(y,y'\in\mathcal R_\delta\). Without the hypothesis \(\mathrm{(H)}\), for all sufficiently large \(N\) (with a threshold depending only on \(\delta\) and the single-site law, uniform in \(0\le\beta<\beta_c\)), one has
\begin{equation}\label{eq:3.7}
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_{I\cup O}},
\mathsf P_{0y}|_{\mathcal F_I}\otimes
\mathsf P_{0y}|_{\mathcal F_O}
\right)
\le K\big(N^{-1/12+\delta}+N^{-\delta}\big),\\
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_I},
\mathsf P_{0y'}|_{\mathcal F_I}
\right)
\le K N^{-1/12+\delta}.
\end{aligned}
\end{equation}
Thus one may take the common exponent \(c_0=\delta\).

(c) All these inequalities remain valid after adjoining the local consumption variables of Proposition~\ref{prop:2.5} at every vertex of the respective regions.
\end{theorem}

The use of an intermediate region to separate current configurations is related to the spatial mixing method of \cite{AizenmanDuminilCopin2021}. Here the intermediate endpoint is selected by a weighted sum of fractional visits. We first establish the requisite integrability and concentration estimates.
\subsection{Exponential integrability of fractional visits}\label{sec:3.2}

For the circle model we use \(f_u\) of \eqref{eq:2.72}. For the quartic model we use the microscopic variables \(\mathfrak f_u^{(M)}\) of \eqref{eq:2.81}. Throughout a block approximation, the microscopic source and sink are fixed vertices \(X=(x,i)\), \(Y=(y,j)\) in distinct blocks. Write \(h=h_M\) and \(\alpha_M=h^2M\). An admissible block size is one for which the microscopic couplings are nonnegative and the specified source normalization is positive.

\begin{lemma}[Uniform exponential integrability of block fractional visits]\label{lem:3.2}
Fix a finite graph \(\Lambda\) with bounded ferromagnetic couplings (in particular, a finite free volume at fixed \(0<\beta<\beta_c\)), distinct vertices \(x\ne y\) with \(C_\Lambda(x,y)>0\), and \(u\notin\{x,y\}\). For every \(s>0\),
\begin{equation}\label{eq:3.8}
\sup_{M\ \mathrm{admissible}}
\mathbb E_{XY}^{\oplus}
\exp\big(s\mathfrak f_u^{(M)}\big)<\infty,
\end{equation}
uniformly over all admissible block sizes \(M\) (with a bound depending on the fixed data \(\Lambda,\beta,x,y,u,s\)). Consequently, at fixed \(\Lambda\), the projected double currents admit subsequential joint limits as \(M\to\infty\) together with the fractional visits; every such limit carries nonnegative variables \(\mathfrak f_u\) satisfying the first- and second-moment identities \eqref{eq:2.87} of Lemma~\ref{lem:2.20}, including coincident observation vertices. Moreover, for fixed \(0<\beta<\beta_c\), fixed distinct \(x,y\) with \(C(x,y)>0\), and fixed \(u\notin\{x,y\}\), after passing \(M\to\infty\) at each fixed \(\Lambda\), the resulting limiting fractional-visit variables \(\mathfrak f_u\) satisfy the same exponential moment bound uniformly over all sufficiently large volumes along any free-volume exhaustion \(\Lambda\uparrow\mathbb Z^4\) (with a bound depending on the fixed data \(\beta,x,y,u,s\), without claiming joint \((M,\Lambda)\)-uniformity or uniformity as \(\beta\downarrow0\)).

\end{lemma}
\begin{proof}
Let \(L_{u,M}\) count the microscopic edge copies in the two currents incident to block \(u\), with an internal edge counted once. By \eqref{eq:2.78}, each microscopic vertex \(U_j=(u,j)\) at which \(f_{U_j}>0\) has positive degree. Its degree is even, since it is neither source nor sink. The sum of the degrees in the block is at most \(2L_{u,M}\). Using \(f_{U_j}\le1\) from Lemma~\ref{lem:2.19}, we obtain
\[
0\le\mathfrak f_u^{(M)}
=\alpha_M\sum_{j=1}^M f_{U_j}
\le\alpha_M L_{u,M}.
\]

Denote the microscopic coupling family by \(\boldsymbol J\), and multiply each coupling incident to block \(u\) by \(e^{s\alpha_M}\) to obtain \(\boldsymbol J'\). In the following calculation, \(\mathcal Z_{XY}(\boldsymbol J)\) and \(\mathcal Z_0(\boldsymbol J)\) denote the microscopic charged and source-free partition functions \(Z_{XY}\) and \(Z_0\) at the indicated couplings. The current expansion gives
\[
\mathbb E_{XY}^{\oplus}e^{s\alpha_M L_{u,M}}
=
\frac{\mathcal Z_{XY}(\boldsymbol J')\mathcal Z_0(\boldsymbol J')}
{\mathcal Z_{XY}(\boldsymbol J)\mathcal Z_0(\boldsymbol J)}.
\]
By the block interaction in \eqref{eq:2.5} (written here for the homogeneous parameter \(a\), with site-dependent \(a_u\) in place of \(a\) in the inhomogeneous case), the increment in the exponent of the spin weight is
\[
\begin{aligned}
\Delta_M=(e^{s\alpha_M}-1)\Bigg[
&\left(\frac1M-a h^2\right)
\left(\frac{|Z_u^{(M)}|^2}{h^2}-M\right)\\
&+2\sum_{b\sim u}J_{ub}
\operatorname{Re}\big(\overline{Z_u^{(M)}}Z_b^{(M)}\big)
\Bigg].
\end{aligned}
\]
The subtracted term \(M\) removes the diagonal of the squared microscopic spin sum. Since \(\alpha_M\) is bounded and tends to zero,
\[
e^{s\alpha_M}-1\le K_s\alpha_M,
\qquad
\left(\frac1M-a h^2\right)
\left(\frac{|Z_u^{(M)}|^2}{h^2}-M\right)
=(\alpha_M^{-1}-a)|Z_u^{(M)}|^2-(1-a\alpha_M).
\]
Consequently,
\[
|\Delta_M|
\le K_s\left(1+|Z_u^{(M)}|^2+
\sum_{b\sim u}|Z_b^{(M)}|^2\right).
\]

Put \(R_M=Z_x^{(M)}\overline{Z_y^{(M)}}\). The increment \(\Delta_M\) is invariant under all within-block permutations. Averaging the two distinguished microscopic spins over their respective blocks by exchangeability, as in the proof of Lemma~\ref{lem:2.20}, gives the exact formulas
\[
\begin{aligned}
\frac{\mathcal Z_{XY}(\boldsymbol J')}{\mathcal Z_0(\boldsymbol J)}
&=\frac{\langle R_Me^{\Delta_M}\rangle_{\boldsymbol J}}{h^2M^2},\\
\frac{\mathcal Z_{XY}(\boldsymbol J)}{\mathcal Z_0(\boldsymbol J)}
&=\frac{C_\Lambda^{(M)}(x,y)}{h^2M^2},\\
\frac{\mathcal Z_0(\boldsymbol J')}{\mathcal Z_0(\boldsymbol J)}
&=\langle e^{\Delta_M}\rangle_{\boldsymbol J}.
\end{aligned}
\]
The factors \(h^2M^2\) therefore cancel before any estimate of the charged ratio. We obtain
\[
\mathbb E_{XY}^{\oplus}e^{s\alpha_M L_{u,M}}
=
\frac{\langle R_Me^{\Delta_M}\rangle_{\boldsymbol J}}
{C_\Lambda^{(M)}(x,y)}
\langle e^{\Delta_M}\rangle_{\boldsymbol J}.
\]
Both numerators are bounded uniformly in \(M\) by Lemma~\ref{lem:2.2} and \eqref{eq:2.7}, using
\(
|R_M|\le (|Z_x^{(M)}|^2+|Z_y^{(M)}|^2)/2
\).
The denominator tends to \(C_\Lambda(x,y)>0\). The remaining finitely many admissible sizes have positive denominators. This proves \eqref{eq:3.8}.

The projected matched-current laws converge in total variation by Lemma~\ref{lem:2.20} and \eqref{eq:2.82}. Together with \eqref{eq:3.8}, this gives tightness of their joint laws with the finite vector of fractional visits. The exponential estimate implies uniform integrability of every fixed power and, by H\"older's inequality, of every fixed product of the visits. Thus \eqref{eq:2.83}--\eqref{eq:2.84} and the coincident-vertex second moment obtained by summing \eqref{eq:2.85} pass to any subsequential joint limit, yielding \eqref{eq:2.87}. The weighted first-moment identities pass to the limit as well, since the projected current space on the fixed graph is countable and discrete.

For the assertion concerning the volume, fix \(0<\beta<\beta_c\) and \(x\ne y\) with \(C(x,y)>0\), and first take the block limit \(M\to\infty\) at each fixed \(\Lambda\) with \(C_\Lambda(x,y)>0\). The coefficients in the expression for \(\Delta_M\) show that its limiting increment is \(s|z_u|^2\). Convergence of the block-spin laws and \eqref{eq:2.7} justify passage to the limit in the preceding exponential expectations. Truncating the exponential of the visit and then using monotone convergence gives
\[
\mathbb E_{xy}^{\oplus} e^{s\mathfrak f_u}
\le
\frac{\langle z_x\overline z_y e^{s|z_u|^2}\rangle_\Lambda}
{C_\Lambda(x,y)}
\langle e^{s|z_u|^2}\rangle_\Lambda.
\]
The two numerators are uniformly bounded by Lemma~\ref{lem:2.3} and H\"older's inequality. Along any free-volume exhaustion, \(C_\Lambda(x,y)\) converges to \(C(x,y)>0\) by Proposition~\ref{prop:2.9}, so the denominator is bounded away from zero for all sufficiently large volumes \(\Lambda\). This proves the claimed fixed-\((\beta,x,y)\) volume-uniform bound.
\end{proof}

In infinite volume, at fixed \(0<\beta<\beta_c\) and \(x\ne y\) with \(C(x,y)>0\), we may consequently realize the visits on an extension of the double-current space by diagonal subsequential convergence along a free-volume exhaustion, using the local convergence of directed multiplicities already established in Section~\ref{sec:2.12} (and re-verified via generating functions in \eqref{eq:3.31} below). In the circle case the corresponding tightness follows from \(0\le f_u\le1\). We write \(\mathfrak f_u=f_u\) in that case, with the same convention for an infinite-volume realization. No uniqueness of the extension is needed. All changes of measure and trajectory reversals in the proof will be performed on finite circle models.

\subsection{The intermediate bands}\label{sec:3.3}

Define
\[
\begin{aligned}
\mathcal U&=\{u\in\mathbb Z^4:r^8\le\rho(u)\le r^{10}\},\\
\mathcal U_{\mathrm{in}}
&=\{w\in\mathbb Z^4:r^3\le\rho(w)\le r^4\}.
\end{aligned}
\]
On both bands use the dyadic weights
\[
\omega_u=2^{-2j}
\qquad\text{when}\qquad
2^j\le\rho(u)<2^{j+1}.
\]
For \(\mathcal D\in\{\mathcal U,\mathcal U_{\mathrm{in}}\}\), put
\begin{equation}\label{eq:3.9}
A_{\mathcal D}=\sum_{u\in\mathcal D}\omega_u C(u),
\qquad
S_{\mathcal D}=\sum_{u\in\mathcal D}\omega_u\mathfrak f_u,
\qquad
\bar S_{\mathcal D}=\frac{S_{\mathcal D}}{A_{\mathcal D}}.
\end{equation}
The source law of the visits will be specified in each application.

\begin{lemma}[Mass of the intermediate bands]\label{lem:3.3}
Under \(\mathrm{(S)}\) and \(\mathrm{(M)}\), for both choices of \(\mathcal D\) and all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(k,\sigma_*\) and the uniform model constants),
\begin{equation}\label{eq:3.10}
k_1 N^{-\sigma_*}\log r
\le A_{\mathcal D}\le K\log r,
\end{equation}
where \(k_1>0\) depends only on the lower constant in \(\mathrm{(M)}\) and the uniform model constants.

\end{lemma}
\begin{proof}
Write \([l,b]\) for the interval of maximum-norm radii defining the band. The dyadic weights satisfy
\[
\rho(u)^{-2}\le\omega_u\le4\rho(u)^{-2}.
\]
The pointwise bound of Lemma~\ref{lem:2.13} implies \(\chi_t\le Kt^2\) for \(t\ge1\), by summation over maximum-norm shells. In particular, the upper bound in \eqref{eq:3.10} follows by summing \(O(\log r)\) dyadic shells, each contributing at most a constant.

For the lower bound, Stieltjes integration by parts for \(t\mapsto\chi_t\) gives
\[
\begin{aligned}
A_{\mathcal D}
&\ge\sum_{l\le\rho(u)\le b}\rho(u)^{-2}C(u)\\
&=b^{-2}\chi_b-l^{-2}\chi_{l^-}
+2\int_l^b t^{-3}\chi_t\,dt\\
&\ge -K+2kN^{-\sigma_*}\log(b/l).
\end{aligned}
\]
Here \(\chi_{l^-}=\sum_{\rho(u)<l}C(u)\). In the two bands, \(\log(b/l)\) equals \(2\log r\) and \(\log r\), respectively. Since \(N^{-\sigma_*}\log r\ge N^{1/6-\sigma_*}\to\infty\), the negative endpoint term is absorbed for sufficiently large \(N\).
\end{proof}

\subsection{Concentration and the finite-graph change of measure}\label{sec:3.4}

We first record a bound involving only scalar correlations on a finite graph. Its precise form will allow the block and volume limits to be taken before invoking spatial estimates.

\begin{proposition}[Finite-graph TV bound and limiting fractional-visit concentration]\label{prop:3.4}
Let \(\Lambda\) be a finite connected graph containing distinct vertices \(0,p\) and a finite set \(\mathcal D\) disjoint from \(\{0,p\}\), with positive source normalization. In the block model fix an admissible \(M\) and fixed microscopic endpoints in the blocks \(0,p\). Write \(\mathbb P_{\Lambda,M}\) for the microscopic double-current law and \(C_{\Lambda,M}\) for the block correlations. In the circle model omit \(M\) and use the ordinary double-current law and correlations. For positive weights \(\omega_u\), define
\[
\begin{aligned}
S_{\Lambda,M}&=\sum_{u\in\mathcal D}\omega_u\mathfrak f_u^{(M)},\\
a_{\Lambda,M}
&=\mathbb E_{\Lambda,M}S_{\Lambda,M}
=\sum_{u\in\mathcal D}\omega_u
\frac{C_{\Lambda,M}(0,u)C_{\Lambda,M}(u,p)}
{C_{\Lambda,M}(0,p)},\\
B_{\Lambda,M}
&=\sum_{u,v\in\mathcal D}\omega_u\omega_v C_{\Lambda,M}(u,v)\\
&\quad{}\times
\frac{C_{\Lambda,M}(0,u)C_{\Lambda,M}(p,v)
+C_{\Lambda,M}(0,v)C_{\Lambda,M}(p,u)}
{C_{\Lambda,M}(0,p)}.
\end{aligned}
\]
In the circle case the summands of \(S_{\Lambda,M}\) use \(f_u\). Whenever \(a_{\Lambda,M}>0\), the tilted law
\[
d\widehat{\mathbb P}_{\Lambda,M}
=\frac{S_{\Lambda,M}}{a_{\Lambda,M}}\,d\mathbb P_{\Lambda,M}
\]
satisfies
\begin{equation}\label{eq:3.11}
\begin{aligned}
d_{\mathrm{TV}}(\widehat{\mathbb P}_{\Lambda,M},\mathbb P_{\Lambda,M})
&=\frac{\mathbb E_{\Lambda,M}|S_{\Lambda,M}-a_{\Lambda,M}|}
{2a_{\Lambda,M}}\\
&\le\frac12\sqrt{\frac{B_{\Lambda,M}}{a_{\Lambda,M}^2}-1}.
\end{aligned}
\end{equation}

For either band in \eqref{eq:3.9}, let \(a_{\mathcal D}(p)\) and \(B_{\mathcal D}(p)\) denote the corresponding expressions with infinite-volume correlations. Put
\[
D(p)=\frac{h_2(p)}{C(p)},
\qquad
e_{\mathcal U}(y)=D(y)\frac{r^{10}}{|y|},
\qquad
e_{\mathcal U_{\mathrm{in}}}(z)=D(z)\frac{r^4}{|z|}.
\]
Assume \(\mathrm{(S)}\) and \(\mathrm{(M)}\). For \(\mathcal D=\mathcal U\) take \(p=y\in\mathcal E\) with \(|y|\ge r^{200}\). For \(\mathcal D=\mathcal U_{\mathrm{in}}\) take \(p=z\in\mathcal E\cup\mathcal R_\theta\) with \(|z|\ge r^8\) and \(0\le\theta\le2\delta\). Then, for all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(k,\sigma_*\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)), uniformly in the indicated endpoints,
\begin{equation}\label{eq:3.12}
\begin{aligned}
\frac12\sqrt{\frac{B_{\mathcal D}(p)}{a_{\mathcal D}(p)^2}-1}
+\mathbb E_{0p}^{\oplus}|\bar S_{\mathcal D}-1|
&\le
K\frac{\sqrt{\log r}}{A_{\mathcal D}}
+K\sqrt{e_{\mathcal D}(p)}\\
&\le K_k N^{-1/12+\sigma_*}.
\end{aligned}
\end{equation}
The same bound holds for every subsequential realization of the limiting visits. All constants are uniform in \(0<\rho_*<1/4\).

\end{proposition}
\begin{proof}
\emph{Proof strategy.} The total-variation distance between the tilted band law and the original double-current law is bounded via Cauchy--Schwarz by half the standard deviation of the Radon--Nikodym density \(S_{\Lambda,M}/a_{\Lambda,M}\), where the first and second moments of \(S_{\Lambda,M}\) are controlled explicitly by the switching identities~\eqref{eq:2.75}--\eqref{eq:2.77} and~\eqref{eq:2.83}--\eqref{eq:2.86}. Estimating the limiting scalar ratio via the infrared and gradient bounds of Lemmas~\ref{lem:2.13}--\ref{lem:2.14} together with the band-mass lower bound of Lemma~\ref{lem:3.3} (passing to the limit via Lemma~\ref{lem:3.2}) produces the advertised error.

The formula for \(a_{\Lambda,M}\) follows from \eqref{eq:2.75} or \eqref{eq:2.83}. By \eqref{eq:2.77} and \eqref{eq:2.86},
\[
\mathbb E_{\Lambda,M}S_{\Lambda,M}^2\le B_{\Lambda,M}.
\]
The coefficient of each of the two Wick products is one, including when \(u=v\). Hence
\[
0\le\operatorname{Var}_{\Lambda,M}(S_{\Lambda,M})
\le B_{\Lambda,M}-a_{\Lambda,M}^2.
\]
The density formula for total variation and the Cauchy--Schwarz inequality give \eqref{eq:3.11}. This argument uses no estimates on the geometry of the finite graph.

We now estimate the limiting scalar expressions. Write \(b_{\mathcal D}=r^{10}\) or \(r^4\), according to the band. For sufficiently large \(N\), any \(h\) with \(\rho(h)\le b_{\mathcal D}\) satisfies \(|h|\le2b_{\mathcal D}\le |p|/4\). The gradient estimate of Lemma~\ref{lem:2.14}, namely \eqref{eq:2.57}, therefore yields
\begin{equation}\label{eq:3.13}
\left|\frac{C(p-h)}{C(p)}-1\right|
\le K D(p)\frac{|h|}{|p|}
\le K e_{\mathcal D}(p).
\end{equation}
Indeed, \(\langle p\rangle^2|p|^{-3}\le4|p|^{-1}\) for \(|p|\ge1\).

For an endpoint in \(\mathcal R_\theta\), one has \(D(p)\le N^\theta\). For an endpoint in \(\mathcal W_{\rho_*}\), one has \(D(p)\le\langle p\rangle^{\rho_*}\). In particular,
\begin{equation}\label{eq:3.14}
\begin{aligned}
e_{\mathcal U}(y)
&\le K\big(N^\delta r^{-190}+r^{-140}\big),\\
e_{\mathcal U_{\mathrm{in}}}(z)
&\le K\big(N^{2\delta}r^{-4}+r^{-2}\big).
\end{aligned}
\end{equation}
The weak-regularity contributions follow from
\[
200(1-\rho_*)-10\ge140,
\qquad
8(1-\rho_*)-4\ge2,
\]
and \(\langle p\rangle^{\rho_*}\le2|p|^{\rho_*}\) for \(|p|\ge1\). These bounds are uniform throughout the stipulated interval of \(\rho_*\).

In the remainder of the proof abbreviate \(A=A_{\mathcal D}\), \(e=e_{\mathcal D}(p)\). The first-moment formula and \eqref{eq:3.13} give
\begin{equation}\label{eq:3.15}
|a_{\mathcal D}(p)-A|\le KeA.
\end{equation}
For the scalar second-moment bound, positivity and \eqref{eq:3.13} imply
\[
B_{\mathcal D}(p)
\le(1+Ke)\sum_{u,v\in\mathcal D}
\omega_u\omega_v C(u-v)\big(C(u)+C(v)\big).
\]
We prove
\begin{equation}\label{eq:3.16}
\sum_{u,v\in\mathcal D}
\omega_u\omega_v C(u-v)\big(C(u)+C(v)\big)
\le A^2+K\log r.
\end{equation}

For a dyadic radius \(d\), let
\[
\mathcal A_d=\{u\in\mathcal D:d\le\rho(u)<2d\}.
\]
There are at most \(K\log r\) nonempty shells. By Lemma~\ref{lem:2.13},
\[
\sum_{u\in\mathcal A_d}\omega_u\le Kd^2,
\qquad
\sum_{u\in\mathcal A_d}\omega_u C(u)\le K.
\]
Consider first \(\mathcal A_d,\mathcal A_b\) with \(b\ge16d\), and take \(u\in\mathcal A_d\), \(v\in\mathcal A_b\). Since \(|u|\le4d\le |v|/4\), Lemma~\ref{lem:2.14} gives
\[
|C(u-v)-C(v)|\le Kdb^{-3}.
\]
Also \(C(u)\le Kd^{-2}\), \(C(v)\le Kb^{-2}\), and \(C(u-v)\le Kb^{-2}\). It follows that
\[
C(u-v)\big(C(u)+C(v)\big)
\le C(u)C(v)+K d^{-2}b^{-2}
\left(\frac d b+\frac{d^2}{b^2}\right).
\]
After multiplication by \(\omega_u\omega_v\) and summation over this ordered pair of shells, the error is at most \(K(d/b+d^2/b^2)\). The sum over \(d\le b/16\) is bounded uniformly in \(b\). The reverse ordering of the two shells has the identical estimate by symmetry. Over all separated ordered pairs, the leading products contribute at most \(A^2\), and the accumulated error is at most \(K\log r\).

For comparable shells, group the points whose radii are within a factor \(16\) of a given dyadic radius \(b\) into a set \(\mathcal A_b^\star\). The weights are bounded by \(Kb^{-2}\), the correlations at the points by \(Kb^{-2}\), and \(|\mathcal A_b^\star|\le Kb^4\). Thus
\[
\begin{aligned}
&\sum_{u,v\in\mathcal A_b^\star}
\omega_u\omega_v C(u-v)\big(C(u)+C(v)\big)\\
&\qquad\le Kb^{-6}\sum_{u\in\mathcal A_b^\star}
\sum_{v\in\mathcal A_b^\star}C(u-v)
\le Kb^{-6}b^4\chi_{64b}\le K.
\end{aligned}
\]
Here we used \(\chi_t\le Kt^2\), and the estimate includes \(u=v\). Summing over \(b\) proves \eqref{eq:3.16}.

We have proved
\begin{equation}\label{eq:3.17}
B_{\mathcal D}(p)\le (1+Ke)(A^2+K\log r).
\end{equation}
For fixed \(r,p\), the finite scalar expressions converge to these infinite-volume expressions, first as \(M\to\infty\) by Lemma~\ref{lem:2.2} and then as \(\Lambda\uparrow\mathbb Z^4\) by Proposition~\ref{prop:2.9}. In particular \(B_{\mathcal D}(p)\ge a_{\mathcal D}(p)^2\). The limiting visit identities, justified by Lemma~\ref{lem:3.2} in the quartic case and boundedness in the circle case, give
\[
\mathbb E_{0p}^{\oplus}S_{\mathcal D}=a_{\mathcal D}(p),
\qquad
\mathbb E_{0p}^{\oplus}S_{\mathcal D}^2\le B_{\mathcal D}(p).
\]
For the infinite-volume realization, these assertions follow on taking the local joint subsequence described after Lemma~\ref{lem:3.2}. Only finitely many observation vertices occur for each fixed \(r\).

By \eqref{eq:3.14}, \(Ke\le1/2\) in \eqref{eq:3.15} for sufficiently large \(N\). Equations \eqref{eq:3.15} and \eqref{eq:3.17} consequently yield
\[
\begin{aligned}
0\le \frac{B_{\mathcal D}(p)}{a_{\mathcal D}(p)^2}-1
&\le K\frac{\log r}{A^2}+Ke,\\
\mathbb E_{0p}^{\oplus}(\bar S_{\mathcal D}-1)^2
&\le\frac{B_{\mathcal D}(p)}{A^2}
-2\frac{a_{\mathcal D}(p)}A+1
\le K\frac{\log r}{A^2}+Ke.
\end{aligned}
\]
Taking square roots proves the first inequality in \eqref{eq:3.12}. By \eqref{eq:3.10},
\[
\frac{\sqrt{\log r}}{A_{\mathcal D}}
\le K_k N^{\sigma_*}(\log r)^{-1/2}
\le K_k N^{-1/12+\sigma_*}.
\]
Both endpoint errors in \eqref{eq:3.14} decay faster than any fixed negative power of \(N\) under \(\mathrm{(S)}\). This proves the second inequality.
\end{proof}

\subsection{The double closed-loop involution}\label{sec:3.5}

We return to a finite circle model, including the microscopic circle models of the block construction. Fix \(x\ne y\) and \(u\notin\{x,y\}\), and suppose that
\[
Z_{xy}>0,
\qquad
Z_{xu}Z_{uy}>0.
\]
The second assumption is imposed only for the individual tilt at \(u\). Points of zero tilt mass will always be omitted from mixtures.

For a total undirected multiplicity configuration \(n\), let
\[
\mathcal O_n=\{P:\partial P=e_x-e_y\},
\qquad
\mathcal U_{u,n}=\{P:\partial P=e_x+e_y-2e_u\},
\]
where the orientations are on the labeled copies of \(n\). Their cardinalities are \(O_n\) and \(U_{u,n}\) of \eqref{eq:2.72}. By \eqref{eq:2.9} and \eqref{eq:2.73}, the double-current law has the realization
\[
\mathbb P_{xy}(n,D^{(0)},D^{(1)})
=\frac{w(n)}{Z_{xy}Z_0},
\qquad D^{(0)},D^{(1)}\in\mathcal O_n,
\]
with the two currents obtained by applying \(\mathcal S\) to the orientations.

Tilt by \(f_u/\mathbb E_{xy}^{\oplus}f_u\), and, conditional on \(n\), adjoin an independent uniform orientation \(D^{(2)}\in\mathcal U_{u,n}\). The resulting law is supported on \(O_nU_{u,n}>0\). By \eqref{eq:2.75}, the probability of each admissible triple is
\begin{equation}\label{eq:3.18}
\widehat{\mathbb P}_u(n,D^{(0)},D^{(1)},D^{(2)})
=\frac{w(n)}{Z_{xu}Z_{uy}O_n}.
\end{equation}
In particular, the mass of \(n\) is \(w(n)O_nU_{u,n}/(Z_{xu}Z_{uy})\).

Form the auxiliary and comparison currents copywise by
\begin{equation}\label{eq:3.19}
\begin{aligned}
K_+&=\frac{D^{(1)}+D^{(2)}}2,
&
K_-&=\frac{D^{(1)}-D^{(2)}}2,\\
R'&=\frac{D^{(0)}+D^{(2)}}2,
&
B'&=\frac{D^{(0)}-D^{(2)}}2.
\end{aligned}
\end{equation}
The copies of \(K_+\) and \(K_-\) form a disjoint partition of the copies of \(n\). Summing \eqref{eq:3.18} over \(D^{(0)}\), or over \(D^{(1)}\), and applying \eqref{eq:2.79} gives
\begin{equation}\label{eq:3.20}
\begin{aligned}
(K_+,K_-)&\sim\mathsf P_{xu}^{\mathrm{dir}}\otimes
\mathsf P_{uy}^{\mathrm{dir}},\\
(R',B')&\sim\mathsf P_{xu}^{\mathrm{dir}}\otimes
\mathsf P_{uy}^{\mathrm{dir}}.
\end{aligned}
\end{equation}
Here and below the product laws refer to the currents after aggregation of their copies with the usual within-class labels. The two displayed pairs can be dependent on one another.

Adjoin independent uniform local matchings to \(K_+,K_-\), denoted by \(M_+,M_-\). These auxiliary matchings will select the trajectories to be reversed. If \(k_+(v),k_-(v)\) are their respective incoming degrees including external half-edges, the mass of an individual decorated configuration is
\begin{equation}\label{eq:3.21}
\frac{w(n)}{Z_{xu}Z_{uy}O_n}
\prod_v\frac1{k_+(v)!\,k_-(v)!}.
\end{equation}
We continue to denote this decorated law by \(\widehat{\mathbb P}_u\).

Let \(I,O\) be disjoint vertex sets (\(I\cap O=\varnothing\)) with disjoint incident-edge sets, with \(x\in I\), \(y\in O\) and \(u\notin I\cup O\). For a matched trajectory \(\gamma\), write \(\mathcal R(\gamma)\) for its vertex range. Denote the open trajectories of \(K_+,K_-\) by \(\gamma_+,\gamma_-\). Define \(\mathcal G\) by the simultaneous requirements
\begin{equation}\label{eq:3.22}
\begin{aligned}
&\mathcal R(\gamma_-)\cap I=\varnothing,
\qquad \mathcal R(\gamma_+)\cap O=\varnothing,\\
&\text{no closed trajectory of }K_-\text{ touches both }I\text{ and }O,\\
&\text{no closed trajectory of }K_+\text{ touches both }I\text{ and }O.
\end{aligned}
\end{equation}

\begin{lemma}[Double closed-loop involution]\label{lem:3.5}
There exist two commuting measure-preserving involutions \(S_1,S_2\) of \eqref{eq:3.21}, each preserving \((n,D^{(0)})\). Write \(\widetilde D^{(1)},\widetilde D^{(2)}\) for the orientations after \(S_2S_1\), and put
\[
R=\frac{D^{(0)}+\widetilde D^{(1)}}2.
\]
Then
\[
(n,D^{(0)},\widetilde D^{(1)})
\stackrel{\mathrm{law}}=(n,D^{(0)},D^{(1)}).
\]
There is a coupling of uniform output matchings of \(R,R',B'\) such that, on \(\mathcal G\),
\begin{equation}\label{eq:3.23}
\begin{aligned}
\widetilde D^{(1)}|_{E^\star(I)}
&=D^{(2)}|_{E^\star(I)},&
\widetilde D^{(1)}|_{E^\star(O)}
&=-D^{(2)}|_{E^\star(O)},\\
(R,M_R)|_{\mathcal F_{I\cup O}}
&=\big((R',M_{R'})|_{\mathcal F_I},
(B',M_{B'})|_{\mathcal F_O}\big).
\end{aligned}
\end{equation}
The comparison outputs have unconditional product law
\(\mathsf P_{xu}\otimes\mathsf P_{uy}\).

Let \(\widehat{\mathsf P}^{\,u}_{xy}\) denote the first-current marginal under the individual tilt, equipped with uniform local matchings. Then
\begin{equation}\label{eq:3.24}
d_{\mathrm{TV}}\left(
\widehat{\mathsf P}^{\,u}_{xy}|_{\mathcal F_{I\cup O}},
\mathsf P_{xu}|_{\mathcal F_I}\otimes
\mathsf P_{uy}|_{\mathcal F_O}
\right)
\le\widehat{\mathbb P}_u(\mathcal G^c).
\end{equation}
For a single region \(I\) with \(x\in I\), \(u,y\notin I\), one has
\begin{equation}\label{eq:3.25}
d_{\mathrm{TV}}\left(
\widehat{\mathsf P}^{\,u}_{xy}|_{\mathcal F_I},
\mathsf P_{xu}|_{\mathcal F_I}
\right)
\le\mathsf P_{uy}\big(\mathcal R(\gamma)\cap I\ne\varnothing\big).
\end{equation}

\end{lemma}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\linewidth]{figures/fig1.pdf}
\caption{(a)~Concentric mixing geometry of Theorem~\ref{thm:3.1} and Section~\ref{sec:3.3}: the inner region \(I=B_{2r}\), the two intermediate resampling bands \(\mathcal U_{\mathrm{in}}\) and \(\mathcal U\), the exterior cutoff boundary \(\partial B_R\) (\(R=r^{100}\)), and a distant endpoint \(|y|\ge r^{200}\) in \(O=\mathbb Z^4\setminus B_R\). (b)~Commuting measure-preserving double closed-loop involutions \(S_1\) and \(S_2\) of Lemma~\ref{lem:3.5} on the good event \(\mathcal G\) in~\eqref{eq:3.22}: \(S_1\) reverses closed \(K_-\) loops touching \(I\) (where \(D^{(1)}=-D^{(2)}\)) and \(S_2\) reverses closed \(K_+\) loops touching \(O\) (where \(D^{(1)}=D^{(2)}\)), matching the local output current \(R\) to the independent comparison currents \(R'\) on \(I\) and \(B'\) on \(O\).}
\label{fig:mixing-involutions}
\end{figure}

\begin{proof}
\emph{Proof strategy.} On the tilted double-current space carrying the auxiliary orientation \(D^{(2)}\in\mathcal U_{u,n}\), the copywise split \(D^{(1)}=K_++K_-\) and \(D^{(2)}=K_+-K_-\) partitions the edge copies into two disjoint matched currents of fixed divergences \(e_x-e_u\) and \(e_u-e_y\) (see Figure~\ref{fig:mixing-involutions}(b)). Reversing all closed matched trajectories of \(K_-\) touching \(I\) (involution \(S_1\)) and all closed matched trajectories of \(K_+\) touching \(O\) (involution \(S_2\)) preserves the full joint measure while forcing the reoriented orientation \(\widetilde D^{(1)}\) to match \(D^{(2)}\) on \(I\) and \(-D^{(2)}\) on \(O\) whenever no crossing or open-path incursion occurs; coupling the local vertex-matching seeds then yields exact equality on \(\mathcal F_{I\cup O}\).

For \(S_1\), select all closed matched trajectories of \(K_-\) touching \(I\) and reverse each selected trajectory in its entirety. On the selected copies \(D^{(1)}=-D^{(2)}\), so the transformation is
\[
(D^{(1)},D^{(2)})\longmapsto(D^{(2)},D^{(1)}).
\]
It leaves \(K_+\) and its matching unchanged. At each matching pair traversed by a reversed trajectory, interchange the incoming and outgoing roles of its two half-edges, retaining their pairing.

Each occurrence of a vertex on a selected closed trajectory contributes one incoming and one outgoing half-edge. Reversal preserves their total numbers at that vertex, even when the trajectory visits the vertex several times. The divergences of \(K_+\) and \(K_-\) are therefore unchanged. Since
\[
D^{(1)}=K_++K_-,
\qquad D^{(2)}=K_+-K_-,
\]
the two prescribed orientation divergences are preserved. The undirected matched trajectories and their ranges are unchanged, so the same trajectories are selected upon a second application. This proves \(S_1^2=\mathrm{id}\).

For \(S_2\), select all closed matched trajectories of \(K_+\) touching \(O\) and reverse them in their entirety. The transformation on selected copies, where \(D^{(1)}=D^{(2)}\), is
\[
(D^{(1)},D^{(2)})\longmapsto(-D^{(1)},-D^{(2)}).
\]
Here \(K_-\) and its matching remain unchanged. Reversing each traversed matching pair preserves its unordered pair of half-edges, all incoming degrees, and both prescribed divergences. The selected undirected trajectories are again invariant under the operation. Hence \(S_2^2=\mathrm{id}\).

Each involution acts on copies disjoint from those of the other and leaves the other selection rule unchanged. They commute. Both preserve \(n,D^{(0)},O_n\) and all the factorials in \eqref{eq:3.21}, proving measure preservation and the assertion about the distribution of \(\widetilde D^{(1)}\).

On \(\mathcal G\), any copy of \(K_-\) incident to \(I\) belongs to a closed trajectory touching \(I\), since its open trajectory avoids \(I\). The copy is reversed by \(S_1\), giving \(\widetilde D^{(1)}=D^{(2)}\) there. A copy of \(K_+\) incident to \(I\) already has \(D^{(1)}=D^{(2)}\). It cannot be reversed by \(S_2\), since no closed trajectory of \(K_+\) touches both regions. This proves the first orientation equality in \eqref{eq:3.23}.

On a copy of \(K_-\) incident to \(O\), the original equality \(D^{(1)}=-D^{(2)}\) is unchanged by \(S_1\), since no closed trajectory of \(K_-\) touches both regions. Every copy of \(K_+\) incident to \(O\) lies on a closed trajectory touching \(O\), since \(\gamma_+\) avoids \(O\). It is reversed by \(S_2\), again giving \(\widetilde D^{(1)}=-D^{(2)}\). This proves the second orientation equality.

As \(D^{(0)}\) is fixed, these equalities imply
\[
R|_{E^\star(I)}=R'|_{E^\star(I)},
\qquad
R|_{E^\star(O)}=B'|_{E^\star(O)}
\]
copywise on \(\mathcal G\). The external half-edges agree in the respective regions by the assumptions on \(x,y,u\).

To construct the output matchings, order the incoming and outgoing lists at each vertex by the common copy labels and the external labels. A uniform random seed at a vertex generates a uniform bijection between the two ordered lists. Choose independent seed families for \(R'\) and \(B'\), independent also of the decorated configuration. For \(R\), use the seeds of \(R'\) on \(I\), those of \(B'\) on \(O\), and fresh independent seeds at all remaining vertices. The seeds for \(R\) are independent uniform variables conditional on the decorated configuration. The seeds for the two comparison currents remain independent of one another. On \(\mathcal G\), the ordered lists coincide in the respective regions, so the induced matchings coincide there. Relabeling the copies within each directed edge class in their common order preserves these equalities. This proves \eqref{eq:3.23}.

By measure preservation the matched output \(R\) has law \(\widehat{\mathsf P}^{\,u}_{xy}\). By \eqref{eq:3.20} and the independent comparison seeds, the other two outputs have product law \(\mathsf P_{xu}\otimes\mathsf P_{uy}\). The coupling inequality gives \eqref{eq:3.24} using this unconditional product law.

For the one-region comparison, apply \(S_1\) alone. Whenever \(\gamma_-\) avoids \(I\), every copy of \(K_-\) incident to \(I\) is reversed, and all copies of \(K_+\) are unchanged. The resulting orientation agrees with \(D^{(2)}\) on \(E^\star(I)\). Coupling the output seeds there with those of \(R'\) gives equality of the restricted configurations. By \eqref{eq:3.20}, the probability of failure is bounded by the right-hand side of \eqref{eq:3.25}.
\end{proof}

For application to the block model, take the inverse images of the macroscopic regions under the block map and perform the involutions on the microscopic circle graph. A closed microscopic trajectory reaching both regions uses interblock copies. Its contraction is a closed matched trajectory visiting both macroscopic regions, because contraction preserves the order of the successive interblock copies and their matching connections. A trajectory confined to one block cannot contribute to this crossing event. The block range of an open trajectory is likewise preserved under contraction.

The independent auxiliary currents and the independent comparison currents in \eqref{eq:3.20} project, in each pair, to the product of the matched laws in \eqref{eq:2.82}. This assertion uses the summation over attachment indices in Lemma~\ref{lem:2.20}. Equality of all microscopic incident multiplicities and output matchings throughout a block determines equality of the induced contracted matching there. For uniform macroscopic copy labels, use independent permutation seeds within each directed macroscopic edge class of the two comparison currents. Use the corresponding seed for the output current on the incident edges of each comparison region and fresh seeds elsewhere. The two incident-edge sets are disjoint. Thus contraction and relabeling preserve the pointwise equalities in \eqref{eq:3.23} and the unconditional product law of the projected comparison outputs.

\subsection{The intermediate-endpoint approximation}\label{sec:3.6}

In this subsection take \(\mathcal D=\mathcal U\), \(p=y\in\mathcal E\), and \(|y|\ge r^{200}\). Define
\begin{equation}\label{eq:3.26}
q_u=
\frac{\omega_u C(u)C(u,y)}
{\displaystyle\sum_{v\in\mathcal U}\omega_v C(v)C(v,y)}
\qquad (u\in\mathcal U).
\end{equation}
By \eqref{eq:3.15} and Lemma~\ref{lem:3.3} the denominator is positive for sufficiently large \(N\). All mixtures of source laws below are taken over their positive-weight indices.

\begin{proposition}[Intermediate-endpoint approximation and iterated limit passage]\label{prop:3.6}
Assume \(\mathrm{(S)}\) and \(\mathrm{(M)}\). With \(I,O\) as in Theorem~\ref{thm:3.1}, for all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(k,\sigma_*\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)),
\begin{equation}\label{eq:3.27}
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_{I\cup O}},
\sum_{u:q_u>0}q_u\,
\mathsf P_{0u}|_{\mathcal F_I}\otimes
\mathsf P_{uy}|_{\mathcal F_O}
\right)\\
&\qquad\le
K\frac{\sqrt{\log r}}{A_{\mathcal U}}
+K\sqrt{e_{\mathcal U}(y)}
+Kr^{-12}+K\frac{r^{-80}}{A_{\mathcal U}}+Kr^{-96}\\
&\qquad\le K_k N^{-1/12+\sigma_*}.
\end{aligned}
\end{equation}

\end{proposition}
\begin{proof}
\emph{Proof strategy.} Starting from the finite-volume block model (or finite circle model), we replace the fixed-endpoint current by its band-averaged mixture via Proposition~\ref{prop:3.4} and apply the commuting trajectory involutions of Lemma~\ref{lem:3.5} to decouple the inner region \(I\) from a finite exterior subset \(O_0\subset O\). Passing first to the block limit \(M\to\infty\) at fixed \(\Lambda\), we bound the resulting macroscopic crossing and open-path incursion probabilities via Lemma~\ref{lem:2.21}, cancel the finite-volume source denominators before taking \(\Lambda\uparrow\mathbb Z^4\), evaluate the limiting sums via Appendix~\ref{app:B}, and finally pass to the full exterior \(O_0\uparrow O\) by \(L^1\)-martingale convergence.

We carry out the coupling on a finite graph, take the block limit, exhaust the lattice, and finally pass to the full exterior sigma-algebra.

\paragraph{Finite graph and finite block size.} Put \(R=r^{100}\). Fix a finite \(O_0\subset O\), enlarging it to contain \(y\) if necessary. Choose a finite free box \(\Lambda\) containing \(B_{R+2}\), \(O_0\), the two intermediate bands and the endpoints, together with all edges incident to \(I\cup O_0\). Set \(O_\Lambda=\Lambda\setminus B_R\). We write \(\mathsf P_{st}^{\Lambda,M}\) for the projected matched-current law in the block model, or for the ordinary matched-current law in the circle case with \(M\) omitted.

Use Proposition~\ref{prop:3.4} on \(\mathcal U\) with \(p=y\), and put
\[
q_u^{\Lambda,M}
=
\frac{\omega_u C_{\Lambda,M}(0,u)C_{\Lambda,M}(u,y)}
{\displaystyle\sum_{v\in\mathcal U}
\omega_v C_{\Lambda,M}(0,v)C_{\Lambda,M}(v,y)}.
\]
We take volumes and admissible block sizes with positive normalizations. Such volumes and sizes exist for all sufficiently large indices by convergence of the scalar denominators. On a connected lattice box with positive nearest-neighbor couplings the relevant distinct-endpoint correlations are positive.

By linearity of the tilt and the first moments in Proposition~\ref{prop:3.4}, the tilted double-current law is the mixture of the individual tilts with masses \(q_u^{\Lambda,M}\). In the microscopic model, conditional on \(u\), the selected microscopic index is uniform in its block. Indeed,
\[
\mathfrak f_u^{(M)}=\alpha_M\sum_{j=1}^M f_{U_j},
\]
and the expectations of the \(M\) summands agree by block permutation symmetry. For every choice of the index, the two projected comparison currents have the same product law by Lemma~\ref{lem:2.20}. Averaging this common product law over the index preserves it.

For matched currents let \(\mathcal L(I,O_\Lambda)\) denote the event that a closed trajectory touches both indicated sets. Define
\[
\begin{aligned}
E_u^{\Lambda,M}={}&
\mathsf P_{uy}^{\Lambda,M}
  \big(\mathcal R(\gamma)\cap I\ne\varnothing\big)
+\mathsf P_{0u}^{\Lambda,M}
  \big(\mathcal R(\gamma)\cap O_\Lambda\ne\varnothing\big)\\
&+\mathsf P_{uy}^{\Lambda,M}\big(\mathcal L(I,O_\Lambda)\big)
+\mathsf P_{0u}^{\Lambda,M}\big(\mathcal L(I,O_\Lambda)\big).
\end{aligned}
\]
These probabilities are computed in the ordinary projected matched laws. The event comparison after Lemma~\ref{lem:3.5} and the union bound on \eqref{eq:3.22} bound the coupling failure probability at \(u\) by \(E_u^{\Lambda,M}\).

Taking the first-current marginal, adjoining independent output matchings, contracting blocks, relabeling, and restricting to \(I\cup O_0\) are common probability kernels. They contract the distance in \eqref{eq:3.11}. Therefore \eqref{eq:3.24} and convexity of total variation yield the finite-graph, finite-\(M\) inequality
\begin{equation}\label{eq:3.28}
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0y}^{\Lambda,M}|_{\mathcal F_{I\cup O_0}},
\sum_{u:q_u^{\Lambda,M}>0}q_u^{\Lambda,M}\,
\mathsf P_{0u}^{\Lambda,M}|_{\mathcal F_I}\otimes
\mathsf P_{uy}^{\Lambda,M}|_{\mathcal F_{O_0}}
\right)\\
&\qquad\le
\frac12\sqrt{\frac{B_{\Lambda,M}}{a_{\Lambda,M}^2}-1}
+\sum_{u:q_u^{\Lambda,M}>0}q_u^{\Lambda,M}E_u^{\Lambda,M}.
\end{aligned}
\end{equation}
No individual tilt or auxiliary probability law at a zero-mass index has been used.

\paragraph{The block limit at fixed volume.} In the quartic case let \(M\to\infty\) with \(\Lambda\) fixed. By Lemmas~\ref{lem:2.2} and \ref{lem:2.20}, the scalar expressions converge and the projected matched-current laws converge in total variation on the countable configuration space of \(\Lambda\). In particular, this convergence holds for the crossing events defining \(E_u^{\Lambda,M}\), which can involve the entire finite configuration. For every limiting positive-weight index the corresponding source normalizations are positive, and all the associated laws converge. The total contribution of the remaining indices tends to zero, since the band is finite and \(0\le E_u^{\Lambda,M}\le4\). The same argument applies to the probability mixtures on the left of \eqref{eq:3.28}. We obtain that inequality with the superscript \(M\) omitted and with the ordinary finite-volume quartic laws. For the circle model this step is unnecessary.

We now apply the macroscopic crossing estimates of Lemma~\ref{lem:2.21}. Write \(\partial B_R\) for the inner vertex boundary of \(B_R\). For \(q_u^\Lambda>0\), \eqref{eq:2.91} gives
\begin{equation}\label{eq:3.29}
\begin{aligned}
\mathsf P_{uy}^{\Lambda}
 \big(\mathcal R(\gamma)\cap I\ne\varnothing\big)
&\le\frac K{C_\Lambda(u,y)}
 \sum_{v\in I}C_\Lambda(u,v)C_\Lambda(v,y),\\
\mathsf P_{0u}^{\Lambda}
 \big(\mathcal R(\gamma)\cap O_\Lambda\ne\varnothing\big)
&\le\frac K{C_\Lambda(0,u)}
 \sum_{b\in\partial B_R}C_\Lambda(0,b)C_\Lambda(b,u).
\end{aligned}
\end{equation}
For the second inequality, every path reaching \(O_\Lambda\) visits the inner boundary. For either pair of source vertices \(s,t\) occurring in \(E_u^\Lambda\), the deletion estimate \eqref{eq:2.89} and the open-path bound give
\begin{equation}\label{eq:3.30}
\mathsf P_{st}^{\Lambda}\big(\mathcal L(I,O_\Lambda)\big)
\le
K\sum_{\substack{v\in I\\d\sim v}}J_{vd}
\sum_{b\in\partial B_R}C_\Lambda(d,b)C_\Lambda(b,v).
\end{equation}
In particular, the right-hand side is independent of the two source vertices. All these bounds concern the macroscopic graph, whose degrees and interaction strengths are uniformly bounded.

\paragraph{The free-volume limit.} We give the local convergence argument for the matched laws. For a finite family \(F\) of oriented edges, write \(n_e\) for the directed multiplicity on \(e\). For fixed distinct \(s,t\) with \(C(s,t)>0\), the finite-volume generating function is
\begin{equation}\label{eq:3.31}
\mathsf E_{st}^{\Lambda}
 \prod_{e\in F}\zeta_e^{n_e}
=
\frac{
\left\langle z_s\overline z_t
\exp\left\{
\sum_{e=(a,b)\in F}(\zeta_e-1)J_{ab}\overline z_a z_b
\right\}\right\rangle_\Lambda}
{C_\Lambda(s,t)}.
\end{equation}
This follows by multiplying the directed edge weights in the current expansion by the corresponding powers of \(\zeta_e\). The source-free version is obtained by omitting the insertion and setting the denominator equal to one.

For \(\zeta_e\) in a fixed bounded neighborhood of \([0,1]\), the absolute value of the numerator integrand is bounded by
\[
K\exp\left(K\sum_{v\in V_F\cup\{s,t\}}|z_v|^2\right),
\]
where \(V_F\) consists of the endpoints of the edges of \(F\). Lemma~\ref{lem:2.3} and H\"older's inequality give a uniform bound on a strictly higher power of this expression. The finite-support polynomial convergence of Proposition~\ref{prop:2.9} therefore extends to the numerator in \eqref{eq:3.31}, by expansion of the exponential and uniform control of its tails. More explicitly, the absolute Taylor remainder of order \(j\) is bounded by \(2^{-j}\exp(2|w|)\) for an exponent \(w\), as follows by summing the absolute series starting at degree \(j+1\). This gives uniform convergence after integration, including the source insertion.

At the fixed inverse temperature \(\beta\) and fixed endpoints \(s,t\) with \(C(s,t)>0\), the denominator converges to a positive limit. Taking all \(\zeta_e\) equal to a fixed real number greater than one gives an exponential moment bound for \(\sum_{e\in F}n_e\) that is uniform along the exhaustion; the tightness and generating-function constants here are taken at fixed \((\beta,s,t,F)\) solely to pass local matched laws as \(\Lambda\uparrow\mathbb Z^4\), whereas the quantitative mixing bound below cancels source denominators at finite volume before passing to the infinite-volume limit and never inherits these auxiliary constants. Hence the finite family of multiplicities is tight. The limit of its generating functions on \([0,1]^F\) determines a unique probability law, by uniqueness of the coefficients of the convergent power series on the open polydisc. Every subsequential limit has this law. On the countable space \(\mathbb N^F\), convergence of the point masses to a probability law implies convergence in total variation, by restriction to finite sets of arbitrarily large limiting mass. Adjoining the common kernel of independent uniform local matchings preserves this convergence for all finite vertex sets.

These consistent local limits define the source laws on the full lattice. The argument also applies to their independent products. Together with Lemma~\ref{lem:3.2} and a diagonal subsequence over the countable observation vertices, it justifies the infinite-volume extensions used in Proposition~\ref{prop:3.4}.

We can now pass to the limit in the inequality obtained from \eqref{eq:3.28} after the block limit. The left-hand side involves only the fixed finite sets \(I,O_0\). The scalar term converges to
\[
\frac12\sqrt{\frac{B_{\mathcal U}(y)}{a_{\mathcal U}(y)^2}-1}.
\]
For the crossing terms, use \eqref{eq:3.29}--\eqref{eq:3.30} before taking the limit. All their numerators are finite sums with fixed \(r,y\). To make the cancellation of the denominators explicit, put
\[
L_\Lambda=\sum_{u\in\mathcal U}
\omega_u C_\Lambda(0,u)C_\Lambda(u,y).
\]
On positive-weight indices,
\[
\begin{aligned}
\frac{q_u^\Lambda}{C_\Lambda(u,y)}
&=\frac{\omega_u C_\Lambda(0,u)}{L_\Lambda},\\
\frac{q_u^\Lambda}{C_\Lambda(0,u)}
&=\frac{\omega_u C_\Lambda(u,y)}{L_\Lambda}.
\end{aligned}
\]
Thus the averaged right-hand sides of \eqref{eq:3.29} are bounded by the corresponding sums after cancellation, extended over the whole band by nonnegativity. No quotient by a zero correlation occurs. The resulting sums converge by Proposition~\ref{prop:2.9}, with
\begin{equation}\label{eq:3.32}
L=\lim_\Lambda L_\Lambda=C(y)a_{\mathcal U}(y)
=C(y)A_{\mathcal U}\big(1+O(e_{\mathcal U}(y))\big).
\end{equation}

We estimate the limiting finite sums. For \(u\in\mathcal U\) and \(v\in I\), \eqref{eq:3.13} implies
\[
C(v,y)\le K C(y),
\qquad C(u,y)\le K C(y).
\]
Moreover \(\rho(u-v)\ge\rho(u)-2r\ge\rho(u)/2\) for sufficiently large \(N\). By \eqref{eq:2.52},
\[
\sum_{v\in I}C(u,v)\le Kr^4\rho(u)^{-2}\le Kr^{-12}.
\]
The first averaged open-path contribution is consequently bounded by
\[
\frac K L
\sum_{u\in\mathcal U}\omega_u C(u)
\sum_{v\in I}C(u,v)C(v,y)
\le Kr^{-12}.
\]

For \(b\in\partial B_R\) and \(u\in\mathcal U\), both \(\rho(b)\) and \(\rho(b-u)\) are bounded below by a fixed positive multiple of \(R\) for all sufficiently large \(r\). Since \(|\partial B_R|\le KR^3\), Lemma~\ref{lem:2.13} gives
\[
\sum_{b\in\partial B_R} C(b)C(b,u)\le K R^{-1}.
\]
The second averaged open-path contribution is therefore at most
\begin{equation}\label{eq:3.33}
\begin{aligned}
\frac K L
\sum_{u\in\mathcal U}\omega_u C(u,y)
\sum_{b\in\partial B_R}C(b)C(b,u)
&\le\frac K{R A_{\mathcal U}}
\sum_{u\in\mathcal U}\omega_u\\
&\le K\frac{r^{20}}{R A_{\mathcal U}}
=K\frac{r^{-80}}{A_{\mathcal U}}.
\end{aligned}
\end{equation}
For the penultimate inequality we summed the dyadic bound
\(\sum_{u\in\mathcal A_d}\omega_u\le Kd^2\) over \(d\le r^{10}\). In particular, this estimate requires no regularity of the individual intermediate endpoint.

Finally, the limit of \eqref{eq:3.30} is bounded by
\[
K r^4 R^3 R^{-4}=Kr^{-96}.
\]
Indeed, there are at most \(Kr^4\) incident directed edges based in \(I\), and each product of correlations to the boundary is at most \(KR^{-4}\). This is also the box estimate \eqref{eq:2.90} with the inner radius \(2r\).

Combining these estimates with \eqref{eq:3.12} gives the first inequality of \eqref{eq:3.27} for \(O_0\), with a bound independent of \(O_0\). The second follows from \eqref{eq:3.10}, \eqref{eq:3.14} and \(\mathrm{(S)}\).

\paragraph{Passage to the full exterior.} Choose finite \(O_j\uparrow O\) containing \(y\), and denote by \(P,Q\) the two probability measures compared in \eqref{eq:3.27}. Let \(P_*=(P+Q)/2\) and \(H=dP/dP_*-dQ/dP_*\). Then
\[
d_{\mathrm{TV}}\big(
P|_{\mathcal F_{I\cup O_j}},Q|_{\mathcal F_{I\cup O_j}}
\big)
=\frac12\int
\left|\mathbb E_{P_*}[H\mid\mathcal F_{I\cup O_j}]\right|\,dP_*.
\]
The increasing sigma-algebras generate \(\mathcal F_{I\cup O}\) by \eqref{eq:3.1}. Martingale convergence in \(L^1(P_*)\) shows that the displayed expression tends to \(\frac12\int|H|\,dP_*=d_{\mathrm{TV}}(P,Q)\). The uniform finite-restriction estimate proves \eqref{eq:3.27}. This passage requires no decomposition of an infinite matched current into finite closed trajectories.
\end{proof}

\subsection{Uniformity of the inner law}\label{sec:3.7}

The intermediate-endpoint mixture in \eqref{eq:3.27} will be compared to a product by introducing the inner band. Define
\begin{equation}\label{eq:3.34}
p_w=\frac{\omega_w C(w)}{A_{\mathcal U_{\mathrm{in}}}},
\qquad
\rho_I=\sum_{w:p_w>0}p_w\,
\mathsf P_{0w}|_{\mathcal F_I},
\qquad w\in\mathcal U_{\mathrm{in}}.
\end{equation}
In particular, the reference law \(\rho_I\) is independent of the distant endpoint.

\begin{lemma}[Uniform comparison of inner marginals]\label{lem:3.7}
Assume \(\mathrm{(S)}\) and \(\mathrm{(M)}\). Suppose \(|z|\ge r^8\) and either \(z\in\mathcal E\) or
\[
C(z)\ge N^{-\theta}h_2(z),
\qquad 0\le\theta\le2\delta.
\]
Then, for all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(k,\sigma_*\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)),
\begin{equation}\label{eq:3.35}
\begin{aligned}
d_{\mathrm{TV}}\left(
\mathsf P_{0z}|_{\mathcal F_I},\rho_I
\right)
&\le K\frac{\sqrt{\log r}}{A_{\mathcal U_{\mathrm{in}}}}
+K\sqrt{e_{\mathcal U_{\mathrm{in}}}(z)}+Kr^{-2}\\
&\le K_kN^{-1/12+\sigma_*}.
\end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Write \(e=e_{\mathcal U_{\mathrm{in}}}(z)\), and define
\[
p_w^{(z)}
=
\frac{\omega_w C(w)C(w,z)}
{\displaystyle\sum_{w'\in\mathcal U_{\mathrm{in}}}
\omega_{w'}C(w')C(w',z)}.
\]
By \eqref{eq:3.13},
\[
\sup_{w\in\mathcal U_{\mathrm{in}}}
\left|\frac{C(w,z)}{C(z)}-1\right|\le Ke.
\]
Let \(l_w=C(w,z)/C(z)\) and \(\bar l=\sum_w p_w l_w\). For sufficiently large \(N\), \(\bar l\ge1/2\), and \(p_w^{(z)}=p_w l_w/\bar l\). Therefore
\begin{equation}\label{eq:3.36}
d_{\mathrm{TV}}(p^{(z)},p)
=\frac1{2\bar l}\sum_w p_w|l_w-\bar l|
\le Ke.
\end{equation}

We give the one-region application of the change of measure, retaining its finite-volume order. On a finite free box \(\Lambda\) containing \(I,\mathcal U_{\mathrm{in}},z\) and all lattice edges incident to \(I\), apply \eqref{eq:3.11} to \(\mathcal U_{\mathrm{in}}\) and \(p=z\). Define \(p_w^{\Lambda,M,(z)}\) by the preceding formula for \(p_w^{(z)}\) with \(C_{\Lambda,M}\) in place of \(C\). The one-region coupling \eqref{eq:3.25}, followed by projection, gives
\[
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0z}^{\Lambda,M}|_{\mathcal F_I},
\sum_{w:p_w^{\Lambda,M,(z)}>0}p_w^{\Lambda,M,(z)}
\mathsf P_{0w}^{\Lambda,M}|_{\mathcal F_I}
\right)\\
&\quad\le
\frac12\sqrt{\frac{B_{\Lambda,M}}{a_{\Lambda,M}^2}-1}
+\sum_{w:p_w^{\Lambda,M,(z)}>0}p_w^{\Lambda,M,(z)}
\mathsf P_{wz}^{\Lambda,M}
\big(\mathcal R(\gamma)\cap I\ne\varnothing\big).
\end{aligned}
\]
Here the scalar expressions correspond to the inner band and endpoint \(z\). As in the proof of Proposition~\ref{prop:3.6}, let \(M\to\infty\) at fixed \(\Lambda\). Total-variation convergence of the projected laws permits passage of the hitting probabilities. Lemma~\ref{lem:2.21} now bounds these probabilities by
\[
\frac K{C_\Lambda(w,z)}
\sum_{v\in I}C_\Lambda(w,v)C_\Lambda(v,z).
\]
Cancel \(C_\Lambda(w,z)\) against its factor in \(p_w^{\Lambda,(z)}\) on the positive-weight indices, and extend the resulting nonnegative sum over the band. By \eqref{eq:3.31} and finite-volume correlation convergence, exhaustion gives
\[
\begin{aligned}
&d_{\mathrm{TV}}\left(
\mathsf P_{0z}|_{\mathcal F_I},
\sum_{w:p_w^{(z)}>0}p_w^{(z)}
\mathsf P_{0w}|_{\mathcal F_I}
\right)\\
&\quad\le
\frac12\sqrt{
\frac{B_{\mathcal U_{\mathrm{in}}}(z)}
{a_{\mathcal U_{\mathrm{in}}}(z)^2}-1}
+
\frac{K\displaystyle\sum_{w\in\mathcal U_{\mathrm{in}}}
\omega_w C(w)\sum_{v\in I}C(w,v)C(v,z)}
{\displaystyle\sum_{w\in\mathcal U_{\mathrm{in}}}
\omega_w C(w)C(w,z)}.
\end{aligned}
\]
The last quotient is at most \(Kr^{-2}\). Indeed, \eqref{eq:3.13} applies to both \(w\in\mathcal U_{\mathrm{in}}\) and \(v\in I\), so \(C(w,z)\ge C(z)/2\) and \(C(v,z)\le2C(z)\) for large \(N\). Moreover, by Lemma~\ref{lem:2.13},
\[
\sup_{w\in\mathcal U_{\mathrm{in}}}
\sum_{v\in I}C(w,v)
\le K r^4\sup_{w\in\mathcal U_{\mathrm{in}}}\rho(w)^{-2}
\le Kr^{-2}.
\]

Changing the weights to \(p_w\) costs at most \eqref{eq:3.36}, by contraction under the kernel \(w\mapsto\mathsf P_{0w}|_{\mathcal F_I}\) on the support of \(p\). Combining this with \eqref{eq:3.12} and \(e\le\sqrt e\) for large \(N\) proves the first inequality of \eqref{eq:3.35}. The second follows from \eqref{eq:3.10} and \eqref{eq:3.14}. The mass exponent is \(\sigma_*\) throughout, while \(\theta\) enters only through the endpoint error.
\end{proof}

\subsection{Exceptional intermediate endpoints and proof of mixing}\label{sec:3.8}

For \(\theta>0\), set
\[
\mathcal B_\theta=
\{u\in\mathcal U:C(u)<N^{-\theta}h_2(u)\}.
\]

\begin{lemma}[Mass of exceptional intermediate endpoints]\label{lem:3.8}
Under the hypotheses of Proposition~\ref{prop:3.6}, for all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(k,\sigma_*\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)), the distribution \(q\) of \eqref{eq:3.26} satisfies
\begin{equation}\label{eq:3.37}
q(\mathcal B_\theta)\le K_kN^{-\theta+\sigma_*}
\qquad(\theta>0).
\end{equation}

\end{lemma}
\begin{proof}
By \eqref{eq:3.13} and \eqref{eq:3.32},
\[
q(\mathcal B_\theta)
\le \frac K{A_{\mathcal U}}
\sum_{u\in\mathcal B_\theta}\omega_u C(u).
\]
On a dyadic shell of radius \(d\), there are at most \(Kd^4\) vertices, the weight is \(d^{-2}\), and an exceptional point satisfies \(C(u)<N^{-\theta}d^{-2}\) since \(|u|\ge\rho(u)\ge d\). Thus
\[
\sum_{u\in\mathcal A_d\cap\mathcal B_\theta}
\omega_u C(u)\le K N^{-\theta}.
\]
Summing over at most \(K\log r\) shells and using \eqref{eq:3.10} gives
\[
q(\mathcal B_\theta)
\le K N^{-\theta}\frac{\log r}{A_{\mathcal U}}
\le K_k N^{-\theta+\sigma_*}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3.1}, parts (a) and (b)]
We first work under \(\mathrm{(S)}\) and \(\mathrm{(M)}\), with \(y,y'\in\mathcal E\) and \(|y|,|y'|\ge r^{200}\). Write
\[
\begin{aligned}
\mathsf Q&=\mathsf P_{0y}|_{\mathcal F_{I\cup O}},
&
\mathsf Q_I&=\mathsf P_{0y}|_{\mathcal F_I},
&
\mathsf Q_O&=\mathsf P_{0y}|_{\mathcal F_O},\\
\alpha_u&=\mathsf P_{0u}|_{\mathcal F_I},
&
\beta_u&=\mathsf P_{uy}|_{\mathcal F_O},
&
\mathsf L&=\sum_{u:q_u>0}q_u\,\alpha_u\otimes\beta_u.
\end{aligned}
\]
Let \(\mathsf L_O=\sum_{u:q_u>0}q_u\beta_u\). Proposition~\ref{prop:3.6} and contraction under the outer marginal give
\begin{equation}\label{eq:3.38}
d_{\mathrm{TV}}(\mathsf Q,\mathsf L)\le\epsilon,
\qquad
d_{\mathrm{TV}}(\mathsf Q_O,\mathsf L_O)\le\epsilon,
\qquad
\epsilon=K_kN^{-1/12+\sigma_*}.
\end{equation}

Fix \(0<\theta\le2\delta\). For every \(u\in\mathcal U\setminus\mathcal B_\theta\) of positive weight, we have \(|u|\ge r^8\) and \(u\in\mathcal R_\theta\). Lemma~\ref{lem:3.7} applies with the same mass condition to \(u\) and \(y\). Hence
\[
d_{\mathrm{TV}}(\alpha_u,\mathsf Q_I)
\le d_{\mathrm{TV}}(\alpha_u,\rho_I)
+d_{\mathrm{TV}}(\rho_I,\mathsf Q_I)
\le K_kN^{-1/12+\sigma_*}.
\]
For exceptional \(u\) use the bound one. Convexity of total variation, the identity
\(d_{\mathrm{TV}}(P\otimes H,Q\otimes H)=d_{\mathrm{TV}}(P,Q)\)
for probability laws with a common factor, and Lemma~\ref{lem:3.8} imply
\[
\begin{aligned}
d_{\mathrm{TV}}(\mathsf L,\mathsf Q_I\otimes\mathsf L_O)
&\le
\sum_{u:q_u>0}q_u\,d_{\mathrm{TV}}(\alpha_u,\mathsf Q_I)\\
&\le K_k N^{-1/12+\sigma_*}+q(\mathcal B_\theta)\\
&\le K_k\big(N^{-1/12+\sigma_*}+N^{-\theta+\sigma_*}\big).
\end{aligned}
\]
The common-factor identity follows in one direction by adjoining the common independent law and in the other by taking the first marginal. Using \eqref{eq:3.38} twice in the triangle inequality now yields
\begin{equation}\label{eq:3.39}
d_{\mathrm{TV}}(\mathsf Q,\mathsf Q_I\otimes\mathsf Q_O)
\le K_k\big(N^{-1/12+\sigma_*}+N^{-\theta+\sigma_*}\big).
\end{equation}
For the comparison of the two inner marginals, Lemma~\ref{lem:3.7} directly gives
\begin{equation}\label{eq:3.40}
\begin{aligned}
d_{\mathrm{TV}}\left(
\mathsf P_{0y}|_{\mathcal F_I},
\mathsf P_{0y'}|_{\mathcal F_I}
\right)
&\le d_{\mathrm{TV}}\left(\mathsf P_{0y}|_{\mathcal F_I},\rho_I\right)
+d_{\mathrm{TV}}\left(\rho_I,\mathsf P_{0y'}|_{\mathcal F_I}\right)\\
&\le K_kN^{-1/12+\sigma_*}.
\end{aligned}
\end{equation}

Under \(\mathrm{(H)}\), the observation following \eqref{eq:3.5} supplies \(\sigma_*=\sigma\) and \(k=k_0\kappa\). Taking \(\theta=\delta\) in \eqref{eq:3.39} proves \eqref{eq:3.6} together with \eqref{eq:3.40}. The choice \(\theta=2\delta\) gives the strengthened first inequality. Since \(\delta\le1/24\), the two rates in \eqref{eq:3.6} are both bounded by \(K_\kappa N^{-c_0}\) whenever \(0<c_0\le\delta-\sigma\). The bounds \eqref{eq:3.14} account for all dependence on weak regularity and are uniform in \(\rho_*\).

If \(y,y'\in\mathcal R_\delta\), the distant regular point \(y\) supplies \(\mathrm{(M)}\) with \(\sigma_*=\delta\) and a uniform lower constant, independently of \(\mathrm{(H)}\). Taking \(\theta=2\delta\) in \eqref{eq:3.39} gives the first estimate in \eqref{eq:3.7}, and \eqref{eq:3.40} gives the second. The inequality \(1/12-\delta\ge\delta\) proves the assertion concerning the common exponent.
\end{proof}

\subsection{Local consumption variables}\label{sec:3.9}

\begin{proposition}[Total-variation contraction under local consumption kernels]\label{prop:3.9}
For a vertex set \(S\), let \(\mathcal K_S\) adjoin to the local matched-current data the vertexwise independent consumption variables of Proposition~\ref{prop:2.5}, retaining the original data. For any two probability laws \(P,Q\) on those data,
\begin{equation}\label{eq:3.41}
d_{\mathrm{TV}}(P\mathcal K_S,Q\mathcal K_S)
\le d_{\mathrm{TV}}(P,Q).
\end{equation}
For the separated regions \(I,O\) of Theorem~\ref{thm:3.1}, the joint kernel factors as \(\mathcal K_I\otimes\mathcal K_O\). Consequently all the estimates of that theorem hold for the enlarged data.

\end{proposition}
\begin{proof}
By \eqref{eq:3.1}, the number of matching pairs at a vertex of \(S\), including the pairs involving external half-edges, and their deterministic ordering are measurable functions of the local data. Thus the kernel \eqref{eq:2.19} of Proposition~\ref{prop:2.5} can be applied at each such vertex using only these data. The independent product over \(S\) defines a Markov kernel, also for countably infinite \(S\) by consistency of its finite products.

For \(0\le F\le1\), one has \(0\le\mathcal K_S F\le1\). Hence
\[
\left|\int F\,d(P\mathcal K_S-Q\mathcal K_S)\right|
=\left|\int \mathcal K_S F\,d(P-Q)\right|
\le d_{\mathrm{TV}}(P,Q).
\]
Taking the supremum proves \eqref{eq:3.41}. Vertexwise independence and the disjointness of the two regions give
\[
(\mathsf Q_I\otimes\mathsf Q_O)(\mathcal K_I\otimes\mathcal K_O)
=(\mathsf Q_I\mathcal K_I)\otimes(\mathsf Q_O\mathcal K_O).
\]
The marginals of the enlarged joint law are precisely the two factors on the right. Applying \eqref{eq:3.41} with the joint kernel to the first comparison of Theorem~\ref{thm:3.1} and with \(\mathcal K_I\) to the second proves part (c), completing the theorem.
\end{proof}

The locality here concerns the full matching and consumption data at the specified vertices. Whether a particular exterior matching pair belongs to the open trajectory from the origin may depend on the configuration in the intervening region.

A general conditional consequence will be useful. Suppose a joint inner and outer law is within total variation \(\epsilon\) of the product of its marginals, allowing the consumption variables in both regions. If \(A\) is an inner event of probability \(p_A>0\) and \(F\) is an exterior observable with \(0\le F\le1\), then
\begin{equation}\label{eq:3.42}
\left|\mathsf E_{0y}[F\mid A]-\mathsf E_{0y}F\right|
\le\frac{\epsilon}{p_A}.
\end{equation}
Indeed, the joint observable \(\mathbf1_A F\) takes values in \([0,1]\), and its expectation under the product law is \(p_A\mathsf E_{0y}F\). Dividing the total-variation estimate by \(p_A\) proves the assertion. In particular, a mixing error \(K_\kappa N^{-c_0}\) remains \(N^{-c_0+o(1)}\) after conditioning on an inner event of probability at least \(N^{-o(1)}\).

\section{Response localization and double charged color-swapping}\label{sec:4}

\subsection{Localization of the charged response}\label{sec:4.1}

We work in the translation-invariant subcritical free state of Section~\ref{sec:3} at \(0\le\beta<\beta_c\), with \(C(p)=C(0,p)\) and \(N=\log T\). Retain the parameters
\[
0<\delta\le \frac1{24},\qquad
0\le \sigma<\delta,\qquad
\kappa>0,\qquad
0<\rho_*<\frac14
\]
and the endpoint classes of \eqref{eq:3.2},
\[
\mathcal R_\delta
 =\{p:C(p)\ge N^{-\delta}h_2(p)\},\qquad
\mathcal W_{\rho_*}
 =\{p:C(p)\ge\langle p\rangle^{-2-\rho_*}\},
\qquad
\mathcal E=\mathcal R_\delta\cup\mathcal W_{\rho_*}.
\]
We use Theorem~\ref{thm:3.1} under the scale hypothesis \((\mathrm S)\) of \eqref{eq:3.3} and the susceptibility hypothesis
\[
(\mathrm H)\qquad \frac{\chi_T}{T^2}\ge\kappa N^{-\sigma}
\]
of \eqref{eq:3.4}. When all endpoints to which the mixing estimates are applied belong to \(\mathcal R_\delta\), we may dispense with \((\mathrm H)\) by \eqref{eq:3.7}.

Let \(c_0>0\) be an admissible mixing exponent in Theorem~\ref{thm:3.1}, and fix \(0<c_1\le c_0\). In particular, one may take \(c_0=\delta-\sigma\) under \((\mathrm H)\), or \(c_0=\delta\) in the regular-endpoint assertion of that theorem. All estimates below hold for all sufficiently large \(N\), with a threshold that may depend on the fixed parameters \(\kappa,\delta,\sigma\) (and on \(c_*\) or \(A\) where present) as well as the fixed single-site law, while remaining strictly uniform in \(0\le\beta<\beta_c\), \(\rho_*\in(0,1/4)\), and all admissible configurations. The constants are likewise uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\). Dependence on \(\kappa\) in the mixing estimates is displayed explicitly and may be omitted when using \eqref{eq:3.7}. We write \(N^{-\omega(1)}\) for an error whose absolute value is \(o(N^{-A})\) for every fixed \(A>0\), uniformly over the indicated configurations.

Fix a reference endpoint \(y_*\in\mathcal E\) with \(|y_*|\ge T^{1/2}\), and put
\[
g(z)=b_0(z,y_*).
\]
The existence of such a point in \(\mathcal R_\delta\) under \((\mathrm H)\) is established in Section~\ref{sec:4.4}. By \eqref{eq:2.26}, \(0\le g\le1\) wherever its defining denominator is positive.

We use \(\mathbb E_{ab}\) for expectation under the matched law \(\mathsf P_{ab}\), augmented whenever necessary by the independent local randomizations of \eqref{eq:2.19}. The same convention applies to probabilities of events involving consumption variables.

\begin{proposition}[Parametric response localization]\label{prop:4.1}
At \(0\le\beta<\beta_c\), suppose that \((\mathrm H)\) holds. Let \(z\in\mathcal R_\delta\) satisfy
\[
e^{N^{1/5}}\le m:=|z|\le e^{N^{3/4}},
\qquad
r=m^{12}\ge e^{N^{1/6}},
\qquad
r^{10}=m^{120}\le T.
\]
Let \(x\in\mathcal E\) with \(|x|\ge m^{3000}\). On the matched path from \(0\) to \(x\), let \(t_0\) be the consumption assigned to the departures preceding the first exit from \(B_r\), and let \(t_1\) be the remaining consumption. Then
\begin{equation}\label{eq:4.1}
0\le
\mathbb E_{0x}\left[
 \frac{C_{t_0}(0,z)-C_{t_0+t_1}(0,z)}{C(0,z)}
\right]
\le K N^{2\delta}m^{-2}.
\end{equation}
Moreover,
\begin{equation}\label{eq:4.2}
\left|b_0(z,x)-g(z)\right|
\le K_\kappa N^{-c_1}.
\end{equation}
For \(x,y\in\mathcal E\) with \(\min\{|x|,|y|\}\ge m^{3000}\),
\begin{equation}\label{eq:4.3}
b_0(x,y)\le 2g(z)+K_\kappa N^{-c_1}.
\end{equation}
The susceptibility hypothesis may be omitted when \(y_*,x,y\in\mathcal R_\delta\), with the condition on \(y\) needed only for \eqref{eq:4.3}.

\end{proposition}
\begin{proof}
\emph{Proof strategy.} We split the consumption \(t\) of the path from \(0\) to \(x\) into the prefix \(t_0\) before its first exit from \(B_r\) (\(r=m^{12}\)) and the remainder \(t_1\) afterward. Bounding late visits across three radial regimes (returns inside \(|a|\le m^2\), intermediate visits \(m^2<|a|\le |x|^{1/2}\), and far visits \(|a|>|x|^{1/2}\)) shows that replacing \(t\) by \(t_0\) incurs error \(O(N^{2\delta}m^{-2})\); since \(C_{t_0}(0,z)/C(0,z)\) depends solely on the local matched-current and consumption data inside \(B_{2r}\), Theorem~\ref{thm:3.1} and Proposition~\ref{prop:3.9} replace the distant endpoint \(x\) by the reference point \(y_*\).

We first record the kernel estimates used in the proof. Counting lattice points in dyadic shells gives, for \(L\ge1\),
\[
\sum_{|a|\le L}h_2(a)\le KL^2,\qquad
\sum_{|a|\le L}h_2(a)^2\le K(1+\log L),\qquad
\sum_{|a|>L}\langle a\rangle^{-6}\le KL^{-2}.
\]
We shall also use the uniform estimate
\begin{equation}\label{eq:4.4}
\sup_{p\in\mathbb Z^4}
\sum_{|a|>L}\langle a\rangle^{-4}h_2(a-p)
\le KL^{-2}.
\end{equation}
Indeed, for any \(D\ge1\), the sum of \(h_2(a-p)\) over \(|a|\le D\) is at most \(KD^2\). The part with \(|a-p|\le D\) satisfies the first shell estimate, while each of the at most \(KD^4\) remaining summands is bounded by \(D^{-2}\). On the shell \(2^jL<|a|\le2^{j+1}L\), multiplication by \(\langle a\rangle^{-4}\) therefore gives a bound \(K(2^jL)^{-2}\). Summation over \(j\ge0\) proves \eqref{eq:4.4}.

For \(p\in\mathcal E\) and \(P=|p|\ge1\), we have
\[
C(p)^{-1}\le K N^\delta P^{2+\rho_*}.
\]
Consequently the gradient estimate \eqref{eq:2.57} gives
\begin{equation}\label{eq:4.5}
\left|\frac{C(a,p)}{C(p)}-1\right|
\le K N^\delta |a|P^{-1+\rho_*},
\qquad |a|\le P/4.
\end{equation}
In particular, uniformly for \(P\ge e^{N^{1/5}}\) and \(|a|\le P^{1/2}\), the ratio is at most \(2\) for sufficiently large \(N\), since \(1/2-\rho_*\ge1/4\). The pointwise infrared bound \eqref{eq:2.52} and the inequality
\(\langle p\rangle^2\le2\langle a\rangle^2+2\langle a-p\rangle^2\) also give
\begin{equation}\label{eq:4.6}
\frac{C(0,a)C(a,p)}{C(p)}
\le K N^\delta P^{\rho_*}
       \big(h_2(a)+h_2(a-p)\big).
\end{equation}
For \(p\in\mathcal R_\delta\), the factor \(P^{\rho_*}\) in this estimate may be replaced by \(1\).

Write the open path as \(\gamma=(\gamma_0,\ldots,\gamma_n)\) and let
\[
\tau=\min\{j:\gamma_j\notin B_r\},
\qquad
\mathcal R_{\rm late}=\{\gamma_j:\tau\le j\le n\}.
\]
The departure convention assigns the visits with indices \(0,\ldots,\tau-1\) to \(t_0\), including the departure along the edge by which the path exits \(B_r\). The visit at \(\tau\) belongs to the remaining segment. Thus
\(\operatorname{supp}t_0\subset B_r\) and
\(\operatorname{supp}t_1\subset\mathcal R_{\rm late}\).
The consumption-loss estimate \eqref{eq:2.33}, applied with initial consumption \(t_0\), yields
\begin{equation}\label{eq:4.7}
0\le
\frac{C_{t_0}(0,z)-C_{t_0+t_1}(0,z)}{C(0,z)}
\le
\frac K{C(0,z)}
\sum_{a\in\mathcal R_{\rm late}}C(0,a)C(a,z).
\end{equation}
In particular, the estimate permits the remaining segment to revisit sites of the prefix.

Put \(X=|x|\). We estimate the expectation on the right of \eqref{eq:4.7} in three regions.

\paragraph{The region \(|a|\le m^2\).} A late visit to \(a\) requires a strictly earlier visit to some vertex \(b\) of the exterior vertex boundary \(\partial_{\rm ext}B_r\). The ordered occupation estimate \eqref{eq:2.32} gives
\[
\begin{aligned}
\mathsf P_{0x}(a\in\mathcal R_{\rm late})
&\le \frac K{C(0,x)}
 \sum_{b\in\partial_{\rm ext}B_r}
 C(0,b)C(b,a)C(a,x)\\
&\le Kr^3r^{-2}r^{-2}
 =Km^{-12}.
\end{aligned}
\]
For the second inequality, the boundary has at most \(Kr^3\) vertices and both distances involving \(b\) are bounded below by a fixed positive multiple of \(r\). Moreover, \eqref{eq:4.5} bounds \(C(a,x)/C(0,x)\) by \(2\). In fact the relative error in that comparison tends to zero uniformly even for \(|a|\le2m^{12}\), since \(X\ge m^{3000}\) and \(3000(1-\rho_*)>12\).

Regularity of \(z\) implies \(C(0,z)^{-1}\le KN^\delta m^2\). The contribution of this region is therefore at most
\[
\begin{aligned}
KN^\delta m^{-10}
 \sum_{|a|\le m^2}h_2(a)h_2(a-z)
&\le KN^\delta m^{-10}(1+\log m).
\end{aligned}
\]
Here Cauchy--Schwarz applies to two sums of squared kernels over balls of radii at most \(2m^2\).

\paragraph{The region \(m^2<|a|\le X^{1/2}\).} The single-visit estimate in \eqref{eq:2.32} and \eqref{eq:4.5} imply
\[
\mathsf P_{0x}(a\in\mathcal R_{\rm late})
\le K\frac{C(0,a)C(a,x)}{C(0,x)}
\le Kh_2(a).
\]
Since \(|a-z|\ge |a|/2\) for large \(m\), the contribution is bounded by
\[
KN^\delta m^2
 \sum_{|a|>m^2}\langle a\rangle^{-6}
\le KN^\delta m^{-2}.
\]

\paragraph{The region \(|a|>X^{1/2}\).} In this region we use \eqref{eq:4.6} in the single-visit estimate. The contribution is at most
\[
\begin{aligned}
&KN^{2\delta}m^2X^{\rho_*}
\sum_{|a|>X^{1/2}}
  \langle a\rangle^{-4}
  \big(h_2(a)+h_2(a-x)\big)\\
&\hspace{2cm}\le KN^{2\delta}m^2X^{-1+\rho_*}
 \le KN^{2\delta}m^{-2}.
\end{aligned}
\]
The first inequality follows from \eqref{eq:4.4}, and the second from \(X\ge m^{3000}\) and \(1-\rho_*\ge3/4\). Adding the three contributions proves \eqref{eq:4.1}.

We next compare the laws of the prefix consumption for different endpoints. By Proposition~\ref{prop:2.5} and \eqref{eq:2.19}, the matched pairs at a vertex carry exchangeable consumption coordinates generated by a local probability kernel. Conditional on the matched flow, the kernels at distinct vertices are independent. Following the open path up to its first exit from \(B_r\) requires only the matching data in \(B_r\) and the incident edges. The one-step enlargement \(B_{r+1}\) lies in \(B_{2r}\). Consequently
\[
A_z(t_0)=\frac{C_{t_0}(0,z)}{C(0,z)}
\]
is a \([0,1]\)-valued function of the inner observations and their local randomizations. The dependence of \(C_{t_0}(0,z)\) on the ambient Gibbs state is deterministic once \(t_0\) is specified.

For \(r=m^{12}\), the scale requirements of Theorem~\ref{thm:3.1} hold, since
\[
r\ge e^{12N^{1/5}}\ge e^{N^{1/6}},
\qquad
r^{10}=m^{120}\le e^{120N^{3/4}}\le T.
\]
The endpoint requirement holds for \(x\) and \(y_*\). Indeed,
\[
r^{200}=m^{2400}\le m^{3000}\le |x|,
\qquad
m^{3000}\le e^{3000N^{3/4}}
 \le e^{N/2}=T^{1/2}\le |y_*|
\]
for all sufficiently large \(N\). Thus \eqref{eq:4.1} applies to the reference endpoint as well.

The inner-marginal comparison in \eqref{eq:3.6}, followed by the total-variation contraction \eqref{eq:3.41}, gives
\[
\left|\mathbb E_{0x}A_z(t_0)
       -\mathbb E_{0y_*}A_z(t_0)\right|
\le K_\kappa N^{-c_0}.
\]
By symmetry of the response and its expectation formula in \eqref{eq:2.26},
\[
\begin{aligned}
|b_0(z,x)-b_0(z,y_*)|
&\le
 \left|\mathbb E_{0x}A_z(t_0)
       -\mathbb E_{0y_*}A_z(t_0)\right|
 +KN^{2\delta}m^{-2}\\
&\le K_\kappa N^{-c_0}+KN^{2\delta}m^{-2}\\
&\le K_\kappa N^{-c_1}.
\end{aligned}
\]
This proves \eqref{eq:4.2}. Finally, the triangle inequality in \eqref{eq:2.26} gives
\[
b_0(x,y)\le b_0(x,z)+b_0(z,y)
\le 2g(z)+K_\kappa N^{-c_1},
\]
which proves \eqref{eq:4.3}. The assertion without \((\mathrm H)\) follows by using \eqref{eq:3.7} in the inner-marginal comparison.
\end{proof}

\subsection{A single charged color-swap}\label{sec:4.2}

Let \(\mathfrak T(x,u,v,y)\) be the triple-cut weight of Lemma~\ref{lem:2.7}. Whenever the denominator is positive, put
\[
\mathcal T(x,u,v,y)
=\frac{\mathfrak T(x,u,v,y)}
       {C(x,u)C(u,v)C(v,y)}.
\]
By \eqref{eq:2.30}, \(0\le\mathcal T(x,u,v,y)\le1\). We write \(W_{ab}(dt)=W^0_{ab}(dt)\) for the unnormalized consumption measure of the path from \(a\) to \(b\).

\begin{lemma}[Single-step charged color-swapping for triple cuts]\label{lem:4.2}
Fix \(a_*>1\), distinct vertices \(u\ne v\), and an auxiliary point \(z\) with \(C(u,z)>0\). Let \(t\) be the consumption of the path from \(v\) to \(y\), and set
\[
\mathcal B=\{C_t(u,z)<a_*^{-1}C(u,z)\}.
\]
Whenever \(C(x,u)C(u,v)C(v,y)>0\),
\begin{equation}\label{eq:4.8}
\mathcal T(x,u,v,y)
\le a_*b_u(x,z)b_v(u,y)
   +a_*\mathcal T(z,u,v,y)
   +\mathsf P_{vy}(\mathcal B).
\end{equation}

\end{lemma}
\begin{proof}
The first conditional integration in \eqref{eq:2.30} gives
\[
\mathfrak T(x,u,v,y)
=\frac12\int W_{vy}(dt)\,F_{u,t}(x,v).
\]
By \eqref{eq:2.24} and consumption monotonicity \eqref{eq:2.11},
\[
0\le \frac{F_{u,t}(x,v)}{2C(x,u)C(u,v)}\le1.
\]
The contribution of \(\mathcal B\) to the normalized integral is therefore at most \(\mathsf P_{vy}(\mathcal B)\).

On \(\mathcal B^c\), Theorem~\ref{thm:2.1} in the consumed environment gives the undivided inequality
\[
F_{u,t}(x,v)C_t(u,z)
\le F_{u,t}(x,z)C_t(u,v)
   +F_{u,t}(v,z)C_t(u,x).
\]
Using \(C_t(u,z)\ge a_*^{-1}C(u,z)\) and \eqref{eq:2.11}, we obtain
\[
F_{u,t}(x,v)
\le \frac{a_*}{C(u,z)}
 \big(F_u(x,z)C_t(u,v)+C(u,x)F_{u,t}(v,z)\big).
\]
Both terms on the right are nonnegative, so their integrals may be extended to the entire consumption space. The exact integrations follow from \eqref{eq:2.25} and \eqref{eq:2.30},
\[
\begin{aligned}
\int W_{vy}(dt)\,C_t(u,v)
 &=\frac12F_v(u,y)
  =C(v,u)C(v,y)b_v(u,y),\\
\int W_{vy}(dt)\,F_{u,t}(v,z)
 &=2\mathfrak T(z,u,v,y).
\end{aligned}
\]
Multiplying by the corresponding prefactors and dividing by \(C(x,u)C(u,v)C(v,y)\) gives \eqref{eq:4.8}, since
\[
F_u(x,z)=2C(u,x)C(u,z)b_u(x,z).
\]
All divisions by a consumed correlation have taken place on \(\mathcal B^c\), where that correlation has a strictly positive lower bound.
\end{proof}

The reverse form of the lemma will be used with a second auxiliary point \(w\) satisfying \(C(v,w)>0\). Let \(s\) be the consumption of the path from \(z\) to \(u\), and put
\[
\mathcal B'=\{C_s(v,w)<a_*^{-1}C(v,w)\}.
\]
Reversing the order of the three paths in the path-weight representation \eqref{eq:2.16} and \eqref{eq:2.29} preserves their joint weight. Equivalently, the second integration in \eqref{eq:2.30} gives
\[
\mathfrak T(z,u,v,y)
=\frac12\int W_{zu}(ds)\,F_{v,s}(u,y).
\]
Applying \eqref{eq:2.4} at \(v\) with auxiliary endpoint \(w\), the preceding argument yields
\begin{equation}\label{eq:4.9}
\mathcal T(z,u,v,y)
\le a_*b_v(w,y)b_u(z,v)
   +a_*\mathcal T(z,u,v,w)
   +\mathsf P_{zu}(\mathcal B').
\end{equation}
Here the two integrals on the good event, after extension to the whole consumption space, are evaluated using
\[
\int W_{zu}(ds)\,C_s(v,u)
 =\tfrac12F_u(z,v),
\qquad
\int W_{zu}(ds)\,F_{v,s}(u,w)
 =2\mathfrak T(z,u,v,w).
\]

\subsection{Double charged color-swapping}\label{sec:4.3}

\begin{theorem}[Parametric double charged color-swapping]\label{thm:4.3}
Fix \(c_*>0\) and \(a_*>1\). Write
\[
d=|u-v|,\qquad
z=u+z_0,\qquad w=v+w_0,\qquad
m=\max\{|z_0|,|w_0|\}.
\]
Assume \((\mathrm H)\) and the geometric hypothesis
\begin{equation}\label{eq:4.10}
\begin{gathered}
(\mathrm G')\qquad
x-u,\ v-u,\ y-v\in\mathcal E,\qquad
z_0,w_0\in\mathcal R_\delta,\\
e^{N^{1/5}}\le |z_0|,|w_0|\le e^{N^{3/4}},\\
m^{3000}\le\min\{d,|x-u|,|y-v|\},
\qquad |y-u|\ge c_*d,\\
r=m^{12}\ge e^{N^{1/6}},
\qquad r^{10}=m^{120}\le T.
\end{gathered}
\end{equation}
Then, for all sufficiently large \(N\) (with a threshold depending on the fixed parameters \(\kappa,\delta,\sigma,c_*\) and the single-site law, uniform in \(0\le\beta<\beta_c\), \(\rho_*\in(0,1/4)\), and all admissible configurations),
\begin{equation}\label{eq:4.11}
\mathcal T(x,u,v,y)
\le (2a_*+2a_*^2)g(z_0)g(w_0)
     +K_{\kappa,c_*,a_*}N^{-c_1}.
\end{equation}
In particular, with \(b_*=\max\{g(z_0),g(w_0)\}\),
\begin{equation}\label{eq:4.12}
\mathcal T(x,u,v,y)
\le (2a_*+2a_*^2)b_*^2
     +K_{\kappa,c_*,a_*}N^{-c_1}.
\end{equation}
The hypothesis \((\mathrm H)\) may be omitted when all five displacements in \eqref{eq:4.10} and the reference endpoint \(y_*\) belong to \(\mathcal R_\delta\).

\end{theorem}
\begin{proof}
\emph{Proof strategy.} We apply the single-step color-swapping bound of Lemma~\ref{lem:4.2} first to the outer segment \(v\to y\) (exchanging \(x\) for an auxiliary regular point \(z\) near \(u\)) and then, after integrating out the first consumption, in reverse order to \(z\to u\) (exchanging \(y\) for an auxiliary point \(w\) near \(v\)). Because the first swap completely integrates out its consumption before the second begins, the two swaps do not interfere; the remaining triple-cut weight \(\mathcal T(z,u,v,w)\) is then decoupled by exploring the middle path \(u\to v\) forward from \(u\) and backward from \(v\) and invoking spatial mixing across the wide annulus separating \(u\) and \(v\).

We first estimate the effect of each outer path on the short correlation used in the corresponding color-swap. We then apply Lemma~\ref{lem:4.2} twice and use spatial mixing to separate the two short responses that remain.

\paragraph{Consumption by the path from \(v\) to \(y\).} Let \(t\) denote its full consumption. By \eqref{eq:2.33} and the single-visit bound \eqref{eq:2.32},
\begin{equation}\label{eq:4.13}
\begin{aligned}
0\le\mathbb E_{vy}\left[1-\frac{C_t(u,z)}{C(u,z)}\right]
&\le\frac K{C(u,z)}
 \sum_a C(u,a)C(a,z)\,
          \mathsf P_{vy}(a\in\mathcal R(\gamma))\\
&\le\frac K{C(u,z)}
 \sum_a C(u,a)C(a,z)
          \frac{C(v,a)C(a,y)}{C(v,y)}.
\end{aligned}
\end{equation}
We claim that
\begin{equation}\label{eq:4.14}
\mathbb E_{vy}\left[1-\frac{C_t(u,z)}{C(u,z)}\right]
\le K_{c_*}N^{2\delta}m^2
           \frac{1+\log d}{d^{3/2}}.
\end{equation}

For this purpose, consider the convolution
\[
S(p)=\sum_a h_2(a-u)h_2(a-z)h_2(a-p),
\qquad D=|p-u|\ge4m.
\]
It satisfies
\begin{equation}\label{eq:4.15}
S(p)\le K\frac{1+\log D}{D^2}.
\end{equation}
Indeed, on \(|a-u|\le D/2\) the last kernel is at most \(KD^{-2}\). By Cauchy--Schwarz the sum of the product of the first two kernels on this region is at most \(K(1+\log D)\), since \(|z-u|\le D/4\). On \(|a-u|>D/2\), the first two kernels have product at most \(K\langle a-u\rangle^{-4}\). The contribution of this region is at most \(KD^{-2}\) by the translated form of \eqref{eq:4.4}. This proves \eqref{eq:4.15}.

Write \(X=|y-v|\). For \(p=v,y\), the respective distances from \(u\) are \(d\) and at least \(c_*d\). Both exceed \(4m\) for sufficiently large \(N\) (with a threshold depending on \(c_*\)). Since \(D\mapsto(1+\log D)/D^2\) decreases for \(D\ge1\), \eqref{eq:4.15} implies
\begin{equation}\label{eq:4.16}
S(v)+S(y)\le K_{c_*}\frac{1+\log d}{d^2}.
\end{equation}
We distinguish two ranges of \(X\).

If \(X\le16d^2\), the translated version of \eqref{eq:4.6} gives
\[
\frac{C(v,a)C(a,y)}{C(v,y)}
\le KN^\delta X^{\rho_*}
          \big(h_2(a-v)+h_2(a-y)\big).
\]
Regularity of \(z_0\) implies \(C(u,z)^{-1}\le KN^\delta m^2\). By \eqref{eq:4.13}, \eqref{eq:2.52} and \eqref{eq:4.16}, the expected loss is at most
\[
\begin{aligned}
KN^{2\delta}m^2X^{\rho_*}\big(S(v)+S(y)\big)
&\le K_{c_*}N^{2\delta}m^2
        \frac{1+\log d}{d^{2-2\rho_*}}\\
&\le K_{c_*}N^{2\delta}m^2
        \frac{1+\log d}{d^{3/2}}.
\end{aligned}
\]
The constants are uniform because \(16^{\rho_*}\le2\) and \(2-2\rho_*\ge3/2\).

If \(X>16d^2\), split the sum in \eqref{eq:4.13} at \(|a-v|=X^{1/2}\). For the inner part, \eqref{eq:4.5} gives
\[
\frac{C(a,y)}{C(v,y)}
\le 1+KN^\delta X^{-1/2+\rho_*}\le2,
\]
where \(X\ge m^{3000}\) and \(1/2-\rho_*\ge1/4\). Hence this part of the expected loss is at most
\[
KN^\delta m^2S(v)
\le KN^\delta m^2\frac{1+\log d}{d^2}.
\]
For \(|a-v|>X^{1/2}\), we have \(d<X^{1/2}/4\) and \(|z-v|\le d+m\le2d\). It follows that
\[
C(u,a)C(a,z)\le K\langle a-v\rangle^{-4}.
\]
Using \eqref{eq:4.6} for the path from \(v\) to \(y\) and then \eqref{eq:4.4}, we bound the remaining contribution by
\[
\begin{aligned}
&KN^{2\delta}m^2X^{\rho_*}
 \sum_{|a-v|>X^{1/2}}
 \langle a-v\rangle^{-4}
 \big(h_2(a-v)+h_2(a-y)\big)\\
&\hspace{2cm}\le KN^{2\delta}m^2X^{-1+\rho_*}\\
&\hspace{2cm}\le KN^{2\delta}m^2d^{-2+2\rho_*}
 \le KN^{2\delta}m^2d^{-3/2}.
\end{aligned}
\]
This proves \eqref{eq:4.14} in both ranges of \(X\).

The cross-separation \(|y-u|\ge c_*d\) was used in \eqref{eq:4.16}. Its role can also be seen directly in \eqref{eq:4.13}. If \(y=u\), the summand \(a=u\) in the normalized convolution on the right, before multiplication by \(K\), equals \(C(u,u)^2\).

\paragraph{Consumption by the path from \(z\) to \(u\).} Let \(s\) be the full consumption of this path. The same occupation and consumption-loss estimates give
\[
0\le\mathbb E_{zu}\left[1-\frac{C_s(v,w)}{C(v,w)}\right]
\le\frac K{C(v,w)}
 \sum_a C(v,a)C(a,w)
        \frac{C(z,a)C(a,u)}{C(z,u)}.
\]
Both \(z_0\) and \(w_0\) are regular. Thus \(C(v,w)^{-1}\le KN^\delta m^2\), and the regular-endpoint form of \eqref{eq:4.6} bounds the last quotient by
\[
KN^\delta\big(h_2(a-z)+h_2(a-u)\big).
\]
The distances of \(z\) and \(u\) from \(v\) are at least \(d-m\ge d/2\) and \(d\), respectively. Applying \eqref{eq:4.15} with the pair \(v,w\) in place of \(u,z\) therefore gives
\begin{equation}\label{eq:4.17}
\mathbb E_{zu}\left[1-\frac{C_s(v,w)}{C(v,w)}\right]
\le KN^{2\delta}m^2\frac{1+\log d}{d^2}.
\end{equation}

\paragraph{The two color-swaps.} Define the exceptional events
\[
\mathcal B=\{C_t(u,z)<a_*^{-1}C(u,z)\},
\qquad
\mathcal B'=\{C_s(v,w)<a_*^{-1}C(v,w)\}.
\]
Both relative losses are nonnegative by \eqref{eq:2.11}. On the corresponding exceptional event each exceeds \(1-a_*^{-1}\). Markov's inequality, \eqref{eq:4.14} and \eqref{eq:4.17} yield
\begin{equation}\label{eq:4.18}
\begin{aligned}
\mathsf P_{vy}(\mathcal B)+\mathsf P_{zu}(\mathcal B')
&\le K_{c_*}\frac{a_*}{a_*-1}
 N^{2\delta}m^2\frac{1+\log d}{d^{3/2}}\\
&=N^{-\omega(1)}.
\end{aligned}
\end{equation}
For the last equality, the function \((1+\log d)d^{-3/2}\) decreases for \(d\ge1\), and the lower bounds \(d\ge m^{3000}\), \(m\ge e^{N^{1/5}}\) give an upper bound
\[
K_{c_*,a_*}N^{2\delta}(1+3000\log m)m^{-4498}.
\]
This is \(o(N^{-A})\) for every fixed \(A>0\).

Substituting \eqref{eq:4.9} into \eqref{eq:4.8}, we obtain
\begin{equation}\label{eq:4.19}
\begin{aligned}
\mathcal T(x,u,v,y)
\le{}&a_*b_u(x,z)b_v(u,y)
       +a_*^2b_v(w,y)b_u(z,v)\\
&+a_*^2\mathcal T(z,u,v,w)
       +\mathsf P_{vy}(\mathcal B)
       +a_*\mathsf P_{zu}(\mathcal B').
\end{aligned}
\end{equation}

\paragraph{Decoupling the two short outer paths.} We now integrate the middle path from \(u\) to \(v\) first, writing \(t\) for its consumption. By \eqref{eq:2.16}, \eqref{eq:2.18}, and \eqref{eq:2.29}, conditioning on the middle path leaves the specified pairing \(z\to u\), \(v\to w\) in the consumed environment. By Proposition~\ref{prop:2.5}, in particular \eqref{eq:2.18}, the weight of this pairing satisfies
\[
\begin{aligned}
\sum_{\substack{\gamma:z\to u\\\gamma':v\to w}}
    W_t(\gamma,\gamma')
&=\int W^t_{zu}(ds)\,C_{t+s}(v,w)\\
&\le C_t(z,u)C_t(v,w).
\end{aligned}
\]
The inequality follows from \eqref{eq:2.11} and \eqref{eq:2.17}. Integrating over the middle path and normalizing gives
\begin{equation}\label{eq:4.20}
\mathcal T(z,u,v,w)
\le \mathbb E_{uv}[AB],
\qquad
A=\frac{C_t(u,z)}{C(u,z)},\qquad
B=\frac{C_t(v,w)}{C(v,w)}.
\end{equation}
In particular the pairing comparison has introduced no contribution from an exchanged pairing.

Put
\[
m_u=|z_0|,\qquad m_v=|w_0|,
\qquad r_u=m_u^{12},\qquad r_v=m_v^{12}.
\]
Explore the middle path forward from \(u\) to its first exit from \(B_{r_u}(u)\), and backward from \(v\) to its first exit from \(B_{r_v}(v)\). Let \(t_u^0,t_v^0\) be the corresponding departure consumptions, and define
\[
A_0=\frac{C_{t_u^0}(u,z)}{C(u,z)},\qquad
B_0=\frac{C_{t_v^0}(v,w)}{C(v,w)}.
\]
The two explorations use the same matched flow and the same family of local randomizations. To see this, reverse the directed edges and interchange the incoming and outgoing members of each matched pair. The matched weight \eqref{eq:2.14} is preserved, with the two endpoints interchanged. The kernel \eqref{eq:2.19} depends on the number of matched pairs at a vertex and is invariant under permutation of their assigned coordinates. Hence reversal preserves the joint law of the path and its assigned consumption coordinates, with the visits read in the opposite order. This also identifies the law of the backward exploration with the forward exploration under \(\mathsf P_{vu}\).

By consumption monotonicity,
\[
0\le A\le A_0\le1,\qquad 0\le B\le B_0\le1.
\]
Both \(v-u\) and \(u-v\) belong to \(\mathcal E\), by reflection symmetry. Applying \eqref{eq:4.1} in the two directions gives
\begin{equation}\label{eq:4.21}
\mathbb E_{uv}(A_0-A)+\mathbb E_{uv}(B_0-B)
\le KN^{2\delta}(m_u^{-2}+m_v^{-2}).
\end{equation}
Indeed, \(d\ge m^{3000}\ge m_u^{3000},m_v^{3000}\), and both individual observation scales satisfy \((\mathrm S)\) by \eqref{eq:4.10}.

We apply Theorem~\ref{thm:3.1} with center \(u\) and scale \(r=m^{12}\). The observations determining \(A_0\) lie in \(B_{r_u+1}(u)\subset B_{2r}(u)\). For every \(a\in B_{r_v+1}(v)\), the norm comparison \(\rho(v-u)\ge d/2\) yields
\[
\begin{aligned}
\rho(a-u)
&\ge \rho(v-u)-r_v-1\\
&\ge \rho(v-u)-m^{12}-1\\
&\ge d/2-m^{12}-1
 >m^{1200}=r^{100}.
\end{aligned}
\]
Thus all observations determining \(B_0\) lie in the exterior region \(\mathbb Z^4\setminus B_{r^{100}}(u)\). The remaining scale and endpoint requirements are
\[
r=m^{12}\ge e^{N^{1/6}},\qquad
r^{10}=m^{120}\le T,\qquad
d\ge m^{3000}\ge m^{2400}=r^{200}.
\]
The inner--outer comparison \eqref{eq:3.6} and the contraction under the local consumption kernels \eqref{eq:3.41} consequently give
\[
\left|\mathbb E_{uv}[A_0B_0]
       -\mathbb E_{uv}A_0\,\mathbb E_{uv}B_0\right|
\le K_\kappa N^{-c_0}.
\]
Here the product of the two local kernels sends the product of the inner and outer marginals to the product of the corresponding augmented marginals, since the two sets of randomizations are independent.

Using \(AB\le A_0B_0\) and the bounds by \(1\), we conclude from \eqref{eq:4.21} that
\begin{equation}\label{eq:4.22}
\begin{aligned}
\mathbb E_{uv}[AB]
&\le \mathbb E_{uv}A\,\mathbb E_{uv}B
 +K_\kappa N^{-c_0}
 +KN^{2\delta}(m_u^{-2}+m_v^{-2})\\
&\le \mathbb E_{uv}A\,\mathbb E_{uv}B
 +K_\kappa N^{-c_1}.
\end{aligned}
\end{equation}
By \eqref{eq:2.26} and path reversal,
\[
\mathbb E_{uv}A=b_u(z,v),\qquad
\mathbb E_{uv}B=b_v(u,w).
\]
Translation invariance and \eqref{eq:4.2} now yield
\[
\begin{aligned}
|b_u(z,v)-g(z_0)|
 &=|b_0(z_0,v-u)-g(z_0)|
 \le K_\kappa N^{-c_1},\\
|b_v(u,w)-g(w_0)|
 &=|b_0(w_0,u-v)-g(w_0)|
 \le K_\kappa N^{-c_1}.
\end{aligned}
\]
All response factors belong to \([0,1]\). Combining these estimates with \eqref{eq:4.20} and \eqref{eq:4.22} proves
\begin{equation}\label{eq:4.23}
\mathcal T(z,u,v,w)
\le g(z_0)g(w_0)+K_\kappa N^{-c_1}.
\end{equation}

\paragraph{Completion of the proof.} The other response factors in \eqref{eq:4.19} satisfy
\[
\begin{aligned}
b_u(x,z)&\le g(z_0)+K_\kappa N^{-c_1},
&
b_v(u,y)&\le 2g(w_0)+K_\kappa N^{-c_1},\\
b_v(w,y)&\le g(w_0)+K_\kappa N^{-c_1},
&
b_u(z,v)&\le g(z_0)+K_\kappa N^{-c_1}.
\end{aligned}
\]
For the estimate of \(b_v(u,y)\), apply \eqref{eq:4.3} with intermediate displacement \(w_0\) and far displacements \(u-v,y-v\). Their lengths are at least \(m_v^{3000}\). The other three estimates follow from \eqref{eq:4.2} using the respective far displacements \(x-u,y-v,v-u\). All regularity and separation conditions follow from \eqref{eq:4.10}.

Substituting these inequalities, \eqref{eq:4.23} and \eqref{eq:4.18} into \eqref{eq:4.19}, and using \(0\le g\le1\), gives
\[
\begin{aligned}
\mathcal T(x,u,v,y)
&\le 2a_*g(z_0)g(w_0)
     +a_*^2g(z_0)g(w_0)
     +a_*^2g(z_0)g(w_0)
     +K_{\kappa,c_*,a_*}N^{-c_1}\\
&=(2a_*+2a_*^2)g(z_0)g(w_0)
     +K_{\kappa,c_*,a_*}N^{-c_1}.
\end{aligned}
\]
This is \eqref{eq:4.11}, and \eqref{eq:4.12} follows from \(g(z_0)g(w_0)\le b_*^2\). When all five displacements and \(y_*\) are regular, every use of spatial mixing is covered by \eqref{eq:3.7}, including those in Proposition~\ref{prop:4.1}. This proves the assertion without \((\mathrm H)\).
\end{proof}

The cutoff \(a_*=2\) gives the coefficient \(12\) in \eqref{eq:4.11}. The choice \(a_*=100/99\) gives
\[
2a_*+2a_*^2=\frac{39800}{9801}<5.
\]
The dependence of the exceptional-event estimate on this choice is confined to the fixed factor \(a_* /(a_*-1)\) in \eqref{eq:4.18}.

\subsection{Endpoint truncation and translation regularity}\label{sec:4.4}

We first quantify the mass lost by restricting the macroscopic endpoint to a regular set. Let \(\alpha\ge0\), \(b>0\), and fix positive constants \(K_0,K_1,k_0>0\). Suppose
\[
\omega=\mathbf1_{B_{K_0 M_T T}},\qquad
1\le M_T\le K_1 N^\alpha,\qquad
\chi_\omega=\sum_y\omega(y)C(y)\ge k_0T^2N^{-\sigma}.
\]
For the endpoint law \(\pi_\omega(y)=\omega(y)C(y)/\chi_\omega\), set
\[
\zeta=\pi_\omega\big(
 \{y:|y|<T^{1/2}\}
 \cup\{y:C(y)<bN^{-\delta}h_2(y)\}\big).
\]
Then
\begin{equation}\label{eq:4.24}
\zeta\le K_b\left(T^{-1}N^\sigma
                     +N^{-\delta+2\alpha+\sigma}\right).
\end{equation}
Here the constant \(K_b\) may also depend on the fixed parameters \(K_0,K_1,k_0\).

Indeed, \eqref{eq:2.52} and the four-dimensional shell estimate give
\[
\begin{aligned}
\zeta
&\le\frac1{\chi_\omega}
 \left(
  \sum_{|y|<T^{1/2}}C(y)
  +bN^{-\delta}\sum_{y\in B_{K_0 M_T T}}h_2(y)
 \right)\\
&\le\frac{KT+K_bN^{-\delta}(M_TT)^2}{\chi_\omega}\\
&\le K_b\left(T^{-1}N^\sigma
                     +N^{-\delta+2\alpha+\sigma}\right).
\end{aligned}
\]
The Euclidean radius of the box in the second sum is at most \(2K_0 M_T T\), which accounts for the norm comparison in this estimate.

For two independently sampled endpoints the discarded probability is at most \(2\zeta\). More generally, if \(\mathcal D\) denotes the discarded set, the contribution of pairs with at least one endpoint in \(\mathcal D\) to the charged sum with kernel \(F_0\) is bounded, by \eqref{eq:2.24}, by
\[
\begin{aligned}
\sum_{x,y}\omega(x)\omega(y)F_0(x,y)
 \mathbf1_{\{x\in\mathcal D\ {\rm or}\ y\in\mathcal D\}}
&\le 2\sum_{x,y}\omega(x)\omega(y)C(x)C(y)
       \big(\mathbf1_{\mathcal D}(x)+\mathbf1_{\mathcal D}(y)\big)\\
&=4\zeta\chi_\omega^2.
\end{aligned}
\]

Taking \(\omega=\mathbf1_{B_T}\), \(\alpha=0\) and \(b=4\) under \((\mathrm H)\), we obtain
\[
\zeta\le K_\kappa
        \left(T^{-1}N^\sigma+N^{-\delta+\sigma}\right)=o(1),
\]
since \(\sigma<\delta\). In particular, for all sufficiently large \(N\) there exists \(y_*\in B_T\) with
\[
|y_*|\ge T^{1/2},\qquad
C(y_*)\ge4N^{-\delta}h_2(y_*).
\]
This supplies a regular reference endpoint for the definition of \(g\).

We next prove that the regularity conditions with a fixed margin persist under the translations needed below. Fix \(A>0\), and suppose that
\[
|y|\ge T^{1/2},\qquad |p|\le e^{A N^{2/3}}.
\]
Uniformly over these \(y,p\), for all sufficiently large \(N\) (with a threshold depending on \(A\) and the single-site law, uniform in \(0\le\beta<\beta_c\) and \(\rho_*\in(0,1/4)\)), the following implications hold:
\begin{equation}\label{eq:4.25}
\begin{gathered}
C(y)\ge4N^{-\delta}h_2(y)
   \quad\Longrightarrow\quad y-p\in\mathcal R_\delta,\\
C(y)\ge4\langle y\rangle^{-2-\rho_*}
   \quad\Longrightarrow\quad y-p\in\mathcal W_{\rho_*},\\
\text{in either case}\qquad
\frac{C(y-p)}{C(y)}=1+N^{-\omega(1)},
\qquad y-p\in\mathcal E.
\end{gathered}
\end{equation}

To prove this, observe first that \(|p|/|y|\le e^{A N^{2/3}-N/2}\), so \(|p|\le |y|/4\) for all sufficiently large \(N\) (depending on \(A\)). Lemma~\ref{lem:2.14} gives
\[
|C(y-p)-C(y)|\le K|p||y|^{-3}.
\]
Under the first lower bound in \eqref{eq:4.25}, we consequently have
\[
\left|\frac{C(y-p)}{C(y)}-1\right|
\le KN^\delta\frac{|p|}{|y|}
\le KN^\delta e^{A N^{2/3}-N/2}
=N^{-\omega(1)}.
\]
Under the second lower bound, the corresponding estimate is
\[
\begin{aligned}
\left|\frac{C(y-p)}{C(y)}-1\right|
&\le K|p||y|^{-1+\rho_*}\\
&\le K e^{A N^{2/3}-(1-\rho_*)N/2}\\
&\le K e^{A N^{2/3}-3N/8}
=N^{-\omega(1)}.
\end{aligned}
\]
The last bound is uniform in \(\rho_*\in(0,1/4)\).

Finally,
\[
\left|\frac{\langle y-p\rangle}{\langle y\rangle}-1\right|
\le \frac{|p|}{\langle y\rangle}
\le e^{A N^{2/3}-N/2}.
\]
The mean value theorem applied to \(t\mapsto t^{-q}\) on \([1/2,3/2]\), uniformly for \(2\le q\le9/4\), gives
\[
\frac{\langle y-p\rangle^{-q}}{\langle y\rangle^{-q}}
=1+N^{-\omega(1)}.
\]
For sufficiently large \(N\), the translated correlation is at least half the original correlation, while either translated threshold is at most twice its original value. The factor \(4\) in the hypotheses of \eqref{eq:4.25} therefore proves both asserted inclusions.

In particular, if \(|u|,|v|\le e^{A N^{2/3}}\) and \(y\) satisfies either far-endpoint condition in \eqref{eq:4.25}, then
\[
|y-u|,\ |y-v|\ge |y|/2,\qquad
|u-v|\le2e^{A N^{2/3}}=o(|y|).
\]
Thus the cross-separation in \eqref{eq:4.10} holds with \(c_*=1\) for either ordering of \(u,v\), and both translated far displacements belong to \(\mathcal E\). Their correlation ratios relative to \(C(y)\) differ from \(1\) by \(N^{-\omega(1)}\), uniformly in the two visit orders.

\section{Constructive single-logarithmic closure}\label{sec:5}

\begin{theorem}[Constructive closure with \(c=10^{-7}\)]\label{thm:5.1}
For the four-dimensional nearest-neighbor XY model and the two-component quartic model with fixed single-site parameters, one may take
\begin{equation}\label{eq:5.1}
c=\eta=10^{-7}.
\end{equation}
There exist finite constants \(K,L_0,\xi_0\), depending only on the fixed single-site law, with \(L_0,\xi_0\geq e\), such that
\begin{equation}\label{eq:5.2}
\begin{aligned}
0\leq\sup_{0\leq\beta\leq\beta_c}
\frac{-\kappa_{4,\beta}(X_L)}{V_{\beta,L}^{\,2}}
&\leq K(\log L)^{-c},
&&L\geq L_0,\\
0\leq g_4(\beta)
&\leq K(\log\xi)^{-c},
&&0<\beta<\beta_c,\quad \xi\geq\xi_0.
\end{aligned}
\end{equation}
More precisely, the independent-path intersection masses satisfy
\begin{equation}\label{eq:5.3}
\begin{aligned}
\sup_{0\leq\beta<\beta_c}
\frac{\mathcal I_{\beta,L}}{\mathcal V_{\beta,L}^{\,2}}
&\leq K(\log L)^{-c},
&&L\geq L_0,\\
\frac{\mathcal I_\beta}{\chi^2\xi^4}
&\leq K(\log\xi)^{-c},
&&0<\beta<\beta_c,\quad \xi\geq\xi_0.
\end{aligned}
\end{equation}
\end{theorem}

\emph{Proof strategy.} The proof combines the geometric intersection approach to triviality \cite{Aizenman1982,AizenmanDuminilCopin2021,Frohlich1982} with the positive path representation \cite{BFS1982}. Assuming for contradiction that the normalized intersection mass remains at least \(N^{-\eta}\) at scale \(T=e^N\), the tree and first-intersection reductions yield lower bounds on the box susceptibility, avoidance probability, and charged response, forcing the monotone spectral and response envelopes to have total logarithmic variation \(O(\eta\log N)\). A one-sided discrete maximal inequality then extracts at least \((\log N)/1000\) separated \(256\)-annulus blocks on which normalizing the weighted intersection count by the actual regular bubble mass produces compatible first- and second-moment bounds with purely numerical coefficients. On each block, backward exterior exploration and the spatial mixing of Theorem~\ref{thm:3.1} turn the truncated Paley--Zygmund hit into an iterative \(255/256\) contraction of the avoidance probability, contradicting the assumed lower bound.

Throughout the proof, \(k\) and \(K\) denote positive lower and finite upper comparison constants, respectively. They may change from line to line. Unless otherwise indicated, they depend only on the fixed single-site law. We suppress the inverse-temperature subscript on the correlations and susceptibilities. All path estimates are made in the subcritical state.
\subsection{Parameters and the quantitative alternatives}\label{sec:5.1}

Fix either the box case, in which \(T=L\), or the integrated case, in which \(T=\xi\). Put \(N=\log T\). The choice of case remains fixed throughout the argument, including when the two numerical scales coincide.

We use the following parameters.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lrl@{}}
\toprule
\textbf{Parameter} & \textbf{Value} & \textbf{Function} \\
\midrule
\(\eta\) & \(10^{-7}\) & Target exponent \\
\(\delta\) & \(1/50\) & Regularity threshold \\
\(\sigma\) & \(\eta/2\) & Susceptibility-loss exponent \\
\(\rho_*\) & \(1/8\) & Weak regularity exponent \\
\(a_*\) & \(100/99\) & Consumption cutoff parameter \\
\(A_1\) & \(1/2\) & Susceptibility loss \\
\(A_2\) & \(5\) & Avoidance loss \\
\(A_3\) & \(7\) & Charged-response loss \\
\(A_4\) & \(29\) & Total logarithmic variation \\
\(c_0\) & \(1/100\) & Mixing exponent \\
\(c_1\) & \(1/100\) & Response localization exponent \\
\(\ell\) & \(14\) & Separation of auxiliary displacements \\
\(h\) & \(16\) & Separation of explorations \\
\(D_{\mathrm{blk}}\) & \(256\) & Number of consecutive annuli in a block \\
\(\tau\) & \(1/4096\) & Maximal-function threshold \\
\(c_3\) & \(1/1000\) & Density of separated effective blocks \\
\(c_4\) & \(1/256\) & Contraction probability \\
\(c_5\) & \(1/256000\) & Survival exponent \\
\bottomrule
\end{tabular}
\end{table}

The exponent constraints are collected below.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llr@{}}
\toprule
\textbf{Estimate} & \textbf{Required inequality} & \textbf{Strict upper threshold on \(\eta\)} \\
\midrule
Fractional-visit concentration & \(A_1\eta+c_0<1/12\) & \(11/75\) \\
Intermediate endpoint truncation & \(A_1\eta+c_0<\delta\) & \(1/50\) \\
Macroscopic endpoint truncation & \((1+A_1+A_3)\eta<\delta\) & \(1/425\) \\
Response localization & \(A_3\eta<c_1\) & \(1/700\) \\
Short-distance summation & \(A_4\eta<1/20\) & \(1/580\) \\
Irregular displacements & \(A_4\eta<2\delta\) & \(1/725\) \\
Two-mark remainder & \(2A_3\eta<c_1\) & \(1/1400\) \\
Effective block density & \(A_4\eta/\tau<5/12-1/4\) & \(1/712704\) \\
Final contraction (with factor-\(2\) safety margin) & \(2A_2\eta<c_5\) & \(1/2560000\) \\
\bottomrule
\end{tabular}
\end{table}

Every threshold in the last column exceeds \(10^{-7}\) (where the final row imposes \(2A_2\eta<c_5\), i.e. \(\eta<1/2560000\), as a conservative factor-\(2\) safety margin for the actual contradiction \(A_2\eta<c_5\), i.e. \(\eta<1/1280000\), in \eqref{eq:5.70}). The remaining numerical inequalities used below are
\begin{equation}\label{eq:5.4}
\begin{gathered}
A_4=2A_1+4A_3=29,\qquad
c_5=c_3c_4<c_0,\qquad
\delta-\tfrac32\eta>c_5,\\
\min\{1/12-\eta/2,\,1/50-\eta/2\}
>\frac3{200}>\frac1{100},\\
2^{\ell-2}>3000,\qquad
\frac{6000}{2^\ell}<1,\qquad
12\cdot200<3000,\qquad 2^h>300,\\
D_{\mathrm{blk}}+h+4=276,\qquad
\frac1{4\cdot276\log2}>\frac1{1000},\\
2^{-1+\tau}<\frac34,\qquad
2^{\tau(D_{\mathrm{blk}}+\ell+2)}<\frac{11}{10},\\
2^{98}\frac{11}{10}\left(\frac34\right)^{D_{\mathrm{blk}}}
<\frac1{100},\qquad
2a_*+2a_*^2=\frac{39800}{9801}<5,\\
\left(\frac{99}{100}\right)^4>\frac9{10},\qquad
4\cdot6^2\cdot\frac65<200,\qquad
\frac{(9/10)^2}{200+9/10}>\frac1{250}>\frac1{256}.
\end{gathered}
\end{equation}
In particular, the constants \(c_3,c_4,c_5\) are numerical and independent of the comparison constants of the model.

For the chosen case define
\[
\epsilon_T=
\begin{cases}
\mathcal I_{\beta,L}/\mathcal V_{\beta,L}^{\,2},
&\text{in the box case},\\[1mm]
\mathcal I_\beta/(\chi^2\xi^4),
&\text{in the integrated case}.
\end{cases}
\]
We shall show that the alternative
\begin{equation}\label{eq:5.5}
\epsilon_T\geq N^{-\eta}
\end{equation}
is impossible once \(N\) exceeds a fixed model-dependent threshold. All subsequent estimates concern this single choice of \((\beta,T)\).

\subsection{Reduction to macroscopic endpoints}\label{sec:5.2}

For a nonnegative endpoint weight \(w\) with \(0<\chi_w<\infty\), put
\[
H_w(v)=\sum_xw(x)C(x-v),\qquad
\chi_w=H_w(0),\qquad
\pi_w(y)=\frac{w(y)C(y)}{\chi_w}.
\]
Write \(\mathcal P_w=\mathcal P_{0,w}\) for the path law in \eqref{eq:2.62}. Equivalently, sample \(y\) according to \(\pi_w\) and then sample a matched current according to \(\mathsf P_{0y}\), retaining its distinguished open path. We use this realization whenever the local degrees of the current are needed.

For two independent samples define
\[
\mathcal D=\{\mathcal R(\gamma)\cap\mathcal R(\gamma')=\{0\}\},
\qquad
P=\mathcal P_w^{\otimes2}(\mathcal D).
\]
In the notation of \eqref{eq:2.34}, write \(S_v(w)=S_v(w,w)\) and \(\mathcal M_v(w)=\mathcal M_v(w,w)\). In particular,
\[
S_v(w)=\sum_{x,y}w(x)w(y)F_v(x,y),
\qquad
0\leq F_v(x,y)\leq2C(x-v)C(y-v)
\]
by \eqref{eq:2.24}.

The bounds \eqref{eq:2.64} and \eqref{eq:2.67} give
\[
\epsilon_T\leq
\begin{cases}
K(\chi_L/L^2)^2,&\text{in the box case},\\
K(\chi/\xi^2)^2,&\text{in the integrated case}.
\end{cases}
\]
In the integrated case, \eqref{eq:2.43} gives
\[
\sum_{|x|>4\xi}C(x)\leq\tfrac12\chi.
\]
Consequently \(\chi_{4\xi}\geq\chi/2\), and \eqref{eq:2.48} yields \(\chi_\xi\geq k\chi\). Thus \eqref{eq:5.5} and a further application of \eqref{eq:2.48} give, in both cases,
\begin{equation}\label{eq:5.6}
\frac{\chi_T}{T^2}\geq kN^{-\eta/2},
\qquad
\frac{\chi_r}{r^2}\geq kN^{-\eta/2}
\quad(1\leq r\leq T).
\end{equation}
In particular, for sufficiently large \(N\) the alternative excludes \(\beta=0\).

Choose
\begin{equation}\label{eq:5.7}
M_T=\lceil K_*N^{\eta/2}\rceil,\qquad
w=\mathbf1_{B_{(M_T+2)T}},
\end{equation}
where \(K_*\geq2\) is a fixed model-dependent constant chosen sufficiently large for the two estimates below. This weight satisfies \(0<\chi_w<\infty\).

\subsubsection*{The box intersection mass}

By \eqref{eq:2.58}, \eqref{eq:5.5}, and \eqref{eq:5.6},
\begin{equation}\label{eq:5.8}
\mathcal I_{\beta,L}
\geq N^{-\eta}\mathcal V_{\beta,L}^{\,2}
\geq kL^8\chi_L^2N^{-\eta}
\geq kL^{12}N^{-2\eta}.
\end{equation}
The contribution of first intersections outside \(B_{M_TL}\) is at most \(KM_T^{-4}L^{12}\) by \eqref{eq:2.65}. Since \(M_T^{-4}\leq K_*^{-4}N^{-2\eta}\), choosing \(K_*\) sufficiently large gives
\begin{equation}\label{eq:5.9}
\mathcal I_{\beta,L}^{\mathrm{near}}
\geq\tfrac12N^{-\eta}\mathcal V_{\beta,L}^{\,2}.
\end{equation}
The scale comparison \eqref{eq:2.48} gives
\begin{equation}\label{eq:5.10}
\chi_L\leq\chi_w\leq KM_T^2\chi_L.
\end{equation}

The first-intersection estimate \eqref{eq:2.66} yields
\[
\mathcal I_{\beta,L}^{\mathrm{near}}
\leq KL^4(M_TL)^4\chi_w^2P.
\]
Combining this with \eqref{eq:5.9}, \eqref{eq:5.10}, and the lower bound on \(\mathcal V_{\beta,L}\) in \eqref{eq:2.58}, we obtain
\begin{equation}\label{eq:5.11}
P\geq kN^{-\eta}M_T^{-4}\frac{\chi_L^2}{\chi_w^2}
\geq kN^{-\eta}M_T^{-8}
\geq kN^{-5\eta}.
\end{equation}

For the charged response, the first inequality in \eqref{eq:2.63} gives
\[
\mathcal I_{\beta,L}^{\mathrm{near}}
\leq\sum_{v\in B_{M_TL}}\mathcal M_v(\mathbf1_{B_L})^2.
\]
Since \(|B_{M_TL}|\leq K(M_TL)^4\), there exists \(v_0\in B_{M_TL}\) such that
\[
\mathcal M_{v_0}(\mathbf1_{B_L})
\geq kN^{-\eta/2}M_T^{-2}L^2\chi_L.
\]
Translation invariance and \(B_L-v_0\subseteq B_{(M_T+2)L}\) give the same lower bound on \(\mathcal M_0(w)\). Applying Lemma~\ref{lem:2.8} in the form \eqref{eq:2.35} directly at the origin, we have
\[
\mathcal M_0(w)^2\leq K H_w(0)^2 S_0(w)
=K\chi_w^2S_0(w).
\]
It follows that
\begin{equation}\label{eq:5.12}
\begin{aligned}
\frac{S_0(w)}{\chi_w^2}
&\geq kN^{-\eta}M_T^{-4}
       \frac{L^4\chi_L^2}{\chi_w^4}\\
&\geq kN^{-\eta}M_T^{-12}
       \left(\frac{L^2}{\chi_L}\right)^2\\
&\geq kN^{-7\eta}.
\end{aligned}
\end{equation}
The last two inequalities use \eqref{eq:5.10} and the uniform bound \(\chi_L\leq KL^2\) from \eqref{eq:2.44}.

\subsubsection*{The integrated intersection mass}

Let \(p_\beta\) be the avoidance probability for the unrestricted endpoint law \(C(y)/\chi\). By \eqref{eq:2.67},
\[
\mathcal I_\beta\leq K\chi^4p_\beta,\qquad
\mathcal I_\beta\leq\mathcal M_0(1)^2
\leq K\chi^2S_0(1).
\]
The comparison \(\chi\leq K\chi_\xi\) established above and \eqref{eq:2.44} give \(\chi\leq K\xi^2\). Hence \eqref{eq:5.5} implies
\[
p_\beta\geq kN^{-\eta},\qquad
\frac{S_0(1)}{\chi^2}\geq kN^{-\eta}.
\]

The tail bound \eqref{eq:2.43} and the charged Wick bound \eqref{eq:2.24} yield
\[
\chi-\chi_w\leq8M_T^{-2}\chi,\qquad
0\leq S_0(1)-S_0(w)\leq4\chi(\chi-\chi_w).
\]
The probability under the unrestricted product law that at least one endpoint lies outside the support of \(w\) is at most \(2(\chi-\chi_w)/\chi\). Restriction of both endpoints and normalization therefore give
\[
P\geq p_\beta-2\frac{\chi-\chi_w}{\chi}.
\]
Since \(M_T^{-2}\leq K_*^{-2}N^{-\eta}\), the constant \(K_*\) can be chosen to preserve at least half of both lower bounds, simultaneously with the choice required for \eqref{eq:5.9}.

In either case, \(\chi_w\geq\chi_T\). We have proved the common reduction
\begin{equation}\label{eq:5.13}
\chi_w\geq kT^2N^{-\eta/2},\qquad
P\geq kN^{-5\eta},\qquad
\frac{S_0(w)}{\chi_w^2}\geq kN^{-7\eta}.
\end{equation}

\subsection{Regularity, mixing, and the charged response}\label{sec:5.3}

We use the sets \(\mathcal R_\delta,\mathcal W_{\rho_*},\mathcal E\) of \eqref{eq:3.2} with the parameters of Section~\ref{sec:5.1}. Thus regularity means \(C(x)\geq N^{-\delta}h_2(x)\), weak regularity means \(C(x)\geq\langle x\rangle^{-2-\rho_*}\), and \(\mathcal E=\mathcal R_\delta\cup\mathcal W_{\rho_*}\).

For the macroscopic endpoints retain the set
\begin{equation}\label{eq:5.14}
\Gamma=\{y:\ |y|\geq T^{1/2},\
C(y)\geq4N^{-\delta}h_2(y)\}.
\end{equation}
Applying \eqref{eq:4.24} with \(\alpha=\sigma=\eta/2\) and \(b=4\), using \eqref{eq:5.7} (with effective box radius \((M_T+2)T\leq2M_TT\) since \(M_T\geq2\)) and \eqref{eq:5.13}, gives
\begin{equation}\label{eq:5.15}
\begin{aligned}
\zeta:=\pi_w(\Gamma^c)
&\leq\frac{KT}{\chi_w}
+\frac{KN^{-\delta}(M_TT)^2}{\chi_w}\\
&\leq KT^{-1}N^{\eta/2}
+KN^{-\delta+3\eta/2}
=o(N^{-7\eta}).
\end{aligned}
\end{equation}
In particular, \(\Gamma\) is nonempty. By \eqref{eq:2.24},
\begin{equation}\label{eq:5.16}
0\leq S_0(w)-S_0(w\mathbf1_\Gamma)
\leq4\zeta\chi_w^2.
\end{equation}

We write \(N^{-\omega(1)}\) for a quantity bounded in absolute value by \(K_A N^{-A}\) for every fixed \(A>0\). The translation estimate \eqref{eq:4.25}, based on Lemma~\ref{lem:2.14}, \eqref{eq:2.57}, gives the following two uniform bounds for \(|y|\geq T^{1/2}\) and \(|u|\leq\exp(O(N^{2/3}))\):
\begin{equation}\label{eq:5.17}
\begin{aligned}
\left|\frac{C(y-u)}{C(y)}-1\right|
&\leq KN^\delta\frac{|u|}{|y|}
=N^{-\omega(1)}
&&\text{if } C(y)\geq4N^{-\delta}h_2(y),\\
\left|\frac{C(y-u)}{C(y)}-1\right|
&\leq K|u||y|^{-1+\rho_*}
=N^{-\omega(1)}
&&\text{if } C(y)\geq4\langle y\rangle^{-2-\rho_*}.
\end{aligned}
\end{equation}
In the first case \(y-u\in\mathcal R_\delta\), and in the second \(y-u\in\mathcal W_{\rho_*}\), for all sufficiently large \(N\). The estimates hold for every fixed constant in the upper bound on \(\log(1+|u|)\).

We now specialize the results of Sections~\ref{sec:3} and~\ref{sec:4}. By \eqref{eq:5.6}, hypothesis \eqref{eq:3.4} holds with a fixed \(\kappa>0\) and \(\sigma=\eta/2\). The strict inequalities in \eqref{eq:5.4} permit the mixing estimate with exponent \(3/200\), and the mixing and localization estimates below with \(c_0=c_1=1/100\). In particular, the localization applications have a strictly larger available mixing exponent.

For
\[
r\geq e^{N^{1/6}},\qquad r^{10}\leq T,\qquad
I=B_{2r},\qquad O=\mathbb Z^4\setminus B_{r^{100}},
\]
Theorem~\ref{thm:3.1}, \eqref{eq:3.6}, yields
\begin{equation}\label{eq:5.18}
\begin{aligned}
d_{\mathrm{TV}}\big(
\mathsf P_{0y}|_{\mathcal F_{I\cup O}},
\mathsf P_{0y}|_{\mathcal F_I}\otimes
\mathsf P_{0y}|_{\mathcal F_O}
\big)&\leq KN^{-c_0},\\
d_{\mathrm{TV}}\big(
\mathsf P_{0y}|_{\mathcal F_I},
\mathsf P_{0y'}|_{\mathcal F_I}
\big)&\leq KN^{-c_0}
\end{aligned}
\end{equation}
for \(y,y'\in\mathcal E\) with \(|y|,|y'|\geq r^{200}\). The restrictions include local matchings. Proposition~\ref{prop:3.9}, \eqref{eq:3.41}, permits the corresponding local consumption variables.

Fix \(y_*\in\Gamma\) and write \(g(z)=b_0(z,y_*)\), with the charged response of \eqref{eq:2.26}. For the normalized triple-cut weight of Section~\ref{sec:4}, Theorem~\ref{thm:4.3}, \eqref{eq:4.12}, gives under \eqref{eq:4.10}
\begin{equation}\label{eq:5.19}
\mathcal T(x,u,v,y)
\leq(2a_*+2a_*^2)b_*^2+KN^{-c_1}
\leq5b_*^2+KN^{-c_1},
\qquad b_*=\max\{g(z_0),g(w_0)\}.
\end{equation}
Here \(a_*=100/99\), and the constant is uniform for a fixed separation constant \(c_*>0\) in \eqref{eq:4.10}. We shall verify the geometric hypotheses for both visit orders in Section~\ref{sec:5.6}.

For a matched path put
\[
R_u=L_ur_{k_u},\qquad
r_k=\frac{m_{k+1}}{(k+1)m_k}.
\]
The index \(k_u\) is the full local index of \eqref{eq:2.13}. The single-mark identity \eqref{eq:2.29} and the response comparison \eqref{eq:2.26} give
\begin{equation}\label{eq:5.20}
\begin{aligned}
\mathbb E_{xy}R_u
&=\frac{C(x-u)C(y-u)}{C(x-y)}b_u(x,y),\\
0\leq b_u(x,y)&\leq1,\qquad
b_u(x,y)\leq b_u(x,z)+b_u(z,y).
\end{aligned}
\end{equation}
Here and below \(\mathbb E_{xy}\) denotes expectation under \(\mathsf P_{xy}\) whenever the denominator is positive.

For \(z\in\mathcal R_\delta\) with \(e^{N^{1/5}}\leq m=|z|\leq e^{N^{3/4}}\), the radius \(m^{12}\) satisfies
\[
m^{12}\geq e^{N^{1/6}},\qquad
(m^{12})^{10}=m^{120}\leq T
\]
for sufficiently large \(N\). Moreover, \(m^{2400}\leq m^{3000}\) and \(m^{3000}\leq T^{1/2}\). Thus Proposition~\ref{prop:4.1}, \eqref{eq:4.2}--\eqref{eq:4.3}, gives
\begin{equation}\label{eq:5.21}
\begin{aligned}
|b_0(z,x)-g(z)|&\leq KN^{-c_1},
&&x\in\mathcal E,\quad |x|\geq m^{3000},\\
b_0(x,y)&\leq2g(z)+KN^{-c_1},
&&x,y\in\mathcal E,\quad |x|,|y|\geq m^{3000}.
\end{aligned}
\end{equation}
The same reference endpoint \(y_*\) is admissible throughout this range.

In particular, every endpoint in \(\Gamma\) satisfies the separation conditions in \eqref{eq:5.21}. Averaging the second estimate against \(\pi_w\otimes\pi_w\) and using \eqref{eq:5.13} and \eqref{eq:5.16}, we obtain
\[
\begin{aligned}
kN^{-7\eta}
&\leq\frac{S_0(w)}{2\chi_w^2}
=\sum_{x,y}\pi_w(x)\pi_w(y)b_0(x,y)\\
&\leq2g(z)+KN^{-c_1}+2\zeta.
\end{aligned}
\]
By \eqref{eq:5.15} and \(7\eta<c_1\), this proves
\begin{equation}\label{eq:5.22}
g(z)\geq kN^{-7\eta}
\quad\text{for }z\in\mathcal R_\delta,\qquad
e^{N^{1/5}}\leq|z|\leq e^{N^{3/4}}.
\end{equation}

\subsection{Monotone envelopes and bubble estimates}\label{sec:5.4}

Set
\[
s_i=2^i,\qquad R_i=e^{s_i},\qquad
\mathcal A_i=B_{R_{i+1}}\setminus B_{R_i},
\qquad
\mathcal A_i^{\mathrm{reg}}=\mathcal A_i\cap\mathcal R_\delta
\quad(i\geq0).
\]
Recall the bubble \(\mathscr B(R)\) of \eqref{eq:2.60} and put
\[
\Delta_i=\sum_{u\in\mathcal A_i}C(u)^2,\qquad
a_i=a(R_i)=d(R_i^{-1})F_{\mathrm{ax}}(R_i^{-1}),
\qquad d(t)=2(1-\cos t).
\]
Lemmas~\ref{lem:2.11} and \ref{lem:2.12}, specifically \eqref{eq:2.44}, \eqref{eq:2.47}, and \eqref{eq:2.49}, together with \eqref{eq:5.6}, give
\begin{equation}\label{eq:5.23}
a_{i+1}\leq a_i\quad(i\geq0),\qquad
kN^{-\eta/2}\leq a_i\leq K\quad(R_i\leq T).
\end{equation}

Put \(E=e^{N^{1/5}}\) and \(i_0=\lceil\log_2N^{1/5}\rceil\). For \(i\geq i_0\) define \(\mathcal D_i\) and, for all integer indices, define \(b_i\) by
\begin{equation}\label{eq:5.24}
\begin{aligned}
\mathcal D_i
&=\{z\in\mathbb Z^4:E\leq|z|\leq2R_{i+1},\
z\in\mathcal R_\delta\},\\
b_i&=
\begin{cases}
1,&i<i_0,\\[1mm]
\displaystyle\min_{z\in\mathcal D_i}g(z),&i\geq i_0.
\end{cases}
\end{aligned}
\end{equation}
The factor \(2\) accommodates the passage from the maximum norm to the Euclidean norm.

To justify the minimum, first take \(i\geq i_0\) with \(R_{i+1}\leq T\). By \eqref{eq:5.6},
\[
\chi_{R_{i+1}}\geq kR_{i+1}^2N^{-\eta/2}.
\]
The mass of points with \(|z|<E\) is at most \(KE^2\) by \eqref{eq:2.44}. The mass of irregular points in \(B_{R_{i+1}}\) is at most \(KN^{-\delta}R_{i+1}^2\), since \(\sum_{z\in B_R}h_2(z)\leq KR^2\) for \(R\geq1\). As \(R_{i+1}\geq E^2\) and \(\delta>\eta/2\), we have
\[
KE^2+KN^{-\delta}R_{i+1}^2
<kR_{i+1}^2N^{-\eta/2}
\]
for all sufficiently large \(N\), uniformly over these indices. A remaining point belongs to \(\mathcal D_i\).

In particular, \(2^{i_0+1}<4N^{1/5}\), so that
\[
R_{i_0+1}<e^{4N^{1/5}}\leq T
\]
for sufficiently large \(N\). Hence \(\mathcal D_{i_0}\neq\varnothing\). The inclusions \(\mathcal D_{i_0}\subseteq\mathcal D_i\) for every \(i\geq i_0\) now prove that all the minimizing sets in \eqref{eq:5.24} are nonempty and finite. This argument requires the susceptibility lower bound only at radii at most \(T\).

By nesting and \eqref{eq:5.20}, \(0\leq b_{i+1}\leq b_i\leq1\) for every integer \(i\). By \eqref{eq:5.22}, \(b_i\geq kN^{-7\eta}\) whenever \(i\geq i_0\) and \(2R_{i+1}\leq e^{N^{3/4}}\). The same lower bound holds for \(i<i_0\) by definition.

We consider candidate terminal indices \(J\) satisfying
\begin{equation}\label{eq:5.25}
N^{1/4}\leq s_{J-D_{\mathrm{blk}}+1},
\qquad s_J\leq N^{2/3}.
\end{equation}
Let \(J_{\max}\) be the largest candidate index. For sufficiently large \(N\) the candidate set is nonempty, and
\[
\log(2R_{J_{\max}+2})\leq\log2+4N^{2/3}
\leq N^{3/4}<N.
\]
Thus the bounds on \(a_i\) and \(b_i\) apply through \(J_{\max}+1\). Define
\[
q_i=a_i^2b_i^4\quad(0\leq i\leq J_{\max}+1),
\qquad
d_i=\log_2(q_i/q_{i+1})\quad(0\leq i\leq J_{\max}).
\]
Monotonicity and telescoping give
\begin{equation}\label{eq:5.26}
d_i\geq0,\qquad
q_i\geq kN^{-29\eta},\qquad
\sum_{i=0}^{J_{\max}}d_i
=\log_2\frac{q_0}{q_{J_{\max}+1}}
\leq29\eta\log_2N+K.
\end{equation}

We shall use the following consequences of Lemma~\ref{lem:2.16}:
\begin{equation}\label{eq:5.27}
\begin{aligned}
\sum_{u\in\mathcal A_i^{\mathrm{reg}}}C(u)^2
&\geq2^{-74}s_i a_{i+1}^2
&&\bigl(N^{1/4}\leq s_i\leq N^{2/3}\bigr),\\
\mathscr B(R_{i+1})
&\leq K+2^{20}\sum_{k=0}^i s_ka_k^2
&&\bigl(i\geq0\bigr).
\end{aligned}
\end{equation}
Indeed, on the indicated range the integer \(n\) in \eqref{eq:2.61} satisfies \(n=s_i/\log2+O(1)\). In view of \eqref{eq:5.23}, \(K4^{-n/2}\leq2^{-29}a_{i+1}\) uniformly for sufficiently large \(N\). The lower bound in \eqref{eq:2.61} therefore gives \(\Delta_i\geq2^{-68}s_i a_{i+1}^2\). The irregular points contribute at most
\[
N^{-2\delta}\sum_{u\in\mathcal A_i}h_2(u)^2
\leq KN^{-2\delta}s_i
=o(s_i a_{i+1}^2),
\]
where the last comparison uses \(a_{i+1}^2\geq kN^{-\eta}\). Subtraction proves the first line of \eqref{eq:5.27}. The second line is the cumulative upper bound in \eqref{eq:2.61}, valid at every index.

\subsection{Selection of effective blocks}\label{sec:5.5}

Call a candidate terminal index \(J\) good if
\begin{equation}\label{eq:5.28}
\sum_{k=i}^Jd_k\leq\tau(J+1-i)
\qquad(0\leq i\leq J).
\end{equation}
The one-sided discrete Hardy--Littlewood maximal inequality gives
\begin{equation}\label{eq:5.29}
\#\{J:\ J\text{ is a bad candidate}\}
\leq\tau^{-1}\sum_{i=0}^{J_{\max}}d_i.
\end{equation}
For the constant one in this formulation, choose the largest remaining bad right endpoint and a witnessing interval ending there. Delete all bad right endpoints in the interval and repeat. Every subsequent chosen interval lies strictly to the left of the preceding one. The chosen intervals are disjoint and cover every bad right endpoint. On each such interval the sum of the \(d_i\) exceeds \(\tau\) times its cardinality, which proves \eqref{eq:5.29}.

The number of candidate indices is \((5/12)\log_2N-O(1)\). By \eqref{eq:5.26}, the number of good indices is at least
\begin{equation}\label{eq:5.30}
\left(\frac5{12}-29\cdot4096\,\eta\right)\log_2N-O(1)
\geq\frac14\log_2N
\end{equation}
for sufficiently large \(N\).

For a good \(J\), exponentiating \eqref{eq:5.28} gives
\begin{equation}\label{eq:5.31}
q_i\leq2^{\tau(J+1-i)}q_{J+1},
\qquad 0\leq i\leq J+1.
\end{equation}
Both factors of \(q_i\) are nonincreasing. Consequently,
\begin{equation}\label{eq:5.32}
\frac{a_i^2}{a_{J+1}^2}\leq\frac{q_i}{q_{J+1}},
\qquad
\frac{b_i^4}{b_{J+1}^4}\leq\frac{q_i}{q_{J+1}}.
\end{equation}
In particular,
\begin{equation}\label{eq:5.33}
\begin{aligned}
a_{J+1}&\asymp a_J,\qquad b_{J+1}\asymp b_J,\\
\sum_{i=0}^{J+1}s_i a_i^2&\leq Ks_Ja_J^2,\\
\sum_{i=0}^{J+1}s_i a_i^2b_{i-\ell}^4
&\leq Ks_Ja_J^2b_J^4.
\end{aligned}
\end{equation}
For the second line, divide the summands by \(s_Ja_{J+1}^2\) and apply \eqref{eq:5.31}--\eqref{eq:5.32}. For the third, use \(a_i^2b_{i-\ell}^4\leq q_{i-\ell}\) when \(i\geq\ell\). In each case the resulting series is geometric with ratio \(2^{-1+\tau}<1\). The finitely many indices \(i<\ell\) contribute \(O_\ell(1)\), absorbed by the lower bound \(s_Jq_J\geq kN^{1/4-29\eta}\).

For a good \(J\), set
\begin{equation}\label{eq:5.34}
j=J-D_{\mathrm{blk}}+1,\qquad
\mathcal B_J=\bigcup_{i=j}^J\mathcal A_i^{\mathrm{reg}},
\qquad
Q_J=\sum_{u\in\mathcal B_J}C(u)^2.
\end{equation}
We use the actual bubble mass \(Q_J\) in the normalization of the intersection count. Since \(2R_{J+1}\leq R_{J+2}\), \eqref{eq:5.27} and \eqref{eq:5.33} yield
\begin{equation}\label{eq:5.35}
2^{-74}s_Ja_{J+1}^2
\leq Q_J
\leq\mathscr B(2R_{J+1})
\leq K+2^{20}\sum_{i=0}^{J+1}s_i a_i^2
\leq Ks_Ja_J^2.
\end{equation}
In particular \(Q_J\asymp s_Ja_J^2\).

For a difference displacement \(z\) with \(0<\rho(z)\leq2R_{J+1}\), define
\begin{equation}\label{eq:5.36}
\mathfrak b_J(z)=
\begin{cases}
b_{\min(i,j)-\ell},
&z\in\mathcal A_i^{\mathrm{reg}},\quad i\geq i_0+\ell,\\
1,&\text{otherwise}.
\end{cases}
\end{equation}
For sufficiently large \(N\), the candidate condition ensures \(j\geq i_0+\ell\).

We claim that
\begin{equation}\label{eq:5.37}
\sum_{0<\rho(z)\leq2R_{J+1}}
C(z)^2\mathfrak b_J(z)^4
\leq\frac65Q_Jb_J^4.
\end{equation}

We first estimate the contribution of the regular earlier annuli at indices \(i_0+\ell\leq i<j\). Write
\[
\theta_i=b_{i-\ell}^4,\qquad
\Delta_i^{\mathrm{reg}}
=\sum_{u\in\mathcal A_i^{\mathrm{reg}}}C(u)^2,\qquad
U_i=\sum_{k=0}^i\Delta_k^{\mathrm{reg}}.
\]
The sequence \(\theta_i\) is nonincreasing. On the specified earlier annuli \(\mathfrak b_J(z)^4=\theta_i\). By positivity we may extend the weighted regular sum to all indices from \(0\) to \(n=j-1=J-D_{\mathrm{blk}}\). Abel summation and the cumulative estimate in \eqref{eq:5.27} give
\begin{equation}\label{eq:5.38}
\begin{aligned}
\sum_{i=0}^n\theta_i\Delta_i^{\mathrm{reg}}
&=\theta_nU_n+\sum_{i=0}^{n-1}(\theta_i-\theta_{i+1})U_i\\
&\leq K\theta_0+
2^{20}\sum_{k=0}^n s_ka_k^2
\left(\theta_n+\sum_{i=k}^{n-1}(\theta_i-\theta_{i+1})\right)\\
&=K\theta_0+2^{20}\sum_{k=0}^n s_ka_k^2\theta_k.
\end{aligned}
\end{equation}
This summation retains all four powers of the response envelope on the regular earlier points.

By \eqref{eq:5.35},
\[
Q_Jb_J^4\geq2^{-74}s_Ja_{J+1}^2b_J^4
\geq2^{-74}s_Jq_{J+1}.
\]
The terms with \(k<\ell\) in \eqref{eq:5.38} have bounded total mass. Using \(a_k^2\theta_k\leq q_{k-\ell}\) for \(k\geq\ell\), and then \eqref{eq:5.31}, bounds the regular earlier contribution divided by \(Q_Jb_J^4\) by
\begin{equation}\label{eq:5.39}
\begin{aligned}
&2^{94}\sum_{k=\ell}^{J-D_{\mathrm{blk}}}
2^{k-J}2^{\tau(J+1-k+\ell)}+o(1)\\
&\qquad\leq
2^{98}\frac{11}{10}
\left(\frac34\right)^{D_{\mathrm{blk}}}+o(1)
<\frac1{100}+o(1).
\end{aligned}
\end{equation}
Indeed, setting \(t=J-k\) gives a geometric sum over \(t\geq D_{\mathrm{blk}}\), with ratio \(2^{-1+\tau}<3/4\) and prefactor \(2^{\tau(1+\ell)}<11/10\).

For \(j\leq i\leq J\), \eqref{eq:5.31}--\eqref{eq:5.32} imply
\[
b_{j-\ell}^4
\leq2^{\tau(D_{\mathrm{blk}}+\ell+2)}b_J^4
<\frac{11}{10}b_J^4.
\]
Thus the regular displacements in these annuli contribute at most \((11/10)Q_Jb_J^4\).

It remains to bound the displacements for which the preceding weighted summation was not used. The pointwise estimate \eqref{eq:2.52} gives, by summation over maximum-norm shells,
\begin{equation}\label{eq:5.40}
\sum_{\rho(z)\leq R_{i_0+\ell}}C(z)^2
\leq K(1+\log R_{i_0+\ell})
\leq K_\ell N^{1/5}.
\end{equation}
This includes the innermost ball and all annuli with \(i<i_0+\ell\). The entire irregular contribution through index \(J\), including irregular points in all the earlier annuli, is at most
\[
KN^{-2\delta}\left(1+\sum_{i=0}^J s_i\right)
\leq Ks_JN^{-2\delta}.
\]
Finally, the region \(R_{J+1}<\rho(z)\leq2R_{J+1}\) has bubble mass \(O(1)\) by \eqref{eq:2.52}. All three estimates also bound the corresponding weighted masses since \(\mathfrak b_J\leq1\).

By \eqref{eq:5.26} and \eqref{eq:5.35},
\begin{equation}\label{eq:5.41}
Q_Jb_J^4\geq ks_JN^{-29\eta}
\geq kN^{1/4-29\eta}.
\end{equation}
The three relative errors are consequently bounded by
\[
K_\ell N^{-1/20+29\eta},\qquad
KN^{-2\delta+29\eta},\qquad
KN^{-1/4+29\eta},
\]
respectively, and all tend to zero. Combining these estimates with \eqref{eq:5.39} and the contribution of the regular block proves \eqref{eq:5.37}.

\subsection{Two marked visits on a single path}\label{sec:5.6}

For distinct \(u,v\) write \(R_{u\prec v}=L_{u\prec v}r_{k_u}r_{k_v}\). By Lemma~\ref{lem:2.7}, \eqref{eq:2.29}--\eqref{eq:2.30},
\begin{equation}\label{eq:5.42}
\begin{aligned}
C(x-y)\mathbb E_{xy}R_{u\prec v}
&=\mathfrak T(x,u,v,y),\\
R_uR_v&=R_{u\prec v}+R_{v\prec u},\\
0\leq\mathcal T(x,u,v,y)
&=\frac{\mathfrak T(x,u,v,y)}
{C(x-u)C(u-v)C(v-y)}
\leq1 .
\end{aligned}
\end{equation}

Take \(x=0\) and \(u,v\in\mathcal B_J\), \(u\neq v\). We allow either \(y\in\Gamma\) or a weakly regular endpoint with the translation margin
\[
|y|\geq T^{1/2},\qquad C(y)\geq4\langle y\rangle^{-2-\rho_*}.
\]
In both cases \eqref{eq:5.17} applies to the translations by \(u\) and \(v\). Indeed,
\begin{equation}\label{eq:5.43}
\begin{gathered}
R_j<|u|,|v|\leq2R_{J+1},\qquad
d:=|u-v|\leq4R_{J+1},\\
|y-u|,|y-v|\geq\tfrac12 T^{1/2},\qquad
|y-u|\asymp|y-v|,\qquad
d\leq\min\{|y-u|,|y-v|\}^{1/4}
\end{gathered}
\end{equation}
for all sufficiently large \(N\), since \(s_J\leq N^{2/3}\). In particular, the two translated far endpoints belong to \(\mathcal E\).

Suppose first that \(u-v\in\mathcal A_i^{\mathrm{reg}}\) with \(i\geq i_0+\ell\). Set \(t=\min(i,j)\) and take \(z_0=w_0\) attaining the minimum in \(b_{t-\ell}\). This is possible by \eqref{eq:5.24} and \(t-\ell\geq i_0\). Put \(z=u+z_0\) and \(w'=v+w_0\). Then
\begin{equation}\label{eq:5.44}
\begin{gathered}
g(z_0)=g(w_0)=\mathfrak b_J(u-v),\qquad
z_0,w_0\in\mathcal R_\delta,\\
e^{N^{1/5}}\leq m:=\max\{|z_0|,|w_0|\}
\leq2R_{t-\ell+1},\qquad
\log m\leq\log2+2^{1-\ell}s_t.
\end{gathered}
\end{equation}
In particular \(m\leq e^{N^{3/4}}\) and \(m^{120}\leq T\) for all sufficiently large \(N\).

Since \(6000/2^\ell<1\) and \(s_t\geq2^\ell N^{1/5}\),
\[
3000\log m
\leq3000\log2+\frac{6000}{2^\ell}s_t
<s_t
\]
uniformly for sufficiently large \(N\). The displacement \(u-v\) has Euclidean length greater than \(R_i\), and both marked vertices have Euclidean length greater than \(R_j\). Together with \eqref{eq:5.43}, this gives
\begin{equation}\label{eq:5.45}
m^{3000}\leq
\min\{d,|u|,|v|,|y-u|,|y-v|\}.
\end{equation}
The displacements \(-u,-v,u-v,v-u\) are regular by inversion symmetry. Furthermore, \(|y-u|,|y-v|\geq d\), so a fixed \(c_*=1\) is admissible in the separation condition. These observations verify \eqref{eq:4.10} for both visit orders, with the auxiliary endpoints \(z,w'\) interchanged when the visit order is reversed. The weakly regular far-endpoint case satisfies the same separation conditions by \eqref{eq:5.43}.

Theorem~\ref{thm:4.3}, \eqref{eq:4.12}, at \(a_*=100/99\), therefore gives
\begin{equation}\label{eq:5.46}
\begin{aligned}
\max\{\mathcal T(0,u,v,y),\mathcal T(0,v,u,y)\}
&\leq(2a_*+2a_*^2)\mathfrak b_J(u-v)^2+KN^{-c_1}\\
&\leq5\mathfrak b_J(u-v)^2+KN^{-c_1}.
\end{aligned}
\end{equation}
Here \(\mathfrak b_J(u-v)\geq kN^{-7\eta}\), so the additive remainder is \(o(\mathfrak b_J(u-v)^2)\) by \(14\eta<c_1\).

Using \eqref{eq:5.42}, the two contributions to the product moment are
\[
\begin{aligned}
\mathbb E_{0y}(R_uR_v)
=C(u-v)\bigg[
&C(u)\frac{C(y-v)}{C(y)}\mathcal T(0,u,v,y)\\
+{}&C(v)\frac{C(y-u)}{C(y)}\mathcal T(0,v,u,y)
\bigg].
\end{aligned}
\]
Both ratios are \(1+N^{-\omega(1)}\) by \eqref{eq:5.17}. For displacements outside the first case in \eqref{eq:5.36}, we have \(\mathfrak b_J(u-v)=1\) and may use \(\mathcal T\leq1\) directly. We conclude in every case that
\begin{equation}\label{eq:5.47}
\mathbb E_{0y}(R_uR_v)
\leq6[C(u)+C(v)]C(u-v)\mathfrak b_J(u-v)^2
\qquad(u\neq v).
\end{equation}

For the coincident marks, \eqref{eq:2.28} gives \(0<r_k\leq K\) in both models. Thus \(R_u\leq KL_u\), and the diagonal occupation bound in \eqref{eq:2.32} and \eqref{eq:5.17} give
\begin{equation}\label{eq:5.48}
\mathbb E_{0y}R_u^2
\leq K\mathbb E_{0y}L_u^2
\leq KC(u)\frac{C(y-u)}{C(y)}
\leq KC(u).
\end{equation}

\subsection{First and second moments of the intersection count}\label{sec:5.7}

Fix \(y,y'\in\Gamma\) and take two independent matched currents with laws \(\mathsf P_{0y}\) and \(\mathsf P_{0y'}\). Write \(\mathbb E_{y,y'}\) and \(\Pr_{y,y'}\) for expectation and probability under this product law, and use primes for the variables of the second current. Define
\begin{equation}\label{eq:5.49}
Y_J=\sum_{u\in\mathcal B_J}R_uR'_u,\qquad
\mathfrak m_J=Q_Jb_J^2.
\end{equation}

Every \(u\in\mathcal B_J\) satisfies \(E\leq|u|\leq2R_{J+1}\), so that \(g(-u)\geq b_J\). Moreover,
\[
|u|^{3000}\leq|y-u|,\qquad |u|^{120}\leq T
\]
for sufficiently large \(N\), by \eqref{eq:5.43} and the candidate condition. Applying \eqref{eq:5.20} and \eqref{eq:5.21} after translation by \(-u\) gives
\[
\mathbb E_{0y}R_u
=C(u)\frac{C(y-u)}{C(y)}
\big(g(-u)+O(N^{-c_1})\big).
\]
By \eqref{eq:5.17}, \eqref{eq:5.22}, and \(7\eta<c_1\), the ratio is at least \(99/100\) and the response is at least \((99/100)b_J\) for sufficiently large \(N\). The same holds for \(y'\). Independence yields
\begin{equation}\label{eq:5.50}
\mathbb E_{y,y'}Y_J
\geq\left(\frac{99}{100}\right)^4Q_Jb_J^2
\geq\frac9{10}\mathfrak m_J.
\end{equation}

For the second moment, independence gives the exact expression
\begin{equation}\label{eq:5.51}
\mathbb E_{y,y'}Y_J^2
=\sum_{u,v\in\mathcal B_J}
\mathbb E_{0y}(R_uR_v)\,
\mathbb E_{0y'}(R_uR_v).
\end{equation}
For any nonnegative displacement weight \(f\),
\begin{equation}\label{eq:5.52}
\begin{aligned}
&\sum_{\substack{u,v\in\mathcal B_J\\u\neq v}}
[C(u)+C(v)]^2C(u-v)^2f(u-v)\\
&\hspace{12mm}\leq4Q_J
\sum_{0<\rho(z)\leq2R_{J+1}}C(z)^2f(z).
\end{aligned}
\end{equation}
Indeed, bound the square by \(2C(u)^2+2C(v)^2\). For each fixed \(u\) in the first term and each fixed \(v\) in the second, the difference variable ranges over a subset of the indicated punctured box. Summation of the remaining factors gives \(4Q_J\).

Equations \eqref{eq:5.37}, \eqref{eq:5.47}, and \eqref{eq:5.52} bound the off-diagonal contribution to \eqref{eq:5.51} by
\[
4\cdot6^2Q_J\cdot\frac65Q_Jb_J^4
=\frac{864}{5}\mathfrak m_J^2.
\]
The diagonal contribution is at most \(KQ_J\) by \eqref{eq:5.48}. Its ratio to \(\mathfrak m_J^2\) is at most \(K/(Q_Jb_J^4)=o(1)\) by \eqref{eq:5.41}. Consequently,
\begin{equation}\label{eq:5.53}
\mathbb E_{y,y'}Y_J^2\leq200\mathfrak m_J^2.
\end{equation}

We record the uniformity needed below and in Section~\ref{sec:6}. Suppose that \eqref{eq:5.6} and \eqref{eq:5.22} hold with fixed positive lower constants and an admissible reference endpoint for \(g\). Both moment bounds \eqref{eq:5.50} and \eqref{eq:5.53} then hold for every pair satisfying
\begin{equation}\label{eq:5.54}
|y|,|y'|\geq T^{1/2},\qquad
C(y)\geq4\langle y\rangle^{-2-1/8},\qquad
C(y')\geq4\langle y'\rangle^{-2-1/8}.
\end{equation}
Indeed, \eqref{eq:5.17} ensures the required weak regularity of the translated endpoints, \eqref{eq:5.21} applies to them, and the two-mark estimate was proved for both endpoint classes. The construction of the blocks in Sections~\ref{sec:5.4}--\ref{sec:5.5} uses only the two indicated lower bounds and the uniform estimates of Section~\ref{sec:2} and Appendices~\ref{app:A}--\ref{app:B}. For sufficiently large \(N\), every pair in \(\Gamma^2\) also satisfies \eqref{eq:5.54}.

\subsection{Exterior exploration and the loss from deletion}\label{sec:5.8}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\linewidth]{figures/fig2.pdf}
\caption{(a)~Multiscale backward exterior exploration across a weighted Abel bubble block \(\mathcal B_J=\bigcup_{i=j}^J\mathcal A_i^{\mathrm{reg}}\) of \(D_{\mathrm{blk}}=256\) regular annuli (Sections~\ref{sec:5.5}--\ref{sec:5.10}): the inner avoidance event \(E_{r_J^{\mathrm{in}}}\) (determined by the inner restrictions \(\mathcal F_{I'}\)) and the backward-explored intersection observable \(Y_J^{\mathrm{out}}\) (determined by the exterior restrictions \(\mathcal F_{O'}\)) are decoupled by Theorem~\ref{thm:3.1} across the scale buffer \(r_J^{\mathrm{in}}\ll R_{\mathrm{cut}}\ll R_j<R_{J+1}\ll R_J^{\mathrm{exit}}\), driving the \(255/256\) survival contraction over separated blocks \(J'\ge J+276\). (b)~Synchronous boundary-slab shifts in the proof of Theorem~\ref{thm:6.3} (Section~\ref{sec:6.6}): translating a subcube \(Q_i\) of side \(R/2\) together with an adjacent internal face slab \(S\) of thickness \(w=\lfloor\theta R\rfloor\) by \(t_l=lwe_j\) keeps all \(\ge 1/(4\theta)\) disjoint slab copies inside the parent cube \(Q_R\).}
\label{fig:exploration-slabs}
\end{figure}

For a good terminal index \(J\), put (see Figure~\ref{fig:exploration-slabs}(a))
\[
r=r_J^{\mathrm{in}}=e^{2^{j-h}},\qquad
R_{\mathrm{cut}}=r^{100},\qquad
R_J^{\mathrm{exit}}=e^{16s_J}.
\]
The candidate conditions and \(2^h>300\) imply
\[
r<R_{\mathrm{cut}}<R_j<R_{J+1}
<R_J^{\mathrm{exit}}<\tfrac12T^{1/2}
\]
for sufficiently large \(N\).

For a path \(\gamma=(x_0,\ldots,x_n)\) starting at the origin, define
\[
\sigma_{\mathrm{cut}}
=\max\{t:x_t\in B_{R_{\mathrm{cut}}}\},\qquad
L_u^{\mathrm{out}}=\sum_{t>\sigma_{\mathrm{cut}}}
\mathbf1_{\{x_t=u\}},\qquad
L_u^{\mathrm{ret}}=L_u-L_u^{\mathrm{out}}.
\]
For a retained far endpoint the exterior segment is obtained by exploring backward from the endpoint until the first entrance into \(B_{R_{\mathrm{cut}}}\). Set
\begin{equation}\label{eq:5.55}
R_u^{\mathrm{out}}=L_u^{\mathrm{out}}r_{k_u},\qquad
Y_J^{\mathrm{out}}
=\sum_{u\in\mathcal B_J}
R_u^{\mathrm{out}}(R'_u)^{\mathrm{out}}.
\end{equation}
The index \(k_u\) remains the full local degree. At every \(u\in\mathcal B_J\) the current has no source, and \(k_u\) is the number of incoming edges, equivalently the number of outgoing edges, counted with multiplicity. It is determined by the local current without identifying which of these edges belong to the exterior segment.

We apply \eqref{eq:5.18} with radius \(r'=3r/4\). Since \(\log r=2^{-h}s_j\), \(s_j\geq N^{1/4}\), and \(s_J\leq N^{2/3}\), for sufficiently large \(N\) we have
\begin{equation}\label{eq:5.56}
\begin{gathered}
B_{r+1}\subseteq B_{2r'},\qquad
(r')^{100}+2<R_{\mathrm{cut}},\\
r'\geq e^{N^{1/6}},\qquad
(r')^{10}\leq T,\qquad
(r')^{200}<T^{1/2}.
\end{gathered}
\end{equation}
The first containment includes every half-edge and matching needed to determine the first-exit prefix from \(B_r\). The second inequality places the final crossing edge of the backward exploration, including its endpoints, in the outer restriction at radius \(r'\). All degrees used in \eqref{eq:5.55} belong to the same outer restriction. Thus \(Y_J^{\mathrm{out}}\) is measurable with respect to the two exterior restrictions, whereas the two first-exit prefixes from \(B_r\) are measurable with respect to the inner restrictions.

We next bound the loss caused by deleting the visits preceding the exterior segment. Throughout this subsection the endpoint pair satisfies \eqref{eq:5.54}. Denote by \(\partial B_R\) the inner vertex boundary of \(B_R\), and by \(\partial^+B_R\) its outer vertex boundary. Each deleted visit to \(u\in\mathcal B_J\) precedes a later visit to \(\partial B_{R_{\mathrm{cut}}}\). Consequently,
\[
L_u^{\mathrm{ret}}
\leq\sum_{a\in\partial B_{R_{\mathrm{cut}}}}L_{u\prec a}.
\]
The ordered occupation estimate \eqref{eq:2.32} and the translation bound \eqref{eq:5.17} imply
\begin{equation}\label{eq:5.57}
\begin{aligned}
\mathbb E_{0y}L_u^{\mathrm{ret}}
&\leq K\sum_{a\in\partial B_{R_{\mathrm{cut}}}}
\frac{C(u)C(u-a)C(y-a)}{C(y)}\\
&\leq KC(u)R_{\mathrm{cut}}^3|u|^{-2}.
\end{aligned}
\end{equation}
In the second line we used \(|\partial B_{R_{\mathrm{cut}}}|\leq KR_{\mathrm{cut}}^3\), \(|u-a|\geq k|u|\), and \eqref{eq:2.52}. We also have \(\mathbb E_{0y}L_u\leq KC(u)\) by \eqref{eq:2.32} and \eqref{eq:5.17}.

Define the nonnegative integer-valued variable
\[
Z_{\mathrm{del}}=
\sum_{u\in\mathcal B_J}
\left(L_u^{\mathrm{ret}}L'_u+L_u(L'_u)^{\mathrm{ret}}\right).
\]
By independence and \eqref{eq:5.57},
\[
\begin{aligned}
\mathbb E_{y,y'}Z_{\mathrm{del}}
&\leq KR_{\mathrm{cut}}^3
\sum_{|u|\geq R_j}C(u)^2|u|^{-2}\\
&\leq KR_{\mathrm{cut}}^3\sum_{n\geq kR_j}n^{-3}
\leq Kr^{300}R_j^{-2}.
\end{aligned}
\]
Since \(0<r_k\leq K\) by \eqref{eq:2.28}, we have pointwise
\[
\mathbf1_{\{Y_J^{\mathrm{out}}<Y_J\}}\leq Z_{\mathrm{del}},
\qquad
0\leq Y_J-Y_J^{\mathrm{out}}\leq KZ_{\mathrm{del}}.
\]
Thus
\begin{equation}\label{eq:5.58}
\begin{aligned}
\Pr_{y,y'}(Y_J^{\mathrm{out}}<Y_J)
&\leq Kr^{300}R_j^{-2},\\
\mathbb E_{y,y'}(Y_J-Y_J^{\mathrm{out}})
&\leq Kr^{300}R_j^{-2}.
\end{aligned}
\end{equation}
The common upper bound is
\[
K\exp\bigl(-(2-300\cdot2^{-h})s_j\bigr)
=N^{-\omega(1)}.
\]

To control visits after the outer first exit, put
\[
\tau_J=\inf\{t:x_t\notin B_{R_J^{\mathrm{exit}}}\},
\qquad
L_u^{\mathrm{late}}=\sum_{t>\tau_J}\mathbf1_{\{x_t=u\}},
\]
with \(\inf\varnothing=\infty\), so that \(L_u^{\mathrm{late}}=0\) if no exit occurs. Each late visit to \(u\in\mathcal B_J\) is preceded by a visit to \(\partial^+B_{R_J^{\mathrm{exit}}}\). Hence \eqref{eq:2.32}, \eqref{eq:5.17}, and \eqref{eq:2.52} give
\[
\begin{aligned}
\mathbb E_{0y}L_u^{\mathrm{late}}
&\leq K\sum_{a\in\partial^+B_{R_J^{\mathrm{exit}}}}
C(a)C(a-u)\frac{C(y-u)}{C(y)}\\
&\leq K(R_J^{\mathrm{exit}})^{-1}.
\end{aligned}
\]
Indeed, the boundary has at most \(K(R_J^{\mathrm{exit}})^3\) vertices, and both \(|a|\) and \(|a-u|\) are bounded below by \(kR_J^{\mathrm{exit}}\).

Let \(\mathcal L_J\) be the event that a common visit in \(\mathcal B_J\) involves a late visit of at least one path. Independence, the total occupation bound \(\mathbb E_{0y}L_u\leq KC(u)\), and \eqref{eq:2.44} yield
\begin{equation}\label{eq:5.59}
\begin{aligned}
\Pr_{y,y'}(\mathcal L_J)
&\leq\frac K{R_J^{\mathrm{exit}}}
\sum_{u\in\mathcal B_J}C(u)\\
&\leq K\frac{R_{J+1}^2}{R_J^{\mathrm{exit}}}
=Ke^{-12s_J}=N^{-\omega(1)} .
\end{aligned}
\end{equation}

\subsection{Endpoint averaging and conditional intersection}\label{sec:5.9}

To obtain a bounded exterior observable, set
\[
\widetilde Y_J=\min\{Y_J^{\mathrm{out}},\mathfrak m_J\}.
\]
For any nonnegative random variable \(W\) with finite second moment, the identity
\[
W=\sqrt{\min(W,1)}\,\max(\sqrt W,W)
\]
and Cauchy--Schwarz give
\[
(\mathbb EW)^2
\leq\mathbb E\min(W,1)\,(\mathbb EW+\mathbb EW^2).
\]
Apply this to \(W=Y_J/\mathfrak m_J\). By \eqref{eq:5.50} and \eqref{eq:5.53}, and since \(x^2/(200+x)\) is increasing for \(x\geq0\),
\[
\mathbb E_{y,y'}\min(Y_J,\mathfrak m_J)
\geq\frac{(9/10)^2}{200+9/10}\mathfrak m_J.
\]
The truncation map is increasing and \(1\)-Lipschitz. Moreover, \(\mathfrak m_J\geq Q_Jb_J^4\) because \(b_J\leq1\). Thus \eqref{eq:5.41}, \eqref{eq:5.58}, and the strict numerical margin in \eqref{eq:5.4} imply
\begin{equation}\label{eq:5.60}
0\leq\widetilde Y_J\leq\mathfrak m_J,\qquad
\mathbb E_{y,y'}\widetilde Y_J
\geq\frac1{250}\mathfrak m_J.
\end{equation}

Let \(E_r\) be the event that both paths exit \(B_r\) and their first-exit prefixes, including the first vertices outside \(B_r\), intersect exactly at the origin. Write
\[
p_r(y,y')=\Pr_{y,y'}(E_r),\qquad
p_r=\mathcal P_w^{\otimes2}(E_r).
\]
At every retained endpoint pair, \eqref{eq:5.56} verifies the scale and endpoint conditions for \eqref{eq:5.18}. The total-variation distance between the joint inner--outer law of the two currents and the product of their joint inner and joint outer marginals is at most \(KN^{-c_0}\). This follows by applying the first estimate of \eqref{eq:5.18} separately to both currents and using the triangle inequality for product measures. By the measurability established in Section~\ref{sec:5.8}, and \(0\leq\widetilde Y_J\leq\mathfrak m_J\),
\begin{equation}\label{eq:5.61}
\begin{aligned}
\mathbb E_{y,y'}[\mathbf1_{E_r}\widetilde Y_J]
&\geq p_r(y,y')\mathbb E_{y,y'}\widetilde Y_J
-KN^{-c_0}\mathfrak m_J\\
&\geq\left(\frac1{250}p_r(y,y')-KN^{-c_0}\right)
\mathfrak m_J.
\end{aligned}
\end{equation}
This estimate holds without any lower bound on \(p_r(y,y')\).

Extend the capped variable by zero outside \(\Gamma^2\), writing
\[
\widehat Y_J=\mathbf1_{\{y,y'\in\Gamma\}}\widetilde Y_J.
\]
Let \(\mathbb E_w\) and \(\Pr_w\) denote expectation and probability under the independent endpoint laws \(\pi_w\otimes\pi_w\) and the corresponding conditional matched-current laws. The mass of endpoint pairs outside \(\Gamma^2\) is at most \(2\zeta\). Integrating \eqref{eq:5.61} therefore gives
\begin{equation}\label{eq:5.62}
\mathbb E_w[\mathbf1_{E_r}\widehat Y_J]
\geq\left(\frac1{250}p_r-KN^{-c_0}-K\zeta\right)
\mathfrak m_J.
\end{equation}
The cap gives the pointwise inequality
\begin{equation}\label{eq:5.63}
\mathbf1_{E_r\cap\{\widehat Y_J>0\}}
\geq\mathfrak m_J^{-1}\mathbf1_{E_r}\widehat Y_J.
\end{equation}
Taking expectations and applying \eqref{eq:5.62}, we obtain
\begin{equation}\label{eq:5.64}
\Pr_w(E_r\cap\{\widehat Y_J>0\})
\geq\frac1{250}p_r-KN^{-c_0}-K\zeta.
\end{equation}

For the particular law furnished by \eqref{eq:5.13}, complete avoidance implies \(E_r\) whenever both paths exit \(B_r\). A path failing to exit has its endpoint in \(B_r\). Since \(w\leq1\), the total endpoint cost is at most \(2\chi_r/\chi_w\). Hence \eqref{eq:2.44} and \eqref{eq:5.13} imply
\[
p_r\geq P-\frac{Kr^2}{\chi_w}
\geq kN^{-5\eta}-N^{-\omega(1)}.
\]
Here \(\log r\leq N^{2/3}\), so \(r^2/\chi_w\leq K\exp(2N^{2/3}-2N)N^{\eta/2}\). Since \(N^{-c_0}+\zeta=o(N^{-5\eta})\), the strict inequality \(1/250>1/256\) in \eqref{eq:5.4} yields
\begin{equation}\label{eq:5.65}
\Pr_w(E_r\cap\{\widehat Y_J>0\})
\geq\frac1{256}p_r.
\end{equation}

We shall also use the estimate for an arbitrary endpoint probability law \(\pi\) supported on the weakly regular far endpoints of \eqref{eq:5.54}. In this case take \(\widehat Y_J=\widetilde Y_J\) on the entire product space. The argument from \eqref{eq:5.61} through \eqref{eq:5.64} applies without a discarded endpoint mass. It gives
\[
\Pr_\pi(E_r\cap\{\widehat Y_J>0\})
\geq\frac1{250}p_r-KN^{-c_0}
\]
for every value of \(p_r=\Pr_\pi(E_r)\), provided \eqref{eq:5.6} and \eqref{eq:5.22} hold. Here \(\Pr_\pi\) denotes the product law obtained by sampling both endpoints independently from \(\pi\).

\subsection{Survival recursion}\label{sec:5.10}

The events \(E_s\) are decreasing in the radius \(s\). Moreover,
\[
E_{r_J^{\mathrm{in}}}\cap\{\widehat Y_J>0\}\cap\mathcal L_J^c
\subseteq E_{r_J^{\mathrm{in}}}\setminus E_{R_J^{\mathrm{exit}}}.
\]
Indeed, a positive exterior count supplies a common vertex of the two paths in \(\mathcal B_J\), which is disjoint from the origin. On \(\mathcal L_J^c\) the common visits occur before the respective first exits from \(B_{R_J^{\mathrm{exit}}}\). If either first exit fails to occur, \(E_{R_J^{\mathrm{exit}}}\) already fails by definition.

For the law in \eqref{eq:5.13}, the event \(\{\widehat Y_J>0\}\) entails that the endpoint pair belongs to \(\Gamma^2\). Thus the integrated contribution of \(\mathcal L_J\) on this event is \(N^{-\omega(1)}\) by \eqref{eq:5.59}. Using \eqref{eq:5.65}, we obtain
\begin{equation}\label{eq:5.66}
p_{R_J^{\mathrm{exit}}}
\leq\frac{255}{256}p_{r_J^{\mathrm{in}}}+N^{-\omega(1)}.
\end{equation}
For any endpoint probability law supported on the retained endpoints in \eqref{eq:5.54}, the last estimate of Section~\ref{sec:5.9} and \eqref{eq:5.59} give
\begin{equation}\label{eq:5.67}
p_{R_J^{\mathrm{exit}}}
\leq\frac{255}{256}p_{r_J^{\mathrm{in}}}+KN^{-c_0}.
\end{equation}
This recursion requires only \eqref{eq:5.6} and \eqref{eq:5.22} as lower-bound hypotheses. It also holds for the law in \eqref{eq:5.13} by \eqref{eq:5.66}.

If \(J'-J\geq D_{\mathrm{blk}}+h+4=276\), then
\[
\log r_{J'}^{\mathrm{in}}=2^{J'-D_{\mathrm{blk}}+1-h}
\geq2^{J+5}\geq16s_J=\log R_J^{\mathrm{exit}}.
\]
Partition the good indices into residue classes modulo \(276\) and retain a largest class. By \eqref{eq:5.30}, the number \(n_*\) of retained indices satisfies
\begin{equation}\label{eq:5.68}
n_*\geq\frac{\log_2N}{4\cdot276}-O(1)
\geq\frac1{1000}\log N
\end{equation}
for sufficiently large \(N\). Order these indices increasingly as \(J_1,\ldots,J_{n_*}\). By the separation just proved,
\[
p_{r_{J_{a+1}}^{\mathrm{in}}}\leq p_{R_{J_a}^{\mathrm{exit}}}
\qquad(1\leq a<n_*).
\]
Iteration of \eqref{eq:5.67} gives
\[
\begin{aligned}
p_{R_{J_{n_*}}^{\mathrm{exit}}}
&\leq(1-c_4)^{n_*}
+KN^{-c_0}\sum_{a=0}^{n_*-1}(1-c_4)^a\\
&\leq e^{-c_4n_*}+\frac K{c_4}N^{-c_0}
\leq N^{-c_3c_4}+\frac K{c_4}N^{-c_0}.
\end{aligned}
\]

For the law in \eqref{eq:5.13}, the probability that either path fails to leave the last box is at most
\[
\frac{K(R_{J_{n_*}}^{\mathrm{exit}})^2}{\chi_w}
\leq KN^{\eta/2}\exp(32N^{2/3}-2N)
=N^{-\omega(1)}.
\]
For a probability law supported on the endpoints of \eqref{eq:5.54}, both paths necessarily leave the last box because \(\rho(y)\geq|y|/2\geq T^{1/2}/2>R_{J_{n_*}}^{\mathrm{exit}}\), and likewise for \(y'\). Complete avoidance implies avoidance of the first-exit prefixes. Since \(c_0>c_3c_4\), we conclude that
\begin{equation}\label{eq:5.69}
P\leq KN^{-c_5},\qquad
c_5=c_3c_4=\frac1{256000}.
\end{equation}
In particular, \eqref{eq:5.69} holds for the complete avoidance probability of any two independent paths with a common endpoint law supported on \eqref{eq:5.54}, whenever \eqref{eq:5.6} and \eqref{eq:5.22} hold. The constant is uniform in that law for fixed lower constants in the two hypotheses.

For the law in \eqref{eq:5.13}, combining the avoidance lower bound with \eqref{eq:5.69} gives
\[
kN^{-5\eta}\leq KN^{-1/256000}.
\]
The exponent gap is
\begin{equation}\label{eq:5.70}
\frac1{256000}-5\cdot10^{-7}
=\frac{109}{32000000}>0.
\end{equation}
Consequently \eqref{eq:5.5} forces \(N\leq(K/k)^{1/(c_5-5\eta)}\). Together with the fixed thresholds of the preceding estimates, this excludes \eqref{eq:5.5} for every sufficiently large \(N\), uniformly in the subcritical inverse temperature and in the chosen case. This proves \eqref{eq:5.3}.

\subsection{Fourth cumulants and the critical endpoint}\label{sec:5.11}

Proposition~\ref{prop:2.18}, \eqref{eq:2.69}--\eqref{eq:2.70}, together with \eqref{eq:1.5}, gives
\[
0\leq-\kappa_{4,\beta}(X_L)
\leq\frac34\mathcal I_{\beta,L},
\qquad
V_{\beta,L}=\frac12\mathcal V_{\beta,L}.
\]
Hence, by \eqref{eq:5.3}, for every \(L\geq L_0\) and \(0\leq\beta<\beta_c\),
\begin{equation}\label{eq:5.71}
0\leq\frac{-\kappa_{4,\beta}(X_L)}{V_{\beta,L}^2}
\leq3\frac{\mathcal I_{\beta,L}}{\mathcal V_{\beta,L}^{\,2}}
\leq K(\log L)^{-c}.
\end{equation}
With the susceptibility normalization of \eqref{eq:1.3} and \eqref{eq:1.4}, the integrated comparison and \eqref{eq:5.3} give
\begin{equation}\label{eq:5.72}
0\leq g_4(\beta)
\leq\frac34\frac{\mathcal I_\beta}{\chi^2\xi^4}
\leq K(\log\xi)^{-c}
\qquad(0<\beta<\beta_c,\ \xi\geq\xi_0).
\end{equation}

It remains to extend the box cumulant bound to criticality. The first and last expressions in \eqref{eq:5.71} give the uniform spin inequality
\[
0\leq-\kappa_{4,\beta}(X_L)
\leq K(\log L)^{-c}V_{\beta,L}^2
\qquad(0\leq\beta<\beta_c).
\]
At fixed \(L\), both \(X_L^2\) and \(X_L^4\) are local polynomials. By \eqref{eq:2.38}, their expectations converge to their critical free-state expectations as \(\beta\uparrow\beta_c\). The symmetry of the state gives \(\mathbb E_\beta X_L=0\), so the variance and fourth cumulant converge as well. Passing to the limit in the spin inequality and using
\[
V_{\beta_c,L}\geq |B_L|G_{\beta_c}(0)>0
\]
proves the critical box bound in \eqref{eq:5.2}.

The positivity and finiteness of the susceptibility threshold follow from Proposition~\ref{prop:2.9} and Lemma~\ref{lem:2.10}. The divergence of \(\chi\) and \(\xi\) at the threshold is \eqref{eq:2.42}, and absolute summability of the subcritical anchored fourth cumulant follows from Lemma~\ref{lem:2.22}. Together with \eqref{eq:5.3}, \eqref{eq:5.71}, and \eqref{eq:5.72}, these facts complete the proofs of Theorems~\ref{thm:1.1}, \ref{thm:1.2}, and \ref{thm:5.1}.\hfill\(\square\)

\section{All-order signed cumulants, white-noise limits, and abstract hyperbolic spatial recursion}\label{sec:6}

The passage from fourth-order estimates to arbitrary joint cumulants uses the Lee--Yang property in two charge variables. We develop the requisite polynomial comparisons in the spirit of \cite{DunlopNewman1975,LeeYang1952,LiebSokal1981,Newman1975}. The distinction between the two charge variables will also permit a spatial recursion with linear volume growth.

\begin{theorem}[All-order cumulants, white-noise limits, and connected couplings]\label{thm:6.1}
Let \(c=10^{-7}\). For either single-site law, there exists a threshold \(L_0\geq e\), depending only on the fixed single-site law and independent of \(m,s,\beta\), such that for every integer \(m\geq2\) and every fixed \(s>4\), there is a finite constant \(C_{m,s}\), depending only on \(m,s\) and the fixed single-site law, for which arbitrary real Schwartz functions \(f_1,\ldots,f_{2m}\) and arbitrary component indices \(\alpha_1,\ldots,\alpha_{2m}\in\{1,2\}\) satisfy
\begin{equation}\label{eq:6.1}
\begin{aligned}
&\sup_{0\leq\beta\leq\beta_c}
\left|\operatorname{cum}\left(
\Phi_{\beta,L}^{\alpha_1}(f_1),\ldots,
\Phi_{\beta,L}^{\alpha_{2m}}(f_{2m})
\right)\right|\\
&\hspace{18mm}\leq
C_{m,s}(\log L)^{-cm/2}
\prod_{i=1}^{2m}p_s(f_i),
\qquad L\geq L_0 .
\end{aligned}
\end{equation}
All odd joint cumulants vanish. The Wick approximation \eqref{eq:1.12} holds, and every subsequential scaling limit consists of two independent, identically distributed centered Gaussian fields, each having variance one on \(\mathbf1_{[-1,1]^4}\) in the sense of mean-square approximation.

If \(L_j\to\infty\), \(0\leq\beta_j<\beta_c\), and \(\xi(\beta_j)/L_j\to0\), then along the full sequence
\begin{equation}\label{eq:6.2}
\begin{aligned}
\Phi_{\beta_j,L_j}&\Longrightarrow W
\quad\text{in }\mathcal S'(\mathbb R^4;\mathbb R^2)_b,\\
\mathbb E[W^\alpha(f)W^\gamma(g)]
&=\frac{\delta_{\alpha\gamma}}{16}
\int_{\mathbb R^4}f(u)g(u)\,du ,
\end{aligned}
\end{equation}
where \(W\) is centered Gaussian white noise.

The series defining \(g_{2m}^{\mathrm{conn}}\) in \eqref{eq:1.14} converges absolutely for every \(0<\beta<\beta_c\). There exists \(\xi_0\geq e\), depending only on the fixed single-site law and independent of \(m\), such that for every integer \(m\geq2\) there is a finite constant \(C_m\), depending only on \(m\) and the fixed single-site law, for which
\begin{equation}\label{eq:6.3}
0\leq g_{2m}^{\mathrm{conn}}(\beta)
\leq C_m(\log\xi)^{-cm/2},
\qquad \xi\geq\xi_0 .
\end{equation}
Throughout the open subcritical interval,
\begin{equation}\label{eq:6.4}
0\leq g_{2m}^{\mathrm{conn}}(\beta)
\leq C_m\bigl(1\vee\xi^{-4(m-1)}\bigr)
\bigl(\log(2+\xi)\bigr)^{-cm/2}.
\end{equation}

\end{theorem}
\subsection{Stable polynomial approximations and charge balance}\label{sec:6.1}

For a finite collection of sites, consider the entire transform
\[
\Psi(x,y)=
\mathbb E\exp\left(
i\sum_v(x_vz_v+y_v\bar z_v)\right).
\]
A real polynomial is stable if it does not vanish when every argument belongs to the open upper half-plane. We shall use a charge-balanced polynomial approximation to \(\Psi\). This formulation of the Lee--Yang property \cite{DunlopNewman1975,LeeYang1952,LiebSokal1981} allows the use of stability-preserving differential operators \cite{BorceaBranden2009} and the block approximation of the quartic law, in the spirit of \cite{SimonGriffiths1973}.

For a single XY spin,
\begin{equation}\label{eq:6.5}
\mathbb E\exp\bigl(i(xz+y\bar z)\bigr)
=\sum_{k\geq0}\frac{(-xy)^k}{(k!)^2}
=\lim_{n\to\infty}L_n(xy/n),
\qquad
L_n(t)=\sum_{k=0}^n\binom nk\frac{(-t)^k}{k!}.
\end{equation}
The convergence is locally uniform by coefficientwise domination by the absolutely convergent series with terms \(|xy|^k/(k!)^2\).

All zeros of \(L_n\) are positive and simple. Indeed, Rodrigues' formula
\[
L_n(t)=\frac{e^t}{n!}\frac{d^n}{dt^n}(e^{-t}t^n)
\]
and integration by parts give orthogonality to all polynomials of degree less than \(n\) for the measure \(e^{-t}\,dt\) on \((0,\infty)\). If there were fewer than \(n\) sign changes on this interval, multiplication by the product of the linear factors corresponding to the sign changes would contradict orthogonality. The product of two complex numbers in the open upper half-plane cannot be a positive real number. Consequently each polynomial \(L_n(xy/n)\) is stable.

We recall the stability-preserving operation
\begin{equation}\label{eq:6.6}
P\longmapsto P-s\partial_i\partial_jP,
\qquad s\geq0.
\end{equation}
Its image is stable or identically zero. Here is a direct proof. At upper-half-plane arguments, factoring the polynomial in its \(i\)-th variable gives
\[
\operatorname{Im}\frac{\partial_iP}{P}\leq0.
\]
Thus \(P+w\partial_iP\) is stable in the original variables and \(w\). More generally, if \(G+wH\) is stable, then \(H\) is stable or identically zero, by taking the locally uniform limit of \((iR)^{-1}(G+iRH)\) as \(R\to\infty\) and using Hurwitz's theorem. If \(H\) is nonzero, then at upper-half-plane arguments
\[
\operatorname{Im}(G/H)\geq0,
\qquad
\operatorname{Im}(\partial_jH/H)\leq0.
\]
For every \(\tau>0\) the imaginary part of
\[
G/H+i\tau-s\partial_jH/H
\]
is strictly positive. Hence \(G+i\tau H-s\partial_jH\) has no zero there. Letting \(\tau\downarrow0\) proves that \(G-s\partial_jH\) is stable or identically zero. The case \(H=0\) is immediate. Taking \(G=P\) and \(H=\partial_iP\) proves \eqref{eq:6.6}.

On a finite graph, an interaction \(J_{uv}(z_u\bar z_v+\bar z_uz_v)\) is implemented by the commuting operators
\[
\exp(-J_{uv}\partial_{x_u}\partial_{y_v}),
\qquad
\exp(-J_{uv}\partial_{y_u}\partial_{x_v}).
\]
On polynomials each exponential series terminates and is the coefficientwise limit of the corresponding powers of \eqref{eq:6.6}. Applied to the product of the polynomials in \eqref{eq:6.5}, these operations preserve equality of the two total charge degrees. They also preserve the alternating coefficient signs, since a paired differentiation lowers both charge degrees by one and is accompanied by a negative sign.

After division by the value at the origin we obtain real stable polynomials
\begin{equation}\label{eq:6.7}
P(x,y)=
\sum_{|\alpha|=|\gamma|}
(-1)^{|\alpha|}c_{\alpha\gamma}x^\alpha y^\gamma,
\qquad
c_{\alpha\gamma}\geq0,
\qquad
P(0,0)=1 .
\end{equation}
The unnormalized constant coefficient is at least one throughout the construction. In particular, the possibility of an identically zero polynomial in the stability-preserving limits is excluded. Specialization of unused field variables to zero preserves stability by Hurwitz's theorem and the same normalization.

For clarity, the convergence after applying the interaction operators can be checked directly in the joint expansion in edge multiplicities and endpoint powers. At a vertex the coefficient of \(x^ky^k\) in the single-site approximation has absolute value
\[
\frac{(n)_k}{n^k(k!)^2}\leq\frac1{(k!)^2},
\]
with the falling factorial interpreted as zero for \(k>n\). It converges to \(1/(k!)^2\). After differentiation, the resulting factorials are exactly those of the expansion of the edge exponentials and endpoint exponentials against the XY moments, with an additional factor in \([0,1]\) at each vertex. On every compact field set the absolute series is bounded by the expansion with the charge constraints removed, whose sum is at most
\[
\exp\left(2\sum_{\{u,v\}}J_{uv}
+\sum_v(|x_v|+|y_v|)\right).
\]
Dominated convergence proves locally uniform convergence of the unnormalized transforms and convergence of their strictly positive normalizations.

For the quartic single-site law, apply Lemma~\ref{lem:2.2} on a fixed finite graph \(\Lambda\). Each microscopic field variable is a positive multiple of the corresponding macroscopic field variable, so the block substitution preserves stability and \eqref{eq:6.7}. The convergence of the block spins and the exponential integrability \eqref{eq:2.7} imply locally uniform convergence of the transforms. Indeed, on any compact field set the modulus of the exponential is bounded by
\[
K\exp\left(p\sum_{v\in\Lambda}|Z_v^{(M)}|^2\right)
\]
for any fixed \(p>0\), and the same estimate with \(2p\) gives uniform integrability. Convergence of all Taylor coefficients and local boundedness then give locally uniform convergence.

Finally, on a fixed finite set of field variables, Proposition~\ref{prop:2.9} gives convergence of local polynomial moments in the free thermodynamic limit. The complex Wick bound \eqref{eq:2.24} and the uniform local second-moment bound give a locally uniform majorant for the transform series. More precisely, the absolute contribution of the terms of bidegree \((k,k)\) is at most
\[
\frac{1}{k!}
\left(K\sum_u|x_u|\sum_v|y_v|\right)^k .
\]
Unbalanced terms vanish by rotation invariance.

The order of the limits is therefore the Laguerre limit \(n\to\infty\), followed in the quartic case by the Curie--Weiss limit \(M\to\infty\) on fixed \(\Lambda\), followed by the free thermodynamic limit \(\Lambda\uparrow\mathbb Z^4\). On each prescribed finite set of field variables, diagonal selection on increasing compact polydiscs gives a sequence of polynomials \eqref{eq:6.7} converging locally uniformly to \(\Psi\). The normalized logarithms converge locally uniformly in a neighborhood of the origin, and so do all their Taylor coefficients.

\subsection{Hyperbolic root comparison}\label{sec:6.2}

We establish the spectral comparisons needed below. The underlying hyperbolicity theory is due to G\aa{}rding \cite{Garding1959}, and the convexity properties of the corresponding spectral functions are studied in \cite{BGLS2001}.

Let \(\mathscr H\) be a real homogeneous polynomial of degree \(d\geq1\), hyperbolic in a direction \(e\). Thus \(\mathscr H(e)>0\) and the roots of \(t\mapsto\mathscr H(te-X)\) are real for every real \(X\). Define the ordered eigenvalues by
\begin{equation}\label{eq:6.8}
\mathscr H(te-X)=
\mathscr H(e)\prod_{\nu=1}^d(t-\lambda_\nu^e(X)),
\qquad
\lambda_1^e(X)\geq\cdots\geq\lambda_d^e(X).
\end{equation}
They are continuous, positively homogeneous, and satisfy
\[
\lambda_\nu^e(X+se)=\lambda_\nu^e(X)+s,
\qquad
\lambda_\nu^e(-X)=-\lambda_{d+1-\nu}^e(X).
\]

We first prove
\begin{equation}\label{eq:6.9}
\lambda_d^e(B)\geq0
\quad\Longrightarrow\quad
\lambda_\nu^e(X+B)\geq\lambda_\nu^e(X)
\quad(1\leq\nu\leq d).
\end{equation}
Suppose initially that \(\lambda_d^e(B)>0\). The continuous functions
\[
f_\nu(s)=\lambda_\nu^e(X+sB)
\]
tend to \(+\infty\) as \(s\to+\infty\) and to \(-\infty\) as \(s\to-\infty\), by homogeneity and the identities above. Fix a real number \(a\). Every branch attains \(a\), and \(\mathscr H(ae-X-sB)\) has degree \(d\) in \(s\), since \(\mathscr H(B)>0\).

We justify counting simultaneous crossings with their full multiplicities. If \(r\) eigenvalues coincide at \(a\) for \(s=s_0\), isolate the cluster by a circle in the complex root plane containing no other eigenvalue. For \(s\) near \(s_0\) the sum of the squared deviations from \(a\) of the roots inside the circle is real analytic in \(s\). This follows by integrating \((t-a)^2\) against the logarithmic derivative in \(t\) of \(\mathscr H(te-X-sB)\) around the circle and dividing by \(2\pi i\). The sum is nonnegative for real \(s\) and vanishes at \(s_0\), hence is \(O((s-s_0)^2)\). Each of the \(r\) deviations is consequently \(O(|s-s_0|)\). Their product shows that \(s_0\) is a zero of multiplicity at least \(r\) of \(\mathscr H(ae-X-sB)\).

The total number of crossings, counted branch by branch, is therefore at most \(d\). Since every branch attains \(a\), each does so exactly once. This holds for every \(a\), and the limits at infinity show that each branch is increasing. For \(\lambda_d^e(B)=0\), apply the result to \(B+\tau e\) and let \(\tau\downarrow0\). This proves \eqref{eq:6.9}.

Since \(\lambda_1^e(Y)e-Y\) has nonnegative smallest eigenvalue, \eqref{eq:6.9} gives
\begin{equation}\label{eq:6.10}
\lambda_1^e(X+Y)\leq\lambda_1^e(X)+\lambda_1^e(Y).
\end{equation}
For \(1\leq k\leq d\), the function
\[
\mathscr H_k(X)=
\prod_{\substack{I\subseteq\{1,\ldots,d\}\\ |I|=k}}
\left(\frac1k\sum_{\nu\in I}\lambda_\nu^e(X)\right)
\]
is a homogeneous polynomial in \(X\), by the fundamental theorem of symmetric polynomials applied to \eqref{eq:6.8}. The translation identity for the eigenvalues shows that \(\mathscr H_k\) is hyperbolic in \(e\), with \(\mathscr H_k(e)=1\), and that its largest eigenvalue is \(k^{-1}\sum_{\nu=1}^k\lambda_\nu^e(X)\). Applying \eqref{eq:6.10} to \(\mathscr H_k\) gives the Ky Fan inequalities
\begin{equation}\label{eq:6.11}
\sum_{\nu=1}^k\lambda_\nu^e(X+Y)
\leq
\sum_{\nu=1}^k\lambda_\nu^e(X)
+\sum_{\nu=1}^k\lambda_\nu^e(Y).
\end{equation}
In particular,
\begin{equation}\label{eq:6.12}
G^e(X)=\sum_\nu(\lambda_\nu^e(X))_+
=\max_{0\leq k\leq d}\sum_{\nu=1}^k\lambda_\nu^e(X)
\end{equation}
is subadditive and is monotone under addition of vectors with nonnegative smallest eigenvalue.

For a polynomial \(P\) as in \eqref{eq:6.7}, let \(d_j=\deg_{y_j}P\) and form the inverse homogenization
\begin{equation}\label{eq:6.13}
\mathscr H(X,Y)=
\prod_jY_j^{d_j}P(X,-Y^{-1}).
\end{equation}
Here \(Y^{-1}\) denotes coordinatewise inversion. Charge balance makes \(\mathscr H\) homogeneous of degree \(\sum_jd_j\), and the alternating signs in \eqref{eq:6.7} make all its coefficients nonnegative. Stability follows because \(z\mapsto-1/z\) preserves the open upper half-plane. A constant \(P\) gives empty spectra and zero power sums, for which all subsequent assertions are immediate.

A nonzero real stable homogeneous polynomial with nonnegative coefficients is hyperbolic in every strictly positive direction \(e\). Indeed, \(\mathscr H(e)>0\), and the upper-half-plane condition excludes nonreal zeros in the upper half-plane of \(t\mapsto\mathscr H(te-X)\) for real \(X\). Conjugation excludes those in the lower half-plane. The assertion extends by continuity to every nonnegative direction \(e\) with \(\mathscr H(e)>0\), since the limiting leading coefficient is nonzero. For each such direction, a coordinatewise nonnegative vector \(X\) has nonnegative eigenvalues, as
\[
\mathscr H(te+X)\geq t^d\mathscr H(e)>0
\qquad(t>0).
\]
Thus \eqref{eq:6.9} includes coordinatewise monotonicity in these directions.

For \(a,b\geq0\), initially with every \(a_j,b_j>0\), set
\[
e_b=(0,b^{-1}),\qquad X_a=(a,0).
\]
We have \(\mathscr H(e_b)=\prod_jb_j^{-d_j}>0\). Charge balance gives the factorization
\begin{equation}\label{eq:6.14}
P(ta,tb)=P(t^2a,b)
=\frac{\mathscr H(e_b-t^2X_a)}{\mathscr H(e_b)}
=\prod_{\nu=1}^d
(1-t^2\lambda_\nu^{e_b}(X_a)).
\end{equation}
All eigenvalues in this formula are nonnegative.

For fixed \(b\), increasing \(a\) increases each ordered eigenvalue by \eqref{eq:6.9}. To compare different \(b\), apply the same argument to the polynomial with its two charge families interchanged. The inverse homogenizations in the two orders can have different degrees. Their strictly positive spectra agree with multiplicities, since each positive eigenvalue is the reciprocal square of a positive root of the same univariate restriction. Equivalently, one may pad both spectra with zeros to a common length.

It follows that, for \(0\leq a\leq a'\) and \(0\leq b\leq b'\),
\begin{equation}\label{eq:6.15}
N_{a,b}^{[P]}(t)\leq N_{a',b'}^{[P]}(t),
\qquad t>0,
\end{equation}
where \(N_{a,b}^{[P]}(t)\) counts the positive roots of \(s\mapsto P(sa,sb)\) in \((0,t]\), with multiplicities. Vanishing coordinates are included by adding a common strictly positive vector tending to zero to each pair of weights. At an endpoint outside the limiting zero sets, the root counts converge by the argument principle. Decreasing such endpoints to an arbitrary \(t>0\) proves the assertion there as well. The same reasoning, using the locally uniform approximation of Section~\ref{sec:6.1} and the normalization at zero, proves the root-count comparison for the limiting transforms.

\subsection{Lorentz-cone monotonicity, Newman's inequality, and weighted polarization}\label{sec:6.3}

Introduce the Lorentz form of the transform
\[
\Psi_{\mathrm L}(t,s)=
\mathbb E\exp\left(\sum_x(it_x\phi_x^1+s_x\phi_x^2)\right)
=\Psi\left(\frac{t-s}{2},\frac{t+s}{2}\right).
\]
The product Lorentz cone
\[
\mathcal C=\{(t,s):t_x\geq|s_x|\text{ for every }x\}
\]
is carried onto the nonnegative charge orthant by this change of variables. Write \(u\preceq w\) if \(w-u\in\mathcal C\), and let \(P_{\mathrm L}\) denote the corresponding change of variables in \(P\).

For \(u\in\mathcal C\) the restriction \(P_{\mathrm L}(tu)\) is even with constant term one and has only real roots. Writing its positive roots as \(r_\nu\), we obtain
\[
P_{\mathrm L}(tu)=\prod_\nu(1-t^2/r_\nu^2),
\qquad
-\frac{m}{(2m)!}D_u^{2m}\log P_{\mathrm L}(0)
=\sum_\nu r_\nu^{-2m}.
\]
For every \(m\geq1\),
\[
\sum_\nu r_\nu^{-2m}
=2m\int_0^\infty t^{-2m-1}N_u^{[P]}(t)\,dt .
\]
Thus \eqref{eq:6.15} gives the comparison of the diagonal logarithmic derivatives at the polynomial level. Passage to Taylor coefficients yields
\begin{equation}\label{eq:6.16}
|D_u^{2m}\log\Psi_{\mathrm L}(0)|
\leq |D_w^{2m}\log\Psi_{\mathrm L}(0)|
\qquad(0\preceq u\preceq w).
\end{equation}

For a real finitely supported weight \(g\), put
\[
X^\alpha(g)=\sum_xg_x\phi_x^\alpha,
\qquad X(g)=X^1(g),
\qquad e_g=(g,0).
\]
For \(w\geq0\), define at the polynomial level
\[
\kappa_{2m}^{[P]}(X(w))
=(-1)^mD_{e_w}^{2m}\log P_{\mathrm L}(0).
\]
The positive roots of \(P_{\mathrm L}(te_w)\) give
\[
(-1)^{m-1}\kappa_{2m}^{[P]}(X(w))
=\frac{(2m)!}{m}\sum_\nu r_\nu^{-2m},
\qquad
-\kappa_4^{[P]}(X(w))=12\sum_\nu r_\nu^{-4}.
\]
The inequality \(\sum_\nu r_\nu^{-2m}\leq(\sum_\nu r_\nu^{-4})^{m/2}\) for \(m\geq2\), followed by convergence of the Taylor coefficients, proves Newman's inequality \cite{Newman1975} in the form
\begin{equation}\label{eq:6.17}
0\leq(-1)^{m-1}\kappa_{2m}(X(w))
\leq\frac{(2m)!}{m}
\left(\frac{-\kappa_4(X(w))}{12}\right)^{m/2},
\qquad m\geq2 .
\end{equation}
This argument allows a Gaussian factor in the limiting transform, which contributes only to the second cumulant.

We next prove a weighted polarization estimate. Let \(n=2m\), let \(w\geq0\) have finite support, and suppose the real weights \(g_i\) satisfy
\[
|g_i|\leq M_iw,\qquad 1\leq i\leq n.
\]
If some \(M_i=0\), the assertion below is immediate. Otherwise, let \(v_i=(g_i/M_i,0)\) for \(\alpha_i=1\) and \(v_i=(0,g_i/M_i)\) for \(\alpha_i=2\). The decomposition
\begin{equation}\label{eq:6.18}
v_i=v_{i,+}-v_{i,-},
\qquad
v_{i,\pm}=2e_w\pm\tfrac12v_i,
\qquad
0\preceq v_{i,\pm}\preceq4e_w
\end{equation}
holds coordinatewise.

Let \(T_n=D^n\log\Psi_{\mathrm L}(0)\), a symmetric multilinear form on the real field directions. Expand each \(v_i\) using \eqref{eq:6.18}. For each resulting choice \(u_1,\ldots,u_n\) of cone directions, polarization gives
\[
T_n(u_1,\ldots,u_n)=
\frac1{n!}\sum_{S\subseteq\{1,\ldots,n\}}
(-1)^{n-|S|}
T_n\left(\sum_{i\in S}u_i,\ldots,\sum_{i\in S}u_i\right).
\]
Indeed, expansion of the right-hand side cancels every monomial omitting an index, and the surviving monomials are the \(n!\) permutations of the \(n\) directions. Each diagonal direction lies between \(0\) and \(4ne_w\). By \eqref{eq:6.16}, the absolute value of its diagonal evaluation is at most \((4n)^n|\kappa_n(X(w))|\). Differentiation in a first-component direction contributes a factor \(i\), of modulus one. Restoring the factors \(M_i\) proves
\begin{equation}\label{eq:6.19}
\begin{aligned}
&\left|\operatorname{cum}
\bigl(X^{\alpha_1}(g_1),\ldots,X^{\alpha_n}(g_n)\bigr)\right|\\
&\hspace{12mm}\leq
\frac{2^{2n}(4n)^n}{n!}
\left(\prod_{i=1}^nM_i\right)|\kappa_n(X(w))|.
\end{aligned}
\end{equation}
The same argument applies to arbitrary signs of the weights and arbitrary assignments of the two components.

\subsection{Separated charge weights, hyperbolic power sums, and packing}\label{sec:6.4}

For nonnegative finitely supported weights \(a,b\), write
\[
\mathfrak Z(a)=\sum_xa_xz_x,
\qquad
\overline{\mathfrak Z}(b)=\sum_xb_x\bar z_x,
\]
and define
\begin{equation}\label{eq:6.20}
D_m(a,b)=
\frac{(-1)^{m-1}m}{(m!)^2}
\operatorname{cum}\bigl(
\underbrace{\mathfrak Z(a),\ldots,\mathfrak Z(a)}_{m},
\underbrace{\overline{\mathfrak Z}(b),\ldots,\overline{\mathfrak Z}(b)}_{m}
\bigr).
\end{equation}
For sets \(E,F\) the notation \(D_m(E,F)\) means \(D_m(\mathbf1_E,\mathbf1_F)\). We use the same convention when only one argument is a set.

At the polynomial level, define
\[
D_m^{[P]}(a,b)=-m[t^{2m}]\log P(ta,tb).
\]
By \eqref{eq:6.14} (initially for strictly positive \(b\), with vanishing coordinates \(b_j=0\) included by continuous extension of the polynomial coefficients \(D_m^{[P]}(a,b)\)),
\begin{equation}\label{eq:6.21}
D_m^{[P]}(a,b)=
F_m^{e_b}(X_a),
\qquad
F_m^e(X)=\sum_\nu\lambda_\nu^e(X)^m.
\end{equation}
The Taylor coefficient of \(t^{2m}\) in \(\log\Psi(ta,tb)\) is \((-1)^m/(m!)^2\) times the mixed cumulant in \eqref{eq:6.20}, since charge balance leaves precisely \(m\) factors from each family. Hence \(D_m^{[P]}(a,b)\to D_m(a,b)\).

The nonnegative spectra, their monotonicity, and the comparison of their \(\ell^m\) and \(\ell^2\) norms give
\begin{equation}\label{eq:6.22}
\begin{gathered}
D_m(a,b)\geq0,\qquad D_m(a,b)=D_m(b,a),\\
D_m(a,b)^{1/m}\leq D_2(a,b)^{1/2},
\qquad m\geq2 .
\end{gathered}
\end{equation}
The equality under interchange follows from conjugation of the cumulant and its reality. The functions \(D_m\) are nondecreasing in each argument and homogeneous of degree \(m\) in each argument separately. The same spectral comparison gives \(D_2(a,b)^{1/2}\leq D_1(a,b)\).

For any nonnegative finitely supported weight \(w\), charge neutrality and \(X(w)=(\mathfrak Z(w)+\overline{\mathfrak Z}(w))/2\) give
\begin{equation}\label{eq:6.23}
D_m(w,w)=
\frac{m2^{2m}}{(2m)!}(-1)^{m-1}\kappa_{2m}(X(w)).
\end{equation}
For the two spin models at \(0\leq\beta<\beta_c\), Proposition~\ref{prop:2.18}, specifically \eqref{eq:2.71}, gives
\begin{equation}\label{eq:6.24}
0\leq D_2(E,F)\leq\mathcal I(\mathbf1_E,\mathbf1_F).
\end{equation}

\begin{lemma}[Weighted comparison of hyperbolic power sums]\label{lem:6.2}
Let \(\mathscr H\) be a real stable homogeneous polynomial of degree \(d\geq1\) with nonnegative coefficients (the constant case \(d=0\) being trivial, as all spectra are empty and both sides vanish). Suppose that \(X=\sum_{i=1}^kX_i\), with \(X_i\geq0\), and that
\[
0\leq e_i\leq e,\qquad
\mathscr H(e_i)>0,\qquad
\mathscr H(e)>0,\qquad
\sum_{i=1}^ke_i\leq A_{\mathrm{cov}}e
\]
for some \(A_{\mathrm{cov}}>0\). For every integer \(m\geq2\),
\begin{equation}\label{eq:6.25}
F_m^e(X)\leq
A_{\mathrm{cov}}^{m-1}\sum_{i=1}^kF_m^{e_i}(X_i).
\end{equation}

\end{lemma}
\begin{proof}
We first compare the positive spectral sums in two base directions. For every real \(V\) and \(t>0\),
\begin{equation}\label{eq:6.26}
\#\{\nu:\lambda_\nu^e(V)>t\}
\leq
\#\{\nu:\lambda_\nu^{e_i}(V)>t\}.
\end{equation}
Suppose first that \(\mathscr H(V-te)\ne0\). The segment joining \(e_i\) to \(e\) consists of nonnegative base directions with strictly positive \(\mathscr H\)-value, by nonnegativity of the coefficients and the inequality \(e_i\leq e\). The eigenvalues of \(V-te\) depend continuously on the base direction along this segment. None can cross zero, since \(\mathscr H(V-te)\ne0\). The number of positive eigenvalues of \(V-te\) in the two bases is therefore the same. In the base \(e_i\), coordinate monotonicity applied to \(V-te\leq V-te_i\) bounds this number by the number of positive eigenvalues of \(V-te_i\). Translation by the corresponding base directions proves \eqref{eq:6.26}. The exceptional values of \(t\) form a finite set and are included by right continuity of the strict counting functions.

Integration in \(t\) gives \(G^e(V)\leq G^{e_i}(V)\). For \(t\geq0\),
\[
X-te\leq
\sum_i\left(X_i-\frac{t}{A_{\mathrm{cov}}}e_i\right).
\]
Using coordinate monotonicity, subadditivity from \eqref{eq:6.12}, and the comparison of the base directions, we find
\[
G^e(X-te)
\leq\sum_iG^e\left(X_i-\frac{t}{A_{\mathrm{cov}}}e_i\right)
\leq\sum_iG^{e_i}\left(X_i-\frac{t}{A_{\mathrm{cov}}}e_i\right).
\]
For \(u\geq0\),
\[
m(m-1)\int_0^\infty t^{m-2}(u-t)_+\,dt=u^m.
\]
Multiply the preceding spectral inequality by \(m(m-1)t^{m-2}\) and integrate. The change of variable \(t=A_{\mathrm{cov}}s\) on the right produces \(A_{\mathrm{cov}}^{m-1}\). This proves \eqref{eq:6.25}.
\end{proof}

We record two further comparisons that hold for every transform admitting the approximation \eqref{eq:6.7}. The first is the triangle inequality
\begin{equation}\label{eq:6.27}
D_m(a_1+a_2,b)^{1/m}
\leq D_m(a_1,b)^{1/m}+D_m(a_2,b)^{1/m}.
\end{equation}
To prove it at the polynomial level, let \(\alpha,\beta,\gamma\) be the nonnegative decreasing spectra of \(X_{a_1},X_{a_2},X_{a_1}+X_{a_2}\) in the common base \(e_b\). The Ky Fan inequalities \eqref{eq:6.11} give
\[
\sum_{\nu\leq k}\gamma_\nu
\leq\sum_{\nu\leq k}(\alpha_\nu+\beta_\nu)
\qquad(1\leq k\leq d).
\]
Abel summation against the decreasing sequence \(\gamma_\nu^{m-1}\), followed by H\"older's inequality, yields
\[
\sum_\nu\gamma_\nu^m
\leq\sum_\nu(\alpha_\nu+\beta_\nu)\gamma_\nu^{m-1}
\leq(\|\alpha\|_m+\|\beta\|_m)\|\gamma\|_m^{m-1}.
\]
The case \(\|\gamma\|_m=0\) is immediate. Otherwise division proves the desired estimate. Passage to the limit gives \eqref{eq:6.27}, and interchange of the charge families gives the triangle inequality in the second argument.

The second comparison is the packing bound
\begin{equation}\label{eq:6.28}
\sum_{i=1}^kD_m(a_i,b)
\leq C_mD_m\left(\sum_{i=1}^ka_i,b\right),
\qquad a_i,b\geq0,\qquad C_2=1 .
\end{equation}
The constant is independent of \(k\), the number of sites, and the degree of the approximating polynomial.

For fixed \(\mathscr H,e\), the symmetric-polynomial identity for the eigenvalue power sums extends \(F(X)=F_m^e(X)\) to a homogeneous polynomial of degree \(m\) in the real coordinates of \(X\). Put \(X=\sum_iX_i\) with \(X_i\geq0\). If \(-2X\leq V\leq2X\), then \eqref{eq:6.9} gives
\[
|\lambda_\nu^e(V)|^m
\leq2^m\bigl(\lambda_\nu^e(X)^m+
\lambda_{d+1-\nu}^e(X)^m\bigr).
\]
Consequently \(|F(V)|\leq2^{m+1}F(X)\).

For real \(U,V\) satisfying \(-X\leq U,V\leq X\), the polynomial \(p(t)=F(U+tV)\) has degree at most \(m\) and satisfies \(|p(t)|\leq2^{m+1}F(X)\) on \([0,1]\). Lagrange interpolation at \(0,1/m,\ldots,1\) gives
\[
|F(U+iV)|\leq
2^{m+1}F(X)
\sum_{j=0}^m
\prod_{\substack{0\leq l\leq m\\l\ne j}}
\left|\frac{i-l/m}{j/m-l/m}\right|
\leq C_mF(X).
\]
Choose independent random variables \(\omega_i\), each uniform on the complex \(m\)-th roots of unity. The real and imaginary parts of \(\sum_i\omega_iX_i\) each lie between \(-X\) and \(X\). By independence and homogeneity,
\[
\mathbb E F\left(\sum_i\omega_iX_i\right)=\sum_iF(X_i).
\]
Indeed, a monomial of degree \(m\) in the \(\omega_i\) has nonzero expectation only if each exponent is a multiple of \(m\), which requires a single exponent equal to \(m\). The interpolation estimate proves \eqref{eq:6.28} at the polynomial level. The limit gives the assertion for \(D_m\).

For \(m=2\) there is a direct quadratic-form verification of the sharp constant. Fix \(b\geq0\) and put \(q_b(a)=D_2(a,b)\). The polynomial expression \(\sum_\nu\lambda_\nu^{e_b}(X_a)^2\) is nonnegative for every real \(a\), so its limit \(q_b\) is a positive semidefinite quadratic form. Let \(B_b\) be its associated symmetric bilinear form. For \(a,d\geq0\), monotonicity gives
\[
0\leq q_b(a+td)-q_b(a)=2tB_b(a,d)+t^2q_b(d),
\qquad t>0.
\]
Division by \(t\) and passage to zero give \(B_b(a,d)\geq0\). Hence
\[
q_b\left(\sum_i a_i\right)
=\sum_iq_b(a_i)+2\sum_{i<j}B_b(a_i,a_j)
\geq\sum_iq_b(a_i).
\]
Equality for a single nonzero summand shows that the constant one is sharp. All comparisons extend to vanishing weight coordinates by continuity, and the packing bound in the second argument follows by symmetry.

\subsection{Schwartz cumulants, joint Gaussianity, and the white-noise regime}\label{sec:6.5}

\subsubsection*{Uniform estimates for arbitrary fixed \(s>4\)}

Fix \(L\geq L_0\) (with \(L_0\geq e\) from Theorem~\ref{thm:5.1}, so that \(\log L\geq1\)), and set
\[
A_0=B_L,\qquad
A_j=B_{2^jL}\setminus B_{2^{j-1}L}\quad(j\geq1).
\]
For nonnegative weights, write \(Q(a,b)=D_2(a,b)^{1/2}\).

We first compare two boxes of different radii. Let \(0\leq j\leq k\), \(q=2^{k-j}\), and \(n=\lfloor2^jL\rfloor\). For \(\ell\in\{0,\ldots,q-1\}^4\), choose the integer translations
\[
(t_\ell)_i=(2\ell_i+1-q)(n+1),
\qquad 1\leq i\leq4.
\]
The boxes \(B_{2^jL}+t_\ell\) are disjoint, since successive coordinate centers differ by \(2(n+1)>2n\). Moreover,
\[
\rho(t_\ell)\leq(q-1)(n+1)\leq2^{k+1}L.
\]
Both \(B_{2^jL}+t_\ell\) and \(B_{2^kL}+t_\ell\) lie in \(B_{2^{k+2}L}\). Translation invariance, monotonicity, and \eqref{eq:6.28} with \(C_2=1\) give
\begin{equation}\label{eq:6.29}
\begin{aligned}
q^4D_2(B_{2^jL},B_{2^kL})
&=\sum_\ell D_2(B_{2^jL}+t_\ell,B_{2^kL}+t_\ell)\\
&\leq\sum_\ell D_2(B_{2^jL}+t_\ell,B_{2^{k+2}L})\\
&\leq D_2(B_{2^{k+2}L},B_{2^{k+2}L}).
\end{aligned}
\end{equation}
The simultaneous translation of the two arguments preserves the original mixed quantity.

By \eqref{eq:6.23}, Theorem~\ref{thm:5.1} in the form \eqref{eq:5.2}, and the sharper scale comparison \eqref{eq:2.94},
\[
\begin{aligned}
Q(A_j,A_k)
&\leq 2^{-2(k-j)}
D_2(B_{2^{k+2}L},B_{2^{k+2}L})^{1/2}\\
&\leq K2^{-2(k-j)}(\log L)^{-c/2}V_{\beta,2^{k+2}L}\\
&\leq K(\log L)^{-c/2}V_{\beta,L}\,2^{2j+4k}.
\end{aligned}
\]
Interchanging \(j,k\) proves, uniformly on \(0\leq\beta\leq\beta_c\),
\begin{equation}\label{eq:6.30}
Q(A_j,A_k)\leq
K(\log L)^{-c/2}V_{\beta,L}
\,2^{2\min(j,k)+4\max(j,k)} .
\end{equation}

For a real lattice weight \(g\), define
\[
N_L(g)=\sum_{j\geq0}2^{4j}\|g\mathbf1_{A_j}\|_\infty.
\]
The separable majorant \(2^{4j+4k}\) in \eqref{eq:6.30}, monotonicity, and the two triangle inequalities \eqref{eq:6.27} imply, for nonnegative finitely supported \(a,b\),
\begin{equation}\label{eq:6.31}
Q(a,b)\leq
K(\log L)^{-c/2}V_{\beta,L}N_L(a)N_L(b).
\end{equation}
In fact one first dominates \(a,b\) by their layerwise suprema, then expands each argument using the triangle inequality.

Let \(g_1,\ldots,g_{2m}\) be arbitrary real finitely supported weights. A vanishing \(N_L(g_i)\) makes the desired estimate immediate. Otherwise put
\[
w=\sum_{i=1}^{2m}\frac{|g_i|}{N_L(g_i)}.
\]
Then \(N_L(w)\leq2m\) and \(|g_i|\leq N_L(g_i)w\). Applying \eqref{eq:6.19}, \eqref{eq:6.17}, \eqref{eq:6.23}, and \eqref{eq:6.31} gives
\begin{equation}\label{eq:6.32}
\begin{aligned}
&\left|\operatorname{cum}
\bigl(X^{\alpha_i}(g_i):1\leq i\leq2m\bigr)\right|\\
&\quad\leq C_m\left(\prod_iN_L(g_i)\right)Q(w,w)^m\\
&\quad\leq C_m(\log L)^{-cm/2}V_{\beta,L}^m
\prod_iN_L(g_i).
\end{aligned}
\end{equation}

For \(f_i\in\mathcal S(\mathbb R^4;\mathbb R)\), set
\[
g_{i,j}(x)=f_i(x/L)\mathbf1_{A_j}(x),
\qquad
Y_{i,j}=V_{\beta,L}^{-1/2}X^{\alpha_i}(g_{i,j}).
\]
For every \(s>4\),
\[
\|g_{i,j}\|_\infty\leq2^sp_s(f_i)2^{-sj},
\qquad
N_L(g_{i,j})\leq 2^sp_s(f_i)2^{-(s-4)j}.
\]
Consequently \eqref{eq:6.32} proves the layerwise bound
\begin{equation}\label{eq:6.33}
\begin{aligned}
&|\operatorname{cum}(Y_{1,j_1},\ldots,Y_{2m,j_{2m}})|\\
&\quad\leq
C_{m,s}(\log L)^{-cm/2}
2^{-(s-4)\sum_i j_i}\prod_{i=1}^{2m}p_s(f_i).
\end{aligned}
\end{equation}
The sum over all layer indices converges geometrically. More precisely, with \(b_s=2^{-(s-4)}<1\),
\[
\sum_{\max_i j_i\geq J_0}b_s^{\sum_i j_i}
\leq 2m\,b_s^{J_0}(1-b_s)^{-2m}.
\]
Thus the contribution with at least one \(j_i\geq J_0\) is at most
\begin{equation}\label{eq:6.34}
C_{m,s}2^{-(s-4)J_0}(\log L)^{-cm/2}
\prod_i p_s(f_i).
\end{equation}

We verify that the resulting series is the cumulant of the full fields. The real Wick bound \eqref{eq:2.27}, applied after taking absolute values of the weights, yields
\[
\|Y_{i,j}\|_{2m}
\leq ((2m-1)!!)^{1/(2m)}
\|g_{i,j}\|_\infty
\left(\frac{V_{\beta,2^jL}}{V_{\beta,L}}\right)^{1/2}.
\]
The covering estimate in \eqref{eq:2.94} bounds this by
\[
C_{m,s}p_s(f_i)2^{-(s-4)j}.
\]
Hence the truncated sums converge in \(L^{2m}\), uniformly in \(\beta\) and \(L\geq L_0\), with a geometric bound on the norm of the remainder. H\"older's inequality gives convergence of all joint moments of subcollections of the \(2m\) variables. The finite moment-cumulant formula therefore gives convergence of their joint cumulant. This proves \eqref{eq:6.1} and \eqref{eq:6.34} for the full fields. For each fixed \(L\), the cumulants of every finite truncation and its normalizing variance pass to the critical state by \eqref{eq:2.38}. The uniform remainder bounds justify the same passage for the full Schwartz fields.

\subsubsection*{Joint Gaussianity}

The global sign symmetry annihilates every odd joint cumulant. Multilinearity extends \eqref{eq:6.1} to vector tests with the seminorm \(p_s(\boldsymbol f)\) of \eqref{eq:1.6}. Covariances are uniformly bounded by \eqref{eq:2.95}. In the moment-cumulant formula for \(2m\) such tests, every surviving partition outside the pairing sum contains a block of size \(2l\geq4\). The contribution of that block is \(O((\log L)^{-cl/2})\), hence \(O((\log L)^{-c})\) since \(\log L\geq1\), while the remaining factors are bounded uniformly. There are finitely many partitions at fixed order. This proves \eqref{eq:1.12}.

By Lemma~\ref{lem:2.23} the field laws are tight in the strong dual. Along a weakly convergent subsequence, evaluations against any finite collection of Schwartz tests converge jointly in law. Uniform integrability of every fixed product follows from the \(L^{2m}\) estimates above at sufficiently high order. The limiting moments therefore satisfy the Gaussian Wick identities with the limiting covariances. Each real linear combination has the moments of a centered Gaussian, which determine its law by Carleman's condition when its variance is positive and by its second moment when the variance vanishes. The Cram\'er--Wold theorem proves joint Gaussianity. Orthogonal invariance gives identical covariance forms for the two components and zero cross-covariances, so the limiting Gaussian components are independent and identically distributed.

The local \(L^2\) estimate \eqref{eq:2.96} and the normalization \eqref{eq:2.97} of Lemma~\ref{lem:2.23} extend each limiting component to \(\mathbf1_{[-1,1]^4}\) by mean-square approximation and give variance one there. In particular, every subsequential limit is nonzero. This proves the Gaussian assertions of Theorem~\ref{thm:1.3}.

\subsubsection*{The white-noise regime}

For \(0\leq\beta<\beta_c\), put
\[
\nu_\beta(z)=\frac{C_\beta(z)}{\chi(\beta)},
\qquad n_L=2\lfloor L\rfloor+1.
\]
This is a probability measure on displacements, with
\[
\sum_z|z|^2\nu_\beta(z)=8\xi^2,\qquad
\sum_z|z|\nu_\beta(z)\leq\sqrt8\,\xi .
\]
These statements include \(\beta=0\), for which \(\nu_0=\delta_0\) and \(\xi(0)=0\).

The exact overlap fraction of two boxes is
\[
b_L(z)=\frac{|B_L\cap(B_L-z)|}{|B_L|}
=\prod_{i=1}^4(1-|z_i|/n_L)_+ .
\]
Since \(0\leq1-b_L(z)\leq n_L^{-1}\sum_i|z_i|\), the variance identity
\[
V_{\beta,L}=\tfrac12\chi n_L^4\sum_z\nu_\beta(z)b_L(z)
\]
implies
\begin{equation}\label{eq:6.35}
\left|\frac{V_{\beta,L}}{8L^4\chi}-1\right|
\leq K\frac{1+\xi}{L}.
\end{equation}
Here we used \(n_L=2L+O(1)\) and Cauchy--Schwarz for the first displacement moment.

For real Schwartz functions \(f,g\), define
\[
A_L(z)=L^{-4}\sum_{x\in\mathbb Z^4}
f(x/L)g((x+z)/L).
\]
We have
\begin{equation}\label{eq:6.36}
\sup_z|A_L(z)|\leq K_{f,g},\qquad
|A_L(z)-A_L(0)|\leq K_{f,g}|z|/L .
\end{equation}
Indeed, \(L^{-4}\sum_x|f(x/L)|\) is bounded uniformly in \(L\geq1\), by summation over unit lattice shells after rescaling, and the second inequality follows from the mean-value theorem and \(\|\nabla g\|_\infty<\infty\). Moreover,
\begin{equation}\label{eq:6.37}
\left|A_L(0)-\int_{\mathbb R^4}fg\right|\leq K_{f,g}/L.
\end{equation}
To see this, integrate the difference between \((fg)(x/L)\) and \(fg(u)\) on each cube \(x/L+[0,L^{-1})^4\). Its absolute value is bounded by \(2L^{-1}\) times the supremum of \(|\nabla(fg)|\) on the cube. The sum of these suprema multiplied by \(L^{-4}\) is bounded by Schwartz decay.

For an explicit truncation of the displacement average, put
\[
R=\sqrt{L(\xi\vee1)}.
\]
On \(|z|\leq R\), the averaged error in \eqref{eq:6.36} is bounded by \(K_{f,g}\xi/L\) using the first displacement moment. On \(|z|>R\), the uniform bound in \eqref{eq:6.36} and \eqref{eq:2.43} give an error at most
\[
K_{f,g}\xi^2/R^2\leq K_{f,g}(1+\xi)/L.
\]
For \(\xi=0\) this tail is empty. Combining the estimates with \eqref{eq:6.37} yields
\begin{equation}\label{eq:6.38}
\left|\sum_z\nu_\beta(z)A_L(z)-\int_{\mathbb R^4}fg\right|
\leq K_{f,g}\frac{1+\xi}{L}.
\end{equation}

The covariance identity from \eqref{eq:1.1} is
\[
\operatorname{Cov}_\beta
\bigl(\Phi_{\beta,L}^\alpha(f),\Phi_{\beta,L}^\gamma(g)\bigr)
=\delta_{\alpha\gamma}
\frac{\chi L^4}{2V_{\beta,L}}\sum_z\nu_\beta(z)A_L(z).
\]
When \((1+\xi)/L\) is sufficiently small, \eqref{eq:6.35} bounds the normalized variance away from zero and permits inversion with an error of order \((1+\xi)/L\). Equations \eqref{eq:6.35} and \eqref{eq:6.38} therefore give
\begin{equation}\label{eq:6.39}
\left|
\operatorname{Cov}_\beta
\bigl(\Phi_{\beta,L}^\alpha(f),\Phi_{\beta,L}^\gamma(g)\bigr)
-\frac{\delta_{\alpha\gamma}}{16}\int_{\mathbb R^4}fg
\right|
\leq K_{f,g}\frac{1+\xi}{L}.
\end{equation}
For the remaining values of \((1+\xi)/L\), the uniform covariance bound \eqref{eq:2.95} proves the same inequality after increasing \(K_{f,g}\).

Now let \(L_j\to\infty\) and \(\xi(\beta_j)/L_j\to0\) as in the theorem. For a finite collection of vector tests \(\boldsymbol f_1,\ldots,\boldsymbol f_l\) and real numbers \(t_1,\ldots,t_l\), write
\[
Y_j=\sum_{i=1}^lt_i\Phi_{\beta_j,L_j}(\boldsymbol f_i),
\qquad
\sigma_t^2=\frac1{16}\sum_{\alpha=1}^2
\int_{\mathbb R^4}\left(\sum_{i=1}^lt_if_i^\alpha\right)^2 .
\]
By \eqref{eq:6.39}, \(\mathbb E Y_j^2\to\sigma_t^2\). The Wick approximation \eqref{eq:1.12} and sign symmetry give convergence of every moment to the corresponding moment of \(\mathcal N(0,\sigma_t^2)\). For \(\sigma_t>0\), the Gaussian moments satisfy Carleman's condition, since
\[
\bigl((2m-1)!!\,\sigma_t^{2m}\bigr)^{-1/(2m)}
\geq \frac1{\sigma_t\sqrt{2m}}.
\]
The method of moments gives \(Y_j\Rightarrow\mathcal N(0,\sigma_t^2)\). When \(\sigma_t=0\), convergence holds in \(L^2\). Cram\'er--Wold proves full-sequence convergence of all finite-dimensional distributions.

We give the passage to the strong dual explicitly. Take the Hermite--Hilbert scale \(H_{-q'}\hookrightarrow H_{-q''}\hookrightarrow\mathcal S'(\mathbb R^4;\mathbb R^2)_b\) of \eqref{eq:2.98}. The uniform second-moment bound in \(H_{-q'}\), the compactness of the first inclusion, and Markov's inequality give tightness in the separable Hilbert space \(H_{-q''}\). The Hermite coordinate evaluations are continuous there and generate its Borel \(\sigma\)-algebra. Every subsequential weak limit in this space has the same centered Gaussian finite-coordinate laws by the preceding argument. These determine a unique probability measure on \(H_{-q''}\), whose image in the strong dual has covariance \eqref{eq:6.2}. Equivalently, its Hermite coordinates are independent centered Gaussians of variance \(1/16\) in the two orthonormal component bases. The coordinate generation assertion of \eqref{eq:2.98} also gives uniqueness of the image law on the strong dual.

Prokhorov's theorem and uniqueness of all subsequential limits give convergence of the entire sequence in \(H_{-q''}\). The continuous inclusion into the strong dual proves \eqref{eq:6.2} and completes Theorem~\ref{thm:1.3}.

\subsection{Abstract hyperbolic spatial recursion for linear-volume cumulants}\label{sec:6.6}

We formulate the spatial argument independently of the path representation. For real \(R\geq1\), write
\[
Q_R=\{0,\ldots,\lceil R\rceil-1\}^4.
\]
By translation invariance we may also use any translate of this cube. For sets \(E,F\), let \(\operatorname{dist}_\infty(E,F)=\inf_{x\in E,y\in F}\rho(x-y)\).

\begin{theorem}[Abstract hyperbolic spatial recursion for linear-volume cumulants]\label{thm:6.3}
Let \((z_x)_{x\in\mathbb Z^4}\) be a translation-invariant complex random field with finite-dimensional entire transforms
\[
\Psi_\Lambda(x,y)=
\mathbb E\exp\left(i\sum_{v\in\Lambda}
(x_vz_v+y_v\bar z_v)\right).
\]
Suppose the following three hypotheses hold.

\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.4em]
\item For each finite \(\Lambda\), there is a locally uniformly convergent sequence
\begin{equation}\label{eq:6.40}
\begin{aligned}
P_l(x,y)&\longrightarrow\Psi_\Lambda(x,y),\\
P_l(x,y)&=\sum_{|\alpha|=|\gamma|}
(-1)^{|\alpha|}c_{\alpha\gamma}^{(l)}x^\alpha y^\gamma,
\qquad c_{\alpha\gamma}^{(l)}\geq0,
\end{aligned}
\quad
P_l(0,0)=1,
\quad P_l\text{ real stable}.
\end{equation}

\item For parameters \(T\geq1\), \(\chi>0\), \(0<\varepsilon\leq1\), and \(K\geq1\),
\begin{equation}\label{eq:6.41}
D_2(Q_{\lceil T\rceil},Q_{\lceil T\rceil})^{1/2}
\leq K\chi T^4\varepsilon .
\end{equation}

\item For some \(\delta_0>0\), whenever \(R\geq T\), \(E,F\subset B_R\), and \(\operatorname{dist}_\infty(E,F)\geq d>0\),
\begin{equation}\label{eq:6.42}
D_2(E,F)^{1/2}
\leq K\chi T^4(R/d)^2\mathfrak e(R),
\qquad
\mathfrak e(R)=
\begin{cases}
\varepsilon,&T\leq R\leq T^{1+\delta_0},\\
1,&R>T^{1+\delta_0}.
\end{cases}
\end{equation}
\end{enumerate}

Then for every integer \(m\geq2\), with
\[
\omega_m=\frac3m-\frac1{4m^2}>0,
\]
there exists \(C_m<\infty\), depending only on \(m\) and \(K\), such that
\begin{equation}\label{eq:6.43}
\sup_{R\geq T}
\frac{D_m(Q_R,Q_R)^{1/m}}
{\chi T^{4-4/m}R^{4/m}}
\leq C_m\bigl(\varepsilon+T^{-\delta_0\omega_m}\bigr).
\end{equation}
In particular, for every \(R\geq T\),
\begin{equation}\label{eq:6.44}
D_m(Q_R,Q_R)
\leq C_m|Q_R|\chi^mT^{4(m-1)}
\bigl(\varepsilon+T^{-\delta_0\omega_m}\bigr)^m .
\end{equation}

\end{theorem}
\begin{proof}
\emph{Proof strategy.} Partitioning a dyadic cube \(Q_R\) into sixteen subcubes \(Q_i\) of side \(R/2\), we apply the weighted hyperbolic power-sum comparison of Lemma~\ref{lem:6.2} with reweighted base directions \(e_i\) corresponding to \(\widetilde b_i\) to split \(D_m(Q_R,Q_R)^{1/m}\) into three pieces: the self-interaction \(A_m(R/2)\), a boundary slab \(S_i\) of thickness \(w=\lfloor\theta R\rfloor\) controlled via disjoint synchronous translations and the packing bound~\eqref{eq:6.28}, and a separated exterior \(F_i\) reduced to the fourth-order bound~(H3) via the spectral comparison~\eqref{eq:6.22}. Choosing \(\varepsilon_R=(T/R)^{1/(4m^2)}\) and \(\theta=\frac{1}{16}(T/R)^{1/(2m)}\) balances the self-absorption slab factor against the multiplicative error while keeping the additive separated error summable, so that the normalized quantity \(a_m(R)\) satisfies a summable dyadic recursion from the base scale~\eqref{eq:6.54}.

Hypothesis (H1) gives all pure real-stable polynomial comparisons of Sections~\ref{sec:6.2}--\ref{sec:6.4} (excluding the model-specific intersection comparison \eqref{eq:6.24}). In particular, for each finite choice of weights the mixed cumulants are real by convergence of the real logarithmic coefficients, and the two charge arguments can be interchanged by conjugation. The use of these comparisons requires no common polynomial approximation over different finite sets.

Write
\[
A_m(R)=D_m(Q_R,Q_R)^{1/m},
\qquad
a_m(R)=\frac{A_m(R)}{\chi T^{4-4/m}R^{4/m}}.
\]
We first work at even integer side lengths \(R\), so that \(Q_R\) partitions into sixteen cubes \(Q_i\) of side \(R/2\). Set
\begin{equation}\label{eq:6.45}
\varepsilon_R=(T/R)^{1/(4m^2)},
\qquad
\theta=\frac1{16}(T/R)^{1/(2m)},
\qquad
w=\lfloor\theta R\rfloor .
\end{equation}
The argument below applies whenever \(R\geq T\) and \(\theta R\geq1\). Define
\[
\begin{aligned}
N_i&=\{x\in Q_R:\operatorname{dist}_\infty(x,Q_i)\leq w\},\\
S_i&=N_i\setminus Q_i,\qquad
F_i=Q_R\setminus N_i,\\
\widetilde b_i&=\mathbf1_{Q_i}+
\varepsilon_R^{-1}\mathbf1_{Q_R\setminus Q_i}.
\end{aligned}
\]

In the inverse homogenization on \(Q_R\), the base direction for the full second charge weight \(\mathbf1_{Q_R}\) is \(e=(0,\mathbf1_{Q_R})\). Those for \(\widetilde b_i\) are
\[
e_i=(0,\mathbf1_{Q_i}+\varepsilon_R\mathbf1_{Q_R\setminus Q_i}).
\]
They have strictly positive \(\mathscr H\)-value and satisfy
\begin{equation}\label{eq:6.46}
0\leq e_i\leq e,
\qquad
\sum_{i=1}^{16}e_i=(1+15\varepsilon_R)e.
\end{equation}
Apply Lemma~\ref{lem:6.2} to \(X_{\mathbf1_{Q_R}}=\sum_iX_{\mathbf1_{Q_i}}\) with these base directions, and then take the polynomial limit in (H1). We obtain
\[
A_m(R)\leq
(1+15\varepsilon_R)^{1-1/m}
\left(\sum_{i=1}^{16}D_m(Q_i,\widetilde b_i)\right)^{1/m}.
\]
The triangle inequality in the second argument gives
\begin{equation}\label{eq:6.47}
\begin{aligned}
A_m(R)\leq{}&
16^{1/m}(1+15\varepsilon_R)^{1-1/m}\\
&\times\left[
A_m(R/2)+
\varepsilon_R^{-1}\max_i D_m(Q_i,S_i)^{1/m}
+\varepsilon_R^{-1}\max_i D_m(Q_i,F_i)^{1/m}
\right].
\end{aligned}
\end{equation}

\subsubsection*{Boundary slabs}

For each \(Q_i\), the set \(S_i\) is contained in a union of at most four rectangular slabs of thickness \(w\), each adjacent to an internal face of \(Q_i\) and contained in \(Q_R\). Indeed, a point of \(S_i\) lies beyond the coordinate interval of \(Q_i\) in at least one coordinate and by at most \(w\) lattice steps in that coordinate. For an upper bound one may take the full parent intervals in the other three coordinates.

Fix such a slab \(S\), perpendicular to the \(j\)-th coordinate (see Figure~\ref{fig:exploration-slabs}(b)). If \(Q_i\) occupies \([0,R/2)\) in that coordinate, the slab occupies \([R/2,R/2+w)\). Use the simultaneous translations
\[
t_l=lwe_j,\qquad 0\leq l<\left\lfloor\frac{R}{2w}\right\rfloor.
\]
If \(Q_i\) occupies \([R/2,R)\), use \(t_l=-lwe_j\) instead. In either case \(Q_i+t_l\) and \(S+t_l\) remain inside \(Q_R\), and the slabs \(S+t_l\) are pairwise disjoint. Since \(w\leq\theta R\) and \(\theta\leq1/16\), the number of translations is at least \(1/(4\theta)\).

Translation invariance, monotonicity, and \eqref{eq:6.28} therefore imply
\[
\begin{aligned}
\frac1{4\theta}D_m(Q_i,S)
&\leq\sum_lD_m(Q_i+t_l,S+t_l)\\
&\leq\sum_lD_m(Q_R,S+t_l)\\
&\leq C_mD_m\left(Q_R,\sum_l\mathbf1_{S+t_l}\right)\\
&\leq C_mD_m(Q_R,Q_R).
\end{aligned}
\]
Using monotonicity and \eqref{eq:6.27} for the union of slabs yields
\begin{equation}\label{eq:6.48}
D_m(Q_i,S_i)^{1/m}
\leq C_m\theta^{1/m}A_m(R).
\end{equation}
The choice \eqref{eq:6.45} gives the identity
\begin{equation}\label{eq:6.49}
\varepsilon_R^{-1}\theta^{1/m}
=16^{-1/m}(T/R)^{1/(4m^2)}
=16^{-1/m}\varepsilon_R .
\end{equation}

\subsubsection*{Separated sets}

If \(F_i\) is nonempty, then \(\operatorname{dist}_\infty(Q_i,F_i)\geq w+1>\theta R\). Both sets are contained in \(B_R\) after translation. Thus \eqref{eq:6.22} and (H3) give
\begin{equation}\label{eq:6.50}
D_m(Q_i,F_i)^{1/m}
\leq D_2(Q_i,F_i)^{1/2}
\leq K\chi T^4\theta^{-2}\mathfrak e(R).
\end{equation}
For empty \(F_i\) the same conclusion holds trivially.

Substitute \eqref{eq:6.48}--\eqref{eq:6.50} into \eqref{eq:6.47}. Since \(0<\varepsilon_R\leq1\), there exists a constant \(C_m\), depending only on \(m,K\), such that
\begin{equation}\label{eq:6.51}
\begin{aligned}
A_m(R)\leq{}&
16^{1/m}(1+C_m\varepsilon_R)A_m(R/2)
+C_m\varepsilon_RA_m(R)\\
&+C_m\varepsilon_R^{-1}\chi T^4\theta^{-2}\mathfrak e(R).
\end{aligned}
\end{equation}
Choose once and for all
\begin{equation}\label{eq:6.52}
K_m\geq\max\{64,(2C_m)^{4m^2}\}.
\end{equation}
For \(R\geq K_mT\) we have \(C_m\varepsilon_R\leq1/2\). Moreover, for every \(T\geq1\) and \(m\geq2\),
\[
\theta R
=\frac{T}{16}(R/T)^{1-1/(2m)}
\geq\frac{K_m^{3/4}}{16}
\geq\sqrt2>1.
\]
In particular \(w\geq1\), uniformly down to \(T=1\).

Absorb the middle term of \eqref{eq:6.51}, use
\((1-C_m\varepsilon_R)^{-1}\leq1+2C_m\varepsilon_R\), and divide by \(\chi T^{4-4/m}R^{4/m}\). The leading factor cancels by \(16^{1/m}(R/2)^{4/m}=R^{4/m}\). The additive factor is determined by
\[
(T/R)^{4/m}\varepsilon_R^{-1}\theta^{-2}
=16^2(T/R)^{4/m-1/m-1/(4m^2)}.
\]
We obtain, for every even integer \(R\geq K_mT\),
\begin{equation}\label{eq:6.53}
a_m(R)\leq
\left[1+C_m'(T/R)^{1/(4m^2)}\right]a_m(R/2)
+C_m'\mathfrak e(R)(T/R)^{\omega_m}.
\end{equation}

\subsubsection*{Initial scale and iteration}

Choose an integer \(R_0\in[K_mT,2K_mT]\), and put \(R_k=2^kR_0\). For \(T\leq R\leq2K_mT\), the cube \(Q_R\) is covered by at most \((2K_m+2)^4\) translates of \(Q_{\lceil T\rceil}\). To use (H2) for the resulting two arguments, we need a bound on their mixed evaluations. We obtain it directly at the level of the fourth-order mixed charge cumulant \(D_2\) by subdividing \(Q_R\) into smaller cells and applying (H2) and (H3), as follows.

Write \(n=\lceil T\rceil\). For \(n\geq4\), partition each complete coordinate interval \(\{0,\ldots,\lceil R\rceil-1\}\) of \(Q_R\) directly into consecutive intervals of length \(h=\lfloor n/4\rfloor\), with at most one shorter terminal interval at the upper end of the coordinate axis. Since \(h\geq n/7\) and \(R\leq2K_mT\), the resulting grid partitions \(Q_R\) into at most \(K_m'\) rectangular cells. Two cells whose interval indices differ by at most one in every coordinate have total coordinate span at most \(2h\leq n\) along each axis, so they fit together inside a translate of \(Q_n\); for these pairs, monotonicity and (H2) bound the mixed square root by \(K\chi T^4\varepsilon\). Any other pair of cells differs by at least two in some coordinate index and is therefore separated by at least one full interval of length \(h\), giving \(\operatorname{dist}_\infty\geq h\geq T/7\). For these pairs use (H3) at radius \(2K_mT+1\), or at radius \(T\) whenever the two cells can be translated together into \(B_T\).

To retain the initial gain uniformly, distinguish whether \(T^{\delta_0}\geq 2K_m+1\). In that case (H3) at radius \(2K_mT+1\) gives \(C_m\chi T^4\varepsilon\) for all the separated pairs. If \(T^{\delta_0}<2K_m+1\), its bound is \(C_m\chi T^4\), and
\[
1\leq(2K_m+1)^{\omega_m}T^{-\delta_0\omega_m}.
\]
For \(n<4\), partition into singleton cells. Equal cells are covered by (H2), and distinct cells have distance at least \(1\geq T/3\), so the same case distinction applies. The number of cells remains bounded in terms of \(K_m\) alone.

The triangle inequality \eqref{eq:6.27} in both arguments for \(m=2\), followed by \eqref{eq:6.22}, now gives
\begin{equation}\label{eq:6.54}
\sup_{T\leq R\leq2K_mT}a_m(R)
\leq C_m''\bigl(\varepsilon+T^{-\delta_0\omega_m}\bigr).
\end{equation}
All constants here are independent of \(\delta_0,T,\chi,\varepsilon\).

For \(k\geq1\) the recursion \eqref{eq:6.53} applies at \(R_k\). Its multiplicative factors have bounded product, since
\[
\prod_{k\geq1}
\left(1+C_m'2^{-k/(4m^2)}\right)
\leq\exp\left(C_m'\sum_{k\geq1}2^{-k/(4m^2)}\right)<\infty .
\]
The additive terms at scales \(R_k\leq T^{1+\delta_0}\) have sum at most
\[
C_m'\varepsilon\sum_{k\geq1}2^{-k\omega_m}
\leq C_m''\varepsilon .
\]
For the remaining scales the first term is at most \(C_m'T^{-\delta_0\omega_m}\), and the successive terms decrease geometrically with ratio \(2^{-\omega_m}\). Their sum is at most \(C_m''T^{-\delta_0\omega_m}\). Iteration from \eqref{eq:6.54} proves the estimate in \eqref{eq:6.43} along \((R_k)\).

For arbitrary \(R\geq R_0\), the first \(R_k\geq R\) satisfies \(R_k<2R\). Monotone embedding of \(Q_R\) in \(Q_{R_k}\) costs at most \(2^{4/m}\) in the normalized bound. The smaller radii are covered by \eqref{eq:6.54}. This proves \eqref{eq:6.43}. Raising it to the \(m\)-th power and using \(R^4\leq|Q_R|\) gives \eqref{eq:6.44}.
\end{proof}
\medskip
The role of charge balance and the initial-scale hypothesis~(H2) in Theorem~\ref{thm:6.3} is examined in detail in Appendix~\ref{app:D} (Remark~\ref{rem:6.4}), which constructs both a two-spin Ising counterexample showing that scalar Lee--Yang stability alone does not yield separated-weight power-sum monotonicity and an exterior-algebra determinantal probability field proving the sharpness of the separated-input rate in the absence of~(H2).

\subsection{Fourth-order estimate for separated endpoint sets}\label{sec:6.7}

\begin{proposition}[Fourth-order estimate for separated endpoint sets]\label{prop:6.5}
For the four-dimensional XY and two-component quartic models, let \(T=\xi(\beta)\), \(N=\log T\), and suppose \(T\) is sufficiently large, with a threshold depending only on the fixed single-site law. For \(R\geq T\), \(E,F\subset B_R\), and \(\operatorname{dist}_\infty(E,F)\geq d>0\),
\begin{equation}\label{eq:6.57}
D_2(E,F)^{1/2}
\leq K\chi T^4(R/d)^2
\begin{cases}
N^{-c/2},&T\leq R\leq T^{1+1/128},\\
1,&R>T^{1+1/128}.
\end{cases}
\end{equation}

\end{proposition}
\begin{proof}
\emph{Proof strategy.} Bounding \(D_2(E,F)\) by the independent-path intersection mass \(\mathcal I(\mathbf1_E,\mathbf1_F)\) via~\eqref{eq:6.24} and decomposing that mass by the first-intersection vertex \(v\in\mathbb Z^4\) via Proposition~\ref{prop:2.18} and Lemma~\ref{lem:2.17}, the second-moment tail~\eqref{eq:2.43} directly yields the baseline bound for \(R>T^{1+1/128}\) and whenever \(\chi/T^2\le N^{-c/2}\). In the remaining regime \(T\le R\le T^{1+1/128}\) with \(\chi/T^2>N^{-c/2}\), we split at \(U=T^{1+1/64}\): vertices with \(|v|>U\) contribute a power-law tail, while for each non-negligible \(|v|\le U\) we truncate the endpoint laws to the weakly regular far set \(\Gamma_*\), localize the charged response via Proposition~\ref{prop:4.1}, and invoke the retained-endpoint survival recursion~\eqref{eq:5.67}--\eqref{eq:5.69} to bound \(P_{v,\mathbf1_E}\le KN^{-c}\).

Empty endpoint sets are immediate. We assume both sets are nonempty, so \(d\leq2R\). Write \(H_E,H_F,\mathcal M_v(E,F),S_v(E,F)\) for the quantities of \eqref{eq:2.34} with the corresponding indicator weights. In particular,
\[
H_E(v)=\sum_{x\in E}C(x-v),\qquad
H_F(v)=\sum_{y\in F}C(y-v).
\]
Both are at most \(\chi\). At least one endpoint set has maximum-norm distance at least \(d/2\) from \(v\). The second-moment tail estimate \eqref{eq:2.43}, with a harmless reduction of the cutoff to include boundary sites, gives
\begin{equation}\label{eq:6.58}
\min(H_E(v),H_F(v))
\leq K\chi\min(1,T^2/d^2).
\end{equation}
For \(\rho(v)>4R\), every endpoint is at Euclidean distance at least \(3\rho(v)/4\) from \(v\), whence
\begin{equation}\label{eq:6.59}
H_E(v)+H_F(v)\leq K\chi T^2\rho(v)^{-2}.
\end{equation}
Using Proposition~\ref{prop:2.18} and Lemma~\ref{lem:2.17} through \eqref{eq:2.71} and \eqref{eq:2.63}, we obtain
\begin{equation}\label{eq:6.60}
\begin{aligned}
D_2(E,F)
&\leq\mathcal I(\mathbf1_E,\mathbf1_F)
\leq K\sum_vH_E(v)^2H_F(v)^2\\
&\leq K\chi^4\left[
R^4\min(1,T^4/d^4)+T^8R^{-4}\right]\\
&\leq K\chi^4T^4(R/d)^4.
\end{aligned}
\end{equation}
Indeed, the exterior sum uses \(\sum_{\rho(v)>4R}\rho(v)^{-8}\leq KR^{-4}\), and the last inequality follows from \(R\geq T\) and \(d\leq2R\).

By \eqref{eq:2.43},
\[
\chi-\chi_{4T}
\leq\sum_{|x|>4T}C(x)\leq\tfrac12\chi .
\]
Thus \(\chi_{4T}\geq\chi/2\), and \eqref{eq:2.44} gives \(\chi\leq KT^2\). The second case of \eqref{eq:6.57} follows from \eqref{eq:6.60}. The first case also follows whenever
\begin{equation}\label{eq:6.61}
\chi/T^2\leq N^{-c/2}.
\end{equation}
We henceforth assume the complementary inequality and \(T\leq R\leq T^{1+1/128}\).

For \(1\leq r\leq T\), \eqref{eq:2.48} gives
\begin{equation}\label{eq:6.62}
\frac{\chi_r}{r^2}
\geq k\frac{\chi_{4T}}{(4T)^2}
\geq kN^{-c/2}.
\end{equation}
This is the susceptibility input \eqref{eq:5.6} with \(\eta=c\).

\subsubsection*{First intersections and the charged response}

Write \(\mathcal I_v(E,F)=\mathcal I_v(\mathbf1_E,\mathbf1_F)\). By Lemmas~\ref{lem:2.8} and \ref{lem:2.17}, equations \eqref{eq:2.35} and \eqref{eq:2.63} give
\begin{equation}\label{eq:6.63}
\begin{aligned}
\mathcal I_v(E,F)&\leq \mathcal M_v(E,F)^2,\\
\mathcal I_v(E,F)&\leq K H_E(v)^2H_F(v)^2P_{v,\mathbf1_E},\\
\mathcal M_v(E,F)^2&\leq K H_E(v)H_F(v)S_v(E,F).
\end{aligned}
\end{equation}
The endpoint law defining \(P_{v,\mathbf1_E}\) in \eqref{eq:2.62} becomes proportional to \(\mathbf1_{E-v}(x)C(x)\) after translation by \(-v\).

If
\begin{equation}\label{eq:6.64}
\mathcal M_v(E,F)^2
\leq N^{-c}H_E(v)^2H_F(v)^2,
\end{equation}
the first inequality in \eqref{eq:6.63} already gives the desired gain. Otherwise the third gives
\begin{equation}\label{eq:6.65}
\frac{S_v(E,F)}{H_E(v)H_F(v)}\geq kN^{-c}.
\end{equation}
All ratios below are used only for positive masses. A zero mass gives zero intersection contribution.

\subsubsection*{Uniform truncation of the endpoint laws}

Set
\[
\gamma=\frac1{64},\qquad \rho_*=\frac18,\qquad U=T^{1+\gamma}.
\]
For \(|v|\leq U\), every endpoint displacement has Euclidean length at most \(U+2R\leq KU\). Retain only the displacements in
\[
\Gamma_*=\{x:|x|\geq T^{1/2},\
C(x)\geq4\langle x\rangle^{-2-\rho_*}\}.
\]
For either endpoint set the removed unnormalized mass is at most
\begin{equation}\label{eq:6.66}
KT+KU^{2-\rho_*}.
\end{equation}
For the first term use \eqref{eq:2.44} at radius \(T^{1/2}\). For the second, the number of lattice points in a Euclidean shell \(l\leq|x|<l+1\) is at most \(K(l+1)^3\), by covering the points by unit cubes and enlarging the shell by a fixed width. Consequently
\[
\sum_{|x|\leq KU}\langle x\rangle^{-2-\rho_*}
\leq K\sum_{l=0}^{\lceil KU\rceil}(l+1)^{1-\rho_*}
\leq KU^{2-\rho_*},
\]
which proves the claimed weak-regularity deletion bound.

For each \(v\) define reference upper bounds \(H_E^*(v),H_F^*(v)\) as follows. If \(\rho(v)\leq4R\), give the endpoint set of greater distance from \(v\) the bound \(K\chi\min(1,T^2/d^2)\) and the other the bound \(K\chi\). If \(\rho(v)>4R\), give both the bound \(K\chi T^2\rho(v)^{-2}\). The constants can be fixed so that \eqref{eq:6.58} and \eqref{eq:6.59} ensure \(H_E\leq H_E^*\), \(H_F\leq H_F^*\) everywhere. The summation in \eqref{eq:6.60} gives
\begin{equation}\label{eq:6.67}
\sum_vH_E^*(v)^2H_F^*(v)^2
\leq K\chi^4T^4(R/d)^4.
\end{equation}

If either actual mass is less than \(N^{-c}\) times its reference bound, the second inequality in \eqref{eq:6.63}, with \(P_{v,\mathbf1_E}\leq1\), gives
\begin{equation}\label{eq:6.68}
\mathcal I_v(E,F)
\leq KN^{-2c}H_E^*(v)^2H_F^*(v)^2 .
\end{equation}
At every remaining \(v\) with \(|v|\leq U\), both actual masses have the lower bound
\begin{equation}\label{eq:6.69}
kN^{-3c/2}T^{2-2\gamma}.
\end{equation}
Indeed, \(\chi\geq T^2N^{-c/2}\), and \(d\leq2T^{1+1/128}\) ensures that \(\min(1,T^2/d^2)\geq kT^{-2\gamma}\). For the exterior reference bounds, \(\rho(v)\leq U\) gives the same lower factor \(T^{-2\gamma}\).

The difference of powers in \eqref{eq:6.69} and the second term of \eqref{eq:6.66} is
\[
2-2\gamma-(1+\gamma)(2-\rho_*)
=\frac{33}{512}>0 .
\]
The first term in \eqref{eq:6.66} has a still smaller power of \(T\). The fraction removed from either endpoint law is therefore bounded by
\begin{equation}\label{eq:6.70}
KN^{3c/2}T^{-33/512}=O_A(N^{-A})
\qquad\text{for every fixed }A>0 .
\end{equation}
This bound is uniform over the remaining vertices and both sets.

\subsubsection*{Localization and survival}

Consider such a vertex for which \eqref{eq:6.65} holds. Translate it to the origin and define the probability measures
\[
\pi_E(x)=\frac{\mathbf1_{E-v}(x)C(x)}{H_E(v)},
\qquad
\pi_F(y)=\frac{\mathbf1_{F-v}(y)C(y)}{H_F(v)}.
\]
Denote their respective conditional laws on \(\Gamma_*\) by \(\pi_E^*,\pi_F^*\). These are well defined by \eqref{eq:6.70}. With \(b_0(x,y)=F_0(x,y)/(2C(x)C(y))\), the charged Wick bound and \eqref{eq:2.26} give \(0\leq b_0\leq1\) and
\[
\sum_{x,y}\pi_E(x)\pi_F(y)b_0(x,y)
=\frac{S_v(E,F)}{2H_E(v)H_F(v)}.
\]
Conditioning the two laws changes the expectation of this \([0,1]\)-valued function by at most the sum of the two removed fractions. Thus \eqref{eq:6.65} and \eqref{eq:6.70} imply
\begin{equation}\label{eq:6.71}
\sum_{x,y}\pi_E^*(x)\pi_F^*(y)b_0(x,y)
\geq kN^{-c}.
\end{equation}

Fix any retained reference endpoint \(y_*\) and put \(g(z)=b_0(z,y_*)\). We use the parameters of Section~\ref{sec:5}, including \(\delta=1/50\) and the susceptibility loss \(\sigma=c/2\). For every regular \(z\) in the range of \eqref{eq:5.22}, all the retained endpoints satisfy the separation required for Proposition~\ref{prop:4.1}. Indeed, their lengths are at least \(T^{1/2}\), whereas \(|z|^{3000}\leq e^{3000N^{3/4}}<T^{1/2}\) for sufficiently large \(N\). They also satisfy the weak-regularity condition \eqref{eq:5.54}. The susceptibility hypothesis follows from \eqref{eq:6.62}.

Using the weak-regular localization estimate \eqref{eq:4.3} (which combines \eqref{eq:2.26} with two applications of \eqref{eq:4.2}), we have uniformly for these endpoints
\[
b_0(x,y)\leq b_0(x,z)+b_0(z,y)
\leq2g(z)+KN^{-c_1},
\]
where the Section~\ref{sec:5} parameters give \(c_1=1/100>c\). Average this inequality against \(\pi_E^*\otimes\pi_F^*\) and apply \eqref{eq:6.71}. It follows that
\begin{equation}\label{eq:6.72}
g(z)\geq kN^{-c}
\quad\text{throughout the regular range of~\eqref{eq:5.22}}.
\end{equation}
In particular, \(g(z)\geq kN^{-7\eta}\) with \(\eta=c\).

The hypotheses \eqref{eq:5.6}, \eqref{eq:5.22}, and \eqref{eq:5.54} of the retained-endpoint survival recursion \eqref{eq:5.67} have now been verified. Apply \eqref{eq:5.69} to the law \(\pi_E^*\). Its support is at distance at least \(T^{1/2}\), so the first exits used in the recursion occur automatically. We obtain avoidance probability at most \(KN^{-1/256000}\). Restoring the original law \(\pi_E\) for the two independent paths changes the probability by at most twice its removed fraction. Thus
\begin{equation}\label{eq:6.73}
P_{v,\mathbf1_E}\leq
KN^{-1/256000}+O_A(N^{-A})\leq KN^{-c}.
\end{equation}
The second inequality in \eqref{eq:6.63} supplies the desired gain.

Combining \eqref{eq:6.64}, \eqref{eq:6.68}, and \eqref{eq:6.73}, we have proved
\[
\mathcal I_v(E,F)\leq
KN^{-c}H_E^*(v)^2H_F^*(v)^2
\qquad(|v|\leq U).
\]
For \(|v|>U\), the norm comparison gives
\[
\rho(v)\geq |v|/2>U/2>4R
\]
for sufficiently large \(T\), since \(U/R\geq T^{1/128}\). The exterior bound \eqref{eq:6.59} and \eqref{eq:6.63} therefore yield
\[
\begin{aligned}
\sum_{|v|>U}\mathcal I_v(E,F)
&\leq K\chi^4T^8
\sum_{\rho(v)>U/2}\rho(v)^{-8}\\
&\leq K\chi^4T^8U^{-4}
=K\chi^4T^4T^{-4\gamma}\\
&\leq KN^{-c}\chi^4T^4(R/d)^4 ,
\end{aligned}
\]
using \(d\leq2R\). Summation over \(|v|\leq U\) by \eqref{eq:6.67}, followed by \eqref{eq:6.24} and \(\chi\leq KT^2\), now gives
\[
D_2(E,F)\leq KN^{-c}\chi^4T^4(R/d)^4
\leq KN^{-c}\chi^2T^8(R/d)^4.
\]
Taking square roots proves the first case of \eqref{eq:6.57} and completes the proof.
\end{proof}

\subsection{Completion of Theorems~\ref{thm:1.4} and \ref{thm:6.1}}\label{sec:6.8}

We first consider \(\xi\geq\xi_0\), where \(\xi_0>1\) is chosen large enough for Proposition~\ref{prop:6.5}, Theorem~\ref{thm:5.1} at every radius at least \(\xi_0\), and \(\log\xi_0\geq1\). These requirements depend only on the fixed single-site law. Set
\[
T=\xi,\qquad
\varepsilon=(\log T)^{-c/2},\qquad
\delta_0=\frac1{128}.
\]
Hypothesis (H1) of Theorem~\ref{thm:6.3} follows from Section~\ref{sec:6.1}. For (H2), embed \(Q_{\lceil T\rceil}\) in \(B_{\lceil T\rceil}\) and use \eqref{eq:6.23} and \eqref{eq:5.2}. We obtain
\[
\begin{aligned}
D_2(Q_{\lceil T\rceil},Q_{\lceil T\rceil})^{1/2}
&\leq D_2(B_{\lceil T\rceil},B_{\lceil T\rceil})^{1/2}\\
&\leq K(\log T)^{-c/2}V_{\beta,\lceil T\rceil}\\
&\leq K\chi T^4(\log T)^{-c/2}.
\end{aligned}
\]
The last inequality follows from \(V_{\beta,L}\leq|B_L|\chi/2\). Hypothesis (H3) is exactly \eqref{eq:6.57}.

Theorem~\ref{thm:6.3} now gives
\[
\sup_{R\geq T}
\frac{D_m(Q_R,Q_R)^{1/m}}
{\chi T^{4-4/m}R^{4/m}}
\leq C_m\left((\log T)^{-c/2}+T^{-\omega_m/128}\right).
\]
For each \(m\geq2\), define
\[
B_m=\sup_{T\geq\xi_0}T^{-\omega_m/128}(\log T)^{c/2}.
\]
Maximizing \(u^{c/2}e^{-\omega_mu/128}\) over \(u>0\) shows that
\[
B_m\leq\left(\frac{64c}{e\omega_m}\right)^{c/2}<\infty .
\]
Hence the power-law remainder is absorbed into the \(m\)-dependent constant \(C_m'''=C_m(1+B_m)\), with no change to \(\xi_0\). Raising the resulting bound to the \(m\)-th power yields
\begin{equation}\label{eq:6.74}
D_m(Q_R,Q_R)
\leq C_m|Q_R|\chi^m\xi^{4(m-1)}
(\log\xi)^{-cm/2},
\qquad R\geq\xi\geq\xi_0 .
\end{equation}

For the complementary range put \(T_*=1\vee\xi\). By \eqref{eq:2.43} at radius \(4T_*\) and \eqref{eq:2.44}, we have \(\chi\leq KT_*^2\). The derivation of \eqref{eq:6.60} uses only the second-moment tail bound and the first-intersection estimate. It therefore applies with \(T_*\) in place of \(T\), giving
\[
D_2(E,F)^{1/2}
\leq K\chi^2T_*^2(R/d)^2
\leq K\chi T_*^4(R/d)^2,\qquad R\geq T_* .
\]
This is (H3) with \(\varepsilon=1\).

For (H2), Newman's sign inequality \eqref{eq:6.17} (or the real Wick bound \eqref{eq:2.27}) together with \(\mathbb E X(w)^4\geq0\) gives, for any nonnegative weight \(w\),
\[
0\leq-\kappa_4(X(w))
=3\operatorname{Var}(X(w))^2-\mathbb E X(w)^4
\leq3\operatorname{Var}(X(w))^2 .
\]
In particular, \eqref{eq:6.23} and the susceptibility bound on the variance give
\[
D_2(Q_{\lceil T_*\rceil},Q_{\lceil T_*\rceil})^{1/2}
\leq K\chi T_*^4.
\]
Thus all three hypotheses hold with \(T_*\) and \(\varepsilon=1\). The choice \eqref{eq:6.52} guarantees \(\theta R\geq\sqrt2>1\) at every recursive scale \(R\geq K_mT_*\), including bounded \(T_*\geq1\). Equation \eqref{eq:6.44} gives
\begin{equation}\label{eq:6.75}
D_m(Q_R,Q_R)
\leq C_m|Q_R|\chi^mT_*^{4(m-1)},
\qquad R\geq T_* .
\end{equation}
In particular, this estimate is uniform for \(0<\xi<\xi_0\).

Fix \(0<\beta<\beta_c\). Lemma~\ref{lem:2.22}, equations \eqref{eq:2.92}--\eqref{eq:2.93}, gives absolute summability of the anchored cumulant kernel and the volume-density identity
\[
\lim_{R\to\infty}
\frac{\kappa_{2m}(X(\mathbf1_{Q_R}))}{|Q_R|}
=\sum_{x_2,\ldots,x_{2m}\in\mathbb Z^4}
U_{2m}^{1\ldots1}(0,x_2,\ldots,x_{2m}).
\]
Combining this identity with \eqref{eq:6.23} gives
\begin{equation}\label{eq:6.76}
g_{2m}^{\mathrm{conn}}(\beta)=
\frac{(2m)!}{m2^{2m}\chi^m\xi^{4(m-1)}}
\lim_{R\to\infty}\frac{D_m(Q_R,Q_R)}{|Q_R|}.
\end{equation}
The right-hand side is nonnegative. Estimate \eqref{eq:6.74} proves \eqref{eq:6.3} with the same \(\xi_0\) for all \(m\). Estimate \eqref{eq:6.75} gives on the complementary interval
\[
g_{2m}^{\mathrm{conn}}(\beta)
\leq C_m\frac{T_*^{4(m-1)}}{\xi^{4(m-1)}}
=C_m\bigl(1\vee\xi^{-4(m-1)}\bigr).
\]
Here \(\log(2+\xi)\) is bounded above and below by positive constants for \(0<\xi<\xi_0\), while \(\log(2+\xi)\asymp\log\xi\) for \(\xi\geq\xi_0\). Enlarging \(C_m\) accordingly proves \eqref{eq:6.4}. This completes Theorems~\ref{thm:1.4} and \ref{thm:6.1}.\hfill\(\square\)

\appendix
\section{Curie--Weiss block approximation, uniform integrability, radial association, and thermodynamic limits}\label{app:A}

\subsection{Interacting Curie--Weiss blocks and exponential integrability}\label{sec:appA.1}

\begin{lemma}[Interacting Curie--Weiss blocks, distinguished spins, and exponential integrability]\label{lem:2.2}
Fix a finite graph, \(\lambda>0\), real quadratic coefficients \(a_x\), and finite nonnegative couplings \(\beta_{xy}\). At each vertex introduce \(M\) unit complex spins \(\zeta_{x,i}\) with product Haar reference measure. Put
\begin{equation}\label{eq:2.5}
\begin{gathered}
c_\lambda=(4\lambda)^{-1/4},
\qquad h_M=c_\lambda M^{-3/4},
\qquad S_x=\sum_{i=1}^M\zeta_{x,i},
\qquad Z_x^{(M)}=h_MS_x,\\
A_M=I+M^{-1/2}B,\qquad
B_{xx}=-a_xc_\lambda^2,\qquad
B_{xy}=\tfrac12\beta_{xy}c_\lambda^2\quad(x\ne y),\\
d\mathbb P_{M,a,\beta}
=\frac{1}{\mathcal B_M(a,\beta)}
 \exp\left\{M^{-1}\sum_{x,y}(A_M)_{xy}S_x\cdot S_y\right\}
 \prod_{x,i}\frac{d\theta_{x,i}}{2\pi},
\qquad \zeta_{x,i}=e^{i\theta_{x,i}} .
\end{gathered}
\end{equation}
Here \(a,\beta\) in the subscripts denote the arrays of coefficients and couplings. For sufficiently large \(M\) this is a ferromagnetic XY model.

The block variables converge in law and in every joint polynomial moment to the quartic model \eqref{eq:2.1}. For every fixed vertex \(v\) and every polynomial \(P\) in the block variables and their conjugates,
\begin{equation}\label{eq:2.6}
\begin{aligned}
c_\lambda M^{1/4}
\mathbb E_{M,a,\beta}
 \left[P(Z^{(M)})\bar\zeta_{v,1}\right]
&\longrightarrow
\langle P(z)\bar z_v\rangle,\\
2c_\lambda^2M^{1/2}
\mathbb E_{M,a,\beta}
 \left[P(Z^{(M)})\bar\zeta_{v,1}^{\,2}\right]
&\longrightarrow
\langle P(z)\bar z_v^{\,2}\rangle .
\end{aligned}
\end{equation}
Moreover, for every compact parameter set \(\mathcal K\) and every \(p>0\),
\begin{equation}\label{eq:2.7}
\sup_{(a,\beta)\in\mathcal K}\sup_{M\geq1}
\mathbb E_{M,a,\beta}
 \exp\left(p\sum_{x\in\Lambda}|Z_x^{(M)}|^2\right)
<\infty .
\end{equation}

\end{lemma}
\begin{proof}
The diagonal entries of \(A_M\) are eventually positive, and \(A_M\) is eventually positive definite, uniformly on compact parameter sets. Distinct microscopic spins in block \(x\) have coupling \(2(A_M)_{xx}/M\), while spins in distinct blocks \(x,y\) have coupling \(\beta_{xy}c_\lambda^2M^{-3/2}\). The remaining diagonal terms are constant.

For \(j\geq0\), put
\[
I_j(r)=\int_0^{2\pi}
e^{r\cos\theta}\cos(j\theta)\frac{d\theta}{2\pi}
=\sum_{\ell\geq0}
\frac{(r/2)^{2\ell+j}}{\ell!(\ell+j)!}.
\]
Let \(n=|\Lambda|\) and \(b_M=c_\lambda M^{1/4}\). Gaussian integration in two real coordinates per vertex gives
\[
e^{M^{-1}S^TA_MS}
=\left(\frac{M}{4\pi}\right)^n(\det A_M)^{-1}
 \int_{\mathbb R^{2n}}
 e^{-Mh^TA_M^{-1}h/4+\sum_xh_x\cdot S_x}\,d^{2n}h,
\]
where the matrix acts on the vertex index in each coordinate. With \(h_x=2w_x/b_M\), integration of the microscopic spins therefore yields
\begin{equation}\label{eq:2.8}
\begin{aligned}
\mathcal B_M(a,\beta)
&=\left(\frac{\sqrt M}{\pi c_\lambda^2}\right)^n
  (\det A_M)^{-1}
  \int_{\mathbb R^{2n}}e^{Q_M(w)}\,d^{2n}w,\\
Q_M(w)
&=-\frac M4h^TA_M^{-1}h
     +M\sum_x\log I_0(|h_x|),\\
Q_M(w)&\longrightarrow
Q(w)=-\lambda\sum_x|w_x|^4
-\sum_xa_x|w_x|^2
+\sum_{\{x,y\}}\beta_{xy}w_x\cdot w_y .
\end{aligned}
\end{equation}
The convergence is locally uniform in \(w\) and uniform on compact parameter sets. Indeed,
\[
\log I_0(r)=\frac{r^2}{4}-\frac{r^4}{64}+O(r^6),
\qquad
A_M^{-1}=I-M^{-1/2}B+O_\Lambda(M^{-1}).
\]
The quartic coefficient in the limit is \(1/(4c_\lambda^4)=\lambda\).

The defining series gives \(I_0(r)<e^{r^2/4}\) for \(r>0\). Together with \(I_0(r)\leq e^r\) and the expansion at zero, this implies
\[
\frac{r^2}{4}-\log I_0(r)\geq k\min(r^4,r^2)
\qquad(r\geq0).
\]
The matrix expansion consequently gives, uniformly on a fixed compact parameter set,
\[
Q_M(w)\leq
K_\Lambda\sum_x|w_x|^2
-k_\lambda\sum_x
\min\{|w_x|^4,\sqrt M\,|w_x|^2\}.
\]
Once \(\sqrt M\,k_\lambda\geq K_\Lambda+1\), the right-hand side is at most \(K'_\Lambda-\sum_x|w_x|^2\), after increasing \(K'_\Lambda\) to bound the quartic branch. In particular all polynomially weighted auxiliary integrals converge.

For the exponential moments let \(T_M=\sum_x|Z_x^{(M)}|^2\). The diagonal term in \eqref{eq:2.5} gives the exact identity
\[
\mathbb E_{M,a,\beta}e^{pT_M}
=\frac{\mathcal B_M(a-p\mathbf1,\beta)}
       {\mathcal B_M(a,\beta)} .
\]
Apply \eqref{eq:2.8} on the union of \(\mathcal K\) and its translate by \((-p\mathbf1,0)\). For \(M\geq M_0(\Lambda,p)\), with \(\lambda,\mathcal K\) fixed, both matrices are positive definite, their determinants are bounded above and away from zero, and the preceding integrable domination holds for both integrals. The numerator integral is uniformly bounded. Local uniform convergence on the unit ball bounds the denominator integral away from zero. The common factor \((\sqrt M/(\pi c_\lambda^2))^n\) cancels. For the remaining finitely many \(M\), the deterministic bound \(T_M\leq nc_\lambda^2\sqrt M\) suffices. This proves \eqref{eq:2.7}.

Conditionally on \(w\), the microscopic spins are independent, with densities \(e^{h_x\cdot\zeta}/I_0(|h_x|)\) relative to Haar measure. Their conditional means give
\[
\mathbb E_{M,a,\beta}[Z_x^{(M)}\mid w]
=b_Me^{i\arg w_x}
 \frac{I_1(2|w_x|/b_M)}{I_0(2|w_x|/b_M)}
\longrightarrow w_x .
\]
The value at \(w_x=0\) is interpreted by continuity. The conditional variance is at most \(Mh_M^2=c_\lambda^2M^{-1/2}\). The series for \(I_j\) gives
\[
\frac{I_j(r)}{I_0(r)}\leq\frac{(r/2)^j}{j!},
\]
so the conditional mean above has modulus at most \(|w_x|\). Dominated convergence in the auxiliary marginal now gives \(Z^{(M)}-w\to0\) in mean square under the joint law. The convergence of the auxiliary marginal and \eqref{eq:2.7} prove convergence in law and in all polynomial moments of the block variables.

For \(j=1,2\), the conditional distinguished-spin expectation satisfies
\[
\begin{aligned}
j!b_M^j\mathbb E_{M,a,\beta}[\bar\zeta_{v,1}^{\,j}\mid w]
&=j!b_M^je^{-ij\arg w_v}
 \frac{I_j(2|w_v|/b_M)}{I_0(2|w_v|/b_M)}
 \longrightarrow \bar w_v^{\,j},\\
\left|j!b_M^j
 \mathbb E_{M,a,\beta}[\bar\zeta_{v,1}^{\,j}\mid w]\right|
&\leq |w_v|^j.
\end{aligned}
\]
Remove the summand \(h_M\zeta_{v,1}\) from \(Z_v^{(M)}\) in \(P\), and denote the resulting vector by \(Z^{(M,-)}\). The scaled expectation changes by at most
\[
K_P b_M^jh_M\,
\mathbb E_{M,a,\beta}
 (1+|Z^{(M)}|^{\deg P}),
\]
which tends to zero by \eqref{eq:2.7}. Conditionally on \(w\), the modified polynomial is independent of the distinguished spin. Moreover \(Z^{(M,-)}-w\to0\) in probability, with uniformly bounded moments of every order for both variables. H\"older's inequality therefore permits replacement of \(P(Z^{(M,-)})\) by \(P(w)\) against the conditional expectation bounded by \(|w_v|^j\). The auxiliary domination proves \eqref{eq:2.6}.
\end{proof}

\subsection{Uniform moments and radial association}\label{sec:2.3}

\begin{lemma}[Uniform local integrability]\label{lem:2.3}
Suppose the degree is at most \(\Delta\), \(0\leq\beta_{xy}\leq\beta_*\), and the quartic coefficients satisfy \(a_x\geq a\). There is a finite \(D=D(\lambda,a,\Delta,\beta_*)\) such that, uniformly over the graphs and admissible environments,
\begin{equation}\label{eq:2.10}
\sup_{\Lambda,x,t}\langle|\phi_x|^{2j}\rangle_t
\leq D^j\sqrt{j!},
\qquad
\sup_{\Lambda,x,t}\langle e^{p|\phi_x|^2}\rangle_t<\infty
\quad(j\geq0,\ p\in\mathbb R).
\end{equation}
In particular, putting \(b=2|a|+\Delta\beta_*\), one may take
\[
C_t(x,x)\leq
M_*=\frac{b+\sqrt{b^2+32\lambda}}{8\lambda}.
\]
For the XY model one may take \(D=M_*=1\).

\end{lemma}
\begin{proof}
In a quartic environment write \(\widetilde a_x=a_x+2\lambda t_x\). The quartic decay justifies integration of the divergence in \(\phi_x\) of \(|\phi_x|^{2j-2}\phi_x\) times the density, for \(j\geq1\). In two real dimensions this gives
\[
\begin{aligned}
4\lambda\langle|\phi_x|^{2j+2}\rangle_t
={}&2j\langle|\phi_x|^{2j-2}\rangle_t
-2\widetilde a_x\langle|\phi_x|^{2j}\rangle_t\\
&+\sum_{y\sim x}\beta_{xy}
 \langle|\phi_x|^{2j-2}\phi_x\cdot\phi_y\rangle_t .
\end{aligned}
\]
With \(m_j^*=\max_x\langle|\phi_x|^{2j}\rangle_t\), H\"older's inequality bounds every expectation in the last sum in absolute value by \(m_j^*\). Hence
\[
4\lambda m_{j+1}^*\leq2j m_{j-1}^*+bm_j^*.
\]
Since \((m_1^*)^2\leq m_2^*\), the positive root of \(4\lambda u^2=2+bu\) bounds \(m_1^*\). Choose \(D\geq M_*\) so large that \(2/D^2+b/D\leq4\lambda\). Substitution of the inductive bounds for \(m_{j-1}^*,m_j^*\) in the recursion proves the moment estimate, using \(j/\sqrt{j(j+1)}\leq1\). The exponential estimate follows by summing \(\sum_{j\geq0}(|p|D)^j/\sqrt{j!}\). The XY assertion follows from the bound on the residual radii.
\end{proof}

H\"older's inequality also gives uniform exponential moments of every fixed finite sum of squared spin norms.

\begin{lemma}[Radial association and consumption monotonicity]\label{lem:2.4}
The squared radii in a quartic environment are positively associated. Every charge-balanced monomial in the complex spins has a nonnegative expectation, nondecreasing in each ferromagnetic coupling and nonincreasing under nonnegative local mass perturbations. In particular, for admissible \(t'\geq t\),
\begin{equation}\label{eq:2.11}
\begin{aligned}
0&\leq C_{t'}(x,y)\leq C_t(x,y)\leq C(x,y),\\
0&\leq F_{v,t'}(a,b)\leq F_{v,t}(a,b)\leq F_v(a,b).
\end{aligned}
\end{equation}
The same comparisons hold under reduction of the radii in a fixed-radius XY model. If \(s,u\geq0\) have disjoint supports, then
\begin{equation}\label{eq:2.12}
Z(t+s+u)Z(t)\geq Z(t+s)Z(t+u),
\qquad
D_t(s+u)\geq D_t(s)D_t(u).
\end{equation}
For fixed \(t,s\), the ratio \(D_t(s)\) is nonincreasing in each interaction strength.

\end{lemma}
\begin{proof}
At fixed radii \(r_x=\sqrt{s_x}\), the angular law has couplings \(\beta_{xy}r_xr_y\). Its Fourier expansion has nonnegative coefficients, so every integral angular character has a real nonnegative expectation. We recall the covariance argument for the angular Ginibre inequalities \cite{Ginibre1970}. For two independent angular configurations write \(\theta=\alpha+\gamma\) and \(\theta'=\alpha-\gamma\). The corresponding surjective torus homomorphism preserves normalized Haar measure. The product density is proportional to
\[
\exp\left\{
2\sum_{\{x,y\}}\beta_{xy}r_xr_y
\cos(\alpha_x-\alpha_y)\cos(\gamma_x-\gamma_y)
\right\}.
\]
For integral charge vectors \(q,q'\), the product of the differences of the two cosine observables is
\[
4\sin(q\cdot\alpha)\sin(q'\cdot\alpha)
 \sin(q\cdot\gamma)\sin(q'\cdot\gamma).
\]
The covariance is half the expectation of this product. Expanding the product density expresses its integral as a sum of squares with nonnegative coefficients. Absolute convergence follows from boundedness of the angular variables on the finite graph. Thus the cosine observables have nonnegative pairwise covariances, and their expectations increase in every angular coupling.

Write \(Z_{\mathrm{ang}}(r)\) for the angular partition function. For distinct vertices \(x,y\), the derivative \(\partial_{r_x}\partial_{r_y}\log Z_{\mathrm{ang}}(r)\) is the sum of the expectation of the mixed derivative of the interaction and the covariance of its two first derivatives. The first term is
\(\beta_{xy}\langle\cos(\theta_x-\theta_y)\rangle_r\). Each first derivative is a nonnegative linear combination of edge cosines. Consequently
\[
\partial_{r_x}\partial_{r_y}\log Z_{\mathrm{ang}}(r)\geq0 .
\]
Integration of these mixed derivatives gives the lattice condition \(Z_{\mathrm{ang}}(r\vee r')Z_{\mathrm{ang}}(r\wedge r')\geq Z_{\mathrm{ang}}(r)Z_{\mathrm{ang}}(r')\) on \([0,\infty)^\Lambda\). The radial marginal has density proportional to \(Z_{\mathrm{ang}}(r)\) relative to a product reference measure on \([0,\infty)^\Lambda\). To deduce positive association directly from the finite-lattice FKG inequality \cite{FKG1971} (cf. \cite{Preston1974})---including for unbounded continuous nondecreasing observables of polynomial growth such as \(\mathbb E[P\mid r]\) and \(\mathbb E[E_{xy}\mid r]\) below---restrict the radial coordinates to \([0,R]^\Lambda\) (\(R>0\)) and discretize each coordinate onto a finite dyadic grid, weighting each cell by its strictly positive one-dimensional radial reference mass and evaluating \(Z_{\mathrm{ang}}\) at the cell midpoint. Because the reference weights factor across sites and \(Z_{\mathrm{ang}}\) satisfies the lattice condition pointwise on the grid, finite FKG \cite{FKG1971} gives positive association for every pair of bounded continuous nondecreasing observables on the grid. Passing the mesh to zero by continuity on \([0,R]^\Lambda\) yields positive association on \([0,R]^\Lambda\), and sending \(R\to\infty\) extends it to all continuous nondecreasing observables of polynomial growth (and to bounded decreasing tilts) by dominated convergence, using the quartic radial tail \(e^{-\lambda\sum_x r_x^4+O(\sum_x r_x^2)}\) and Lemma~\ref{lem:2.3} (specifically \eqref{eq:2.10}). This establishes positive association of the radii and hence of their squares.

Let \(P\) be a charge-balanced monomial. Its conditional angular expectation is a product of nonnegative powers of the radii and a nonnegative angular character expectation. Both factors are nondecreasing in every radius. To verify coupling monotonicity after radial integration, put \(E_{xy}=\phi_x\cdot\phi_y\). The covariance decomposition gives
\[
\partial_{\beta_{xy}}\langle P\rangle
=\mathbb E\big[\operatorname{Cov}(P,E_{xy}\mid r)\big]
+\operatorname{Cov}\big(\mathbb E[P\mid r],
                         \mathbb E[E_{xy}\mid r]\big).
\]
Angular conjugation symmetry permits replacement of the angular character in \(P\) by its cosine in both conditional expressions. The first term is nonnegative by the angular covariance inequality. The second is nonnegative by radial association, since both conditional expectations increase in the radii. This establishes coupling monotonicity for quartic spins. A local mass increase tilts the radial law by a decreasing positive function, so association gives the asserted decrease of the monomial expectation. The residual density in \eqref{eq:2.3} proves \eqref{eq:2.11}.

For quartic spins, the scalar factors in the two successive radial tilts separate when the supports of \(s,u\) are disjoint. The remaining factors are the two decreasing functions
\[
\exp\left(-2\lambda\sum_xs_x|\phi_x|^2\right),
\qquad
\exp\left(-2\lambda\sum_xu_x|\phi_x|^2\right).
\]
Their nonnegative covariance gives \eqref{eq:2.12}. For fixed radii, \eqref{eq:2.11} follows from angular monotonicity and the external radial factors, and \eqref{eq:2.12} follows by applying the lattice condition for \(Z_{\mathrm{ang}}\) to the two sets of lowered radii. Zero radii follow by continuity.

Finally, whenever both partition functions are positive,
\[
\partial_{\beta_{xy}}\log D_t(s)
=C_{t+s}(x,y)-C_t(x,y)\leq0.
\]
If \(t+s\) is inadmissible, the ratio is identically zero.
\end{proof}

\subsection{Thermodynamic limits and the susceptibility threshold}\label{sec:2.7}

We specialize to the nearest-neighbor graph of \(\mathbb Z^4\), the homogeneous single-site law, and coupling \(\beta\) on every edge. We use \(\rho(x)=|x|_\infty\), \(B_R=\{x:\rho(x)\leq R\}\), \(B_R(u)=u+B_R\), and the notation of \eqref{eq:1.2}--\eqref{eq:1.5}. In particular, \(\rho(x)\leq|x|\leq2\rho(x)\).

\begin{proposition}[Free states, finite-set criterion, and periodic-to-free bridge]\label{prop:2.9}
The free finite-volume measures converge locally, with all polynomial moments, along every exhaustion of \(\mathbb Z^4\). Their limit is independent of the exhaustion. For a finite set \(S\ni0\), put
\[
\mathfrak a_\beta(S)
=\sum_{\substack{u\in S,\ v\notin S\\u\sim v}}
 J_{uv}C_{S,\beta}^{\mathrm f}(0,u).
\]
For any finite ambient graph \(\Lambda\) containing \(S\) with its induced lattice edges and the required incident edges,
\begin{equation}\label{eq:2.36}
C_{\Lambda,\beta}(0,y)
\leq
\mathbf1_{\{y\in S\}}C_{S,\beta}^{\mathrm f}(0,y)
+\sum_{\substack{u\in S,\ v\notin S\\u\sim v}}
 J_{uv}C_{S,\beta}^{\mathrm f}(0,u)C_{\Lambda,\beta}(v,y).
\end{equation}
The same inequality holds in infinite volume and on tori in which \(S\) and its incident edges embed without identification. Finite susceptibility is equivalent to the existence of a finite \(S\ni0\) with \(\mathfrak a_\beta(S)<1\). In that case the two-point function decays exponentially, and the periodic two-point functions converge to the free two-point function.

For arbitrary finite ferromagnetic couplings,
\begin{equation}\label{eq:2.37}
0\leq\partial_{\beta_{ab}}C(x,y)
\leq\tfrac12\big(C(x,a)C(y,b)+C(x,b)C(y,a)\big).
\end{equation}
At every finite \(\beta_c\) the free state is left-continuous in all local polynomial moments,
\begin{equation}\label{eq:2.38}
\lim_{\beta\uparrow\beta_c}
\langle P\rangle_\beta^{\mathrm f}
=\langle P\rangle_{\beta_c}^{\mathrm f}.
\end{equation}

\end{proposition}
\begin{proof}
We give the finite-set argument in the path representation \cite{BFS1982}, using the correlation inequalities of \cite{Ginibre1970} and the finite-set principle of \cite{Lieb1980,Simon1980}. Upon enlarging a free graph, first add the new vertices as isolated sites and then turn on the additional ferromagnetic couplings. By Lemma~\ref{lem:2.4} every charge-balanced local monomial has a nonnegative expectation increasing under this operation. Lemma~\ref{lem:2.3} and H\"older's inequality bound each such expectation uniformly along the exhaustion. Its limit is the supremum over finite graphs containing its support. The remaining complex monomials vanish by rotation invariance. This proves exhaustion-independent convergence of all polynomial moments.

On every fixed finite set the uniform local exponential moments imply tightness and uniform integrability of polynomial observables. They also give a finite moment generating function in a neighborhood of the origin for every real linear combination of the local coordinates. Thus the limiting moments determine the finite-dimensional distributions. Consistency gives the free thermodynamic state. Translation and lattice symmetries follow from independence of the exhaustion. The finite-range Gibbs conditional expectations for bounded continuous local observables are continuous functions of the finitely many boundary spins, by dominated convergence on compact boundary sets. Passing their finite-volume identities to the limit gives the Gibbs property.

To prove \eqref{eq:2.36}, first consider a path from \(0\) to \(y\) entirely in \(S\). Its weight in \(\Lambda\) is bounded by its weight in the isolated graph on \(S\), since \(D_0(s)\) decreases when the exterior interactions are turned on. For a path leaving \(S\), take the first exiting edge \(u\to v\). The prefix ending at \(u\) is wholly in \(S\), and its last visit is assigned to that prefix. For fixed prefix consumption the continuation from \(v\) to \(y\) has total weight at most \(C_{\Lambda,\beta}(v,y)\) by \eqref{eq:2.11}. The exiting edge contributes \(J_{uv}\), and summing the possible prefixes gives at most \(C_{S,\beta}^{\mathrm f}(0,u)\). This proves \eqref{eq:2.36}. The argument is unchanged for each translate of \(S\).

Let \(D_S=1+\max_{u\in S}\rho(u)\) and suppose \(\mathfrak a_\beta(S)<1\). For \(y\) with \(\rho(y)\geq D_S\), iterate \eqref{eq:2.36} with translates centered at the successive exterior endpoints. Each such endpoint is at maximum-norm distance at most \(D_S\) from the preceding center. For the first \(\lfloor\rho(y)/D_S\rfloor\) iterations the term with \(y\) inside the translated set vanishes. The sum of the coefficients at each step is \(\mathfrak a_\beta(S)\). Lemma~\ref{lem:2.3} and Cauchy--Schwarz bound the remaining correlation by \(M_*\). This gives exponential decay, with the case \(\mathfrak a_\beta(S)=0\) giving vanishing correlations beyond the corresponding range. The identical proof on sufficiently large tori uses the periodic maximum-norm distance and gives uniform constants.

Conversely, if \(\chi(\beta)<\infty\), free monotonicity gives
\[
\mathfrak a_\beta(B_R)
\leq4\beta\sum_{\rho(u)=R}C_\beta(u)
\longrightarrow0
\qquad(R\to\infty,\ R\in\mathbb N).
\]
This proves the equivalence. The criterion is open in \(\beta\) by continuity of finite-volume correlations. It holds at \(\beta=0\) with \(S=\{0\}\). Together with monotonicity of susceptibility, this proves \(\beta_c>0\) and exponential decay for every \(\beta<\beta_c\).

We next establish the bridge to periodic volumes without assuming convergence of periodic residual partition functions. The lower derivative bound in \eqref{eq:2.37} is Lemma~\ref{lem:2.4}. Differentiation of the two-point expectation gives
\[
\begin{aligned}
\partial_{\beta_{ab}}C(x,y)
={}&\tfrac12\langle z_xz_a\bar z_y\bar z_b\rangle
 +\tfrac12\langle z_xz_b\bar z_y\bar z_a\rangle\\
&-C(x,y)C(a,b).
\end{aligned}
\]
The two terms of \eqref{eq:2.24} pairing \(x\) with \(y\) cancel the subtracted product. The other pairings give the upper bound in \eqref{eq:2.37}.

Fix \(\beta<\beta_c\) and \(x,y\). With \(D_S=1+\max_{u\in S}\rho(u)\) for the finite set \(S\ni0\) chosen above with \(\mathfrak a_\beta(S)<1\), on an even torus of side length greater than \(\max(4R+4,2D_S+2)\), with \(x,y\in B_{R/2}\), multiply the couplings crossing the boundary of \(B_R\) by a common parameter \(s\in[0,1]\). At \(s=0\) the correlation is \(C_{B_R,\beta}^{\mathrm f}(x,y)\). Every two-point function on the right of \eqref{eq:2.37} is bounded by its value at \(s=1\). The uniform periodic exponential bound just proved therefore gives
\[
0\leq C_{\mathrm{per},\beta}(x,y)
        -C_{B_R,\beta}^{\mathrm f}(x,y)
\leq K_\beta(1+R)^3e^{-k_\beta R}
\]
for all such tori, after summing the crossing derivatives and integrating in \(s\). The same argument applies to arbitrary sufficiently large periodic cubes. Sending first the torus size and then \(R\) to infinity proves the asserted equality of thermodynamic two-point functions.

Finally, for a charge-balanced local monomial \(P\), finite-volume continuity and monotonicity give
\[
\begin{aligned}
\lim_{\beta\uparrow\beta_c}\langle P\rangle_\beta^{\mathrm f}
&=\sup_{\beta<\beta_c}\sup_{\Lambda}
       \langle P\rangle_{\Lambda,\beta}^{\mathrm f}\\
&=\sup_{\Lambda}\sup_{\beta<\beta_c}
       \langle P\rangle_{\Lambda,\beta}^{\mathrm f}
 =\langle P\rangle_{\beta_c}^{\mathrm f}.
\end{aligned}
\]
Charge-unbalanced monomials vanish, and linearity proves \eqref{eq:2.38}. The same local moment determinacy argument identifies the limiting states.
\end{proof}

\section{Reflection positivity, spectral monotonicity, infrared estimates, and quantitative bubble increments}\label{app:B}

\subsection{Reflection positivity and the infrared bound}\label{sec:2.8}

Our Fourier conventions are
\begin{equation}\label{eq:2.39}
\begin{gathered}
\mathbb T^4=[-\pi,\pi)^4,\qquad
d\mathfrak m(p)=\frac{d^4p}{(2\pi)^4},
\qquad
\widehat f(p)=\sum_{x\in\mathbb Z^4}e^{ip\cdot x}f(x),\\
d(u)=2(1-\cos u)=4\sin^2(u/2),
\qquad
\omega_{\mathrm{lat}}(p)=\sum_{i=1}^4d(p_i),\\
C(x)=\int_{\mathbb T^4}e^{-ip\cdot x}\widehat C(dp).
\end{gathered}
\end{equation}
The positive spectral measure \(\widehat C(dp)\) exists by positive definiteness of the covariance. We use \(\widehat C(p)\) for its density relative to \(\mathfrak m\) when it is absolutely continuous. In the subcritical state the density is continuous by Proposition~\ref{prop:2.9}.

\begin{lemma}[Reflection positivity and Gaussian domination]\label{lem:2.10}
The free thermodynamic state is reflection positive with respect to coordinate site planes, coordinate bond planes, and the lattice-preserving face-diagonal planes
\[
x_i\pm x_j=l,\qquad i\ne j,\quad l\in\mathbb Z.
\]
For reflection \(\vartheta\) in any of these planes and square-integrable local observables \(A,B\) supported in one closed half-space,
\begin{equation}\label{eq:2.40}
\langle A\,\vartheta\bar A\rangle\geq0,
\qquad
|\langle A\,\vartheta\bar B\rangle|^2
\leq
\langle A\,\vartheta\bar A\rangle
\langle B\,\vartheta\bar B\rangle .
\end{equation}
For \(0<\beta<\beta_c\),
\begin{equation}\label{eq:2.41}
0\leq\widehat G_\beta(p)
\leq\frac1{\beta\omega_{\mathrm{lat}}(p)},
\qquad
0\leq\widehat C_\beta(p)
\leq\frac2{\beta\omega_{\mathrm{lat}}(p)}
\quad(p\ne0).
\end{equation}
Moreover \(\beta_c<\infty\). The critical spectral measure is absolutely continuous and its density satisfies \eqref{eq:2.41} at \(\beta_c\) almost everywhere.

\end{lemma}
\begin{proof}
We give the reflection and Gaussian domination arguments of \cite{FILS1978,FSS1976} with the normalization of \eqref{eq:2.1}. On a symmetric finite free graph, a coordinate bond reflection pairs the crossing interactions. Expanding
\[
e^{\beta\phi_x\cdot\phi_{\vartheta x}}
=\prod_{\alpha=1}^2
 \sum_{j\geq0}\frac{\beta^j}{j!}
 (\phi_x^\alpha)^j(\phi_{\vartheta x}^\alpha)^j
\]
expresses the crossing factor as a sum of reflected products with nonnegative coefficients. The two half-graph interactions are reflected copies. Integration gives a sum of absolute squares for \(\langle A\,\vartheta\bar A\rangle\). Absolute convergence for bounded local \(A\) follows from the quartic decay or bounded spin norm. For coordinate site planes and face-diagonal planes, no nearest-neighbor edge joins the two open half-spaces. Conditioning on the spins of the fixed layer gives the same positivity by conditional independence and reflection symmetry. Cauchy--Schwarz for the resulting positive semidefinite form proves the second assertion of \eqref{eq:2.40}. Symmetric exhaustions and Proposition~\ref{prop:2.9} give the infinite-volume inequalities first for bounded continuous local observables and then by \(L^2\) approximation for the stated class.

For Gaussian domination, work on an even periodic cube of side at least four. For \(h_x\in\mathbb R^2\) define
\[
\mathcal Z_{\mathrm{GD}}(h)
=\int\exp\left\{
-\frac\beta2\sum_{\{x,y\}}
 |(\phi_x-h_x)-(\phi_y-h_y)|^2
\right\}
\prod_x e^{4\beta|\phi_x|^2}\,d\rho_{\mathrm{site}}(\phi_x).
\]
The diagonal factors compensate exactly for the degree eight at \(h=0\). On each crossing edge the kernel \(e^{-\beta|u-v|^2/2}\) is positive definite, as follows from its Gaussian Fourier representation. Applying reflection Cauchy--Schwarz across a coordinate bond plane, including the opposite cut of the torus, yields
\[
\mathcal Z_{\mathrm{GD}}(h)^2
\leq\mathcal Z_{\mathrm{GD}}(h^+)
    \mathcal Z_{\mathrm{GD}}(h^-),
\]
where \(h^\pm\) copies the indicated half of \(h\) by reflection onto the other half. Indeed, the Fourier representation factors the crossing kernels into a function of the variables in one half and its reflected conjugate in the other, integrated against a common positive measure. Cauchy--Schwarz in those Fourier variables gives the displayed inequality.

For \(\beta>0\), the partition function is continuous in \(h\) and invariant under adding a constant vector. On the subspace of mean-zero \(h\), divergence of \(\|h\|\) forces divergence of the norm of its edge differences by connectedness of the finite graph. For each fixed \(\phi\) the integrand then tends to zero, and the integrable product measure with factors \(e^{4\beta|\phi_x|^2}\) gives domination. Thus a maximizer exists. Choose a maximizer having the fewest edges with unequal neighboring values. If some edge has unequal values, reflect in a bond plane crossing it. Both \(h^+\) and \(h^-\) are maximizers. All crossing edges now have equal endpoint values, and the sum of the numbers of unequal edges in the two reflected fields is twice the original number of unequal edges internal to the two halves. At least one reflected field has strictly fewer unequal edges. The contradiction proves
\[
\mathcal Z_{\mathrm{GD}}(h)\leq\mathcal Z_{\mathrm{GD}}(0).
\]

Take the perturbation \(th\) in one Cartesian component, with \(h\) now real-valued. Twice differentiating at zero gives
\[
\beta\left\langle
\left(\sum_x(-\Delta h)_x\phi_x^1\right)^2
\right\rangle_{\mathrm{per}}
\leq\sum_{\{x,y\}}(h_x-h_y)^2 ,
\qquad
(-\Delta h)_x=\sum_{y\sim x}(h_x-h_y).
\]
The first derivative vanishes by symmetry. The two sides are quadratic forms diagonalized by the periodic Fourier basis. Applying the inequality to the real and imaginary parts of each nonconstant mode yields the periodic bound
\(\widehat G_{\mathrm{per},\beta}(p)\leq1/(\beta\omega_{\mathrm{lat}}(p))\). Positivity follows from the covariance representation. The factor two for \(C\) follows from orthogonal invariance.

For fixed \(0<\beta<\beta_c\), Proposition~\ref{prop:2.9} gives convergence of periodic two-point functions at every fixed displacement, with uniform exponential decay in periodic distance. Represent the tori by centered cubes and extend their correlations by zero outside. The resulting functions converge in \(\ell^1(\mathbb Z^4)\) by a uniform summable exponential bound. Approximation of each \(p\ne0\) by periodic momenta proves \eqref{eq:2.41}.

By Lemma~\ref{lem:2.4} the diagonal second moment is bounded below by its value at zero coupling. Consequently, throughout the positive subcritical interval,
\[
0<\tfrac12m_1
\leq G_\beta(0)
\leq\frac1\beta
\int_{\mathbb T^4}
\frac{d\mathfrak m(p)}{\omega_{\mathrm{lat}}(p)} .
\]
The integral is finite because \(\omega_{\mathrm{lat}}(p)\geq k|p|^2\) on the frequency cube and the dimension is four. This proves \(\beta_c<\infty\).

Finally, \eqref{eq:2.38} gives convergence of all Fourier coefficients of the positive spectral measures as \(\beta\uparrow\beta_c\). Their total masses are bounded by Lemma~\ref{lem:2.3}. Approximation by trigonometric polynomials gives weak convergence to the critical spectral measure. For every nonnegative continuous \(f\), \eqref{eq:2.41} implies
\[
\int f(p)\,\widehat C_{\beta_c}(dp)
\leq\frac2{\beta_c}
 \int\frac{f(p)}{\omega_{\mathrm{lat}}(p)}\,d\mathfrak m(p).
\]
This measure inequality proves absolute continuity, the critical density bound and the absence of an atom at zero.
\end{proof}

The openness of the finite-set criterion implies \(\chi(\beta_c)=\infty\). Monotone convergence using \eqref{eq:2.38} gives divergence of the subcritical susceptibilities. For each fixed \(R\), the contribution of \(\{|x|\leq R\}\) is uniformly bounded by Lemma~\ref{lem:2.3}. The definition \eqref{eq:1.3} then gives
\begin{equation}\label{eq:2.42}
\chi(\beta)\longrightarrow\infty,
\qquad
\xi(\beta)\longrightarrow\infty
\qquad(\beta\uparrow\beta_c).
\end{equation}
Indeed, \(\liminf_{\beta\uparrow\beta_c}\xi(\beta)^2\geq R^2/8\) for every \(R\). The same second-moment identity gives
\begin{equation}\label{eq:2.43}
\sum_{|x|>R\xi}C_\beta(x)
\leq 8R^{-2}\chi(\beta)
\qquad(R>0,\ 0\leq\beta<\beta_c).
\end{equation}
At \(\beta=0\) the left-hand side is zero.

\begin{lemma}[Hard-box infrared bound]\label{lem:2.11}
For a constant \(K\) depending only on the fixed single-site law, uniformly for \(L\geq1\) and \(0\leq\beta\leq\beta_c\),
\begin{equation}\label{eq:2.44}
\begin{aligned}
\sup_{v\in\mathbb Z^4}\sum_{x\in B_L}C_\beta(x-v)
&\leq KL^2,\\
\chi_{\beta,L}&\leq KL^2,\\
\mathcal V_{\beta,L}&\leq KL^6.
\end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Fix \(0<\beta_0<\beta_c\) at which the finite-set criterion holds. For \(\beta\leq\beta_0\), monotonicity bounds the first sum by \(\chi(\beta_0)\).

For an integer \(R\geq1\), put
\[
b_R(x)=\prod_{j=1}^4\left(1-\frac{|x_j|}{R}\right)_+,
\qquad
\widehat b_R(p)=
\prod_{j=1}^4\frac1R
\left(\frac{\sin(Rp_j/2)}{\sin(p_j/2)}\right)^2 .
\]
The Fourier formula follows by convolving the indicator of a one-dimensional interval of \(R\) successive integers with its reflection in each coordinate. Values at zero frequency are defined by continuity. In particular \(\widehat b_R\geq0\), \(\widehat b_R\leq R^4\), and \(\int\widehat b_R\,d\mathfrak m=1\). For \(R=1\) the function is the indicator of the origin and the Fourier transform is identically one.

Choose \(R=2\lceil L\rceil+2\). Then \(\mathbf1_{B_L}\leq16b_R\). For \(\beta\geq\beta_0\), nonnegativity of \(C\) and \eqref{eq:2.41} imply
\[
\sum_{x\in B_L}C_\beta(x-v)
\leq K\int_{\mathbb T^4}
\frac{\widehat b_R(p)}{\omega_{\mathrm{lat}}(p)}
\,d\mathfrak m(p).
\]
Here the translation contributes a Fourier phase of modulus one. On \(|p|_\infty\leq R^{-1}\) the integral is bounded by \(KR^4\int_{|p|\leq2/R}|p|^{-2}\,d^4p\leq KR^2\). On the complementary region use \(\omega_{\mathrm{lat}}(p)^{-1}\leq KR^2\) and the unit integral of \(\widehat b_R\). This proves the first assertion, since \(R\leq6L\). Taking \(v=0\) and then summing the first bound over \(v\in B_L\) gives the remaining assertions.
\end{proof}

\subsection{Scalar Stieltjes monotonicity and comparison of scales}\label{sec:2.9}

\begin{lemma}[Scalar spectral comparison]\label{lem:2.12}
For \(0\leq\beta<\beta_c\), put
\[
F_{\mathrm{ax}}(u)=\widehat C(ue_1),
\qquad 0<u\leq\pi .
\]
In each coordinate, with the remaining momenta \(q\) fixed, the Fourier density is a nonnegative Stieltjes function of \(d(u)\), allowing a nonnegative constant term. More precisely, for a finite positive measure \(\nu_q\) on \([0,1)\),
\begin{equation}\label{eq:2.45}
\begin{aligned}
\widehat C(u,q)
&=\int_{[0,1)}
  \frac{1-t^2}{(1-t)^2+t\,d(u)}\,\nu_q(dt),\\
u&\longmapsto F_{\mathrm{ax}}(u)
&&\text{is nonincreasing on }(0,\pi],\\
u&\longmapsto d(u)F_{\mathrm{ax}}(u)
&&\text{is nondecreasing on }(0,\pi],\\
0\leq\widehat C(p)&\leq F_{\mathrm{ax}}(|p|_\infty)
&&\text{for }p\ne0.
\end{aligned}
\end{equation}
For every integer \(R\geq1\) one has the explicit lower bound
\begin{equation}\label{eq:2.46}
\chi_R\geq2^{-28}F_{\mathrm{ax}}(R^{-1}).
\end{equation}
Uniformly for real \(R\geq1\),
\begin{equation}\label{eq:2.47}
\chi_R\asymp F_{\mathrm{ax}}(R^{-1})
\asymp R^2d(R^{-1})F_{\mathrm{ax}}(R^{-1}).
\end{equation}
Consequently, for \(1\leq r\leq R\),
\begin{equation}\label{eq:2.48}
\frac{\chi_R}{R^2}\leq K\frac{\chi_r}{r^2},
\qquad
\chi_R\leq K(R/r)^2\chi_r .
\end{equation}
The real-space comparisons in \eqref{eq:2.48} extend to \(\beta=\beta_c\). In the subcritical state the function
\begin{equation}\label{eq:2.49}
a(R)=d(R^{-1})F_{\mathrm{ax}}(R^{-1})
\quad\text{is nonincreasing in }R,\qquad
a(R)\asymp\frac{\chi_R}{R^2}.
\end{equation}

\end{lemma}
\begin{proof}
We construct the reflection transfer operators, using the site and bond positivity of \cite{FILS1978,FSS1976}. Let \(n\) be a signed coordinate vector or a signed face-diagonal vector of the form \(\pm e_i\pm e_j\), \(i\ne j\). Let \(\vartheta_n\) be reflection in \(n\cdot x=0\). On local observables supported in \(n\cdot x\geq0\), define
\[
(A,B)_n=\langle\vartheta_n\bar A\,B\rangle .
\]
By \eqref{eq:2.40} this is a positive semidefinite form. Denote translation of the support by \(n\) by \(U_n\). The identity \(\vartheta_n U_n=U_n^{-1}\vartheta_n\) and translation invariance give
\((A,U_n B)_n=(U_n A,B)_n\). Moreover \((A,U_n A)_n\geq0\) by reflection positivity in the intermediate plane \(n\cdot x=|n|^2/2\), applied to \(U_n A\). For a coordinate vector this is a bond plane, and for a face diagonal it is a fixed lattice layer.

To verify contractivity put \(d_j=\|U_n^jA\|_n\) for \(j\geq0\). Symmetry and reflection Cauchy--Schwarz yield
\[
d_j^2=(U_n^{j-1}A,U_n^{j+1}A)_n
\leq d_{j-1}d_{j+1}\quad(j\geq1).
\]
Ordinary Cauchy--Schwarz and invariance under translation and reflection bound every \(d_j\) by \(\langle|A|^2\rangle^{1/2}\). A bounded nonnegative sequence satisfying this log-convexity inequality is nonincreasing. Indeed, any strict increase between positive consecutive terms would force geometric growth by iteration, and a zero term forces the next one to vanish. Thus \(d_1\leq d_0\). The translation descends to the quotient by the null space and extends to a positive self-adjoint contraction \(\mathsf T_n\) on its Hilbert completion.

Take first \(n=e_1\), and write \(\mathsf T=\mathsf T_{e_1}\). For transverse momentum \(q\in\mathbb T^3\) and a transverse cube \(D_L=[-L,L]^3\cap\mathbb Z^3\), set
\[
A_{L,q}=|D_L|^{-1/2}\sum_{b\in D_L}e^{iq\cdot b}z_{(0,b)} .
\]
For \(j\geq0\), translation invariance gives
\[
(A_{L,q},\mathsf T^jA_{L,q})_{e_1}
=\sum_{b\in\mathbb Z^3}
 e^{iq\cdot b}C(j,b)
 \frac{|D_L\cap(D_L-b)|}{|D_L|}.
\]
Subcritical exponential decay gives convergence to
\(H_q(j)=\sum_b e^{iq\cdot b}C(j,b)\). By the spectral theorem the expressions on the left are the \(j\)-th moments of positive measures on \([0,1]\) whose masses are uniformly bounded by the \(j=0\) estimate. A weakly convergent subsequence gives a positive measure \(\nu_q\) with \(H_q(j)=\int t^j\,\nu_q(dt)\) for all \(j\geq0\). Reflection symmetry gives \(H_q(-j)=H_q(j)\). The decay of \(H_q(j)\) excludes mass at \(1\), and absolute summability implies
\(\int(1+t)/(1-t)\,\nu_q(dt)<\infty\).

Summing the geometric Fourier series now gives
\[
\widehat C(u,q)
=\int_{[0,1)}
 \left(1+2\sum_{j\geq1}t^j\cos(ju)\right)\nu_q(dt)
=\int_{[0,1)}
 \frac{1-t^2}{(1-t)^2+t\,d(u)}\,\nu_q(dt).
\]
For \(t>0\) the integrand is \((1-t^2)/t\) times the reciprocal of \(d(u)+(1-t)^2/t\), and the atom at zero contributes a constant. Each integrand decreases in \(d(u)\), while its product with \(d(u)\) increases. The construction applies in every coordinate. Decreasing the other three absolute frequencies to zero and using coordinate symmetry gives the last inequality of \eqref{eq:2.45}.

For a lower comparison near zero we also use face-diagonal reflection positivity. Fix distinct coordinates \(i,j\) and restrict the spatial correlation to the sublattice
\[
\mathcal L_{ij}=\{x\in\mathbb Z^4:x_i\equiv x_j\pmod2\}.
\]
An orthogonal lattice basis of \(\mathcal L_{ij}\) consists of \(e_i-e_j,e_i+e_j\) and the two remaining coordinate vectors. The same wave-packet argument with \(n=e_i-e_j\) applies on this sublattice. The transverse vectors now lie on \(n\cdot x=0\), and translation by \(n\) is represented by the positive contraction \(\mathsf T_n\) already constructed. The sublattice Fourier transform is therefore nonincreasing in the absolute value of the frequency \(p_i-p_j\) on \([0,\pi]\) when \(p_i+p_j\) and the other frequencies are fixed. On the other hand the parity indicator gives this transform explicitly as
\begin{equation}\label{eq:2.50}
\sum_{x\in\mathcal L_{ij}}e^{ip\cdot x}C(x)
=\tfrac12\big[\widehat C(p)
              +\widehat C(p+\pi e_i+\pi e_j)\big].
\end{equation}
All identities here are justified by absolute summability.

For \(u,v\geq0\) with \(u+v\leq1\), compare the coordinates \((u,v)\) with \((u+v,0)\) in \eqref{eq:2.50}. The absolute difference frequency increases from \(|u-v|\) to \(u+v\), with the sum frequency fixed. The second term of the folded expression at \((u,v)\) is at most its first term, by coordinate monotonicity and \(\pi-u\geq u,\ \pi-v\geq v\). Both terms at \((u+v,0)\) are nonnegative. Hence
\[
\widehat C(\ldots,u,v,\ldots)
\geq\tfrac12\widehat C(\ldots,u+v,0,\ldots).
\]
Coordinate sign symmetry and three successive applications show that, for \(R\geq1\),
\begin{equation}\label{eq:2.51}
\widehat C(p)\geq2^{-3}F_{\mathrm{ax}}(R^{-1})
\qquad\text{when }|p|_\infty\leq(4R)^{-1}.
\end{equation}
Indeed the total sum of absolute coordinates is then at most \(R^{-1}\).

For integer \(R\geq1\), use the function \(b_R\) of Lemma~\ref{lem:2.11}. It satisfies \(0\leq b_R\leq\mathbf1_{B_R}\), and hence
\[
\chi_R\geq
\int_{\mathbb T^4}\widehat b_R(p)\widehat C(p)\,d\mathfrak m(p).
\]
On the frequency cube of \eqref{eq:2.51}, each one-dimensional Fej\'er factor is at least \(R/2\). In fact \(|Rp_j/2|\leq1/8\), so \(|\sin(Rp_j/2)/(Rp_j/2)|\geq1-1/384\), and \(|\sin(p_j/2)|\leq|p_j|/2\). This includes \(R=1\), for which the factor is identically one. The normalized volume of that cube is \((4\pi R)^{-4}\geq2^{-16}R^{-4}\). Integration of \eqref{eq:2.51} gives a lower bound \(2^{-4-16-3}F_{\mathrm{ax}}(R^{-1})\), which implies \eqref{eq:2.46}.

For the upper bound choose \(R'=2\lceil R\rceil+2\) and use \(\mathbf1_{B_R}\leq16b_{R'}\). On \(|p|_\infty\geq R^{-1}\), \eqref{eq:2.45} bounds \(\widehat C(p)\) by \(F_{\mathrm{ax}}(R^{-1})\). On the complementary region, apart from the single point zero, it gives
\[
\widehat C(p)
\leq \frac{d(R^{-1})}{d(|p|_\infty)}
            F_{\mathrm{ax}}(R^{-1})
\leq \frac{K}{R^2|p|_\infty^2}F_{\mathrm{ax}}(R^{-1}).
\]
The integral against \(\widehat b_{R'}\) over the first region is at most \(F_{\mathrm{ax}}(R^{-1})\). Over the second region it is at most
\[
K(R')^4R^{-2}F_{\mathrm{ax}}(R^{-1})
  \int_{|p|_\infty<R^{-1}} |p|_\infty^{-2}\,d\mathfrak m(p)
\leq K F_{\mathrm{ax}}(R^{-1}).
\]
This proves the upper bound for all real \(R\geq1\). For the lower bound at real \(R\), let \(l=\lfloor R\rfloor\geq R/2\). Then \(\chi_R=\chi_l\), and the monotonicity of \(d(u)F_{\mathrm{ax}}(u)\) implies
\[
F_{\mathrm{ax}}(l^{-1})
\geq \frac{d(R^{-1})}{d(l^{-1})}F_{\mathrm{ax}}(R^{-1})
\geq k F_{\mathrm{ax}}(R^{-1}),
\]
using \(d(u)\asymp u^2\) for \(0<u\leq1\). This completes the first comparison in \eqref{eq:2.47}.

The second follows from \(R^2d(R^{-1})\asymp1\). Since \(d(u)F_{\mathrm{ax}}(u)\) increases in \(u\), \eqref{eq:2.49} and thence \eqref{eq:2.48} follow with constants independent of \(\beta\). Passage to the critical state in the real-space inequalities uses \eqref{eq:2.38} on the finite boxes.
\end{proof}

\subsection{Pointwise infrared and gradient estimates}\label{sec:2.10}

For every \(R>0\) put
\[
D_{\mathrm{sp}}(R)=\sup_{\rho(x)\geq R}C(x).
\]
We use the reflection transfer operators to control differences between separated layers, and then average these differences over a box. This gives the pointwise estimates needed for spatial comparisons, in the reflection-positive setting of \cite{AizenmanDuminilCopin2021,FSS1976}.

\begin{lemma}[Pointwise infrared bound]\label{lem:2.13}
For either model, uniformly for \(0\leq\beta\leq\beta_c\) and \(R\geq1\),
\begin{equation}\label{eq:2.52}
D_{\mathrm{sp}}(R)\leq K\frac{\chi_R}{R^4},
\qquad
0\leq C(x)\leq K h_2(x),
\qquad h_2(x)=\langle x\rangle^{-2},\quad
\langle x\rangle=1+|x|.
\end{equation}

\end{lemma}
\begin{proof}
The construction of the transfer operator \(\mathsf T_n\) in Lemma~\ref{lem:2.12} used only reflection positivity and invariance for its positivity and contractivity. These properties hold throughout the closed interval \(0\leq\beta\leq\beta_c\). The spectral theorem gives
\begin{equation}\label{eq:2.53}
\|(I-\mathsf T_n)\mathsf T_n^j\|
\leq\sup_{0\leq t\leq1}(1-t)t^j
\leq\frac1{j+1}
\qquad(j\geq0).
\end{equation}

We first establish a difference estimate with the pointwise supremum on its right. Suppose \(r\geq64\), \(w\cdot n\geq r/2\), and \(n\) is a signed coordinate or face-diagonal vector as in Lemma~\ref{lem:2.12}. Write
\[
l=\left\lfloor\frac{w\cdot n}{|n|^2}\right\rfloor,
\qquad y=w-ln,\qquad 0\leq y\cdot n<|n|^2,
\qquad m=\lfloor l/3\rfloor .
\]
Then \(l\geq r/4-1\) and \(m\geq r/16\). In the reflection inner product,
\[
\begin{aligned}
C(w+n)-C(w)
&=(z_0,(\mathsf T_n-I)\mathsf T_n^l z_y)_n\\
&=(\mathsf T_n^m z_0,
  (\mathsf T_n-I)\mathsf T_n^{l-2m}
  \mathsf T_n^m z_y)_n .
\end{aligned}
\]
Here the subscripts on the spin observables \(z_0,z_y\) denote their lattice sites. The two squared endpoint norms are
\[
\|\mathsf T_n^m z_0\|_n^2=C(2mn),
\qquad
\|\mathsf T_n^m z_y\|_n^2
=C\left(\left(2m+\frac{2y\cdot n}{|n|^2}\right)n\right).
\]
These identities follow by reflecting the supports in \(n\cdot x=0\). Both separations have maximum norm at least \(2m\). The middle operator has norm at most \((l-2m+1)^{-1}\) by \eqref{eq:2.53}. Consequently
\begin{equation}\label{eq:2.54}
|C(w+n)-C(w)|\leq\frac{K}{r}D_{\mathrm{sp}}(r/8).
\end{equation}

We convert this to all signed coordinate differences at a point \(x\) with \(\rho(x)=r\geq64\). Choose a signed coordinate vector \(e\) with \(x\cdot e=r\). The steps \(e,-e\) follow from \eqref{eq:2.54} at \(x\) and \(x-e\), respectively. For a transverse signed coordinate step \(d\), if \(x\cdot d\geq0\), apply \eqref{eq:2.54} to the diagonal \(e+d\) at \(x\), and to \(e\) at \(x+d\). Their differences give \(C(x+d)-C(x)\). If \(x\cdot d<0\), apply it to \(e-d\) at \(x+d\) and to \(e\) at \(x\), using
\[
(x+d)\cdot(e-d)=r-x\cdot d-1\geq r.
\]
Thus, after a fixed enlargement of \(K\),
\begin{equation}\label{eq:2.55}
|C(x+d)-C(x)|\leq \frac{K}{r}D_{\mathrm{sp}}(r/8)
\quad\text{for every signed coordinate vector }d.
\end{equation}

Let \(0<\varepsilon\leq1/4\). For \(r=\rho(x)\geq128\) and \(y\in B_{\varepsilon r}(x)\), join \(x\) to \(y\) by a coordinate path with at most \(4\varepsilon r\) steps lying in the same box. Along this path the maximum norm is at least \(3r/4\). Summing \eqref{eq:2.55} gives
\[
C(x)\leq C(y)+K\varepsilon D_{\mathrm{sp}}(k_1r)
\]
with an absolute \(k_1\in(0,1)\), for example \(k_1=1/16\). The box contains at least \((\varepsilon r)^4\) vertices and is contained in \(B_{2r}\). Averaging over \(y\) and applying \eqref{eq:2.48} yields
\[
C(x)\leq K_\varepsilon\frac{\chi_r}{r^4}
           +K\varepsilon D_{\mathrm{sp}}(k_1r).
\]
For \(r\geq R\geq128\), \eqref{eq:2.48} gives
\(\chi_r/r^4\leq K\chi_R/(R^2r^2)\leq K\chi_R/R^4\). Taking the supremum therefore gives
\begin{equation}\label{eq:2.56}
D_{\mathrm{sp}}(R)
\leq K_\varepsilon\frac{\chi_R}{R^4}
     +K\varepsilon D_{\mathrm{sp}}(k_1R).
\end{equation}

Fix \(\varepsilon\) so small that \(\theta=K\varepsilon\) satisfies \(\theta k_1^{-4}<1/2\), with \(K\) the coefficient in the second term of \eqref{eq:2.56}. For \(R\geq128\), let \(j\) be the least positive integer with \(k_1^jR<128\). Iteration and monotonicity of the box sums give
\[
D_{\mathrm{sp}}(R)
\leq K_\varepsilon\frac{\chi_R}{R^4}
        \sum_{i=0}^{j-1}(\theta k_1^{-4})^i
     +\theta^jD_{\mathrm{sp}}(k_1^jR).
\]
The last term is at most \(M_*k_1^{4j}\leq M_*128^4R^{-4}\), since \(\theta\leq k_1^4\). The uniform lower bound \(\chi_R\geq C(0)\geq m_1>0\) absorbs it. For \(1\leq R<128\) the same conclusion follows by increasing \(K\) and using Lemma~\ref{lem:2.3}. This proves the first estimate in \eqref{eq:2.52}.

For \(x\ne0\) apply that estimate at \(R=\rho(x)\) and use \eqref{eq:2.44} to obtain \(C(x)\leq K\rho(x)^{-2}\). The inequalities \(\rho(x)\leq|x|\leq2\rho(x)\) and the uniform diagonal bound give the second estimate, including \(x=0\).
\end{proof}

\begin{lemma}[Scalar gradient estimate]\label{lem:2.14}
Uniformly for \(0\leq\beta\leq\beta_c\), \(x,h\in\mathbb Z^4\), \(x\ne0\), and \(|h|\leq|x|/4\),
\begin{equation}\label{eq:2.57}
|C(x+h)-C(x)|
\leq K\frac{|h|}{|x|^3}.
\end{equation}

\end{lemma}
\begin{proof}
For \(\rho(x)=r\geq64\) the separated-layer estimate \eqref{eq:2.55} and Lemma~\ref{lem:2.13} give
\[
|C(x+d)-C(x)|
\leq \frac K r D_{\mathrm{sp}}(r/8)
\leq Kr^{-3}
\]
for every signed coordinate vector \(d\). The two inverse powers of \(r\) in the endpoint norm product come from the reflected separations in \eqref{eq:2.54}, both at least \(r/8\), and the remaining power comes from \eqref{eq:2.53}. The bound for \(1\leq r<64\) follows by increasing \(K\) and using the uniform local second moment. In particular the unit-step bound holds both as \(K\rho(x)^{-3}\) and as \(K|x|^{-3}\) for \(x\ne0\).

Join \(x\) to \(x+h\) by changing each coordinate monotonically through its prescribed displacement. The number of steps is \(\sum_i|h_i|\leq2|h|\). At every intermediate point \(z\), coordinatewise monotonicity gives \(|z-x|\leq|h|\), and therefore \(|z|\geq3|x|/4\). Summing the Euclidean unit-step estimate proves \eqref{eq:2.57}. The same construction with \(\rho(h)\leq\rho(x)/4\) uses at most \(4\rho(h)\) steps and keeps \(\rho(z)\geq3\rho(x)/4\), giving the corresponding maximum-norm estimate.
\end{proof}

\subsection{Box geometry and the bubble diagram}\label{sec:2.11}

\begin{lemma}[Box comparisons]\label{lem:2.15}
For every real \(L\geq1\) and \(0\leq\beta\leq\beta_c\),
\begin{equation}\label{eq:2.58}
\begin{aligned}
L^4\chi_L&\leq\mathcal V_L\leq KL^4\chi_L,\\
\sup_v H_L(v)&\leq K\chi_L,\\
H_L(v)&\leq KL^4\frac{\chi_{\rho(v)}}{\rho(v)^4}
\qquad\bigl(\rho(v)\geq2L\bigr).
\end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{eq:2.59}
\begin{aligned}
\sum_v H_L(v)^4&\leq KL^4\chi_L^4,\\
\sum_{v\notin B_{ML}}H_L(v)^4
&\leq KM^{-4}L^{12}
\qquad(M\geq2).
\end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Translation invariance and positivity give
\[
\mathcal V_L=\sum_h C(h)|B_L\cap(B_L-h)|.
\]
For every \(h\in B_L\),
\[
|B_L\cap(B_L-h)|
=\prod_{i=1}^4(2\lfloor L\rfloor+1-|h_i|)
\geq(\lfloor L\rfloor+1)^4\geq L^4.
\]
Restriction of the sum to these displacements proves the lower bound.

If \(\rho(v)\leq2L\), then \(H_L(v)\leq\chi_{3L}\leq K\chi_L\) by \eqref{eq:2.48}. If \(\rho(v)\geq2L\), every \(x\in B_L\) satisfies \(\rho(x-v)\geq\rho(v)/2\). Consequently \eqref{eq:2.52} and monotonicity of the box susceptibility give
\[
H_L(v)\leq KL^4\frac{\chi_{\rho(v)}}{\rho(v)^4}
\leq K\chi_L\frac{L^2}{\rho(v)^2},
\]
where the last inequality follows from \eqref{eq:2.48}. This proves the remaining bounds in \eqref{eq:2.58}, since \(\mathcal V_L=\sum_{v\in B_L}H_L(v)\).

Inside \(B_{2L}\) the fourth powers sum to at most \(KL^4\chi_L^4\). On the annulus \(2^jML<\rho(v)\leq2^{j+1}ML\), with \(M\geq2\) and \(j\geq0\), their sum is at most
\[
K(2^jML)^4\chi_L^4(2^jM)^{-8}
=K2^{-4j}M^{-4}L^4\chi_L^4.
\]
Summing the geometric series first with \(M=2\) and then with arbitrary \(M\geq2\), and using \(\chi_L\leq KL^2\) in the latter estimate, proves \eqref{eq:2.59}.
\end{proof}

Define the bubble diagram by
\begin{equation}\label{eq:2.60}
\mathscr B(R)=\sum_{x\in B_R}C(x)^2.
\end{equation}
The pointwise infrared bound gives \(\mathscr B(R)\leq K\log(2+R)\). We shall need a comparison that retains the dependence of the increments on the axial spectral function. The use of bubble increments at the upper critical dimension is related to the multiscale estimates of \cite{AizenmanDuminilCopin2021} and the infrared method of \cite{FSS1976}.

\begin{lemma}[Quantitative bubble increments]\label{lem:2.16}
Suppose \(0\leq\beta<\beta_c\). For \(i\geq0\), put
\[
\begin{gathered}
s_i=2^i,\qquad R_i=e^{s_i},\qquad
\mathcal A_i=B_{R_{i+1}}\setminus B_{R_i},\\
a_i=d(R_i^{-1})F_{\mathrm{ax}}(R_i^{-1}),
\qquad
\Delta_i=\sum_{u\in\mathcal A_i}C(u)^2.
\end{gathered}
\]
The sequence \(a_i\) is nonincreasing and uniformly bounded. Let \(t_0=\lceil R_i\rceil\), \(t_\ell=2^\ell t_0\), and let \(n\) be the largest nonnegative integer for which \(t_n\leq R_{i+1}\). Then
\begin{equation}\label{eq:2.61}
\begin{aligned}
\mathscr B(R_{i+1})
&\leq K+2^{20}\sum_{k=0}^i s_ka_k^2
&& (i\geq0),\\
\Delta_i&\geq2^{-68}s_i a_{i+1}^2
&&\bigl(s_i\ \text{ sufficiently large},\
K4^{-n/2}\leq2^{-29}a_{i+1}\bigr).
\end{aligned}
\end{equation}
The constant in the condition on \(4^{-n/2}\) can be chosen independently of \(\beta\) and \(i\). Without this condition one has \(\Delta_i\geq k s_i a_{i+1}^2-K\) for every \(i\geq0\).

\end{lemma}
\begin{proof}
The monotonicity follows from \eqref{eq:2.45}. Uniform boundedness follows from \eqref{eq:2.47} and \eqref{eq:2.44}.

We first prove the upper bound. Write \(t=|p|_\infty\). For \(0<t\leq R_k^{-1}\), spectral monotonicity and \(d(t)\geq t^2/4\) give
\[
0\leq\widehat C(p)\leq F_{\mathrm{ax}}(t)
\leq\frac{a_k}{d(t)}
\leq4a_kt^{-2}.
\]
Split the Fourier inverse into \(C_{\rm lo}+C_{\rm hi}\) at \(t=R_{i+1}^{-1}\), including the frequency cube below this threshold in \(C_{\rm lo}\). The volume of the cube \(\{|p|_\infty\leq t\}\) is \(16t^4\) for \(0\leq t\leq\pi\). Hence
\[
\sup_x|C_{\rm lo}(x)|
\leq\frac{4\cdot64}{(2\pi)^4}a_{i+1}
\int_0^{R_{i+1}^{-1}}t\,dt
=\frac{128}{(2\pi)^4}a_{i+1}R_{i+1}^{-2}.
\]
Since \(|B_R|\leq81R^4\) for \(R\geq1\), the squared mass of \(C_{\rm lo}\) on \(B_{R_{i+1}}\) is bounded by \(Ka_{i+1}^2\leq K\).

On each frequency band \(R_{k+1}^{-1}<t\leq R_k^{-1}\), Parseval's identity with the conventions of \eqref{eq:2.39} bounds the squared mass of its inverse transform by
\[
\frac{16\cdot64}{(2\pi)^4}a_k^2
\int_{R_{k+1}^{-1}}^{R_k^{-1}}\frac{dt}{t}
=\frac{1024}{(2\pi)^4}s_ka_k^2.
\]
The region \(t>R_0^{-1}\) contributes at most \(K\), since there \(\widehat C(p)\leq F_{\mathrm{ax}}(R_0^{-1})\leq K\). The frequency bands are disjoint. Applying Parseval to their union, followed by
\[
|C_{\rm lo}+C_{\rm hi}|^2
\leq2|C_{\rm lo}|^2+2|C_{\rm hi}|^2,
\]
gives the first line of \eqref{eq:2.61}, since \(2048/(2\pi)^4<2^{20}\). This argument applies to every \(i\geq0\).

For the lower bound, \eqref{eq:2.46}, the inequality \(d(t)\leq t^2\), and the monotonicity in \eqref{eq:2.45} imply, for every integer \(1\leq r\leq R_{i+1}\),
\[
\frac{\chi_r}{r^2}
\geq2^{-28}r^{-2}F_{\mathrm{ax}}(r^{-1})
\geq2^{-28}d(r^{-1})F_{\mathrm{ax}}(r^{-1})
\geq2^{-28}a_{i+1}.
\]
With the radii in the statement,
\[
n=\left\lfloor\frac{\log(R_{i+1}/\lceil R_i\rceil)}
                            {\log2}\right\rfloor
=\frac{s_i}{\log2}+O(1).
\]
For \(1\leq k,\ell\leq n\), define
\[
h_k=t_k^{-2}\sum_{u\in B_{t_k}\setminus B_{t_{k-1}}}C(u),
\qquad
f_\ell=\frac{\chi_{t_\ell}-\chi_{t_0}}{t_\ell^2}.
\]
The annuli in these sums are disjoint subsets of \(\mathcal A_i\). By Cauchy--Schwarz and \(|B_t|\leq81t^4\),
\[
\sum_{k=1}^n h_k^2\leq81\Delta_i.
\]
The exact identity \(f_\ell=\sum_{k=1}^\ell4^{-(\ell-k)}h_k\) yields the discrete Hardy bound
\[
\sum_{\ell=1}^n f_\ell^2
\leq\left(\sum_{j\geq0}4^{-j}\right)^2\sum_{k=1}^nh_k^2
\leq144\Delta_i.
\]
Indeed, extend the sequence \(h_k\) by zero and apply the triangle inequality in \(\ell^2\) to the sum of its translates.

By \eqref{eq:2.44}, \(\chi_{t_0}/t_\ell^2\leq K4^{-\ell}\). Under the stated condition, every \(\ell\geq n/2\) therefore satisfies
\[
f_\ell\geq2^{-28}a_{i+1}-K4^{-n/2}
\geq2^{-29}a_{i+1}.
\]
For sufficiently large \(s_i\) one has \(n\geq s_i\), and at least \(n/2\) indices in \(\{1,\ldots,n\}\) satisfy \(\ell\geq n/2\). Consequently
\[
\Delta_i\geq\frac{n}{288}\,2^{-58}a_{i+1}^2
\geq2^{-68}s_i a_{i+1}^2.
\]
Finally, using \((A-B)^2\geq A^2/2-B^2\) with \(A=\chi_{t_\ell}/t_\ell^2\) and \(B=\chi_{t_0}/t_\ell^2\) gives
\[
144\Delta_i\geq n\,2^{-57}a_{i+1}^2
-K\sum_{\ell\geq1}16^{-\ell}.
\]
The asserted unconditional estimate follows from the formula for \(n\) and the uniform bound on \(a_{i+1}\).
\end{proof}

\section{Subcritical exponential clustering and strong-dual tightness}\label{app:C}

\subsection{Subcritical clustering and anchored cumulants}\label{sec:2.17}

We next establish absolute convergence of the integrated connected correlations at every fixed order. The argument combines the finite-set criterion of \cite{Lieb1980,Simon1980}, correlation monotonicity \cite{Ginibre1970}, and the prescribed-pairing representation \cite{BFS1982}.

\begin{lemma}[Exponential clustering at fixed order and volume density]\label{lem:2.22}
Fix \(0<\beta<\beta_c\) and an integer \(n\geq2\). There exist \(K_{n,\beta}<\infty\) and \(k_{n,\beta}>0\) such that, for every component assignment and all labeled vertices,
\begin{equation}\label{eq:2.92}
|U_n^{\alpha_1\ldots\alpha_n}(x_1,\ldots,x_n)|
\leq K_{n,\beta}
\exp\{-k_{n,\beta}\operatorname{diam}(x_1,\ldots,x_n)\}.
\end{equation}
Here the diameter is Euclidean. In particular, every fixed-order anchored cumulant is absolutely summable. For every sequence of lattice cubes \(Q_R\) with side length tending to infinity and every \(m\geq1\),
\begin{equation}\label{eq:2.93}
\lim_{R\to\infty}
\frac{\kappa_{2m}(\sum_{x\in Q_R}\phi_x^1)}{|Q_R|}
=\sum_{x_2,\ldots,x_{2m}}
U_{2m}^{1\ldots1}(0,x_2,\ldots,x_{2m}).
\end{equation}

\end{lemma}
\begin{proof}
Proposition~\ref{prop:2.9} gives
\[
C_\beta(x,y)\leq K_\beta e^{-k_\beta|x-y|}.
\]
By Lemma~\ref{lem:2.4}, the same upper bound holds in finite free volumes after arbitrary decreases of the ferromagnetic couplings.

We first prove factorization for two groups of insertions, of combined degree at most \(n\), separated by maximum-norm distance \(r\). It suffices to treat \(r\geq12\), since all moments of bounded degree are uniformly bounded by Lemma~\ref{lem:2.3} and H\"older's inequality. Around the first group form the union \(D\) of boxes of radius \(\lfloor r/3\rfloor\) centered at its insertion sites. Every endpoint of a nearest-neighbor edge crossing the boundary of \(D\) is at distance at least \(kr\) from every insertion. For an insertion in the first group this follows from the inclusion of its entire box in \(D\), and for an insertion in the second group it follows from the separation \(r\) and the triangle inequality. The number of crossing edges is at most \(K_n(1+r)^4\).

In a finite volume containing the insertions, decrease all the boundary couplings to zero. Denote a current choice of the couplings by \(\boldsymbol\beta\), its expectation by \(\langle\cdot\rangle_{\boldsymbol\beta}\), and its two-point function by \(C_{\boldsymbol\beta}\). Consider any complex monomial \(M\) in a subcollection of the insertion labels. If its charge is nonzero, its expectation vanishes throughout the interpolation by rotation invariance. For a neutral monomial and a crossing edge \(\{u,v\}\), differentiation gives
\[
\begin{aligned}
\partial_{\beta_{uv}}\langle M\rangle_{\boldsymbol\beta}
={}&\tfrac12\langle M z_u\bar z_v\rangle_{\boldsymbol\beta}
+\tfrac12\langle M\bar z_u z_v\rangle_{\boldsymbol\beta}\\
&-\langle M\rangle_{\boldsymbol\beta}C_{\boldsymbol\beta}(u,v).
\end{aligned}
\]
The derivative is nonnegative by Lemma~\ref{lem:2.4}. In either of the two oriented moments, sum first over the prescribed pairings in which the additional positive and negative labels are paired with one another. For each pairing of the original labels, integrate the original paths with their combined consumption \(t\). The mass of the new path, integrated last, is \(C_{\boldsymbol\beta,t}(u,v)\) or \(C_{\boldsymbol\beta,t}(v,u)\). Both are bounded by \(C_{\boldsymbol\beta}(u,v)\) by \eqref{eq:2.11}. Summing over the original pairings, the contribution in either orientation is at most
\[
\langle M\rangle_{\boldsymbol\beta}C_{\boldsymbol\beta}(u,v).
\]
Averaging the two orientations gives this same bound, which is cancelled in the derivative upper bound by the normalization term.

Every remaining pairing connects at least one boundary endpoint to an original insertion. Its simultaneous path sum is bounded by the product of its unconsumed two-point functions by \eqref{eq:2.21}. One of the factors is at most \(K_\beta e^{-k_\beta kr}\), while all other factors are uniformly bounded. The number of pairings is bounded in terms of \(n\). Nonnegativity of the derivative therefore gives
\[
\bigl|\partial_{\beta_{uv}}\langle M\rangle_{\boldsymbol\beta}\bigr|
\leq K_{n,\beta}e^{-k'_\beta r}.
\]
Integrate over all boundary couplings, each varying over an interval of length at most \(\beta\). Writing \(\langle\cdot\rangle_{\rm cut}\) for the resulting expectation, we obtain
\[
|\langle M\rangle-\langle M\rangle_{\rm cut}|
\leq K_{n,\beta}(1+r)^4e^{-k'_\beta r}.
\]
The same bound holds for Cartesian monomials by expansion into complex charges. It is uniform in the finite volume and applies to every subcollection of the original insertions.

Let \(A,B\) be two such monomials supported in the first and second groups, respectively. The cut measure factors between \(D\) and its complement. Applying the last estimate separately to \(AB,A,B\) gives
\[
\begin{aligned}
|\langle AB\rangle-\langle A\rangle\langle B\rangle|
\leq{}&
|\langle AB\rangle-\langle AB\rangle_{\rm cut}|\\
&+|\langle A\rangle_{\rm cut}-\langle A\rangle|\,
  |\langle B\rangle_{\rm cut}|\\
&+|\langle A\rangle|\,
  |\langle B\rangle_{\rm cut}-\langle B\rangle|\\
\leq{}&K_{n,\beta}(1+r)^4e^{-k'_\beta r}.
\end{aligned}
\]
The boundedness of the marginal moments used here follows from Lemma~\ref{lem:2.3}. Taking free thermodynamic limits proves the same factorization estimate with the original infinite-volume marginal expectations.

Let \(D_x=\operatorname{diam}(x_1,\ldots,x_n)\). Take a Euclidean minimum spanning tree on the labeled positions, allowing zero-length edges between coincident labels. A longest edge has length at least \(D_x/(n-1)\), since the path joining a pair of vertices at distance \(D_x\) contains at most \(n-1\) edges. Removing the longest edge gives two nonempty groups. Any shorter edge joining these groups would produce a spanning tree of smaller total length. Their mutual Euclidean distance is therefore at least \(D_x/(n-1)\), and their maximum-norm distance is at least \(D_x/(2(n-1))\).

Compare the joint law of the \(n\) labeled spins with the product of its marginal laws on these two groups. For every subset of the labels, the corresponding moment changes by at most
\[
K_{n,\beta}(1+D_x)^4e^{-k''_{n,\beta}D_x},
\]
by the factorization estimate, with zero change for a subset contained in a single group. In the moment-cumulant formula
\[
\operatorname{cum}(Y_1,\ldots,Y_n)
=\sum_{\pi}(|\pi|-1)!(-1)^{|\pi|-1}
\prod_{B\in\pi}\left\langle\prod_{i\in B}Y_i\right\rangle,
\]
the sum ranges over the partitions of \(\{1,\ldots,n\}\). Telescoping each product of moments and using their uniform bounds shows that the cumulant changes by at most the same expression with a larger \(K_{n,\beta}\). The mixed cumulant under the product of the two marginal laws vanishes, since the logarithm of its joint moment generating function is the sum of two functions of disjoint sets of variables. Absorbing the polynomial factor into the exponential proves \eqref{eq:2.92}, including bounded diameters by enlargement of the constant.

For \(x_1=0\), the number of displacement tuples of diameter at most \(R\) is at most \(K_n(1+R)^{4(n-1)}\). Thus \eqref{eq:2.92} implies absolute summability. By multilinearity of cumulants and translation invariance,
\[
\begin{aligned}
&\frac{\kappa_{2m}(\sum_{x\in Q_R}\phi_x^1)}{|Q_R|}\\
&\quad=
\sum_{x_2,\ldots,x_{2m}}
U_{2m}^{1\ldots1}(0,x_2,\ldots,x_{2m})
\frac{|Q_R\cap(Q_R-x_2)\cap\cdots\cap(Q_R-x_{2m})|}
     {|Q_R|}.
\end{aligned}
\]
The ratio lies in \([0,1]\) and tends to one for each fixed displacement tuple, since a boundary layer of fixed width has vanishing relative volume in \(Q_R\). Dominated convergence proves \eqref{eq:2.93}.
\end{proof}

\subsection{Uniform normalization of the field and strong-dual tightness}\label{sec:2.18}

We conclude the preliminaries with the test-function estimates and the topological facts needed for the passage to scaling limits. Write \(\mathcal S=\mathcal S(\mathbb R^4;\mathbb R^2)\) and equip its dual \(\mathcal S'_b\) with the topology of uniform convergence on bounded subsets of \(\mathcal S\).

\begin{lemma}[Box covering, Schwartz test-function bounds, and strong-dual tightness]\label{lem:2.23}
Uniformly for \(0\leq\beta\leq\beta_c\), \(L\geq1\), and integers \(j\geq0\),
\begin{equation}\label{eq:2.94}
\begin{aligned}
V_{\beta,2^jL}^{1/2}
&\leq K2^{4j}V_{\beta,L}^{1/2},\\
V_{\beta,T}
&\leq K(T/L)^6V_{\beta,L}
\qquad(1\leq L\leq T).
\end{aligned}
\end{equation}
For every \(s>4\), every real Schwartz function \(f\), and every component \(\alpha\),
\begin{equation}\label{eq:2.95}
\sup_{\substack{L\geq1\\0\leq\beta\leq\beta_c}}
\|\Phi_{\beta,L}^\alpha(f)\|_{L^2(\mu_\beta)}
\leq K_s p_s(f).
\end{equation}
The same bound holds for the vector field evaluated on \(\boldsymbol f\), with \(p_s(\boldsymbol f)=p_s(f^1)+p_s(f^2)\). For every bounded function supported in a fixed continuum box \(B\),
\begin{equation}\label{eq:2.96}
\mathbb E_\beta|\Phi_{\beta,L}^\alpha(f)|^2
\leq K_B L^{-4}\sum_x|f(x/L)|^2.
\end{equation}
The unit-box normalization is
\begin{equation}\label{eq:2.97}
\operatorname{Var}_\beta
\left(\Phi_{\beta,L}^\alpha(\mathbf1_{[-1,1]^4})\right)=1.
\end{equation}
It persists under mean-square extension of every subsequential limiting covariance as \(L\to\infty\) to the unit-box indicator.

There is a Hermite--Hilbert scale \(H_r\) associated with \(A=1-\Delta+|u|^2\) on \(\mathbb R^4\), acting diagonally on the two components, with orthonormal Hermite eigenbasis \((\psi_k)_{k\geq1}\) and eigenvalues \(\lambda_k\), such that for suitable integers \(q''>q'>0\),
\begin{equation}\label{eq:2.98}
\begin{gathered}
H_{-q'}\ \lhook\joinrel\xrightarrow{\ \mathrm{compact}\ }\ 
H_{-q''}\ \lhook\joinrel\xrightarrow{\ \mathrm{continuous}\ }\ 
\mathcal S'_b,\\
\sup_{\substack{L\geq1\\0\leq\beta\leq\beta_c}}
\mathbb E_\beta\|\Phi_{\beta,L}\|_{-q'}^2<\infty,\\
\mathcal B(\mathcal S'_b)
=\sigma\bigl(T\mapsto T(\psi_k):k\geq1\bigr).
\end{gathered}
\end{equation}
In particular, the field laws are tight in the separable Hilbert space \(H_{-q''}\) and in \(\mathcal S'_b\).

\end{lemma}
\begin{proof}
Cover \(B_{2^jL}\) by at most \(K2^{4j}\) translates of \(B_L\). Such a covering follows by covering each coordinate interval by consecutive intervals of \(2\lfloor L\rfloor+1\) lattice sites. Partition the larger box into disjoint subsets of these translates. Nonnegativity of the covariance bounds the variance of the sum over each subset by \(V_{\beta,L}\). The triangle inequality in \(L^2(\mu_\beta)\) proves the first line of \eqref{eq:2.94}.

For the sharper estimate, \eqref{eq:2.58} and \eqref{eq:2.48} give
\[
V_{\beta,T}\leq KT^4\chi_{\beta,T}
\leq KT^4(T/L)^2\chi_{\beta,L}
\leq K(T/L)^6V_{\beta,L}.
\]
The comparison holds at \(\beta=0\), where \(\chi_{\beta,R}=m_1\) for \(R\geq1\), and at \(\beta_c\) by the real-space extension of \eqref{eq:2.48}, equivalently by \eqref{eq:2.38} at the two fixed radii.

Put
\[
A_0=B_L,\qquad A_j=B_{2^jL}\setminus B_{2^{j-1}L}
\quad(j\geq1).
\]
For \(x\in A_j\), the definition of \(p_s\) gives
\[
|f(x/L)|\leq 2^s p_s(f)2^{-sj}.
\]
For any finite \(D\subseteq A_j\), covariance nonnegativity and the first line of \eqref{eq:2.94} imply
\[
\begin{aligned}
\left\|V_{\beta,L}^{-1/2}
\sum_{x\in D}f(x/L)\phi_x^\alpha\right\|_2
&\leq2^sp_s(f)2^{-sj}
\frac{V_{\beta,2^jL}^{1/2}}{V_{\beta,L}^{1/2}}\\
&\leq K_s p_s(f)2^{-(s-4)j}.
\end{aligned}
\]
Summation over \(j\) proves convergence in \(L^2\) and \eqref{eq:2.95}. The vector statement follows by the triangle inequality. The same proof applies to any real function with finite \(p_s\).

If \(f\) is supported in a fixed continuum box \(B\), the sampled support is contained in \(B_{K_BL}\) for a constant \(K_B\geq1\). For each \(x\) in this support, the sum of \(G_\beta(x,y)\) over the support is bounded by \(K_B\chi_{\beta,L}\) by \eqref{eq:2.48}. Symmetry and \(2|rs|\leq r^2+s^2\) give
\[
\sum_{x,y}f(x/L)f(y/L)G_\beta(x,y)
\leq K_B\chi_{\beta,L}\sum_x|f(x/L)|^2.
\]
Division by \(V_{\beta,L}\geq L^4\chi_{\beta,L}/2\) proves \eqref{eq:2.96}.

The identity \eqref{eq:2.97} follows directly from \eqref{eq:1.5} and \eqref{eq:1.6}. Let \(D=[-1,1]^4\). Choose smooth functions \(f_\varepsilon\) with \(0\leq f_\varepsilon\leq1\), supported in a common compact box for \(0<\varepsilon<1/2\), and equal to \(\mathbf1_D\) outside the \(\varepsilon\)-neighborhood of \(\partial D\). They may be chosen as inner or outer smooth approximations. Counting the lattice points in the union of the eight boundary slabs gives the squared discrete \(L^2\) norm bound
\[
L^{-4}\sum_x
|f_\varepsilon(x/L)-\mathbf1_D(x/L)|^2
\leq K(\varepsilon+L^{-1}).
\]
Indeed, each slab has at most \(K(1+\varepsilon L)\) choices in its normal coordinate and at most \(KL^3\) choices in the other coordinates. By \eqref{eq:2.96},
\[
\lim_{\varepsilon\downarrow0}\limsup_{L\to\infty}
\sup_{0\leq\beta\leq\beta_c}
\mathbb E_\beta
|\Phi_{\beta,L}^\alpha(f_\varepsilon-\mathbf1_D)|^2=0.
\]
For smooth tests supported in a common compact box the right side of \eqref{eq:2.96} converges, apart from its constant, to the squared continuum \(L^2\) norm. Every subsequential limiting covariance therefore defines a bounded positive bilinear form on the \(L^2\) completion of such tests, by Cauchy--Schwarz. Along a weakly convergent sequence of field laws, the covariance on smooth tests indeed converges to that of the limiting law. The real Wick bound \eqref{eq:2.27} and \eqref{eq:2.95} give, by spatial truncation,
\[
\mathbb E_\beta|\Phi_{\beta,L}^\alpha(f)|^4
\leq3\bigl(\mathbb E_\beta
|\Phi_{\beta,L}^\alpha(|f|)|^2\bigr)^2
\leq K_s p_s(f)^4,
\]
which provides uniform integrability of the products of two test evaluations. The preceding approximation and the \(L^2\) triangle inequality transfer the variance one in \eqref{eq:2.97} to the extension at \(\mathbf1_D\).

We now construct the Hilbert scale and establish strong-dual tightness. Let \((h_j)_{j\geq0}\) be the normalized one-dimensional Hermite functions, and let \(\boldsymbol e_1,\boldsymbol e_2\) be the Cartesian basis of \(\mathbb R^2\). Enumerate
\[
\psi_{\boldsymbol n,\alpha}(u)
=\boldsymbol e_\alpha\prod_{i=1}^4 h_{n_i}(u_i),
\qquad \boldsymbol n\in\mathbb N_0^4,\quad \alpha\in\{1,2\},
\]
as \((\psi_k)_{k\geq1}\) in nondecreasing order of the eigenvalues of \(A\). These functions form an orthonormal basis of \(L^2(\mathbb R^4;\mathbb R^2)\). The product Hermite equations give
\[
A\psi_{\boldsymbol n,\alpha}
=(5+2|\boldsymbol n|_1)\psi_{\boldsymbol n,\alpha}.
\]
The multiplicity of \(5+2j\) is \(2\binom{j+3}{3}\), so
\[
\sum_{k\geq1}\lambda_k^{-b}
=2\sum_{j\geq0}\binom{j+3}{3}(5+2j)^{-b}
<\infty\qquad(b>4).
\]

For \(r\geq0\), let \(H_r\) be the completion of the finite Hermite sums under
\[
\|\boldsymbol f\|_r^2
=\sum_{k\geq1}\lambda_k^{2r}
|\langle\boldsymbol f,\psi_k\rangle_{L^2}|^2,
\]
and let \(H_{-r}\) be its Hilbert dual relative to the \(L^2\) pairing. In coordinates,
\[
H_{-r}
=\left\{(t_k)_{k\geq1}:
\|(t_k)\|_{-r}^2
=\sum_{k\geq1}\lambda_k^{-2r}|t_k|^2<\infty\right\}.
\]

We recall explicitly why the integer-indexed norms \(\|\cdot\|_r\) generate the Schwartz topology. For a nonnegative integer \(r\),
\(\|\boldsymbol f\|_r=\|A^r\boldsymbol f\|_{L^2}\) on \(\mathcal S\), by integration by parts and the Hermite expansion. Since \(A^r\) is a differential operator with polynomial coefficients, this norm is continuous on \(\mathcal S\). Conversely, the one-dimensional relations
\[
\begin{aligned}
u h_j(u)&=\sqrt{j/2}\,h_{j-1}(u)
           +\sqrt{(j+1)/2}\,h_{j+1}(u),\\
h_j'(u)&=\sqrt{j/2}\,h_{j-1}(u)
           -\sqrt{(j+1)/2}\,h_{j+1}(u)
\end{aligned}
\]
hold with the term of index \(-1\) omitted. A word of length \(l\) in coordinate multiplications and derivatives is a sum of at most \(2^l\) shift operators on the Hermite indices. Each fixed shift has coefficients bounded by \(K_l\lambda_k^{l/2}\) and takes distinct admissible indices to distinct indices. Orthogonality thus gives a bound \(K_l\|\boldsymbol f\|_{l/2}\) for the \(L^2\) norm of the word applied to a finite Hermite sum. Applying the Sobolev inequality \(\|g\|_\infty\leq K\sum_{|\delta|\leq3}\|\partial^\delta g\|_2\) in four dimensions to \(u^\gamma\partial^\nu\boldsymbol f\) yields
\[
\sup_u |u^\gamma\partial^\nu\boldsymbol f(u)|
\leq K_{\gamma,\nu}\|\boldsymbol f\|_r
\qquad\bigl(2r\geq|\gamma|+|\nu|+3\bigr).
\]
The Sobolev inequality here follows from Fourier inversion and Cauchy--Schwarz using the integrability of \((1+|p|^2)^{-3}\) in four dimensions.

For any \(\boldsymbol f\in\mathcal S\), its Hermite partial sums converge in every \(H_r\) by the formula for \(\|A^r\boldsymbol f\|_2\). The preceding inequalities make these sums Cauchy in every Schwartz seminorm, with limit \(\boldsymbol f\) by \(L^2\) uniqueness. Conversely, the same inequalities show that any coefficient sequence belonging to every \(H_r\) has a Hermite series converging in \(\mathcal S\). This proves the topological identity \(\mathcal S=\bigcap_{r\geq0}H_r\) and the density of the finite Hermite sums in \(\mathcal S\).

For \(t\in H_{-r}\), set
\[
i_r(t)(\boldsymbol f)
=\sum_{k\geq1}t_k\langle\boldsymbol f,\psi_k\rangle_{L^2}.
\]
Cauchy--Schwarz gives
\[
\sup_{\boldsymbol f\in D}|i_r(t)(\boldsymbol f)|
\leq\|t\|_{-r}\sup_{\boldsymbol f\in D}\|\boldsymbol f\|_r
\]
for every bounded \(D\subset\mathcal S\). This proves continuity of \(i_r:H_{-r}\to\mathcal S'_b\), and evaluation on the basis proves injectivity. Every \(T\in\mathcal S'\) satisfies \(|T(\boldsymbol f)|\leq K_T\|\boldsymbol f\|_r\) for some integer \(r\), since these increasing norms generate the Schwartz topology. It therefore extends to \(H_r\) and belongs to \(i_r(H_{-r})\). We have proved
\[
\mathcal S'_b=\bigcup_{r\in\mathbb N_0}i_r(H_{-r})
\]
as a set.

Choose any \(s>4\) and an integer \(q\) large enough that \(p_s(\boldsymbol f)\leq K_s\|\boldsymbol f\|_q\). Such a \(q\) exists by the preceding Schwartz seminorm bounds. Choose \(q'=q+3\) and \(q''=q'+1\). By \eqref{eq:2.95} and Tonelli's theorem,
\[
\begin{aligned}
\mathbb E_\beta\sum_{k\geq1}
\lambda_k^{-2q'}|\Phi_{\beta,L}(\psi_k)|^2
&\leq K_s\sum_{k\geq1}
 \lambda_k^{-2q'}\|\psi_k\|_q^2\\
&=K_s\sum_{k\geq1}\lambda_k^{-2(q'-q)}
<\infty
\end{aligned}
\]
uniformly in \(\beta,L\). The sequence of Hermite coordinates therefore defines an \(H_{-q'}\)-valued random element almost surely. It is measurable as the limit of its finite coordinate truncations. Its image under \(i_{q'}\) is the original field, since the two continuous functionals agree on every Hermite function and the finite Hermite sums are dense in \(\mathcal S\). For the original continuity assertion one may also use Lemma~\ref{lem:2.3} directly. Indeed, \(\sum_x\langle x\rangle^{-6}|\phi_x|\) has finite expectation and is almost surely finite, which ensures continuity of the lattice sum on \(\mathcal S\) for each fixed \(L\).

The inclusion \(H_{-q'}\hookrightarrow H_{-q''}\) is compact. Its truncation to the first \(l\) coordinates has finite rank, and the norm of the remainder is at most
\[
\sup_{k>l}\lambda_k^{-(q''-q')}\longrightarrow0.
\]
Thus the closure in \(H_{-q''}\) of a bounded ball of \(H_{-q'}\) is compact. The uniform second-moment bound and Markov's inequality give tightness in \(H_{-q''}\), a separable complete Hilbert space. Continuity of \(i_{q''}\) gives tightness in the strong dual.

Finally, let \(\mathcal C=\sigma(T\mapsto T(\psi_k):k\geq1)\). Since each evaluation is strongly continuous, \(\mathcal C\subseteq\mathcal B(\mathcal S'_b)\). For every integer \(r\geq0\),
\[
E_r=i_r(H_{-r})
=\left\{T\in\mathcal S'_b:
\sum_{k\geq1}\lambda_k^{-2r}|T(\psi_k)|^2<\infty\right\}
\in\mathcal C.
\]
The equality follows from the coefficient description and density of the finite Hermite sums. The inverse coordinate map \(E_r\to H_{-r}\) is measurable for the trace of \(\mathcal C\), since its finite truncations are measurable and converge in \(H_{-r}\). If \(U\in\mathcal B(\mathcal S'_b)\), continuity of \(i_r\) makes \(i_r^{-1}(U)\) Borel in \(H_{-r}\). Its inverse image under the coordinate map is \(U\cap E_r\), which belongs to \(\mathcal C\). Taking the countable union over \(r\) gives \(U\in\mathcal C\), proving the last assertion of \eqref{eq:2.98}.
\end{proof}

All subsequent open-path estimates are made in the subcritical state. Finite-box cumulant bounds pass to \(\beta_c\) by \eqref{eq:2.38}. For Schwartz tests, the layer bounds in the proof of \eqref{eq:2.95} and the real Wick estimate \eqref{eq:2.27} give uniform convergence of spatial truncations in every fixed even moment, permitting the same passage for their joint moments and cumulants.

\section{Sharpness of the hyperbolic spatial recursion}\label{app:D}

\begin{remark}[Role of charge balance and initial-scale input]\label{rem:6.4}
Two features of the theorem deserve separate discussion.

First, the two charge families and their \(U(1)\) balance are essential for the separated spectral comparison. Consider two zero-field Ising spins with \(\rho=\mathbb E\sigma_1\sigma_2\in(0,1)\). Their logarithmic moment generating function is
\[
\log\cosh t+\log\cosh s+
\log(1+\rho\tanh t\tanh s).
\]
The coefficients of \(t^2s^2\) and \(t^3s^3\) are \(-\rho^2/2\) and \(\rho/9+\rho^3/3\), respectively. Thus
\[
\kappa_{2,2}=-2\rho^2,\qquad
\kappa_{3,3}=4\rho+12\rho^3.
\]
The scalar analogue obtained by inserting these mixed cumulants into \eqref{eq:6.20} would give
\[
D_2^{\mathrm{sc}}=\rho^2,\qquad
D_3^{\mathrm{sc}}=\rho^3+\rho/3>\rho^3
=(D_2^{\mathrm{sc}})^{3/2}.
\]
In particular, scalar Lee--Yang stability alone does not imply \eqref{eq:6.22} for separated weights.

Second, suppose (H1) and (H3) hold with a fixed \(\delta_0>0\), the susceptibility
\(\chi=\sum_x\mathbb E[z_0\bar z_x]\) satisfies \(0<\chi<\infty\), and \(\varepsilon=(\log T)^{-c/2}\) for \(T\geq T_0(m,K,\delta_0,c)\). Without (H2), the corresponding uniform linear-volume estimate has the weaker rate
\begin{equation}\label{eq:6.55}
\sup_{R\geq T}
\frac{D_m(Q_R,Q_R)}{|Q_R|\chi^mT^{4(m-1)}}
\leq C_m\varepsilon^{m-1}
=C_m(\log T)^{-c(m-1)/2}.
\end{equation}
To see the origin of this power, put \(S=T\varepsilon^{1/4}\), which tends to infinity. Hypothesis (H1) gives nonnegative two-point correlations by its degree-two coefficients. Hence
\[
D_2(Q_{\lceil S\rceil},Q_{\lceil S\rceil})^{1/2}
\leq D_1(Q_{\lceil S\rceil},Q_{\lceil S\rceil})
\leq K\chi S^4.
\]
For \(S\leq R<T\) and nonempty separated \(E,F\subset B_R\) (empty sets being trivial, so \(d\leq2R\)), pack simultaneous translates of \(E,F\) into \(B_{KT}\), with centers on a grid of spacing \(\lceil5R\rceil\). One can take at least \(k(T/R)^4\) translates inside \(B_{4T}\), with the two unions separated by at least \(d\), since \(d\leq2R\). For example, when \(R\leq T/10\) take coordinate shifts \(\lceil5R\rceil l\) with \(0\leq l<\lfloor T/\lceil5R\rceil\rfloor\), and for larger \(R\) use a single translate. Translation invariance, monotonicity in the second argument, and \eqref{eq:6.28} with \(C_2=1\) in the first argument give, for the translated unions \(E',F'\),
\[
k(T/R)^4D_2(E,F)\leq D_2(E',F').
\]
For large \(T\), \(4T\leq T^{1+\delta_0}\), so (H3) gives
\[
D_2(E,F)^{1/2}
\leq K\chi T^4\varepsilon(R/d)^2
=K\chi S^4(R/d)^2.
\]
For \(T\leq R\leq T^{1+\delta_0}\) the same bound follows directly from (H3). Above \(T^{1+\delta_0}\) the bound acquires the factor \(\varepsilon^{-1}\). Repeating \eqref{eq:6.53} with \(S\) in place of \(T\) and unit initial gain gives a bounded normalized recursion, since the additional tail is at most
\[
C_m\varepsilon^{-1}(S/T^{1+\delta_0})^{\omega_m}
\leq C_m\varepsilon^{-1}T^{-\delta_0\omega_m}=o(1).
\]
The resulting volume density is bounded by \(C_m\chi^mS^{4(m-1)}\), which proves \eqref{eq:6.55}.

The power of \(\varepsilon\) in this assertion is sharp under these hypotheses. We give a translation-invariant example to make the optimality precise. Assume \(S\geq1\), let \(n=\lfloor S\rfloor\geq1\), let \(v_x=n^{-2}\mathbf1_{x+Q_n}\) in the real Hilbert space \(\ell^2(\mathbb Z^4)\), and put \(A_{xy}=\langle v_x,v_y\rangle\). Thus \(0\leq A_{xy}\leq1\), \(A_{xx}=1\), and \(A_{xy}=0\) for \(\rho(x-y)\geq n\). On a finite set \(\Lambda\) consider
\begin{equation}\label{eq:6.56}
\Psi_\Lambda(x,y)=
\exp\left(-\tau\sum_{i\in\Lambda}x_iy_i\right)
\det(I-XA_\Lambda YA_\Lambda^{\mathsf t}),
\qquad \tau=4(2n)^4,
\end{equation}
where \(X,Y\) are the diagonal matrices of the field variables. The determinant is stable, since \(X^{-1}-A_\Lambda YA_\Lambda^{\mathsf t}\) has strictly negative definite imaginary part at upper-half-plane arguments. Cauchy--Binet gives its coefficient at \(x_Iy_J\), for \(|I|=|J|\), as \((-1)^{|I|}\det(A_{I,J})^2\). The Gaussian factor is approximated by \(\prod_i(1-\tau x_iy_i/l)^l\). This proves the polynomial property (H1).

We verify that \eqref{eq:6.56} is a probability transform. On the tensor square of the exterior algebra of the span of the \(v_i\), let \(L_i\) be exterior multiplication by \(v_i\) in both factors. These operators commute, satisfy \(L_i^2=0\) and \(\|L_i\|\leq1\), and \(L_i\) commutes with \(L_j^*\) whenever \(A_{ij}=0\). For \(I\subseteq\Lambda\) put \(L_I=\prod_{i\in I}L_i\), and define
\[
M_D=\sum_{I\subseteq D}(-1/\tau)^{|I|}L_I^*L_I,
\qquad D\subseteq\Lambda .
\]
Writing \(D_0=(2n)^4\geq16\), we claim that
\[
M_D\geq(1-D_0^{-1})M_{D\setminus\{i\}}\geq0
\qquad(i\in D).
\]
Induct on \(|D|\), starting with \(M_\varnothing=I\). For \(B=D\setminus\{i\}\),
\[
M_D=M_B-\tau^{-1}L_i^*M_BL_i.
\]
Remove from \(B\) the at most \((2n-1)^4-1<D_0\) indices \(j\) with \(A_{ij}\ne0\), obtaining \(B'\). The induction hypothesis and the displayed recursion on smaller sets give
\[
0\leq M_B\leq M_{B'}
\leq(1-D_0^{-1})^{-D_0}M_B\leq4M_B.
\]
Since \(L_i\) commutes with \(M_{B'}\),
\(L_i^*M_BL_i\leq M_{B'}\leq4M_B\). This proves the claim.

Let \(\Omega\) be the tensor vacuum and let \(z_i\) be independent circular complex Gaussians of variance \(\tau\). The nonnegative density relative to their law
\[
\left\langle
\sum_{I\subseteq\Lambda}\tau^{-|I|}z_I L_I\Omega,\,
M_\Lambda
\sum_{J\subseteq\Lambda}\tau^{-|J|}z_J L_J\Omega
\right\rangle,
\qquad z_I=\prod_{i\in I}z_i,
\]
has transform \eqref{eq:6.56}. Indeed, expanding \(M_\Lambda\) retains only subsets \(K\subseteq\Lambda\setminus(I\cup J)\) (since \(L_i^2=0\)), with weight \((-\tau)^{-|K|}\langle L_{I\cup K}\Omega,L_{J\cup K}\Omega\rangle\). Under the independent Gaussian law, differentiating \(\mathbb E e^{i\sum_v(x_vz_v+y_v\bar z_v)}=e^{-\tau\sum_v x_vy_v}\) gives
\[
\mathbb E\bigl[\bar z_Iz_J e^{i\sum_v(x_vz_v+y_v\bar z_v)}\bigr]
=e^{-\tau\sum_v x_vy_v}
\sum_{S\subseteq I\cap J}
\tau^{|S|}(i\tau)^{|I\setminus S|+|J\setminus S|}x_{I\setminus S}y_{J\setminus S}.
\]
Setting \(I_0=I\setminus S\), \(J_0=J\setminus S\), and \(U=S\cup K\subseteq\Lambda\setminus(I_0\cup J_0)\), the sum over disjoint partitions \(U=S\cup K\) of \((-1)^{|K|}\tau^{-|U|}\langle L_{I_0\cup U}\Omega,L_{J_0\cup U}\Omega\rangle\) vanishes unless \(U=\varnothing\). What remains is \(e^{-\tau\sum_v x_vy_v}\sum_{I_0,J_0}i^{|I_0|+|J_0|}\langle L_{I_0}\Omega,L_{J_0}\Omega\rangle x_{I_0}y_{J_0}\). Since \(\langle L_{I_0}\Omega,L_{J_0}\Omega\rangle\) equals \(\det(A_{I_0,J_0})^2\) when \(|I_0|=|J_0|\) and \(0\) otherwise, this equals \eqref{eq:6.56}, including the constant term one. Consistency under restriction follows by setting unused field variables to zero. The finite-dimensional laws consequently define a translation-invariant complex field.

Its covariance is \(\tau\delta_{xy}+A_{xy}^2\), so \(\chi\asymp n^4\). For \(m\geq2\), expansion of the logarithmic determinant gives
\[
D_m(E,F)=\operatorname{tr}\bigl((A_{E,F}A_{E,F}^{\mathsf t})^m\bigr).
\]
When \(d\geq n\) this vanishes. Otherwise the fourth-order trace is at most \(KR^4n^{12}\), by choosing the first vertex in \(B_R\) and the next three within distance \(n\) of their predecessors. It follows that
\[
D_2(E,F)^{1/2}\leq KR^2n^6
\leq K\chi T^4\varepsilon(R/d)^2 .
\]
Thus (H3) holds even with the gain at every scale. Conversely, in the trace on \(Q_R\), choose the first vertex at distance at least \(n\) from the boundary and all remaining \(2m-1\) vertices within distance \(\lfloor n/4\rfloor\) of it. Every matrix entry in these terms is bounded below by a positive absolute constant. For \(R\geq4n\) this gives
\[
D_m(Q_R,Q_R)\geq k_m|Q_R|n^{4(2m-1)}.
\]
After division by \(|Q_R|\chi^mT^{4(m-1)}\), the lower bound is \(k_m\varepsilon^{m-1}\). This verifies the sharpness of \eqref{eq:6.55} and explains the additional gain supplied by (H2).
\end{remark}

\section*{Acknowledgments}
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}